\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,graphicx,booktabs,bm,mathrsfs,microtype,xcolor}
\usepackage{hyperref}
\hypersetup{pdftitle={Corner formation and continuation to cusps for the water wave equations without surface tension},pdfauthor={Feng Shao, Dongyi Wei, Zhifei Zhang}}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[prop]{Definition}
\theoremstyle{remark}
\newtheorem{rem}{Remark}[section]
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\e}{\varepsilon}\newcommand{\dd}{\,d}
\newcommand{\p}{\partial}\newcommand{\del}{\nabla}
\newcommand{\dv}{\operatorname{div}}\newcommand{\rr}{\operatorname{Re}}\newcommand{\ii}{\operatorname{Im}}
\newcommand{\cl}{\overline}\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\wt}{\widetilde}

\newcommand{\HH}{\mathbb H}

\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks
\title[Corner formation and continuation for water waves]{Corner formation and continuation to cusps for the water wave equations without surface tension}
\author[F. Shao]{Feng Shao}
\address[F. Shao]{Academy of Mathematics \& Systems Science and Hua Loo-Keng Center for Mathematical Sciences, Chinese Academy of Sciences, Beijing 100190, China}
\email{fshao@amss.ac.cn}
\author[D. Wei]{Dongyi Wei}
\address[D. Wei]{School of Mathematical Sciences, Peking University, Beijing 100871, China}
\email{jnwdyi@pku.edu.cn}
\author[Z. Zhang]{Zhifei Zhang}
\address[Z. Zhang]{School of Mathematical Sciences, Peking University, Beijing 100871, China}
\email{zfzhang@math.pku.edu.cn}
\date{\today}
\begin{document}
\begin{abstract}
We consider the two-dimensional irrotational water wave equations without surface tension. By computer-assisted proofs, we construct two self-similar solutions for zero gravity which form corners of fluid angles approximately $46.8751^\circ$ and $49.5966^\circ$, respectively.

For any admissible self-similar profile, we prove a finite-codimensional stability result and construct asymptotically self-similar finite-energy solutions with an analytic initial interface and velocity, allowing nonzero gravity. We also construct bounded drops forming any prescribed number of corners simultaneously.

We further investigate the evolution of the interface after corner formation. Independently of the self-similar construction, we establish a local existence result for a class of symmetric angled-crested water waves with initial relative velocity of order $r^q$, where $r$ is the distance to the vertex, $0<q<1$ and the fluid angle is smaller than $\pi/(1+q)$. The corner immediately evolves into a cusp. Applying this result, we continue selected symmetric finite-energy solutions through the singular time, preserving the energy. The abstract results on corner formation and continuation do not rely on the computer-assisted construction of the two profiles.
\end{abstract}
\maketitle
\tableofcontents

% ---------------------------------------------------------------------
\section{Introduction}\label{first}

We consider the following free-boundary problem:
\begin{equation}\label{Eq.Euler}
\begin{aligned}
 \p_tu+u\cdot\nabla u+\nabla P&=-g e_2,\qquad \dv u=\curl u=0 &&\text{in }\Omega(t),\\
 P&=0,\qquad V_{\bf n}=u\cdot{\bf n}&&\text{on }\p\Omega(t),
\end{aligned}
\end{equation}
Here $u=(u_1,u_2)$ is the velocity, $P$ is the pressure, $e_2=(0,1)$ and $g\geq0$ is the gravitational acceleration. The unit normal $\mathbf n$ points out of the fluid, and $V_{\bf n}$ is the normal velocity of the free boundary. The fluid density is one, and the exterior pressure is zero. In the infinite-depth problem, the fluid occupies the region
\begin{equation}\label{Eq.domain}
 \Omega(t)=\{(x_1,x_2)\in\R^2:x_2<\eta(t,x_1)\}.
\end{equation}
By \eqref{Eq.domain}, the kinematic condition in \eqref{Eq.Euler} is
\begin{equation}\label{Eq.kinematic}
 \p_t\eta(t,x_1)+u_1(t,x_1,\eta(t,x_1))\p_1\eta(t,x_1)=u_2(t,x_1,\eta(t,x_1)).
\end{equation}
We first construct solutions of \eqref{Eq.Euler} whose free surfaces form a corner in finite time although the slope remains bounded. We then use the interface and velocity at the singular time as initial data for the outgoing problem. Corollary \ref{Cor.all} gives finite-energy solutions which start from analytic data and continue through the corner formation time. The fluid angles and the corresponding outgoing cusp exponents are given in \eqref{Eq.both}.

The terminal velocity gives the relevant length scale for the continuation. For the symmetric finite-energy solutions that we continue below, place the vertex at the origin. Along either arm of the terminal interface we have
\begin{equation}\label{Eq.firstvelocity}
 |u(T,x)-u(T,0)|\asymp |x|^{1-1/\beta},\qquad 1<\beta<\frac32 .
\end{equation}
By \eqref{Eq.firstvelocity},
\begin{equation}\label{Eq.timescale}
 \frac{|x|}{|u(T,x)-u(T,0)|}\asymp |x|^{1/\beta}\longrightarrow0\qquad\text{as }x\longrightarrow0 .
\end{equation}
Thus the time needed for the relative velocity to produce a displacement of size $|x|$ is of order $|x|^{1/\beta}$. This gives the scale $|x|\asymp(t-T)^\beta$ used in the outgoing construction.

\subsection{Main results}\label{Subsec.main}
We denote by $A=-\p_{\bf n}P$ the Taylor coefficient and by $\kappa$ the curvature of the interface. All the angles in this paper are measured inside the fluid. For a graph tending to $c$ at infinity we write
\begin{equation}\label{Eq.energy}
 E(t)=\frac12\int_{\Omega(t)}|u(t,x)|^2\dd x+
 \frac g2\int_\R|\eta(t,x_1)-c|^2\dd x_1.
\end{equation}
If $g=0$, only the kinetic energy occurs in \eqref{Eq.energy}. Reflection symmetry means that $\eta,u_2,P$ are even and $u_1$ is odd in $x_1$.

We first state the conditions on the incoming profile used in Theorems \ref{Thm.local}, \ref{Thm.drop} and \ref{cross}. Write $z=-x_2+i x_1$ and $\HH=\{w\in\C:\rr w>0\}$. We take
\begin{equation}\label{Eq.admissible}
 1<\beta<\frac32,\qquad q=1-\frac1\beta,\qquad 0<\nu<\frac{1}{1+q}.
\end{equation}
The exponents used for the far-field estimates are
\begin{equation}\label{Eq.exponents}
 s=\nu/\beta,\qquad p=1-\nu,\qquad \alpha=\nu-s,\qquad d=1/s .
\end{equation}
\begin{definition}\label{Def.profile}
Assume \eqref{Eq.admissible}. We call $(Z,F)$ an admissible profile if the following conditions hold.
\begin{enumerate}
\item $Z,F$ are holomorphic in $\HH$, extend holomorphically across each finite point of $i\R$ and are real symmetric. Write
\begin{equation}\label{Eq.profiledef}
 D=Z',\qquad R_*=1/D,\qquad V_*=V=F'/D,\qquad
 ib_*=(\beta Z-\cl V)/D\quad\text{on }i\R .
\end{equation}
We have $D\ne0$ on $\cl{\HH}$ and
\begin{equation}\label{Eq.KB}
 K=\rr(\beta Z\cl D-F')=0,\qquad
 B=\rr((2\beta-1)F-\beta ZV)+\tfrac12|V|^2=0\qquad (w=iy).
\end{equation}
\item There is a constant $C>1$ such that for $y\in\R$,
\begin{equation}\label{Eq.positive}
 C^{-1}\langle y\rangle^p\leq\rr R_*(iy)\leq|R_*(iy)|\leq C\langle y\rangle^p,
 \qquad b_*(y)/y\geq C^{-1}.
\end{equation}
Here $b_*(y)$ denotes the value at $iy$ and the quotient at zero is $b_*'(0)$.
\item As $|w|\to\infty$ in $\cl\HH$, for some $c_R>0$,
\begin{equation}\label{Eq.tails}
 R_*=c_Rw^p+O(|w|^{p-s}),\qquad V_*=c_Vw^\alpha+O(|w|^{\alpha-s}),
 \qquad c_V=-\frac1{\beta-1}.
\end{equation}
The estimates in \eqref{Eq.tails} hold after applying $(w\p_w)^j$ for any fixed integer $j\geq0$ to the remainders.
\end{enumerate}
\end{definition}

By \eqref{Eq.KB}, $b_*$ is real. By the symmetry in Definition \ref{Def.profile}, $b_*(0)=0$. The normalization of $c_V$ in \eqref{Eq.tails} can be made whenever $c_V<0$. Indeed, under the change $(Z,F)\mapsto(\ell Z,\ell^2 F)$, we have
\begin{equation}\label{Eq.scalecV}
 (K,B,R_*,V_*,b_*)\longmapsto(\ell K,\ell^2 B,\ell^{-1}R_*,\ell V_*,b_*),
 \qquad \ell=-\frac{1}{(\beta-1)c_V}>0 .
\end{equation}
The interface and velocity profiles associated with $(Z,F)$ are given by
\begin{equation}\label{Eq.profilesurface}
 \eta_{\rm s}(\ii Z(iy))=-\rr Z(iy),\qquad
 (u_{2{\rm s}}+iu_{1{\rm s}})\circ Z=V_*.
\end{equation}
By Lemma \ref{Lem.any}, $Z$ is injective and the interface in \eqref{Eq.profilesurface} is a graph. We first construct two admissible profiles.
\begin{thm}[Self-similar solutions]\label{Thm.profiles}
Let $g=0$ and $T>0$. There exist two admissible profiles in the sense of Definition \ref{Def.profile} which give rise to reflection symmetric solutions of \eqref{Eq.Euler} of the form
\begin{equation}\label{Eq.similarity}
\begin{aligned} \eta(t,x_1)&=(T-t)^\beta\eta_{\rm s}\left(\frac{x_1}{(T-t)^\beta}\right),\quad
 u(t,x)=(T-t)^{\beta-1}u_{\rm s}\left(\frac{x}{(T-t)^\beta}\right),\\
 P(t,x)&=(T-t)^{2\beta-2}P_{\rm s}\left(\frac{x}{(T-t)^\beta}\right).\end{aligned}
\end{equation}
The two pairs $(\beta,\nu)$ belong respectively to the two boxes
\begin{equation}\label{Eq.box}
 \begin{array}{|c|c|c|}
 \hline
 &\beta&\nu\\ \hline
 {\rm I}&(1.27633176795,1.27633176797)&(0.26041701132,0.26041701134)\\ \hline
 {\rm II}&(1.24122646870,1.24122646873)&(0.27553673374,0.27553673376).\\ \hline
\end{array}
\end{equation}
For $0\leq t<T$, the free boundary, velocity and pressure of either solution are real analytic at every finite point up to the boundary. The pressure is positive in the fluid and the Taylor coefficient is positive on the free boundary. Moreover,
\begin{equation}\label{Eq.rates}
 \sup_{t<T}\|\p_1\eta(t)\|_\infty<\infty,\qquad
 \|\kappa(t)\|_\infty\asymp (T-t)^{-\beta},\qquad
 \|\del u(t)\|_\infty\asymp (T-t)^{-1}.
\end{equation}
The graph has a local minimum at $x_1=0$ and two maxima at $\pm (T-t)^\beta X_m$. The limiting graph is
\begin{equation}\label{Eq.cornerexact}
 \eta(T,x_1)=-\cot(\pi\nu/2)|x_1|.
\end{equation}
The convergence is locally uniform and is smooth away from zero. The kinetic energy of either solution is infinite.
\end{thm}

\begin{rem}\label{Rem.computer}
In the proof of Theorem \ref{Thm.profiles}, the far-field coefficients follow from analytic recurrences, but the approximate profiles on the whole boundary use numerically fitted rational functions. Sections \ref{S.profileI} and \ref{S.curve} correct these approximations. The bounds on the defects and the inverses used in the correction are verified by interval computations as described in Appendix \ref{App.guide}. The plots in Figures \ref{Fig.crests} and \ref{Fig.incoming} are not used in the proof.

Theorems \ref{Thm.local}, \ref{Thm.drop} and \ref{cross} apply to any admissible profile. In particular, they do not require $\ii D(iy)$ to have exactly one zero on $y>0$. Theorem \ref{main} does not require an incoming profile.
\end{rem}

\begin{figure}[htbp]
\centering\includegraphics[width=.98\linewidth]{figures/crests.pdf}
\caption{Schematic illustrations of the two reference profiles. The left panel has equal scales. On the right we subtract the height at the origin to show the shallow depressions. The fluid lies below each graph. The curves are not numerical evaluations of the profiles.}\label{Fig.crests}
\end{figure}

To state our next result, let $Z$ denote the conformal map from $\HH$ onto the initial fluid domain and put
\begin{equation}\label{Eq.RVdef}
 R=1/Z',\qquad V=(u_2+i u_1)\circ Z .
\end{equation}
On $w=iy$ we use the Fourier transform $\widehat f(\xi)=\int_\R e^{-iy\xi}f(y)\dd y$. For $M=2,4,8,\ldots$, $|f|_{j,M}$ denotes the $H^j$ norm of $f(M\,\cdot)$ on $1/2<|\cdot|<2$, and $|f|_{j,1}=\|f\|_{H^j(-2,2)}$. We allow a fixed enlargement of the intervals. Let $\mathcal Y_j$ be the real Banach space of pairs with Fourier support in $(-\infty,0]$ and finite norm
\begin{equation}\label{Eq.data}
 \|h\|_{\mathcal Y_j}=\sup_{M=1,2,4,\ldots} M^2\big(|h_1|_{j,M}+|h_2|_{j,M}\big).
\end{equation}
In the symmetric case we use the subspace defined by $h(-y)=\overline{h(y)}$.

\begin{thm}[Finite energy solutions]\label{Thm.local}
Let $(Z,F)$ be an admissible profile, $g\geq0$ and $T>0$. Then the following assertions hold.
\begin{enumerate}
\item There exists a symmetric finite energy solution of \eqref{Eq.Euler} for $0\leq t<T$. The initial data can be chosen to be
\begin{equation}\label{Eq.initial}
 \eta(0,x_1)=c+\int_0^\infty\psi(r)\cos(rx_1)\dd r,\qquad
 (u_2+i u_1)(0,z)=\int_0^\infty\varphi(r)e^{-rz}\dd r,
\end{equation}
where $\psi\in C^\infty_c(\R;\R)$ is even and $\varphi\in C^\infty_c((0,\infty);\R)$. Both initial functions are entire. The solution is real analytic before $T$ and satisfies \eqref{Eq.rates}. The pressure is positive in the fluid and, on the surface,
\begin{equation}\label{Eq.Taylor}
 A(t,x_1)\asymp
 \begin{cases}
 ((T-t)^\beta+|x_1|)^{2q-1}(1+|x_1|)^{-1-2q},&g=0,\\
 1+((T-t)^\beta+|x_1|)^{2q-1},&g>0,
 \end{cases}
 \qquad q=1-1/\beta .
\end{equation}
We have $E(t)=E(0)<\infty$. The velocity extended by zero converges strongly in $L^2(\R^2)$ at $T$. For the data in \eqref{Eq.initial}, $\eta(t)-c$ converges strongly in $L^2(\R)$. The limiting interface is smooth away from the origin and
\begin{equation}\label{Eq.localcorner}
 \eta(T,x_1)=-\cot(\pi\nu/2)|x_1|+o(|x_1|),\qquad x_1\to0 .
\end{equation}
In the units of Subsection \ref{Sec.local} with $T=1$, the rescaled graph $(1-t)^{-\beta}\eta(t,(1-t)^\beta\,\cdot)$ converges to $\eta_{\rm s}$ in $C^\infty_{\rm loc}$. The velocity has the corresponding limit in conformal coordinates.
\item For the given profile, fix the time, the position of the singularity, and the conformal normalization. Let $n$ be sufficiently large and $\mathcal Y=\mathcal Y_{n+8}$. In the units of \eqref{Eq.gravity} there are a bounded surjection $\Pi:\mathcal Y\longrightarrow\R^N$, a linear right inverse $J$ with Schwartz columns supported in frequency in compact subsets of $(-\infty,0)$, and $r>0$ such that for all sufficiently large $L_0$ the data
\begin{equation}\label{Eq.graph}
 (R,V)|_{t=0}=(R^\circ,V^\circ)|_{t=0}+h+J a_{L_0}(h),\qquad h\in\ker\Pi,\quad\|h\|_{\mathcal Y}<r ,
\end{equation}
form a $C^{1,1}$ submanifold of codimension $N<\infty$. Here $(R^\circ,V^\circ)$ is given in \eqref{Eq.cutoff}. The corresponding finite energy solutions form the same corner at time one and satisfy \eqref{Eq.decaypert}. Conversely, every solution small in the initial norm and in the norm on the left hand side of \eqref{Eq.decaypert} is obtained in this way. This assertion holds both in the full space $\mathcal Y$ and in its reflection symmetric subspace. We have $N\geq4$ in the symmetric space and $N\geq7$ in the full space. Data with all the $\mathcal Y_j$ bounds give smooth solutions before the singular time.
\end{enumerate}

\end{thm}

\begin{rem}
The symmetric manifold in \eqref{Eq.graph} contains the data in part \textup{(1)}. The initial interface and velocity in \eqref{Eq.initial} are analytic in the physical variables. The codimension in \eqref{Eq.graph} is computed with the singular time, the vertex and the conformal normalization fixed. See Remark \ref{Rem.full} for the effect of varying the parameters.
\end{rem}

\begin{rem}\label{Rem.scaling}
The solutions in Theorem \ref{Thm.local} are asymptotically self-similar near the corner. To see why they are not globally self-similar, suppose that \eqref{Eq.similarity} holds in the entire fluid and $E(0)<\infty$. If $g>0$, we first translate the constant height at infinity to zero. Changing variables in \eqref{Eq.energy} gives
\begin{equation}\label{Eq.exactenergy}
E(0)=E(t)=\frac{(T-t)^{4\beta-2}}2\int_{\Omega_{\rm s}}|u_{\rm s}(X)|^2\dd X
 +\frac{g(T-t)^{3\beta}}2\int_\R|\eta_{\rm s}(X_1)|^2\dd X_1,
\end{equation}
where the second term is omitted when $g=0$. If $g=0$ and $u_{\rm s}\ne0$, then $\beta=1/2$. For $\beta$ satisfying \eqref{Eq.admissible}, letting $t\uparrow T$ in \eqref{Eq.exactenergy} gives $E(0)=0$.
\end{rem}

For the drop we use the conformal map from $\mathbb D=\{|\zeta|<1\}$, normalized by $z(0)=0$. For $m\ge1$, fix $L_0$ large and write $\zeta=\exp(-iy/(mL_0))$ on the circle. The initial variables and the area are
\begin{equation}\label{Eq.diskdata}
 R=-\frac{mL_0}{\zeta z_\zeta},\qquad V=(u_2+i u_1)\circ z,\qquad
 \mathcal S(R)=m^2L_0^2\int_{\mathbb D}\frac{\dd A(\zeta)}{|\zeta R|^2}.
\end{equation}
Let $\mathcal Y^{m}_{L_0}$ denote the real Banach space of pairs in \eqref{Eq.dropmodes} with the norm in \eqref{Eq.data} of order $n+8$ on one period $|y|\le\pi L_0$, using the extension in \eqref{Eq.dropmodes} on the end blocks. Here and below $M\lesssim L_0$ in this norm. For fixed $L_0$ it is equivalent to the Sobolev norm of order $n+8$ on the circle.
\begin{thm}[A bounded drop]\label{Thm.drop}
Let $(Z,F)$ be an admissible profile, $g\ge0$, $S,T>0$ and $m\ge1$ an integer. We state the assertions on the shape, the symmetry and the kinetic energy in the frame falling from rest at $t=0$.
\begin{enumerate}
\item There is a solution of \eqref{Eq.Euler} on $[0,T)$ in a simply connected bounded domain of area $S$, invariant under reflection in the real axis in the $z$ plane and rotation by $2\pi/m$. The initial domain is $Z_i(\mathbb D)$ and the initial complex velocity $u_2+i u_1=P_i(z)$, where $Z_i,P_i$ are real coefficient polynomials and $\rr(-Z_i')>0$ on $\cl{\mathbb D}$. The kinetic energy is strictly positive, finite and conserved. The solution is real analytic before $T$.

The limiting parametrization is one-to-one. There are exactly $m$ corners, all of opening $\pi\nu$. At each of them the local similarity limit is the given profile up to a rotation and a dilation. The boundary and velocity converge smoothly off these points. The zero extensions of the velocities converge strongly in $L^2$. If $r$ is the shortest boundary arclength to the $m$ marked particles, then
\begin{equation}\label{Eq.dropTaylor}
 P>0\quad\hbox{in }\Omega(t),\qquad A\asymp\big((T-t)^\beta+r\big)^{2q-1},\qquad \inf_{0\leq t<T}\inf_{\p\Omega(t)} A>0 .
\end{equation}
Moreover, $\|\del u(t)\|_\infty\asymp(T-t)^{-1}$ and $\|\kappa(t)\|_\infty\asymp(T-t)^{-\beta}$.
\item Fix $m$ and the normalization of \eqref{Eq.diskdata}. Let $N$ be given by \eqref{Eq.N} in the symmetric space for this profile. For $L_0$ sufficiently large there are a surjection $\Pi_{L_0}:\mathcal Y^m_{L_0}\to\R^N$, a right inverse $J_{L_0}$ and a $C^{1,1}$ map $a_{L_0}^{m}$ defined near zero in $\ker\Pi_{L_0}$ such that the data
\begin{equation}\label{Eq.diskgraph}
 (R,V)(0)=(R^\circ,V^\circ)(0)+h+J_{L_0}a_{L_0}^{m}(h),
 \qquad \Pi_{L_0}h=0,\quad \|h\|_{\mathcal Y^{m}_{L_0}}<r
\end{equation}
form a submanifold of codimension $N$ in $\mathcal Y^m_{L_0}$. Here $(R^\circ,V^\circ)$ is given by \eqref{Eq.diskref}. The corresponding solutions satisfy \eqref{Eq.diskbounds} through order $n+4$ and form $m$ corners at time one. Smooth data give \eqref{Eq.diskbounds} at every fixed order. The data in part \textup{(1)} can be chosen on this manifold before dilation. After a fixed dilation to area $S$ and time $T$, the intersection of this manifold with the hypersurface of area $S$ has codimension $N$ in the hypersurface locally at the polynomial data.
\end{enumerate}
\end{thm}
\begin{rem}
The codimension in Theorem \ref{Thm.drop} is taken in the space with the prescribed symmetries. All the corners are determined by the same solution on one period. For a bounded drop with $g>0$, given a solution $(\Omega,u,P)$ for $g=0$, we take
\begin{equation}\label{Eq.droplift}
 \Omega_g(t)=\Omega(t)-\tfrac12gt^2e_2,\qquad
 (u_g,P_g)(t,x)=(u-gt e_2,P)(t,x+\tfrac12gt^2e_2).
\end{equation}
By \eqref{Eq.Euler}, the initial data and the area are unchanged. The symmetries and the kinetic energy assertion hold in the falling frame.
\end{rem}

We now pose the initial value problem at the corner. In Theorems \ref{main} and \ref{cross}, the singular time is zero and the vertex is at the origin.

Let $g\geq0$, $X=-x_2$, $Y=x_1$ and $Z=X+iY$. Denote by $U^{\rm ph}$ the physical velocity in the $(X,Y)$ coordinates. For an interface $X=\mathcal H(t,Y)$ with $\mathcal H(t,Y)\to c_\infty$ as $|Y|\to\infty$, let $\Omega^{\rm ph}=\{X>\mathcal H(t,Y)\}$ and
\begin{equation}\label{physicalenergy}
 \mathcal E=\frac12\int_{\Omega^{\rm ph}}|U^{\rm ph}|^2\,dX\,dY+
 \frac g2\int_\R|\mathcal H-c_\infty|^2\,dY .
\end{equation}
As before, we extend the velocity by zero when comparing velocities on different domains.

We now pass to the falling frame by subtracting $gt^2/2$ from the downward coordinate and $gt e_X$ from the velocity. We continue to write $X$ for the downward coordinate in this frame. Let $u=(f,w)=U^{\rm ph}-gt e_X$ and $F=f-iw$. By \eqref{Eq.Euler},
\begin{equation}\label{eul}
 u_t+u\cdot\del u=-\del P,\qquad F\ \text{holomorphic},\qquad P|_{\p\Omega}=0 .
\end{equation}
We assume symmetry with respect to the $X$ axis. At infinity we require $u+gt e_X\to0$ and $P-g(X-c_\infty+gt^2/2)\to0$. Let
\begin{equation}\label{Eq.outpar}
 0<q<1,\qquad 0<\theta<\frac{\pi}{2(1+q)}.
\end{equation}
The opening is $2\theta$. We use $e=\tan\theta$ and label the upper arm by its initial position $x_0(y)+i h_0(y)$, where $y>0$ and $h_0(y)=ey$. The similarity exponent is $\beta=1/(1-q)$; the estimates below use $a=1-q$ and $d=(1-q)/q$. Let $F_0$ be holomorphic in the initial fluid, continuous on its closure, symmetric under conjugation, zero at the tip and $O(|Z|^{-1-p})$ at infinity, with $p=3/4$. Write $b_0(y)=\rr F_0(x_0(y)+i h_0(y))$. The two longitudinal variables are
\begin{equation}\label{two}
 u_0=\log y,\qquad s=\log y+y,\qquad \p_s=(1+y)^{-1}\p_{u_0}.
\end{equation}
Assume $x_0,b_0$ are real traces of bounded holomorphic functions on a fixed strip of $s$. Require, for some $\lambda>0$, in this strip
\begin{align}
 x_0=y+O(y^{1+\lambda}),\qquad b_0=y^q+O(y^{q+\lambda})\quad &(y\le1),\label{data0}\\
 x_0=c_\infty+O(y^{-1-p}),\qquad b_0=O(y^{-1-p})\quad &(y\ge1).\label{datainf}
\end{align}
Here and below the weights in a complex neighborhood are evaluated at the real center. Since $ds/dy=(1+y)/y$, the analytic inverse function theorem on disks of radius comparable to $y/(1+y)$ gives the inverse $y(s)$ on a smaller strip. For the range of $q,\theta$ in \eqref{Eq.outpar}, if the leading coefficient of $b_0$ in \eqref{data0} is $b_{\rm in}>0$, we solve the normalized problem with gravity $g/b_{\rm in}^2$ and take
\begin{equation}\label{Eq.normalize}
 (\Omega^{\rm ph},U^{\rm ph},P)(t)
 =\big(\Omega^{\rm ph}_{1},b_{\rm in}U^{\rm ph}_{1},b_{\rm in}^2P_{1}\big)(b_{\rm in}t),
\end{equation}
where the subscript $1$ denotes the solution with initial velocity divided by $b_{\rm in}$.

\begin{thm}[The initial value problem with a corner]\label{main}
Let $g\geq0$ and let $q,\theta$ satisfy \eqref{Eq.outpar}. Assume that the initial domain and $F_0$ satisfy the above conditions, including \eqref{data0} and \eqref{datainf}, with $b_{\rm in}>0$. Then there exist $t_+>0$ and a symmetric solution of \eqref{eul} on $[0,t_+]$, classical off the tip for positive times. The interface is a graph, the physical velocity is uniformly $C^q$ in space and the pressure is positive inside the fluid. We have $-\p_nP>0$ on the regular arms. The velocity extended by zero and the relative height attain their initial values strongly in $L^2$, and the energy \eqref{physicalenergy} is conserved. Write $(x(t,y),h(t,y))$ for the position in the falling frame of the particle initially at $(x_0(y),ey)$. For small $y>0$ we have
\begin{equation}\label{estmain}
 x\asymp y(1+ty^{q-1}),\qquad h\asymp ey/(1+ty^{q-1}),\qquad x_s\asymp x,\qquad h_s\asymp h .
\end{equation}

For fixed $q,\theta,g,c_\infty$, choose one of the homogeneous solutions in Subsection \ref{continuation} and a bounded right inverse as in Proposition \ref{rightinverse} at the base data. In the class \eqref{rate} with normalization \eqref{Eq.select}, the solution is locally unique and is locally Lipschitz as a function of the two initial traces in the norms of Subsection \ref{Sec.selection}. This does not give uniqueness among all finite-energy solutions with the same corner data.
\end{thm}

\begin{rem}
For example, we may take
\begin{equation}
 x_0(y)=\frac{y}{\sqrt{1+y^2}},\qquad F_0(Z)=\frac{Z^q}{\rr((1+ie)^q)(1+Z)^4},
\end{equation}
where we take the principal branch of $Z^q$. The choice of $s$ in \eqref{two} allows a strip of fixed width in $y$ near infinity. We need this property in applying Theorem \ref{main} to the solution with initial data \eqref{Eq.initial}.
\end{rem}

\begin{thm}[Formation of a cusp]\label{cross}
Let $(Z,F)$ be an admissible profile, $g\ge0$ and $T>0$. Take the symmetric solution with initial data \eqref{Eq.initial} constructed in part \textup{(1)} of Theorem \ref{Thm.local}. Translate the singular time to zero. Write $\nu_i=\nu$ for the incoming exponent, so that the opening is $\pi\nu_i$. By \eqref{Eq.admissible},
\begin{equation}\label{Eq.angleq}
 q=1-1/\beta,\qquad 0<q<1,\qquad (1+q)\nu_i<1 .
\end{equation}
There exists $t_+>0$ such that the solution can be continued to $[0,t_+]$ with the following properties. The solution is classical away from the tip on both open time intervals. Denoting by $\mathbf 1(t)$ the characteristic function of the fluid, we have
\begin{equation}\label{Eq.globalmatch}
\begin{aligned}
 \lim_{t\to0^\pm}\big(\|\mathbf 1(t)U^{\rm ph}(t)-\mathbf 1(0)U^{\rm ph}(0)\|_{L^2(\R^2)}
 +\|\mathcal H(t)-\mathcal H(0)\|_{L^2(\R)}\big)&=0,\\
 \mathcal E(t)&=\mathcal E(0).
\end{aligned}
\end{equation}
Here the data at $t=0$ are the terminal data in Theorem \ref{Thm.local}. The mass and momentum equations hold in the sense of distributions across $t=0$ without a force concentrated at the tip. At each regular point of the terminal interface, the limits of the velocity, pressure and their spatial derivatives from both sides agree. Away from the tip the velocity and the graph are $C^1$ in time, smooth in space and satisfy the Euler equations through $t=0$.

For $0<t\leq t_+$, the tip has physical coordinates $(gt^2/2,0)$. In the falling coordinates $x=X-gt^2/2$, $h=|Y|$ the arms satisfy, for each fixed $0<t\le t_+$,
\begin{equation}\label{cusp}
 h\sim c_+ t^{-2/q} x^{2/q-1}\quad (x\downarrow0),\qquad
 \del U^{\rm ph}\longrightarrow \frac1t\operatorname{diag}(1,-1),\qquad
 -\p_nP\sim \frac{2h}{t^2},
\end{equation}
where $c_+>0$ is determined by the selected outgoing profile and the velocity normalization. The asymptotics in \eqref{cusp} also hold for the solutions given by Theorem \ref{main}, with the constant $c_+$ of the chosen outgoing profile and normalization. The pressure is positive in the fluid, with strict Taylor sign on the regular arms. For the solutions of Theorem \ref{Thm.local} under consideration, $q<1/3$ and
\begin{equation}\label{twosided}
 \|\del U^{\rm ph}(t)\|_\infty\asymp |t|^{-1},\qquad
 \sup_{\p\Omega^{\rm ph}(t)\ {\rm regular}}(-\p_n P)\asymp |t|^{\beta-2}
 \quad(0<|t|\ll1).
\end{equation}
\end{thm}
\begin{rem}
The regularity at infinity in \eqref{datainf} is used in Theorem \ref{cross}. We verify this condition for the symmetric solutions in part \textup{(1)} of Theorem \ref{Thm.local}. A general element of the manifold \eqref{Eq.graph} need not have analytic initial traces. The uniqueness assertion in Theorem \ref{main} is subject to \eqref{Eq.select}.
\end{rem}

We now apply Theorems \ref{Thm.local}, \ref{Thm.drop} and \ref{cross} to the two profiles in Theorem \ref{Thm.profiles}.
\begin{cor}\label{Cor.all}
Let $T>0$ and $g\ge0$. For each of the two pairs $(\beta,\nu)$ in Theorem \ref{Thm.profiles} there is a finite codimensional manifold of initial data for which the solution has finite energy and forms a corner of opening $\pi\nu$ at time $T$. The symmetric manifold contains data of the form \eqref{Eq.initial} for which the solution admits a continuation through $T$ satisfying \eqref{Eq.globalmatch} and \eqref{weak}. For each fixed $t>T$ sufficiently close to $T$, in the falling frame with origin at the tip,
\begin{equation}\label{Eq.corjet}
 h(t,x)\sim c_+(t-T)^{-2/q}x^{2/q-1}\qquad(x\downarrow0),\qquad q=1-1/\beta .
\end{equation}
The two angles and exponents are approximately
\begin{equation}\label{Eq.both}
 \begin{array}{|c|c|c|c|}
 \hline
 &\pi\nu&q&2/q-1\\ \hline
 \mathrm I&46.8751^\circ&0.216505&8.237677\\ \hline
 \mathrm {II}&49.5966^\circ&0.194345&9.290964\\ \hline
\end{array}
\end{equation}
For either pair and for any $S>0$ and integer $m\ge1$, there are also drops of area $S$ forming $m$ corners of opening $\pi\nu$ simultaneously at $T$, with the initial data and the finite codimensional manifold in Theorem \ref{Thm.drop}.
\end{cor}

We give the proof of Corollary \ref{Cor.all} at the end of Section \ref{S.curve}.

\begin{rem}
For profile \textup{I}, $q\simeq0.21650465$ and $2/q-1\simeq8.237677$. In view of \eqref{cusp}, write $h(t,x)$ for the half-width at axial distance $x$. For each fixed sufficiently small $t>0$ we have
\begin{equation}
 \lim_{x\downarrow0}\frac{h(t,x/2)}{h(t,x)}=2^{1-2/q}\simeq\frac1{301.85}.
\end{equation}
For $t=0$ the corresponding limit is $1/2$.
\end{rem}

\subsection{Related results}

The local well-posedness of the water wave equations has been extensively studied. The early results for small initial data are due to Nalimov, Yosihara and Craig \cite{WWNalimov,WWYosihara,WWCraig}. Wu \cite{WWWu97,WWWu99} proved the local well-posedness for large initial data in two and three dimensions, as well as the positivity of the Taylor coefficient for irrotational gravity water waves of infinite depth. We refer to \cite{LannesBook,WWLannes05,WWLindblad,WWCS,WWSZ08,WWZZ} and the references therein for the general free boundary problem. For the problems with surface tension, see \cite{WWABZ11}. The local theory at low regularity was developed in \cite{WWABZ14,WWHIT,WWAIT1}. See also \cite{WZBreak,DePBreak} for blow-up criteria.

For small localized data, the almost global existence for two-dimensional gravity water waves was proved by Wu \cite{WWWu09}. Global existence was subsequently proved in \cite{WWIPg,WWAD}.

\smallskip
\noindent\textbf{Singularity formation.}
There are various types of singularities in water waves. Following the earlier numerical work \cite{LHC76}, Castro et al. \cite{Turning} proved that water waves with an initially graphical interface may overturn. The formation of splash and splat singularities (self-intersections of the interface) was proved in \cite{Splash,SplashAnnals,SplashCapillary,Splash3D}. For the exclusion of splash singularities in the two-fluid problem under suitable regularity assumptions, see \cite{NoSplashFIL,NoSplashCS}. Our singularity is of a different type: the slope of the graph remains bounded, whereas the curvature and the velocity gradient become unbounded. In fact, distinct particles on the interface remain distinct at the singular time (see Proposition \ref{crosslabel}).

\smallskip
\noindent\textbf{Waves with corners and cusps.}
The existence of steady waves of greatest height was proved by Toland \cite{Toland1978}, and Stokes' conjecture \cite{Stokes1847} on the $120^\circ$ angle at the crest was proved in \cite{AFT,Plotnikov,VarWeiss}. The results on nonexistence of cusps for certain steady waves in \cite{DuPuYang} do not apply to the time-dependent cusps considered here.

For water waves with angled crests, we refer to the local theory of Kinsey and Wu \cite{KW,Wu} and the rigidity result of Agrawal \cite{Ag}, which implies that the angle is preserved in their solution class. See also \cite{AgUniformGravity,AgCap1,AgCap2} for the uniform-in-gravity estimates and capillary water waves. C\'ordoba, Enciso and Grubic \cite{CEGCusps,CEG} established a local theory with corners allowing nonconstant angles and proved singularity formation from certain initially angled crests. However, their local existence results and the local theory of Wu do not apply to the terminal data of our incoming solutions, since the terminal velocity is not Lipschitz at the vertex of the corner. In Theorem \ref{main} we establish a local existence result with such rough initial velocities and show that the corner evolves into a cusp.

\smallskip
\noindent\textbf{Self-similar solutions and jet formation.}
For exact potential flows and local singularities of free surfaces, we refer to \cite{LH76,LH80,KSZ94,ZK,KZWedge}. Liu and Pego \cite{LiuPego2019,LiuPego2021} gave numerical evidence for corner formation for the zero-gravity water wave equations without surface tension. Wu \cite{WuS} constructed self-similar solutions in this setting; the non-flat profiles with an angle already have corners. Recently, Carballeira et al. \cite{Capillary} constructed self-similar capillary waves which form corners with fluid angles close to $\pi$. The pressure and surface tension have the same scaling, i.e.,
\begin{equation}
 2\beta-2=-\beta,\qquad\beta=\frac23.
\end{equation} By reversing time they also constructed solutions smooth immediately after a corner at rest. In contrast, for our problem $1<\beta<3/2$, the terminal velocity is non-Lipschitz and the flow after corner formation develops a cusp. We also mention related numerical and experimental studies of singular free surfaces and jet formation \cite{LHO95,ZKFL00,KM83,GSA14}.

The method of constructing finite-energy singular solutions by truncating self-similar profiles has been used in the study of compressible fluids (see \cite{MRRSprofile,MRRSfinite,SWZrelativistic}). In particular, our finite-codimensional stability analysis in \cite{SWZZaxis} motivates the proof of Theorem \ref{Thm.local}. We refer to \cite{CWWhollow} for self-similar implosion of hollow vortices, \cite{SWZspiral} for self-similar solutions of incompressible Euler, and \cite{JLSreflection,SWWZshock} for continuation through implosion of self-similar shock waves.

\smallskip
\noindent\textbf{Comparison of the outgoing problem with the existing theories.}
The initial velocity at the corner does not have a bounded first derivative. To see this, consider the arm $Y>0$ of the terminal interface. By Lemma \ref{power}, in the downward coordinates and for some $B>0$,
\begin{equation}\label{Eq.secants}
 \rr F_0(x_0(y)+iey)=B y^q+o(y^q),\qquad |x_0(y)+iey|\sim y/\cos\theta .
\end{equation}
Since $F_0(0)=0$ and $0<q<1$, it follows from \eqref{Eq.secants} that
\begin{equation}\label{Eq.nolip}
 \frac{|F_0(x_0(y)+iey)-F_0(0)|}{|x_0(y)+iey|}
 \geq \big(B\cos\theta+o(1)\big)y^{q-1}\longrightarrow+\infty\qquad\text{as }y\downarrow0.
\end{equation}
In particular, the velocity is not Lipschitz at the vertex. The outgoing solution also has a different opening at the tip for every $t>0$: by \eqref{data0} and \eqref{estmain},
\begin{equation}\label{Eq.twolimits}
 \lim_{y\downarrow0}\lim_{t\downarrow0}\frac{h(t,y)}{x(t,y)}=\tan\theta,\qquad
 \lim_{t\downarrow0}\lim_{y\downarrow0}\frac{h(t,y)}{x(t,y)}=0 .
\end{equation}

\subsection{Notations and organization of the paper}
We write $f\lesssim g$ if $f\leq Cg$ and $f\asymp g$ if $f\lesssim g$ and $g\lesssim f$. The constants may depend on a fixed profile and the number of derivatives. Constants in estimates uniform in a truncation parameter are independent of that parameter. We use $\langle y\rangle=(1+y^2)^{1/2}$. A prime on a holomorphic function denotes the complex derivative. On the imaginary axis this derivative is $-i\p_y$. We use the principal branch in the right half-plane. Under the change from the original variables to $(X,Y)$, the holomorphic representative of the velocity changes from $u_2+i u_1$ to $-u_2-i u_1$ before subtraction of the falling velocity.

Section \ref{Sec.profile} gives the proof of Theorem \ref{Thm.profiles} from the existence of two admissible profiles and outlines the arguments for the other theorems. Sections \ref{Sec.energy} and \ref{Sec.drop} use an admissible profile to construct the finite-energy solutions and the bounded drops. Section \ref{prof} solves the initial value problem with a corner without using an incoming profile. In Section \ref{match}, we verify the hypotheses of Theorem \ref{main} for the terminal data of Theorem \ref{Thm.local} and join the incoming and outgoing solutions. Sections \ref{S.profileI} and \ref{S.curve} construct the two profiles needed for Corollary \ref{Cor.all}. The interval computations are described in Appendix \ref{App.guide}.

% ---------------------------------------------------------------------
\section{Roadmap of the proofs}\label{Sec.profile}
We first recover the physical solution from a pair $(Z,F)$ satisfying \eqref{Eq.KB} and describe the two constructions of such a pair. The finite-energy and drop constructions use any profile satisfying Definition \ref{Def.profile}. To continue the finite-energy solution, we must also prove that its terminal data satisfy the near-corner and far-field estimates \eqref{data0} and \eqref{datainf} in the outgoing coordinates.
\subsection{Reduction to the profile equations}\label{Subsec.reduction}

Let $g=0$. Plugging \eqref{Eq.similarity} into \eqref{Eq.Euler} and \eqref{Eq.kinematic}, we have, with $X=x/(T-t)^\beta$,
\begin{align}
 \p_t u(t,x)&=(T-t)^{\beta-2}\big(\beta X\cdot\nabla u_{\rm s}-(\beta-1)u_{\rm s}\big)(X),\label{Eq.derivsim}\\
 \p_t \eta(t,x_1)&=\beta(T-t)^{\beta-1}(X_1\eta_{\rm s}'(X_1)-\eta_{\rm s}(X_1)).\label{Eq.derivgraph}
\end{align}
It follows from \eqref{Eq.derivsim} and \eqref{Eq.derivgraph} that
\begin{align}
 (\beta X+u_{\rm s})\cdot\nabla u_{\rm s}-(\beta-1)u_{\rm s}+\nabla P_{\rm s}&=0,\qquad
 \dv u_{\rm s}=\curl u_{\rm s}=0,\label{Eq.sEuler}\\
 (\beta X+u_{\rm s})\cdot{\bf n}&=P_{\rm s}=0\qquad\text{on }X_2=\eta_{\rm s}(X_1).\notag
\end{align}
Write $Z$ for the conformal map in the similarity variables and use $D,V,F$ from \eqref{Eq.profiledef}. The complex velocity in the $z$ plane is $-(T-t)^{\beta-1}\cl V$. Dividing the relative velocity by the boundary tangent $iD$ gives the condition that $(\beta Z-\cl V)/D$ is purely imaginary, which is the first equation in \eqref{Eq.KB}. The physical velocity potential is $-(T-t)^{2\beta-1}\rr F(w)$, where $Z(w)=z/(T-t)^\beta$. At fixed $z$, we have $D\p_t w=\beta Z/(T-t)$. Differentiating the potential and choosing the real constant in $F$, Bernoulli's law gives
\begin{equation}\label{Eq.Ps}
 P_{\rm s}(Z(w))=\rr(\beta ZV-(2\beta-1)F)-\tfrac12|V|^2.
\end{equation}
Setting $P_{\rm s}=0$ on the boundary gives the second equation in \eqref{Eq.KB}.

By \eqref{Eq.admissible} and \eqref{Eq.exponents},
\begin{equation}\label{Eq.parameters}
 dp=d-\beta,\qquad d\alpha=\beta-1,\qquad \frac{\alpha}{\nu}=q=1-\frac1\beta,\qquad
 2\alpha<s,\qquad p>\alpha .
\end{equation}
The profile construction reduces to the following lemma. The sign assertion is used only to count the extrema of the interface.

\begin{lem}\label{Lem.profile}
For each box in \eqref{Eq.box} there are $\beta,\nu$ in this box and an admissible profile $(Z,F)$ with these exponents.

Moreover, $\ii D(iy)$ has exactly one zero on $y>0$, being positive before the zero and negative after it.
\end{lem}

We prove Lemma \ref{Lem.profile} for profiles \textup{I} and \textup{II} in Sections \ref{S.profileI} and \ref{S.curve}, respectively. We first show how an admissible profile yields the pressure and the limiting interface.

For $w=\epsilon+iy$ let $\mathcal P$ denote the Poisson extension from $i\R$ to $\HH$. We identify $f(iy)$ with its boundary trace $f(y)$ and put
\begin{equation}\label{Eq.A}
 \mathcal A(f,h)(y)=\frac1{2\pi}\int_\R\frac{\cl{f(y)-f(x)}(h(y)-h(x))}{(y-x)^2}\dd x .
\end{equation}
By \eqref{Eq.tails} and $F'=DV$ we have
\begin{equation}\label{Eq.mapinf}
 Z(w)=\frac{w^\nu}{\nu c_R}+O(|w|^{\nu-s}),\qquad
 F(w)=O(|w|^{\nu+\alpha}).
\end{equation}
\begin{lem}\label{Lem.signP}
Let $Z,V$ be as in Definition \ref{Def.profile} and $P_{\rm s}$ be given by \eqref{Eq.Ps}. Then
\begin{equation}\label{Eq.variance}
 2P_{\rm s}(Z(w))=\mathcal P(|V|^2)(w)-|\mathcal P V(w)|^2>0 ,
\end{equation}
and, at every $y\in\R$,
\begin{equation}\label{Eq.pressuretrace}
 -\partial_{\bf n} P_{\rm s}(Z(iy))=|R_*(iy)|\mathcal A(V,V)(y)>0 .
\end{equation}
\end{lem}
\begin{proof}
By \eqref{Eq.mapinf}, the harmonic part of $2P_{\rm s}\circ Z$ has growth $O(|w|^{\nu+\alpha})$ at infinity with $\nu+\alpha<1$. By \eqref{Eq.KB}, its trace is $|V|^2$. The Poisson integral is well defined since $2\alpha<1$. It has growth $O(1+|w|^{2\alpha})$, by scaling the Poisson kernel, or by estimating its convolution against $1+|y|^{2\alpha}$. The difference of the two harmonic extensions has zero trace and sublinear growth. Its odd reflection is harmonic in the whole plane and is constant by the interior gradient estimate on disks of radius tending to infinity. The zero trace gives zero. The same argument applied to each component of $V$ gives $V=\mathcal P V$. Hence
\begin{align}
 2P_{\rm s}(Z(\epsilon+iy))
 &=\frac{\epsilon}{\pi}\int_\R\frac{|V(iy')|^2}{\epsilon^2+(y'-y)^2}\dd y'-|V(\epsilon+iy)|^2\notag\\
 &=\frac{\epsilon}{\pi}\int_\R\frac{|V(iy')-V(\epsilon+iy)|^2}{\epsilon^2+(y'-y)^2}\dd y'>0,\label{Eq.variancecalc}
\end{align}
where we have used that $V$ is nonconstant.

Applying \eqref{Eq.variancecalc} to $V-V(iy)$ and letting $\epsilon\downarrow0$, we get
\begin{align}
 -\p_{\bf n}P_{\rm s}(Z(iy))
 &=|R_*(iy)|\lim_{\epsilon\downarrow0}\frac{P_{\rm s}(Z(\epsilon+iy))}{\epsilon}\notag\\
 &=\frac{|R_*(iy)|}{2\pi}\int_\R\frac{|V(iy')-V(iy)|^2}{(y'-y)^2}\dd y'
 =|R_*(iy)|\mathcal A(V,V)(y)>0.\label{Eq.profileTaylor}
\end{align}
Here the square of the Poisson extension of $V-V(iy)$ at $\epsilon+iy$ is $O_y(\epsilon^2)$, and $2\alpha<1$ by \eqref{Eq.parameters}.
This proves \eqref{Eq.pressuretrace}.
\end{proof}

\begin{lem}\label{Lem.any}
Let $(Z,F)$ be an admissible profile. Then $Z$ is one-to-one and $Z(i\R)$ is a graph. For $g=0$, \eqref{Eq.similarity}, \eqref{Eq.profilesurface} and \eqref{Eq.Ps} give a solution of \eqref{Eq.Euler} with positive pressure in the fluid and positive Taylor coefficient on the free boundary. The solution satisfies \eqref{Eq.rates} and \eqref{Eq.cornerexact} and has infinite kinetic energy.
\end{lem}
\begin{proof}
By Lemma \ref{Lem.signP} and \eqref{Eq.similarity}, for $X=x/(T-t)^\beta$,
\begin{equation}
 P(t,x)=(T-t)^{2\beta-2}P_{\rm s}(X)>0,\qquad
 A(t,x)=-(T-t)^{\beta-2}\partial_{\bf n}P_{\rm s}(X)>0
\end{equation}
in the fluid and on the free boundary, respectively.

By \eqref{Eq.positive} and the maximum principle, $\rr D>0$ in $\HH$. For $w_1\ne w_2$ in $\cl\HH$ we have
\[
 \rr\frac{Z(w_2)-Z(w_1)}{w_2-w_1}=\int_0^1\rr D(w_1+t(w_2-w_1))\dd t>0 .
\]
Hence $Z$ is injective. By \eqref{Eq.mapinf}, $\ii Z(iy)$ tends to $\pm\infty$ as $y\to\pm\infty$. By \eqref{Eq.mapinf}, $|Z(w)|\to\infty$ uniformly as $|w|\to\infty$ in $\cl\HH$. Thus every finite boundary point of $Z(\HH)$ belongs to $Z(i\R)$. Conversely, injectivity on $\cl\HH$ implies $Z(i\R)\subset\p Z(\HH)$. The image lies on the fluid side of this graph: for $w>0$ real and sufficiently large, $Z(w)$ is real and positive with $\rr Z(w)>\rr Z(0)$. Hence $Z(\HH)$ is the entire component lying below the graph in the physical coordinates. Since $\p_y\ii Z(iy)=\rr D(iy)>0$, we have
\begin{equation}\label{Eq.slope}
 \eta_{\rm s}(\ii Z(iy))=-\rr Z(iy),\qquad
 \eta_{\rm s}'(\ii Z(iy))=\ii D(iy)/\rr D(iy).
\end{equation}

By \eqref{Eq.mapinf} and \eqref{Eq.slope},
\begin{equation}\label{Eq.angle}
 \lim_{X_1\to+\infty}\frac{\eta_{\rm s}(X_1)}{X_1}
 =-\lim_{y\to+\infty}\frac{\rr Z(iy)}{\ii Z(iy)}
 =-\frac{\cos(\pi\nu/2)}{\sin(\pi\nu/2)} .
\end{equation}
Hence \eqref{Eq.cornerexact} follows from \eqref{Eq.similarity}, \eqref{Eq.angle} and symmetry. Differentiating \eqref{Eq.tails} gives smooth convergence on compact sets away from zero. The uniform slope bound proved below and $(T-t)^\beta\eta_{\rm s}(0)\to0$ extend the convergence to compact sets containing zero. By \eqref{Eq.positive}, \eqref{Eq.tails} and analyticity on compact sets,
\begin{align}
 \|\p_1\eta(t)\|_\infty&=\|\eta_{\rm s}'\|_\infty<\infty,\qquad
 \|\kappa(t)\|_\infty=(T-t)^{-\beta}
 \left\|\frac{\eta_{\rm s}''}{(1+|\eta_{\rm s}'|^2)^{3/2}}\right\|_\infty\asymp (T-t)^{-\beta},\label{Eq.curvcalc}\\
 \|\nabla u(t)\|_\infty&=(T-t)^{-1}\|\nabla u_{\rm s}\|_\infty\asymp (T-t)^{-1}.\label{Eq.velcalc}
\end{align}
Combining \eqref{Eq.curvcalc} and \eqref{Eq.velcalc} gives \eqref{Eq.rates}. Finally, since $1-p=\nu$, by \eqref{Eq.tails} we have
\begin{equation}\label{Eq.divergent}
 \int_{\Omega_{\rm s}}|u_{\rm s}|^2\dd X
 =\int_{\HH}|V_*|^2 |R_*|^{-2}\dd A(w)
 \gtrsim\int_1^\infty r^{2(\alpha+\nu)-1}\dd r=+\infty,
\end{equation}
where $dA$ is the area measure on $\C$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{Thm.profiles}]
By Lemmas \ref{Lem.profile} and \ref{Lem.any}, it suffices to determine the critical points of $\eta_{\rm s}$.
By \eqref{Eq.slope} and the sign of $\ii D$ in Lemma \ref{Lem.profile}, $\eta_{\rm s}$ has a local minimum at zero and two maxima at $\pm X_m$. In the normalization \eqref{Eq.tails}, the approximate values are
\begin{equation}
\begin{array}{|c|c|c|c|}
 \hline
 &X_m&\eta_{\rm s}(X_m)&\eta_{\rm s}(0)\\ \hline
 {\rm I}&.709491&2.113371&2.061555\\ \hline
 {\rm II}&.787913&2.599390&2.531931\\ \hline
\end{array}
\end{equation}
\end{proof}

\begin{figure}[htbp]
\centering\includegraphics[width=.99\linewidth]{figures/incoming.pdf}
\caption{Schematic illustration of the evolution corresponding to profile I with $T=1$. The scales are fixed. The first three curves are smooth, and the limiting curve has a corner at the origin. The curves for $t<1$ illustrate the similarity scaling rather than numerical evaluations of the profile.}\label{Fig.incoming}
\end{figure}

\smallskip
We now explain the choice of unknowns in the linearization about an approximate pair $(Z,F)$. If we replace $Z$ by $Z+x$ and vary $F$ independently, the velocity variation contains a term linear in $x'$. We include $Vx$ in the variation of $F$. Then \eqref{Eq.cancelV} has no term linear in $x'$, and the principal equations can be written in terms of a real normal displacement and a real potential correction.

For a real symmetric function set $f^\#(w)=f(-w)$, $Ef=(f+f^\#)/2$ and $Of=(f-f^\#)/2$. These formulas are first used on the imaginary axis. In a common domain of analyticity we use the same letters for their continuations. Put
\begin{equation}\label{Eq.split}
\begin{gathered}
 W=DD^\#,\qquad T_1=\frac{\beta Z-V^\#}{D},\qquad C_1=ET_1,\qquad Q=OT_1,\\
 \rho=E\left(\frac{T_1V'-(\beta-1)V}{D^\#}\right).
\end{gathered}
\end{equation}
In particular $WC_1=K$. Let $\mathcal S$ be the Schwarz integral in $\HH$ with real part prescribed on the axis and imaginary constant equal to zero at a positive real point. For even real data of sublinear growth its formula is
\begin{equation}\label{Eq.Schwarz}
 (\mathcal S f)(w)=\frac{2w}{\pi}\int_0^\infty\frac{f(iy)}{w^2+y^2}\dd y.
\end{equation}
With $\mathcal S$ given by \eqref{Eq.Schwarz}, for the normal displacement $X$ and a real potential correction $r$ let
\begin{equation}\label{Eq.lift}
 x=D\mathcal S(X/W),\quad h=\mathcal S r,\quad
 Z_1=Z+x,\quad F_1=F+Vx+h,\quad v=V_1-V=\frac{V'x+h'}{D+x'} .
\end{equation}
Indeed, by \eqref{Eq.lift},
\begin{equation}\label{Eq.cancelV}
 (D+x')v=F'+V'x+Vx'+h'-(D+x')V=V'x+h'.
\end{equation}

\begin{lem}\label{Lem.variation}
With $\Lambda r=-Eh'$ the change of $(K,B)$ at fixed parameters is $\mathcal L(X,r)+\mathcal E(X,r)+\mathcal N(X,r)$, where
\begin{align}
 \mathcal L(X,r)&=(2\beta X-(QX)'+\Lambda r,\ (2\beta-1)r-Qr'-\rho X),\label{Eq.L}\\
 \mathcal E(X,r)&=\left((O(C_1D^\# x))',\ C_1\Lambda r+\frac{B'}{W}O(xD^\#)\right),\notag\\
 \mathcal N(X,r)&=\left(\beta E(x(x')^\#),\ \tfrac12 vv^\#-E((\beta x-T_1 x')v)\right).\notag
\end{align}
\end{lem}
\begin{proof}
By \eqref{Eq.split} and \eqref{Eq.lift} we have $E(xD^\#)=X$ and $Eh=r$. The linear terms in the first equation are
\begin{equation}
 \beta X+E((\beta Z^\#-V)x'-V'x-h').
\end{equation}
Using $(\beta Z^\#-V)'=-\beta D^\#-V'$ and $Ef'=(Of)'$ gives the first components in \eqref{Eq.L} and in $\mathcal E$. In the second equation use \eqref{Eq.cancelV}. The terms containing $x$ without $v$ are
\begin{equation}
 -E\left(\frac{T_1V'-(\beta-1)V}{D^\#}D^\#x\right)
 =-\rho X+(B'/W)O(xD^\#).
\end{equation}
Finally $-E(T_1 h')=C_1\Lambda r-Qr'$. Collecting the other terms gives the assertion.
\end{proof}
For profile \textup{I}, we first solve \eqref{Eq.KB} on the two open half-axes. This does not imply analyticity at the origin: Proposition \ref{p.os} and Remark \ref{Rem.osc} describe the oscillatory term that can remain even when both wall residuals vanish. By Lemma \ref{ax.center}, its coefficient must satisfy $\mathfrak u_e=0$. We use the two real parameters in \eqref{family5} to solve this complex equation together with \eqref{Eq.KB}, using \eqref{joint20} and \eqref{Eq.centerstep}.

For profile \textup{II}, we instead solve the linearized equations on the contour \eqref{Transmission1} in a class that is holomorphic across $w=0$. In this class the parameters are used to cancel the two growing modes at infinity, not to impose an additional condition at the origin. The inverse bound \eqref{Eq.inv2} and the residual estimate \eqref{c.defect} give the contraction in \eqref{Eq.contractII}.

% ---------------------------------------------------------------------
\subsection{Truncation of the self-similar solutions}\label{Sec.local}

The divergence in \eqref{Eq.divergent} comes from infinity. We replace the far field of $(R_*,V_*)$ by one in which the height tends to a constant and the velocity decays. We will solve for the difference from this truncated pair in similarity coordinates. Take $T=1$ and set
\begin{equation}\label{Eq.cutL}
 \sigma=-\log(1-t),\qquad L=L_0e^{d\sigma},\qquad L(1-t)^d=L_0 .
\end{equation}
Thus $L$ increases in the similarity variables, whereas the radius $L_0$ in the original conformal coordinates is fixed.

Let $\widehat R,\widehat V$ be the pair in \eqref{Eq.RVdef} in the original conformal coordinates; here the hat does not denote the Fourier transform. The similarity variables are defined by
\begin{equation}\label{Eq.reconstruct}
 \widehat R(t,\zeta)=(1-t)^{d-\beta}R(\sigma,(1-t)^{-d}\zeta),\qquad
 \widehat V(t,\zeta)=(1-t)^{\beta-1}V(\sigma,(1-t)^{-d}\zeta).
\end{equation}
Let $R_\infty=c_R(L/2)^p$, $C_\infty=c_R(L_0/2)^p$ and take $\iota=0$ or $1$. We work with gravity $g_{\rm ref}$ given by
\begin{equation}\label{Eq.gravity}
 G_L=\iota L^{2\alpha-1},\qquad
 g_{\rm ref}=\iota C_\infty L_0^{2\alpha-1},\qquad
 G_L R_\infty=g_{\rm ref}(1-t)^{2-\beta}.
\end{equation}
By \eqref{Eq.parameters} we have
\begin{equation}\label{Eq.gsmall}
 d(p+2\alpha-1)=d(2\alpha-\nu)=\beta-2<0,\qquad
 G_L R_\infty=g_{\rm ref}e^{-(2-\beta)\sigma}.
\end{equation}
By \eqref{Eq.gsmall}, the gravity coefficient on the similarity scale tends to zero. This alone does not give a weighted estimate on the whole axis, where the cutoff is at $|y|\asymp L$. We therefore retain gravity in the equations below. For $g>0$, the proof in Subsection \ref{S.phys} rescales the solution with $g_{\rm ref}>0$ to the prescribed values of $g$ and $T$. On the imaginary axis the equations are
\begin{equation}\label{Eq.RV}
\begin{aligned}
 R_\sigma+bR_y-dpR&=CR-i|R|^2V_y,\\
 V_\sigma+bV_y-d\alpha V&=aR+G_L(R-R_\infty),\\
 b_y&=d+C+2\rr(\cl R\p_w V),\qquad b(0)=0,\\
 C&=2\rr\mathcal A(R,V),\qquad a=\mathcal A(V,V).
\end{aligned}
\end{equation}
Here $\mathcal A$ is defined in \eqref{Eq.A}. We recover \eqref{Eq.Euler} from \eqref{Eq.RV} in Subsection \ref{S.phys}.

\begin{lem}\label{Lem.stat}
For $\iota=0$, let $R_*,V_*,b_*$ be as in Definition \ref{Def.profile}. Then $(R_*,V_*,b_*)$ is a stationary solution of \eqref{Eq.RV} with $b_*(0)=0$.
\end{lem}
\begin{proof}
On the boundary the relative velocity in the complex coordinate $z=-x_2+ix_1$ is $ib_*D$, and the outward unit normal is $-D/|D|$. Thus the complex form of the profile Euler equation in \eqref{Eq.sEuler} gives $b_*(V_*)_y-(\beta-1)V_*=A\cl D/|D|$, where $A=-\p_{\bf n}P_{\rm s}$. By \eqref{Eq.profileTaylor} and $(V_*)_y=iV_*'$,
\begin{equation}\label{Eq.asta}
 a=D(ib_* V_*'-(\beta-1)V_*).
\end{equation}
The holomorphic function $\beta ZR_*-dw$ has sublinear growth by \eqref{Eq.mapinf} and \eqref{Eq.tails}, and its real part on the axis is $\rr(\cl V_*R_*)$. To compute its inward derivative, write the Poisson integral of the product as the sum of the constant, the two single differences, and
\[
  \rr\,\mathcal P\big((R_*-R_*(iy))\cl{V_*-V_*(iy)}\big).
\]
The single differences give $\rr(\cl V_*R_*'+R_*\cl{V_*'})$. Dividing the last term by the inward distance and passing to the limit gives $2\rr\mathcal A(R_*,V_*)=C$; the product is quadratic at $iy$ and grows at most as $|y'|^{p+\alpha}$ at infinity. By the Cauchy-Riemann equations, this inward derivative equals $\p_y\ii(\beta ZR_*-dw)$. Subtracting $\p_y\ii(\cl V_*R_*)=\rr(\cl V_*R_*'-R_*\cl{V_*'})$ gives the first identity below.
\begin{equation}\label{Eq.bsta}
 (b_*)_y=d+C+2\rr(\cl R_* V_*'),\qquad
 b_*(R_*)_y=((b_*)_y-\beta)R_*-R_*^2\cl{V_*'} .
\end{equation}
The second identity follows by differentiating $\beta Z-\cl V_*=ib_*D$. Since $d-\beta=dp$ and $d\alpha=\beta-1$, by \eqref{Eq.asta} and \eqref{Eq.bsta},
\begin{align}
 b_*(R_*)_y-dpR_*&=CR_*+2\rr(\cl R_* V_*')R_*-R_*^2\cl{V_*'}
 =CR_*-i|R_*|^2(V_*)_y,\label{Eq.stationaryR}\\
 b_*(V_*)_y-d\alpha V_*&=aR_* .\label{Eq.stationaryV}
\end{align}
Also $b_*(0)=0$ by symmetry. The integrals converge since $p+\alpha<1$ and $2\alpha<1$.
\end{proof}

Lemma \ref{Lem.stat} gives zero residual before truncation and for zero gravity. In defining the truncated pair, we require $R^\circ$ to approach $R_\infty$ without a $w^{-1}$ term, so that the primitive of $1/R^\circ-1/R_\infty$ converges at infinity. To obtain this cancellation we take
\begin{equation}\label{Eq.cutoff}
\begin{aligned}
 R^\circ&=c_R\frac{(1+w)^p(1+w/(2L))^p}{(1+w/L)^{2p}}
   \exp\left(-\frac{pw}{(L+w)^2}\right)
   \left[1+\frac{R_*/(c_R(1+w)^p)-1}{(1+w/L)^6}\right],\\
 V^\circ&=(1+w/L)^{-6}V_* .
\end{aligned}
\end{equation}
By expanding the logarithm in \eqref{Eq.cutoff}, for fixed $L$ and $|w|\to\infty$, we have
\begin{align}
 \log(R^\circ/R_\infty)
 &=\frac{p+2pL-2pL-p}{w}+O_L(|w|^{-2})=O_L(|w|^{-2}),\label{Eq.nolog}\\
 R^\circ-R_\infty&=O_L(|w|^{-2}),\qquad V^\circ=O_L(|w|^{\alpha-6}).\label{Eq.cutdecay}
\end{align}
The exponential in \eqref{Eq.cutoff} cancels the $p/w$ term that remains from the three powers in $R^\circ$. Without this cancellation the primitive of $1/R^\circ-1/R_\infty$ would have a logarithmic term. By \eqref{Eq.cutdecay} the primitive instead has a finite limit. For fixed $w$, all the cutoff factors tend to one as $L\to\infty$, so the truncated pair converges locally to $(R_*,V_*)$.

We write $v=(r,v_2)=(R-R^\circ,V-V^\circ)$, $Y=\langle y\rangle$, $Z_L=(1+Y^2/L^2)^{1/2}$, and
\begin{equation}\label{Eq.cutweights}
 W_R=Y^p Z_L^{-p-\iota},\qquad W_V=Y^\alpha Z_L^{-\alpha-1/2}.
\end{equation}
We take $0<100\theta<\min\{s,\nu,p-\alpha,1/2-\alpha\}$. With the intervals of \eqref{Eq.data} let
\begin{align}
 \|v\|_{j,L}^2&=\sum_M M^{-2\theta}\left(W_R(M)^{-2}|r|_{j,M}^2+
                    W_V(M)^{-2}|v_2|_{j+1/2,M}^2\right),\label{Eq.dyadic}\\
 \mathfrak d_j(v)&=\sup_{\sigma\geq0}e^{\delta\sigma}\|v(\sigma)\|_{j,L(\sigma)}.
\label{Eq.dpert}
\end{align}
The two weights agree with the growth of $R_*,V_*$ for $1\ll Y\ll L$. For $Y\gg L$, the factor $Z_L^{-\iota}$ puts one extra power of decay on the perturbation of $R$ when gravity is positive. We choose $\delta>0$ below. In this norm the estimate used in Theorem \ref{Thm.local} is
\begin{equation}\label{Eq.decaypert}
 \mathfrak d_{n+4}(v)\leq C(\|h\|_{\mathcal Y}+L_0^{-\theta}),\quad
 |a_{L_0}(0)|\leq C L_0^{-\theta},\quad
 \lim_{r'\downarrow0,\,L_0\to\infty}\sup_{\|h\|_{\mathcal Y}\leq r'}\|Da_{L_0}(h)\|=0 .
\end{equation}

Let $\mathcal X$ be the space with nonpositive Fourier support and norm \eqref{Eq.dyadic} for $j=n$, $L=\infty$. Denote by $\mathscr L$ the real linearization of \eqref{Eq.RV} at $(R_*,V_*)$ for $G_L=0$. The weighted energy estimate \eqref{grav_energy7} contains a term $\mathfrak R$ which cannot be absorbed directly. By Lemmas \ref{Lem.weightenergy} and \ref{Lem.absorb}, for some $J<\infty$ and bounded linear functionals $\mathbf B_j$ we have
\begin{equation}\label{Eq.roadenergy}
 \mathfrak R\leq\omega\mathcal E+C_0\sum_{j=1}^J|\mathbf B_j v|^2,\qquad \omega=\frac{d\theta}{16}.
\end{equation}
To control the last term in \eqref{Eq.roadenergy}, we add $\mathbf H(f-\mathbf Bv)$ to the first two equations of \eqref{Eq.RV}. The term $-\mathbf H\mathbf Bv$ yields decay, and we use the term $\mathbf H f$ to impose $f=\mathbf Bv$ after adjusting the initial data. With this choice the added terms cancel in the equations themselves. For $f\in C([0,\infty),\R^J)$ let
\begin{equation}\label{Eq.Fdelta}
 \|f\|_\delta=\sup_{\sigma\geq0}e^{\delta\sigma}|f(\sigma)|,\qquad
 \mathcal F_\delta=\{f\in C([0,\infty),\R^J):\|f\|_\delta<\infty\}.
\end{equation}
We will prove the following two lemmas in Subsection \ref{S.man}.

\begin{lem}\label{Lem.feedback}
There exist a finite family of bounded real functionals $\mathbf B$ on $\mathcal X$ and a map $\mathbf H:\R^J\to\mathcal X$ with negative frequency Schwartz columns such that
\begin{equation}\label{Eq.stablesg}
 S(\sigma)=e^{\sigma(\mathscr L-\mathbf H\mathbf B)},\qquad
 \|S(\sigma)\|_{\mathcal X\to\mathcal X}\leq C e^{-\omega\sigma},\qquad \omega=d\theta/16 .
\end{equation}
Let $O(\sigma)=\mathbf B S(\sigma)$ and $K(\sigma)=O(\sigma)\mathbf H$. Add $\mathbf H(f-\mathbf Bv)$ to the first two equations in \eqref{Eq.RV} and prescribe $v(0)=v_i\in\mathcal Y$. For $0<\delta<\omega$ sufficiently small and $\epsilon=\|v_i\|_{\mathcal Y}+\|f\|_\delta+L_0^{-\theta}$ sufficiently small the problem has a unique small solution with $\mathfrak d_{n+4}(v)\lesssim\epsilon$. With $\mathcal F_\delta$ as in \eqref{Eq.Fdelta}, the map
\begin{equation}\label{Eq.observe}
 \mathbf B v=O(\cdot)v_i+K*f+\mathcal R(v_i,f)
\end{equation}
is $C^{1,1}$ into $\mathcal F_\delta$ with a uniform bound and $\|D\mathcal R(v_i,f)\|\to0$ as $\epsilon\to0$. The convolution is on the positive half-line.
\end{lem}

By \eqref{Eq.stablesg}, for $\rr z>-\omega$ we can define
\begin{equation}\label{Eq.detmatrix}
 \Delta(z)=I-\int_0^\infty e^{-z\sigma}K(\sigma)\dd\sigma .
\end{equation}
By \eqref{Eq.stablesg}, we can approximate $K$ by smooth functions compactly supported in $(0,\infty)$ in $L^1(e^{\omega\sigma/2}\dd\sigma)$. For each approximation, integration by parts in the Laplace transform gives a bound $C/|z|$ on $\rr z\geq-\omega/2$; the approximation error is bounded uniformly there by the weighted $L^1$ error. Hence $\Delta(z)\to I$ uniformly in this half-plane as $|z|\to\infty$. The zeros of $\det\Delta$ in this half-plane lie in a compact subset of its domain of holomorphy and are finite in number. We take $0<\delta<\omega/2$ sufficiently small so that none is on $\rr z=-\delta$. Put
\begin{equation}\label{Eq.N}
 N=\sum_{\rr z>-\delta}\ord_z\det\Delta .
\end{equation}

\begin{lem}\label{Lem.range}
There exists a quotient map $\pi:\mathcal F_\delta\to\R^N$ with $\ker\pi=(I-K*)\mathcal F_\delta$. The operator $I-K*$ is one-to-one and bounded below. Moreover $\Pi v_i=\pi(O(\cdot)v_i)$ maps $\mathcal Y$ onto $\R^N$.
\end{lem}
As in Theorem \ref{Thm.local}, $J$ in the next lemma denotes the right inverse of $\Pi$, not the number of observations in \eqref{Eq.roadenergy}. 
\begin{lem}\label{Lem.shoot}
Assume Lemmas \ref{Lem.feedback} and \ref{Lem.range}. There exist $r>0$ and $L_*>0$ such that for $L_0\ge L_*$ and $h\in\ker\Pi$, $\|h\|_{\mathcal Y}<r$, there is a unique small pair $(f,a)\in\mathcal F_\delta\times\R^N$ satisfying
\begin{equation}\label{Eq.closefeed}
 v_i=h+Ja,\qquad f=\mathbf Bv ,
\end{equation}
where $v$ is the solution in Lemma \ref{Lem.feedback}. The map $h\mapsto(f,a)$ is $C^{1,1}$ and $a=a_{L_0}(h)$ satisfies \eqref{Eq.decaypert} together with $v$. Conversely, all sufficiently small solutions in the class of Theorem \ref{Thm.local} are obtained in this way.
\end{lem}
\begin{proof}
By \eqref{Eq.observe} and \eqref{Eq.closefeed},
\begin{equation}\label{Eq.forcingzero}
 f=\mathbf Bv\quad\Longleftrightarrow\quad
 (I-K*)f-O(\cdot)Ja=O(\cdot)h+\mathcal R(h+Ja,f).
\end{equation}
Let
\begin{equation}\label{Eq.isom}
 \mathcal D(f,a)=(I-K*)f-O(\cdot)Ja .
\end{equation}
Since $\pi O(\cdot)J=I$, by Lemma \ref{Lem.range} we have
\begin{align}
 \mathcal D(f,a)=g_1
 &\quad\Longleftrightarrow\quad
 a=-\pi g_1,\qquad (I-K*)f=g_1-O(\cdot)J\pi g_1,\label{Eq.solveVolterra}\\
 \|f\|_\delta+|a|&\leq C\|g_1\|_\delta.\label{Eq.inverseVolterra}
\end{align}
Thus $\mathcal D:\mathcal F_\delta\times\R^N\to\mathcal F_\delta$ is an isomorphism. By \eqref{Eq.forcingzero} and \eqref{Eq.isom}, it suffices to solve
\begin{equation}\label{Eq.datafixed}
 (f,a)=\mathcal D^{-1}\left(O(\cdot)h+\mathcal R(h+Ja,f)\right).
\end{equation}
By Lemma \ref{Lem.feedback} and \eqref{Eq.inverseVolterra}, the Lipschitz constant of the right hand side of \eqref{Eq.datafixed} on a small ball is bounded by a fixed multiple of the supremum of $\|D\mathcal R\|$ there. Choose the ball small and then $L_0$ large so that this bound is at most $1/2$. By \eqref{Eq.observe} and \eqref{Eq.inverseVolterra}, the image of the origin has size $O(\|h\|_{\mathcal Y}+L_0^{-\theta})$. Hence the map in \eqref{Eq.datafixed} maps the ball into itself if $\|h\|_{\mathcal Y}$ is sufficiently small and $L_0$ sufficiently large. Denote the fixed point by $(f(h),a_{L_0}(h))$. By \eqref{Eq.solveVolterra} and $\Pi h=0$,
\begin{align}
 a_{L_0}(h)&=-\pi\mathcal R(h+Ja_{L_0}(h),f(h)),\label{Eq.aj}\\
 \|f(h)\|_\delta+|a_{L_0}(h)|&\lesssim\|h\|_{\mathcal Y}+\|\mathcal R(0,0)\|_\delta
 \lesssim\|h\|_{\mathcal Y}+L_0^{-\theta}.\label{Eq.ajbound}
\end{align}
By the implicit function theorem, $(f,a_{L_0})$ is $C^{1,1}$ with a uniform bound. Differentiating \eqref{Eq.aj} and using \eqref{Eq.ajbound} and Lemma \ref{Lem.feedback}, we obtain
\begin{equation}
 \|Da_{L_0}(h)\|\lesssim\|D\mathcal R(h+Ja_{L_0}(h),f(h))\|\longrightarrow0
 \qquad\text{as }\|h\|_{\mathcal Y}+L_0^{-\theta}\longrightarrow0 .
\end{equation}
Together with the bound on $v$ in Lemma \ref{Lem.feedback}, this gives \eqref{Eq.decaypert}. Conversely, for a solution small in the norms of Theorem \ref{Thm.local}, $f=\mathbf Bv$ is small in $\mathcal F_\delta$ by boundedness of the observations and the norm with $L=\infty$ being no larger than the norm with finite $L$. Put $a=\Pi v(0)$ and $h=v(0)-Ja$. Then $\Pi h=0$ and the original solution also solves the problem with feedback, since $\mathbf H(f-\mathbf Bv)=0$. Its parameters solve \eqref{Eq.datafixed}, so uniqueness of the fixed point gives the converse. 
\end{proof}
By Lemma \ref{Lem.shoot}, the additional term $\mathbf H(f-\mathbf Bv)$ vanishes. Since $\Pi J=I$,
\begin{equation}\label{Eq.splity}
 \mathcal Y=\ker\Pi\oplus J\R^N,\qquad
 (I-J\Pi)(h+Ja_{L_0}(h))=h,\qquad \Pi(h+Ja_{L_0}(h))=a_{L_0}(h).
\end{equation}
By \eqref{Eq.splity}, \eqref{Eq.graph} is a $C^{1,1}$ submanifold of codimension $N$. Lemma \ref{Lem.codim} gives the lower bounds on $N$. In Subsection \ref{S.phys}, we use Lemmas \ref{e.entire} and \ref{e.analytic} to obtain \eqref{Eq.initial} and recover the solution in the physical variables.

\subsection{Formation of corners on a drop}\label{Subsec.drop}
The half-plane truncation in \eqref{Eq.cutoff} cannot be used directly for a drop. Let $Z$ be the conformal map from the disk to the drop. In the logarithmic variable $\zeta=\exp(-w/(mL))$, the chain rule gives
\begin{equation}\label{Eq.pole}
 \frac{1}{\p_w Z(\zeta)}=-\frac{mL}{\zeta Z'(\zeta)} .
\end{equation}
Since $Z'(0)\ne0$, the reciprocal derivative has a simple pole at $\zeta=0$. On the boundary the pole is one positive Fourier mode. The velocity is holomorphic at $\zeta=0$ and does not have such a mode. We keep this distinction in defining the disk projection.

Let $w=iy$, $\omega_m=\exp(-2\pi i/m)$ and $D=-i\p_y$. In view of \eqref{Eq.pole}, we take
\begin{equation}\label{Eq.dropmodes}
 R=\zeta^{-1}\mathcal R(\zeta^m),\qquad
 V=\zeta^{m-1}\mathcal V(\zeta^m)
\end{equation}
with $\mathcal R,\mathcal V$ holomorphic on the disk and real symmetric. Under translation by $2\pi L$ both functions acquire the factor $\omega_m^{-1}$. Let $\Pi_-$ retain the strictly negative frequencies and half of the constant term on the full circle of length $2\pi mL$. Put
\begin{equation}\label{Eq.diskproj}
 Q=\Pi_-(\cl V R+\cl R V),\quad N=\Pi_-|V|^2,\qquad iB=Q-\cl V R .
\end{equation}
For fixed $\zeta$ on the circle, $y/L$ is constant on each logarithmic chart. Since $L_\sigma=dL$, differentiation at fixed $\zeta$ gives $\p_\sigma+dy\p_y$. In these coordinates the equations are
\begin{align}
 (\p_\sigma+dy\p_y)R&=dpR+(DQ)R-QDR,\label{Eq.drophol}\\
 (\p_\sigma+dy\p_y)V&=d\alpha V+RDN-QDV .\notag
\end{align}
For traces on the full circle, define $C(f,h)=D\Pi_-(\cl f h)-\cl f Dh$. We use this form to rewrite the Taylor coefficient and the transport velocity in \eqref{Eq.drophol}.
\begin{lem}\label{Lem.disksym}
The right hand side of \eqref{Eq.drophol} preserves the class \eqref{Eq.dropmodes}. On the circle, \eqref{Eq.drophol} takes the form \eqref{Eq.RV} with $G_L=0$ and
\begin{equation}\label{Eq.diskfields}
 b=dy+B,\qquad C=C(R,V)+C(V,R),\qquad a=C(V,V).
\end{equation}
Moreover,
\begin{equation}\label{Eq.diska}
 a(y)=\frac1{2\pi}\int_\R\frac{|V(y)-V(y')|^2}{(y-y')^2}\dd y',
\end{equation}
where we extend $V$ to $\R$ with period $2\pi mL$.
\end{lem}
\begin{proof}
By \eqref{Eq.dropmodes} and \eqref{Eq.diskproj}, the Fourier expansions of $Q,N$ involve only powers $\zeta^{km}$, $k\ge0$. Since $D\zeta^j=-j\zeta^j/(mL)$, we have
\begin{equation}
 DN\in\zeta^m\C[[\zeta^m]],\qquad RDN\in\zeta^{m-1}\C[[\zeta^m]].
\end{equation}
In particular the constant term of $N$ cannot generate a pole in the velocity equation. The terms involving $Q$ preserve the powers in \eqref{Eq.dropmodes} because multiplication by $Q$ shifts the exponent only by nonnegative multiples of $m$, and $D$ preserves the exponent. On the boundary $Q+\cl Q=\cl V R+\cl R V$, so $B$ is real. Since $C(f,h)=\cl{C(h,f)}$, the product rule gives
\begin{align}
 (DQ)R-\cl V R DR&=\big(C(R,V)+C(V,R)\big)R+|R|^2DV,\notag\\
 RDN-\cl V R DV&=C(V,V)R,\qquad
 B_y=C(R,V)+C(V,R)+2\rr(\cl R DV).\label{Eq.diskdrift}
\end{align}
Using $iB=Q-\cl V R$ and \eqref{Eq.diskdrift} gives \eqref{Eq.diskfields}.

For modes $f=e^{i\xi y},h=e^{i\xi' y}$, $\xi,\xi'\leq0$, the multiplier of $C(f,h)$ is
\begin{equation}
 (\xi'-\xi)\mathbf1_{\xi'<\xi}-\xi'
 =\frac{|\xi|+|\xi'|-|\xi'-\xi|}{2}
 =\frac1{2\pi}\int_\R\frac{(1-e^{-i\xi z})(1-e^{i\xi' z})}{z^2}\dd z .
\end{equation}
Summing over the modes of $V$ gives \eqref{Eq.diska}. For a pair of frequencies consisting of $1/(mL)$ from $R$ and a nonpositive frequency from $V$, the displayed integral multiplier is zero, whereas the multiplier of $C(f,h)$ is $-1/(mL)$ in either order. Thus $C$ contains the additional term $-2\rr(\cl V R_+)/(mL)$, where $R_+$ is the positive mode. This term occurs in the drift equation, but not in the Taylor coefficient \eqref{Eq.diska}.
\end{proof}

\begin{figure}[htbp]
\centering\includegraphics[width=.96\linewidth]{figures/drop.pdf}
\caption{A drop with four marked points. The drawing uses an area preserving geometric interpolation with the local incoming shape. It illustrates the symmetry and the limiting angles. The intermediate contours are not a numerical integration of \eqref{Eq.drophol}.}\label{Fig.drop}
\end{figure}

On one period $|y|\leq\pi L$ put
\begin{equation}\label{Eq.diskref}
 R^\circ=\zeta^{-1}R_*(L(1-\zeta^m)),\qquad V^\circ=\zeta^{m-1}V_*(L(1-\zeta^m)),\qquad
 Y=(1+4L^2\sin^2(y/(2L)))^{1/2}.
\end{equation}
By \eqref{Eq.diskref}, $L(1-\zeta^m)=iy+O(y^2/L)$ for fixed $y$, whereas $1+|L(1-\zeta^m)|\asymp Y$ uniformly on one period. Thus the reference pair is locally close to $(R_*,V_*)$ and the weights in \eqref{Eq.dyadic} are $Y^p,Y^\alpha$. The error $\ell^\circ$ obtained by substituting \eqref{Eq.diskref} into the transport equations satisfies
\begin{equation}\label{Eq.diskerror}
 M^{-p}|\ell_R^\circ|_{j,M}+M^{-\alpha}|\ell_V^\circ|_{j,M}
       \lesssim_j L^{-\theta}M^{-s/2}.
\end{equation}
Let $N,J$ be as in Theorem \ref{Thm.local} in the symmetric space. For a Schwartz pair $f$ with Fourier support compactly contained in $(-\infty,0)$ set
\begin{equation}\label{Eq.periodize}
 f^{[L]}(y)=\sum_{k\in\mathbb Z}\omega_m^k f(y+2\pi L k).
\end{equation}
For $a\in\R^N$ put $J_L a=(Ja)^{[L]}$. By reindexing \eqref{Eq.periodize}, $f^{[L]}(y+2\pi L)=\omega_m^{-1}f^{[L]}(y)$, so its frequencies belong to $1/(mL)+L^{-1}\mathbb Z$. The Fourier coefficients are proportional to samples of $\widehat f$ at these frequencies, and hence vanish at positive frequencies. Thus $J_La$ belongs to the class in \eqref{Eq.dropmodes} without adding to the pole of $R$. We will prove the following proposition.

\begin{prop}\label{p.disk}
For $L_0$ sufficiently large there are a uniformly bounded left inverse $\Pi_{L_0}$ of $J_{L_0}$ and a $C^{1,1}$ map $a^m_{L_0}$ as in \eqref{Eq.diskgraph}. For $\|h\|_{\mathcal Y^m_{L_0}}<r$ sufficiently small, the solution with initial values \eqref{Eq.diskgraph} satisfies
\begin{equation}\label{Eq.diskdecay}
 |a^m_{L_0}(h)|+\mathfrak d_{n+4}(R-R^\circ,V-V^\circ)
 \lesssim \|h\|_{\mathcal Y^m_{L_0}}+L_0^{-\theta}.
\end{equation}
For smooth initial values and any fixed $j\ge0$ we have
\begin{equation}\label{Eq.diskbounds}
 \|(R-R^\circ,V-V^\circ)\|_{n+j,L}\lesssim_j e^{-\delta\sigma},\qquad
 \rr(\zeta R)\gtrsim Y^p,\qquad |R|\lesssim Y^p,\qquad a\asymp Y^{2\alpha-1}.
\end{equation}
The norm in \eqref{Eq.diskdecay} and \eqref{Eq.diskbounds} is given by \eqref{Eq.dyadic} on one period with weights $Y^p,Y^\alpha$ and $Y$ as in \eqref{Eq.diskref}. The pointwise estimates also hold under the assumptions of \eqref{Eq.diskdecay}.
\end{prop}
We prove \eqref{Eq.diskerror} and Proposition \ref{p.disk} in Subsection \ref{Subsec.period}. To see how the corners arise, let $\omega_m^j$ be one of the $m$-th roots of unity. By \eqref{Eq.diskref}, for bounded $y$ we have
\begin{equation}\label{Eq.roots}
 \zeta=\omega_m^j e^{-iy/(mL)},\qquad
 L(1-\zeta^m)=L(1-e^{-iy/L})=iy+O(y^2/L).
\end{equation}
It follows from \eqref{Eq.diskbounds} and \eqref{Eq.roots} that
\begin{equation}
 \omega_m^j(R,V)(\sigma,\omega_m^j e^{-iy/(mL)})\longrightarrow
 (R_*,V_*)(iy)\qquad\text{in }C^\infty_{\rm loc}(\R_y)\quad\text{as }\sigma\to\infty.
\end{equation}
To prove Proposition \ref{p.disk}, add the periodization of the forcing in Lemma \ref{Lem.feedback} to \eqref{Eq.drophol}. Let $\Phi_{L_0}(v_i,F)$ denote the observation of the resulting perturbation with initial value $v_i$. We solve
\begin{equation}\label{Eq.diskgoal}
 F-\Phi_{L_0}(h+J_{L_0}a,F)=0,\qquad h\in\ker\Pi_{L_0}.
\end{equation}
At zero, the derivative of the left hand side of \eqref{Eq.diskgoal} with respect to $(F,a)$ converges in operator norm to $\mathcal D$ in \eqref{Eq.isom}. By \eqref{Eq.inverseVolterra}, the derivative remains invertible for all sufficiently large $L_0$. Equation \eqref{Eq.diskgoal} selects the initial correction $J_{L_0}a$ and makes the periodized forcing vanish. Solving it for each small $h\in\ker\Pi_{L_0}$ gives the graph in \eqref{Eq.diskgraph}. Lemma \ref{Lem.poly} selects polynomial data on the graph.

\subsection{The initial value problem with a corner}\label{Subsec.wedge}
We explain the construction of the solution in Theorem \ref{main} for $b_{\rm in}=1$. By \eqref{Eq.normalize}, this suffices. In view of \eqref{data0}, the initial position of a particle near the tip has size $y$, and its initial axial velocity has size $y^q$. The ratio of $ty^q$ to $y$ is
\begin{equation}\label{Eq.criticalscale}
 \frac{ty^q}{y}=ty^{q-1}=\left(\frac{t^\beta}{y}\right)^{1-q}.
\end{equation}
We first solve the homogeneous problem with $x_0(y)=y$, $h_0(y)=ey$ and $b_0(y)=y^q$ in the falling frame. We use that solution as a reference near $y\asymp t^\beta$.
In the homogeneous problem we seek a domain of the form $t^\beta\Omega(1)$, with velocity $t^{\beta-1}u(1,t^{-\beta}X,t^{-\beta}Y)$ and pressure $t^{2\beta-2}P(1,t^{-\beta}X,t^{-\beta}Y)$. We use $X,Y$ for the coordinates at $t=1$ and write $Y=h(X)$, $X>0$, for the upper arm. Let $v(X)=f(X,h(X))$, $\omega(X)=-w(X,h(X))$ and
\begin{equation}\label{Eq.wedgevariables}
 A=v/X,\quad H_1=h/X,\quad D=\beta X-v,\quad m=h',\quad n_1=-(P_Y)_b,\quad \dot{~}=X\p_X .
\end{equation}
A prime denotes differentiation in $X$. A subscript $b$ denotes restriction to the arm, so that $F_b=v+i\omega$. At time $t$, the upper arm is $Y=t^\beta h(t^{-\beta}X)$. Its normal velocity agrees with the fluid velocity if and only if $(v-\beta X)h'=-\omega-\beta h$. Along that arm the material derivative of the axial velocity is $t^{\beta-2}((\beta-1)v+(v-\beta X)v')$, with the profile evaluated at the similarity coordinate. Thus
\begin{equation}\label{kin}
 D h'=\beta h+\omega,\qquad Dv'=(\beta-1)v+(P_X)_b .
\end{equation}
Given $v,h$, we solve the even harmonic Dirichlet problem for $f$ with trace $v$ on both arms and recover the conjugate with $w(X,0)=0$. The divergence of the momentum equation gives
\begin{equation}\label{pressure}
 -\Delta P=2|\del f|^2,\qquad P|_{\p\Omega}=0 .
\end{equation}
The Dirichlet problems are solved in the weighted classes of Lemma \ref{wedgeinverse}, which exclude additional homogeneous solutions. We use
\begin{equation}\label{chart}
 k=\log\left(\frac{X^a A}{(1-A)^q}\right),\qquad
 H_1=e\,l\,e^U,\qquad l=\frac{(1-A_0)^2}{1-a A_0},
\end{equation}
The scalar function $A\mapsto A/(1-A)^q$ is strictly increasing from zero to infinity on $(0,1)$, so that $k$ determines $A$ in this interval. Let $A_0$ be the value corresponding to $k=0$ and let $v_0=XA_0$. Equivalently, $X=y+y^q$ and $v_0=y^q$ parametrise this reference function. In particular, $1-A_0\asymp X^d$ at zero and $A_0\asymp X^{-a}$ at infinity. By \eqref{kin},
\[
 (\beta-A)X A'=A(A-1)+(P_X)_b/X,\qquad
 (\beta-A)X (\log H_1)'=A+\omega/h .
\]
In the variables \eqref{chart}, these identities become
\begin{equation}\label{chartdot}
 \dot k=\frac{(P_X)_b}{\beta X A(1-A)},\qquad
 \dot U=\frac{A+\omega/h}{\beta-A}-\frac{A_0+v_0'}{\beta-A_0}.
\end{equation}
Since $\dot{\log l}=(A_0+v_0')/(\beta-A_0)$, we define $\mathcal M_e(k,U)=(k_{\rm new},U_{\rm new})$ by
\begin{align}
 U_{\rm new}(X)&=-\int_X^\infty\left(\frac{A+\omega/h}{\beta-A}-\frac{A_0+v_0'}{\beta-A_0}\right)(\xi)\frac{d\xi}{\xi},\label{Eq.Unew}\\
 k_{\rm new}(X)&=-\int_X^\infty\frac{(P_{{\rm new},X})_b(\xi)}{\beta\xi A(\xi)(1-A(\xi))}\frac{d\xi}{\xi}.\label{Eq.knew}
\end{align}
The integrals from infinity impose $k,U\to0$ there, giving $v\sim X^q$ and $h\sim eX$. In \eqref{Eq.knew} we first solve the harmonic problem with trace $v$ on the new graph $h_{\rm new}=eXl\exp U_{\rm new}$ and then solve \eqref{pressure} on that graph. This order gains a derivative in the pressure trace (Lemma \ref{wedgeinverse}). At a fixed point both graphs coincide. We prove existence by Leray--Schauder degree in Proposition \ref{degree}. With the material label normalized by $y/X\to1$ at infinity, \eqref{kin} gives $D y'=\beta y$. In Subsection \ref{continuation} we use this relation to obtain the homogeneous solution in material coordinates.

We next consider the data satisfying \eqref{data0} and \eqref{datainf}. The variable $s$ in \eqref{two} is determined by the initial label $y$ and is constant along a particle trajectory. We introduce three unknowns $K,J,D$ (here $D$ is the logarithmic height correction, not the quantity $\beta X-v$ in \eqref{Eq.wedgevariables}). To incorporate the leading deformation of the arm near the tip, take

\begin{equation}\label{scales}
 S=ty^{q-1},\qquad \chi=(1+y^4)^{-2},\qquad M=1+q S\chi,\qquad c=M_t/M.
\end{equation}
Take
\begin{equation}\label{Eq.weightsout}
 E=(1+y)^{-2-p},\qquad E_h=(1+y)^{-1-p},\qquad B=y^q(1+y)^{-1-p-q}.
\end{equation}
With $K,J,D$ vanishing at $t=0$, we set
\begin{equation}\label{ans}
 b=b_0-gt(1-\chi)+BK,\quad
 x=x_0+tb+\tfrac12 gt^2(1-\chi)+yEJ,\quad h=h_0 e^{E_hD}/M.
\end{equation}
Here $b$ is the axial velocity on the boundary. The terms containing $g(1-\chi)$ give the falling-frame limits $b\to-gt$ and $x\to c_\infty-gt^2/2$ at infinity. They vanish to fourth order in $y$ near the tip. The expression for $x-tb$ in \eqref{ans} isolates the displacement not accounted for by $tb$; the cancellation is used in estimating the transverse velocity.

For a given arm let $f$ be the even harmonic function whose trace is $b$ and whose limit at infinity is $-gt$. Construct its odd companion $w$ by $dw=f_Y\,dX-f_X\,dY$ and $w(X,0)=0$. Solve
\begin{equation}\label{pp}
 -\Delta P=2|\del f|^2,\qquad P|_{\p\Omega}=0,\qquad P-g(X-c_\infty+gt^2/2)\to0\quad\text{at infinity}.
\end{equation}
The behavior at the tip in both Dirichlet problems will follow from the estimates below. A subscript $b$ on a function of space denotes evaluation on the arm. Our evolution equations are
\begin{equation}\label{ODE}
 B K_t=-(P_X)_b+g(1-\chi),\qquad yE J_t=-t B K_t,\qquad E_h D_t=w_b/h+c .
\end{equation}
Indeed, by \eqref{ans}, $x_t=b$, $h_t=w_b$ and $b_t=-(P_X)_b$ are equivalent to \eqref{ODE}. In particular,
\begin{equation}
 yEJ_t=x_t-b-tb_t-gt(1-\chi)=-tBK_t,\qquad
 E_hD_t=\frac{h_t}h+\frac{M_t}{M}.
\end{equation}
The equations \eqref{ODE} impose only the axial component of momentum. In Lemma \ref{residual}, we use the Poisson equation in \eqref{pp} and irrotationality to show that the momentum residual is divergence-free and curl-free. Its axial component is harmonic, vanishes on both arms and tends to zero at the two ends. Once that component vanishes by the maximum principle, the transverse component is constant in space and is zero by odd symmetry. Thus the solution of \eqref{ODE} satisfies both components of \eqref{eul}.

Let $U=(K,J,D)$ and choose one homogeneous solution $U_*$ in the variables \eqref{profile}. The homogeneous operator satisfies $-\beta U_*'=\mathcal G_*(U_*)$ by \eqref{starid}. When the material label is fixed and $t\downarrow0$, $\log y-\beta\log t\to+\infty$, where $U_*=O(ty^{q-1})$. In order to include the region $y\asymp t^\beta$ without prescribing an additional initial value there, we seek
\begin{equation}\label{Eq.outsplit}
 U(t,s)=U_*(\log y-\beta\log t)+t^\gamma V\left(\log t,\frac{s-\beta\log t}{\sigma_t}\right),
\end{equation}
where $\sigma_t=1-t^{1/4}$ as in Subsection \ref{glue}. We integrate \eqref{ODE} from $t=0$ at fixed material label and subtract the corresponding homogeneous integral equation using \eqref{starid}. The factor $t^\gamma$ in \eqref{Eq.outsplit} gives the decaying time weight in the operator \eqref{lin}. At the base data the resulting equation \eqref{nonlin} has the form $LV=N(V)$ with $L=I-\mathcal L_\gamma^t$. Proposition \ref{rightinverse} gives a bounded right inverse $\mathcal J$ on $-\infty<\log t\leq\log t_+$, uniformly as $t_+\downarrow0$. Since $L\mathcal J=I$, the operator $\mathsf P=I-\mathcal JL$ is a projection onto $\ker L$ and
\begin{equation}\label{Eq.roadinv}
 LV=N(V),\quad \mathsf PV=0\qquad\Longleftrightarrow\qquad V=\mathcal JN(V).
\end{equation} Let $\gamma_0$ be as in Lemma \ref{analyticrhs} and $0<\gamma<\gamma_0$ as in Proposition \ref{rightinverse}. By Lemmas \ref{analyticrhs} and \ref{integral}, for $\|V_j\|_{\mathcal E}\leq1$ we have
\begin{align}
 \|N(V_1)\|_{\mathcal E}&\le C(t_+^{\gamma_0-\gamma}+t_+^\gamma),\label{Eq.roadnonlin}\\
 \|N(V_1)-N(V_2)\|_{\mathcal E}&\le Ct_+^\gamma\|V_1-V_2\|_{\mathcal E}.\label{Eq.roadlip}
\end{align}
Since $0<\gamma<\gamma_0$, for $t_+$ sufficiently small we have
\[
 C\|\mathcal J\|(t_+^{\gamma_0-\gamma}+t_+^\gamma)\leq\frac12,
 \qquad C\|\mathcal J\|t_+^\gamma\leq\frac12 .
\]
Thus $V\mapsto\mathcal JN(V)$ is a contraction on the closed unit ball. The normalization $\mathsf PV=0$ selects the solution; the argument does not exclude solutions outside the selected class. In Section \ref{prof} we prove the elliptic estimates and the right-inverse result, and recover the physical solution from the fixed point.

\subsection{Formation of a cusp}\label{Subsec.cusproad}
We now translate the formation time to zero. To continue the solution of Theorem \ref{Thm.local}, we must verify the hypotheses of Theorem \ref{main} for the terminal data without changing either the velocity or the free surface. Let $\nu_i$ be the incoming exponent in \eqref{Eq.angleq} and take $\theta=\pi\nu_i/2$. By \eqref{Eq.angleq}, $\theta<\pi/(2(1+q))$. Let $Z_T,\widehat V_T$ be the terminal conformal map and velocity in the convention \eqref{Eq.RVdef}, with $Z_T(0)=0$. In the downward coordinates of Section \ref{first}, the holomorphic velocity on the terminal interface is $-\widehat V_T$. We label the terminal interface by $Y=y\tan\theta$. Lemma \ref{power} gives
\[
 Z_T(i\xi)=c_0(i\xi)^{\nu_i}+O(\xi^{\nu_i+\varepsilon_1}),\qquad
 \widehat V_T(i\xi)=c_V(i\xi)^{q\nu_i}+O(\xi^{q\nu_i+\varepsilon_1})
\]
for some $\varepsilon_1>0$ as $\xi\downarrow0$, where $c_0=1/(\nu_i c_R)>0$ and $c_V=-1/(\beta-1)$. Taking real and imaginary parts gives
\begin{align}
 y&=\frac{\ii Z_T(i\xi)}{\tan\theta}\sim c_0\cos\theta\,\xi^{\nu_i},
 &x_0(y)&=\rr Z_T(i\xi)\sim y,\label{Eq.roadtrace}\\
 b_0(y)&=-\rr\widehat V_T(i\xi)\sim-c_V\cos(q\theta)\xi^{q\nu_i},
 &\lim_{y\downarrow0}\frac{b_0(y)}{y^q}&=\frac{-c_V\cos(q\theta)}{(c_0\cos\theta)^q}>0,\label{Eq.roadsign}
\end{align}
The positive limit in \eqref{Eq.roadsign} is the constant $b_{\rm in}$ in \eqref{Eq.normalize}. The expansions also give an error of relative order $y^{\varepsilon_1/\nu_i}$ on the real line. To use Theorem \ref{main}, we need the error estimates in a strip of $s=\log y+y$. Near zero, disks of radius $cy$ in the complex $y$ plane suffice; at infinity, disks of fixed radius $c$ suffice. The bounds of Lemma \ref{Lem.endtrace} near zero and at infinity for $g>0$, and those of Lemma \ref{Lem.zeroFar} at infinity for $g=0$, give such complex neighborhoods with uniform bounds after weighting. In the case $g=0$ one cannot use a positive lower bound for the Taylor coefficient uniform in the horizontal position. In Lemma \ref{terminal} we use Lemma \ref{Lem.diam} on smaller disks to pass from the real-line errors to the complex errors. Near zero one retains a positive power of $y$ in the relative errors; at infinity one retains a decay rate faster than $y^{-1-p}$ since the real traces are $O(y^{-2})$ after subtracting $c_\infty$ from $x_0$. These estimates prove \eqref{data0} and \eqref{datainf} in the required strip, with the normalization \eqref{Eq.normalize}.

By \eqref{estmain}, for fixed $t>0$ and $y\downarrow0$,
\begin{equation}\label{Eq.roadxy}
 x\asymp ty^q,\qquad h\asymp t^{-1}y^{2-q},\qquad
 h\asymp t^{-1}\left(\frac{x}{t}\right)^{(2-q)/q}=t^{-2/q}x^{2/q-1}.
\end{equation}
Since $2/q-1>1$, the second limit in \eqref{Eq.twolimits} follows. For the asymptotic equivalence in \eqref{cusp}, the estimate \eqref{rate} is insufficient: even for fixed $t>0$ the remainder may not tend to zero as $y\downarrow0$. We prove the limit in \eqref{Eq.remtip} by writing \eqref{nonlin} as $V=\mathcal L_\gamma^t V+N(V)$ and using the vanishing of the integrands at the left end and the integrable time weight. The limit identifies the leading coefficient of the half-width with that of the homogeneous solution (Lemma \ref{Lem.width}). The velocity gradient tends to $t^{-1}\operatorname{diag}(1,-1)$. In Lemma \ref{Lem.tipP}, we rescale distances near a point of the arm by its half-width $h$ and pressure by $h^2$. The domains tend to a strip of half-width one, and the pressure tends to $(1-\widetilde Y^2)/t^2$, giving the asymptotic Taylor coefficient in \eqref{cusp}.

It remains to join the two solutions. By Lemma \ref{Lem.match}, their velocity and pressure limits on the regular parts agree. For pressure, the function $P+|U^{\rm ph}|^2/2-g(X-c_\infty)$ is harmonic and uniformly bounded near the formation time. Its two limits have the same regular boundary trace; pulling the difference back to the disk reduces uniqueness to that for bounded harmonic functions with zero boundary values except at the tip and infinity. Thus the pressure gradients agree on every compact regular patch. To prove the distributional mass and momentum equations, we use the strong convergence of the relative height and of the zero extensions of the velocities in \eqref{Eq.globalmatch}. The time boundary terms at $t=-\epsilon$ and $t=\epsilon$ cancel in the limit, while the integrals over $|t|<\epsilon$ vanish by the local bounds. Lemma \ref{Lem.weak} gives the precise argument, including the absence of a force supported at the tip.

\begingroup
\let\R\relax \newcommand{\R}{\mathbb R}
\let\Rea\relax \newcommand{\Rea}{\operatorname{Re}}
\let\Ima\relax \newcommand{\Ima}{\operatorname{Im}}
\let\e\relax \newcommand{\e}{\mathrm e}
\let\ii\relax \newcommand{\ii}{\mathrm i}
\let\dd\relax \newcommand{\dd}{\,\mathrm d}
\let\pr\relax \newcommand{\pr}{\mathfrak r}
\let\pv\relax \newcommand{\pv}{\mathfrak v}
\let\pu\relax \newcommand{\pu}{\mathfrak u}
\let\pa\relax \newcommand{\pa}{\mathfrak a}
\let\prb\relax \newcommand{\prb}{\mathfrak r_{\!b}}
\let\Dt\relax \newcommand{\Dt}{\mathcal D}
\let\NN\relax \newcommand{\NN}{\mathcal N}
\let\GG\relax \newcommand{\GG}{G_L}
\let\ssigma\relax \newcommand{\ssigma}{\varsigma}
\let\T\relax \newcommand{\T}{\mathcal T}
\let\Ff\relax \newcommand{\Ff}{\mathcal F}
\let\abe\relax \newcommand{\abe}{a^{+}}
\def\ssigma{\sigma}\def\cdotb{\bullet}
% ---------------------------------------------------------------------
\section{Finite energy solutions}\label{Sec.energy}
We prove Theorem \ref{Thm.local} for an arbitrary admissible profile. The proof uses the assumptions in \eqref{Eq.admissible}, not the construction in Lemma \ref{Lem.profile}. All constants in this section may depend on the chosen profile. By \eqref{Eq.admissible} and \eqref{Eq.parameters},
\begin{equation}\label{Eq.margin}
 0<\alpha<s/2,\qquad 0<p<1,\qquad p+\alpha=1-s,\qquad
 \nu+\alpha<1,\qquad p+2\alpha-1=\alpha-s<0 .
\end{equation}
We take $\theta$ as in \eqref{Eq.dyadic}, decreasing it so that $100\theta<\min(\alpha,s-2\alpha,p-\alpha)$.
\subsection{Weighted energy estimates}\label{S.feedback}\label{S.ener}
The norm in \eqref{Eq.dyadic} has half a derivative more on the velocity perturbation than on the perturbation of the reciprocal conformal derivative. We first identify the coupled principal part of the equations for the highest derivatives. We then prove an energy inequality in which the terms without a sign are controlled by finitely many bounded linear functionals of the perturbation.
In this subsection we write $r=R-R^\circ$, $v=V-V^\circ$. Thus $(r,v)$ denotes the pair in \eqref{Eq.dyadic}. With $W_R,W_V$ given by \eqref{Eq.cutweights}, let
\begin{equation}\label{e.def}
\begin{aligned}
 D&=-\ii\partial_y,\quad \Dt=\partial_\sigma+b\partial_y,\quad B=b-dy,\quad h=|R|^2,\quad \abe=a+G_L,\\
 \pr&=Y^p Z_L^{-p},\quad\prb=W_R,\quad\pv=W_V,\quad\pu=\pv Z_L^{-3/2+\iota},\quad
 \pa=Y^{2\alpha-1}Z_L^{-2\alpha-1}.
\end{aligned}
\end{equation}
In this subsection $Z=Z_L$ is the scalar weight in \eqref{Eq.cutweights}, not the conformal map, and $K=\min(Y,L)$. Since $Y\asymp KZ$ and $\prb=\pr Z^{-\iota}$,
\begin{equation}\label{e.weights}
 \pr\asymp K^p,\quad\pv\asymp K^\alpha Z^{-1/2},\quad
 \pa\asymp K^{1+2\alpha}Y^{-2},\quad
 \pa+G_L\asymp\pa Z^{2\iota}.
\end{equation}
The last equivalence for $\iota=1$ follows by considering $Y\le L$ and $Y>L$ separately. We shall use \eqref{Eq.margin} for both values of $\iota$.

We write $\Pi_+$ and $\Pi_-$ for the projections onto positive and negative frequencies, respectively.

\begin{lem}\label{Lem.neg}
Let $R,V$ be smooth traces with nonpositive Fourier support and $|\partial_y^j R|\lesssim_j Y^{p-j}$, $|\partial_y^j V|\lesssim_j Y^{\alpha-j}$ for $j\ge0$. Assume $p+\alpha<1$, $2\alpha<1$. Then \eqref{Eq.RV} preserves the frequency constraint and has the form \eqref{e.hol}.
\end{lem}
\begin{proof}
For $(f,k)=(R,V),(V,R),(V,V)$ we have
\begin{equation}\label{e.project}
 \mathcal A(f,k)=D\Pi_-(\bar f k)-\bar f Dk
              =-\overline{Df}k-D\Pi_+(\bar f k).
\end{equation}
The multiplier for frequencies $-\lambda,-\mu$, $\lambda,\mu\ge0$, is
$\mu-(\mu-\lambda)_+=\min(\lambda,\mu)$. This agrees with \eqref{Eq.A} by
$\int_\R (1-\cos(\lambda y))y^{-2}\dd y=\pi|\lambda|$. For growing functions one can first subtract the value at $y$ in the differentiated Poisson integral. The integrand at infinity is $O(|x|^{p+\alpha-2}+|x|^{2\alpha-2})$. The identity follows by letting the distance to the boundary tend to zero. We introduce the holomorphic functions $Q,N$ by the first two formulas in \eqref{e.q}. By \eqref{e.project}, $DQ=d+C+\bar V DR+\bar R DV$. Since $D\bar V=-\overline{DV}$,
\[
 D(Q-\bar V R)=d+C+2\Rea(\bar R DV)=b_y .
\]
The real part of $Q-\bar V R$ vanishes on the boundary, and the imaginary constant is fixed by $b(0)=0$. Substituting $Q=\bar V R+ib$ into \eqref{Eq.RV} gives
\begin{align}
 Q&=dw+\Pi_-(\bar V R+\bar R V)+\ii k,\qquad N=\Pi_-|V|^2,\qquad Q-\bar V R=\ii b,\label{e.q}\\
 R_\sigma+QDR&=(DQ-\beta)R,\qquad
 V_\sigma+QDV=d\alpha V+RDN+G_L(R-R_\infty).\label{e.hol}
\end{align}
Here $k$ is the real integration constant fixed above. For the second equation in \eqref{e.hol} we have used $DN=a+\bar V DV$. All terms in \eqref{e.hol} are boundary traces with nonpositive Fourier support, which gives the claimed preservation of the frequency constraint.
\end{proof}

\begin{lem}\label{e.proj}
Suppose $|f|_{2,M}\leq m_M$ on each block, where
\begin{equation}\label{glue26}
\frac{m_J}{m_M}\lesssim
 \begin{cases}
  (J/M)^{\ell},&J\le M,\\
  (J/M)^{u},&J>M,
 \end{cases}
 \qquad -1<\ell\le u<1 ,
\end{equation}
and $f$ has negative frequencies. For $\chi_M(y)=\chi(y/M)$ supported in the corresponding enlarged block, and fixed smooth $\chi$, we have for $k\geq0$
\begin{equation}\label{glue27}
\|(\Pi_+(\chi_M f))(M\cdot)\|_{H^k(\R)}\lesssim_k m_M .
\end{equation}
For $\mathcal J(f,g)=D\Pi_-(\bar f g)-\bar f Dg$ and negative frequency factors one has, for $j\geq2$,
\begin{equation}\label{glue28}
\|\mathcal J(f,g)\|_{H^j}\lesssim_j
 \|f\|_{H^2}\|g\|_{H^j}+\|g\|_{H^2}\|f\|_{H^j}.
\end{equation}
If only $g$ has negative frequencies, then
\begin{equation}\label{glue29}
\|\Pi_+(\bar f g)\|_{H^k}\lesssim_{k,l}
      \|f\|_{H^{k+l+1/2}}\|g\|_{H^{-l}},
       \qquad k,l\ge0 ,
\end{equation}
\end{lem}
\begin{proof}
Let $\widetilde\chi_M$ be a cutoff equal to one on a neighborhood of $\operatorname{supp}\chi_M$. At distance comparable to $\max(M,J)$ the $l$-th derivative of the kernel of $D\Pi_\pm$ is $O_l(\max(M,J)^{-2-l})$. Thus
\begin{align}
 M^l|\partial_y^l D\Pi_\pm((1-\widetilde\chi_M)f)|
 &\lesssim_l \sum_{J\lesssim M}\frac{Jm_J}{M^2}
 +\sum_{J\gtrsim M}\frac{M^l m_J}{J^{1+l}}\lesssim_l\frac{m_M}M.\label{e.far}
\end{align}
The sums converge by $\ell>-1$ and $u<1$, with constants independent of $M$. Since $D\Pi_+f=0$, on the support of $\chi_M$ the derivatives of positive order of $\Pi_+(\widetilde\chi_M f)$ are the negatives of the derivatives of $\Pi_+((1-\widetilde\chi_M)f)$ estimated in \eqref{e.far}. For the zeroth order term, the $L^2$ boundedness of $\Pi_+$ gives
\[
 \|\Pi_+(\widetilde\chi_M f)\|_{L^2}\leq\|\widetilde\chi_M f\|_{L^2}\lesssim M^{1/2}m_M .
\]
Together the estimates show that $\chi_M\Pi_+(\widetilde\chi_M f)$ has rescaled $H^k$ norm bounded by $C_k m_M$. It remains to estimate $\Pi_+\chi_M\Pi_-(\widetilde\chi_M f)$, since
\[
 \Pi_+(\chi_M f)=\Pi_+(\chi_M\Pi_+(\widetilde\chi_M f))+\Pi_+(\chi_M\Pi_-(\widetilde\chi_M f)).
\]
After rescaling to the unit block, we use the Hilbert--Schmidt estimate
\begin{equation}
 \|\Pi_+\chi\Pi_-\|_{L^2\to H^j}^2
 \lesssim\int_{\xi>0,\,\eta<0}\langle\xi\rangle^{2j}|\widehat\chi(\xi-\eta)|^2\dd\xi\dd\eta
 \leq\int_0^\infty \xi\langle\xi\rangle^{2j}|\widehat\chi(\xi)|^2\dd\xi.
\end{equation}
This proves \eqref{glue27}. For \eqref{glue29} the kernel of the operator from $H^{-l}$ to $H^k$, in the Fourier variables $\xi>0$, $\eta<0$, is $\langle\xi\rangle^k\widehat{\bar f}(\xi-\eta)\langle\eta\rangle^l$ up to the Fourier normalization. Its squared $L^2$ norm is bounded by
\[
 C\int_0^\infty z\langle z\rangle^{2k+2l}|\widehat{\bar f}(z)|^2\dd z\leq C\|f\|_{H^{k+l+1/2}}^2 .
\]
This gives \eqref{glue29} by the Hilbert--Schmidt inequality. For \eqref{glue28}, split the integral defining the multiplier $\min(\lambda,\mu)$ at $\lambda=\mu$. On $\lambda\geq\mu$, $\langle\lambda-\mu\rangle^j\lesssim\langle\lambda\rangle^j$ and the multiplier equals $\mu$. Young's inequality gives the bound by $C\|f\|_{H^j}\|\mu\widehat g(-\mu)\|_{L^1}$, and the last norm is bounded by $C\|g\|_{H^2}$ by Cauchy--Schwarz. Interchange $f,g$ on the other part. After localization the extra positive parts are estimated using \eqref{glue27}, \eqref{glue29} and $\mathcal J(f,g)=\overline{\mathcal J(g,f)}$.
\end{proof}

In the rest of this subsection subscripts $j$ on $R,V,a,b,C$ denote $\partial_y^j$. 
\begin{lem}\label{Lem.top}
For a smooth solution of \eqref{Eq.RV} set $r=R-R^\circ$, $v=V-V^\circ$, $U=r_n$, $X=v_n$. Then $(U,X)$ satisfies \eqref{grav_tail1}, with the remainders in \eqref{glue38}. The only term involving $v_{n+1}$ is $-\ii hX_y$.
\end{lem}
\begin{proof}
We first differentiate the equations for the full traces, setting $U=R_n$ and $X=V_n$. By Lemma \ref{Lem.neg}, \eqref{e.project} and $\ii B_y=\partial_y(\Pi_-(\bar R V)-\Pi_+(\bar V R))$ we can write
\begin{equation}\label{glue30}
\begin{split}
 b_n&=-\ii(\bar R X-R\bar X)+b_n^\sharp,\\
 a_n&=-\overline{DV}X-DV\bar X+a_n^\sharp,\\
 C_n&=-\overline{DV}U-DV\bar U-\overline{DR}X-DR\bar X+C_n^\sharp .
 \end{split}
\end{equation}
Here the superscript $\sharp$ denotes the remainder after subtracting the displayed endpoint terms. In particular, differentiating $a=\mathcal A(V,V)$ gives the two endpoint terms $\mathcal A(V,V_n)$ and $\mathcal A(V_n,V)$, which by \eqref{e.project} and its conjugate give the terms $-\overline{DV}X-DV\bar X$ plus the differentiated opposite-frequency projections. The mixed products in $C_n$ are treated in the same way.

Apply $\partial_y^n$ to \eqref{Eq.RV}. In the equation for $X=V_n$, the terms containing $\bar X$ arise from $Ra_n$ and $-V_y b_n$; in the equation for $U=R_n$, the terms containing $\bar U$ arise from $RC_n$ and $-i(\partial_y^n|R|^2)V_y$. They cancel by $DV=-iV_y$:
\begin{equation}
 -R DV\bar X-\ii R V_y\bar X=-R(DV+\ii V_y)\bar X=0,\qquad
 -R DV\bar U-\ii R V_y\bar U=0.
\end{equation}
The terms containing $\bar X$ in the equation for $U$ also cancel, since $-R DR\bar X-iR R_y\bar X=0$. The coefficients of $X$ in its own equation coming from $Ra_n$ and $-V_y b_n$ add up to $-2\Rea(\bar R DV)X$. The corresponding terms multiplying $U$ in its equation add up to $(\bar R DV-R\overline{DV})U=2i\Ima(\bar R DV)U$. We place these terms and the commutators $-n b_y X$, $-n b_y U$ in the principal part. With $c_j=\binom nj$, the remaining terms are
\begin{equation}\label{glue33}
\begin{split}
 F_n={}&R a_n^\sharp-V_y b_n^\sharp
  +\sum_{j=1}^{n-1}c_j a_jR_{n-j}-\sum_{j=2}^{n-1}c_j b_j V_{n+1-j},\\
 G_n={}&-\big(2\Rea(\bar R DR)+\ii n h_y\big)X+R C_n^\sharp-R_y b_n^\sharp\\
 &+DV\sum_{j=1}^{n-1}c_j\bar R_j R_{n-j}
  +\sum_{j=1}^{n-1}c_j C_j R_{n-j}
  -\sum_{j=2}^{n-1}c_j\big(b_jR_{n+1-j}+\ii h_j V_{n+1-j}\big).
 \end{split}
\end{equation}
We write $\ell^\circ$ for the left hand side of \eqref{Eq.RV} minus the right hand side at $(R^\circ,V^\circ)$, and $\Delta$ for the difference from its value at this pair. From now on $U=r_n$ and $X=v_n$. Subtraction gives
\begin{equation}\label{grav_tail1}
\begin{split}
 (\Dt+A_n)X&=\abe U+F,\qquad
 A_n=-d\alpha+n b_y+2\Rea(\bar R DV),\\
 (\Dt+B_n^{\rm top})U&=-\ii h X_y+G,\qquad
 B_n^{\rm top}=-dp+n b_y-C-2\ii\Ima(\bar R DV).
 \end{split}
\end{equation}
where
\begin{equation}\label{glue38}
\begin{split}
 F&=\Delta F_n-\Delta b\,V^\circ_{n+1}
      -\Delta A_n\,V^\circ_n+\Delta a\,R^\circ_n-\partial_y^n\ell_V^\circ,\\
 G&=\Delta G_n-\Delta b\,R^\circ_{n+1}
      -\Delta B_n^{\rm top}\,R^\circ_n-\ii\Delta h\,V^\circ_{n+1}
      -\partial_y^n\ell_R^\circ .
 \end{split}
\end{equation}
Here $\Delta\abe=\Delta a$, since $G_L$ does not depend on the perturbation. The term $-ih X_y$ in the equation for $U$ is kept in the principal part; the remainders $F,G$ have the orders estimated in Lemma \ref{e.remainder}. This coupled system is the reason for estimating $X$ with an additional half derivative.
\end{proof}

Let $\NN_R=CR-\ii hV_y-BR_y$ and $\NN_V=aR-BV_y+G_L(R-R_\infty)$. Put $e=\|(r,v)\|_{n,L}$.
\begin{lem}\label{e.remainder}
For $n\geq10$, $e\leq1$ and all $L$ sufficiently large,
\begin{equation}\label{grav_tail2}
\begin{aligned}
&\frac{|\Delta\NN_R|_{0,M}}{\prb(M)}
  +\frac{|\Delta\NN_V|_{0,M}}{\pv(M)}
  +M^n\left(\frac{|G+\partial_y^n\ell_R^\circ|_{0,M}}{\prb(M)}
            +\frac{|F+\partial_y^n\ell_V^\circ|_{1,M}}{\pv(M)}\right)
 \lesssim_n e M^{-\min(s,1/2)+3\theta},\\
 &\frac{|\ell_R^\circ|_{n+1,M}}{\prb(M)}
  +\frac{|\ell_V^\circ|_{n+1,M}}{\pv(M)}
 \lesssim_n L^{-\theta} M^{-s/2}.
\end{aligned}
\end{equation}
If $L\to\infty$ and $(r,v)/e\to0$ in $H^{n-1}_{\rm loc}\times H^n_{\rm loc}$, the first left hand side divided by $e$ tends to zero on fixed blocks with the $H^1$ norm replaced by $H^{1/2}$.
\end{lem}
\begin{proof}
On each block we evaluate the weights at $Y=M$. By $p+\alpha=1-s$,
\begin{equation}\label{e.keys}
 \frac{Z^\iota\pr\pv}M\lesssim K^{-s} Z^{-1/2}\lesssim M^{-\min(s,1/2)},\qquad
 \frac{G_L\prb}{\pv}\lesssim M^{-\min(s,1/2)},\qquad \frac{K^{1-s}}M\lesssim M^{-s}.
\end{equation}
For the gravity estimate there is nothing to prove if $\iota=0$. For $\iota=1$, when $M\le L$, $L^{2\alpha-1}\le M^{2\alpha-1}$ and $\prb/\pv\asymp M^{p-\alpha}$. When $M>L$, we have $\prb/\pv\asymp L^{p-\alpha}Z^{-1/2}$, and therefore $G_L\prb/\pv\asymp L^{-s}Z^{-1/2}\lesssim M^{-\min(s,1/2)}$. Notice that $s$ need not be less than $1/2$ under \eqref{Eq.admissible}. The exterior decay rate $M^{-\min(s,1/2)}$ rather than $M^{-s}$ is sufficient: since $1-s=p+\alpha$ and $100\theta<\min(s,\alpha)$, we have $\min(s,1/2)-4\theta>s/2$. We next prove the estimates
\begin{equation}\label{grav_tail4}
\begin{split}
 |C|_{n,M}+M^n|C_n^\sharp|_{1,M}
    +M^{n-1}|b_n^\sharp|_{1,M}+|B_y|_{n-1,M}
       &\lesssim M^{-1+2\theta}\pr\pv,\\
 |a|_{n,M}+M^n|a_n^\sharp|_{1,M}
       &\lesssim M^{-1+2\theta}\pv^2,\qquad
 |B|_{n,M}\lesssim K^{1-s+2\theta}.
 \end{split}
\end{equation}
Indeed, $|R|_{n,M}\lesssim M^\theta\pr$, $|V|_{n,M}\lesssim M^\theta\pv$. By \eqref{e.weights},
\begin{align}
 M^{2\theta}\pr(M)\pv(M)&\asymp
 \begin{cases}M^{1-s+2\theta},&M\le L,\\ L^{3/2-s}M^{-1/2+2\theta},&M>L,\end{cases}\label{Eq.Mrv}\\
 M^{2\theta}\pv(M)^2&\asymp
 \begin{cases}M^{2\alpha+2\theta},&M\le L,\\ L^{1+2\alpha}M^{-1+2\theta},&M>L.\end{cases}\label{Eq.Mvv}
\end{align}
All four powers in \eqref{Eq.Mrv} and \eqref{Eq.Mvv} belong to $(-1,1)$ by the choice of $\theta$. Hence the terms away from a block are estimated by the kernel bound \eqref{e.far}, and the localized products by \eqref{glue28}. We detail the gain of a derivative in $a_n^\sharp$. In the differentiated product defining $a$, the endpoint terms are $\mathcal J(V,V_n)$ and $\mathcal J(V_n,V)$. After the subtraction in \eqref{glue30} these terms are $-D\Pi_+(\bar V V_n)$ and its conjugate by \eqref{e.project}. On a unit block apply \eqref{glue29} with $k=2$, $l=0$ to estimate the projected product in $H^2$, hence its derivative in $H^1$. For the terms $\mathcal J(V_j,V_{n-j})$, $1\le j\le n-1$, the differentiated inputs have at least one derivative available. In fact,
\[
 \langle\lambda-\mu\rangle\min(\lambda,\mu)\lesssim\langle\lambda\rangle\langle\mu\rangle\qquad(\lambda,\mu\geq0).
\]
We put the factor with more derivatives in $H^1$ and the other in $H^2$ and use Young's inequality as in Lemma \ref{e.proj}. The latter factor has at least two derivatives available since $n\ge10$. This proves the required $H^1$ estimate for these products without using an $(n+1)$-st derivative of $V$. The same argument for the mixed products proves the estimate for $C_n^\sharp$. For $b_n^\sharp$ use \eqref{glue29} with $k=1$ on the endpoint products, without the multiplier $D$. The interior products are estimated in $H^1$ directly. Finally, since $B(0)=0$, integration of the estimate for $B_y$ gives
\begin{equation}
 |B|_{0,M}\lesssim\sum_{J\lesssim M} J^{2\theta}\pr(J)\pv(J)
 \lesssim K^{1-s+2\theta}.
\end{equation}
In estimating the sum we use $1-s+2\theta>0$ on $J\le L$ and $-1/2+2\theta<0$ on $J>L$ in \eqref{Eq.Mrv}. For differences, each product contains one factor $r$ or $v$, and the local norms of that factor have the additional bound $e$ from \eqref{Eq.dyadic}. The same estimates therefore hold with a factor $e$.

The cancellation at infinity in \eqref{Eq.cutoff} gives, for $j\ge1$,
\begin{equation}\label{grav_tail5}
M^j|\partial_y^j R^\circ|_{k,M}\lesssim_{k,j}\pr Z^{-2},\qquad
 |R^\circ-R_\infty|_{k,M}\lesssim_k \pr Z^{-2}\quad(M\ge L).
\end{equation}
The first bound in \eqref{grav_tail5} also holds for $M<L$. Hence the differentiated $R$ in a product with undifferentiated $B$ may be estimated with $\prb$. In \eqref{glue33} and \eqref{glue38} the products involving a differentiated $B$, $C$ or $h$ cost at most $M^{3\theta}Z^\iota\pr\pv/M$ after normalization. In more detail,
\begin{align}
 M^n|\Delta(Ra_n^\sharp)|_{1,M}/\pv
 &\lesssim e M^{3\theta}\pr\pv/M,\\
 M^n|\Delta(RC_n^\sharp)|_{0,M}/\prb
  + M^n|\Delta(h_y V_n)|_{0,M}/\prb
 &\lesssim e M^{3\theta}\pr^2\pv/(M\prb),\\
 M^n|\Delta B\,R^\circ_{n+1}|_{0,M}/\prb
 &\lesssim e K^{1-s+2\theta}/M .
\end{align}
For $a_j R_{n-j}$, $1\le j<n$, and $b_j V_{n+1-j}$, $2\le j<n$, the indices of both factors are at most $n-1$, so the additional derivative in the $H^1$ estimate for $F$ is allowed. In the last sum in $G_n$ only the $L^2$ estimate is needed. Together with $\pr^2\pv/\prb=Z^\iota\pr\pv$, \eqref{e.keys} gives the first bound in \eqref{grav_tail2}.

For the compactness assertion, fix a block and first restrict the integrals to a finite union of enlarged blocks. The lower order factors converge strongly after normalization by $e$. Terms containing $v_n/e$ converge in $L^2$ by the assumed $H^n_{\rm loc}$ convergence. The endpoint term containing $r_n/e$ occurs under the opposite-frequency projection; here $r_n/e\to0$ in $H^{-1}_{\rm loc}$ and we use \eqref{glue29} with $l=1$. The tails estimated by \eqref{e.far} tend uniformly to zero as the finite union is enlarged, since the exponents in \eqref{Eq.Mrv} and \eqref{Eq.Mvv} are strictly between $-1$ and $1$. Thus the normalized terms converge to zero in the indicated $L^2$ norms; interpolation, using the uniform $H^1$ bound for the normalized remainder of $F$, gives convergence in $H^{1/2}$.

We now estimate the residual of $(R^\circ,V^\circ)$. The gravity term by itself satisfies
\begin{equation}\label{grav_tail6}
\frac{\GG|R^\circ-R_\infty|_{j,M}}{\pv}
 \lesssim_j
 \begin{cases}
 L^{\alpha-s}M^{-\alpha},&M\le L,\\
 L^{-s}Z^{-3/2},&M\ge L .
 \end{cases}
\end{equation}
for $\iota=1$, by \eqref{grav_tail5} when $M\ge L$ and $|R^\circ-R_\infty|_{j,M}\lesssim_j L^p$ when $M\le L$. The first line is at most $L^{-s/2}M^{-s/2}$ since
\[
 L^{\alpha-s}M^{-\alpha}=L^{-s/2}M^{-s/2}(M/L)^{s/2-\alpha},
\]
and the second is at most $L^{-s/2}M^{-s/2}$ using $M\asymp LZ$ and $s/2<3/2$. Both bounds are at most $L^{-\theta}M^{-s/2}$. For $M\le L$ subtract the profile equations. On every block $J$ we have
\begin{align}
 J^{-p}|R^\circ-R_*|_{k,J}
      +J^{-\alpha}|V^\circ-V_*|_{k,J}
 &\lesssim_k \min(1,J/L)\lesssim L^{-\theta}J^\theta .\label{e.inside}
\end{align}
The same estimate holds after a logarithmic time derivative of the cutoff at fixed $y$. The operator $\partial_\sigma+dy\partial_y$ annihilates functions of $w/L$, since $\partial_\sigma L=dL$ and $w=iy$ on the boundary. The only cutoff factor not of this form apart from $(1+w)^p$ is $\exp(-pw/(L+w)^2)$, whose logarithmic transport derivative is $dpw/(L+w)^2$. Using \eqref{e.inside} in \eqref{e.far} and \eqref{glue28} costs $L^{-\theta}M^{-s+3\theta}$ in the nonlinear terms. For the linear terms use $(w\partial_w-p)R_*=O(M^{p-s})$, $(w\partial_w-\alpha)V_*=O(M^{\alpha-s})$ and the corresponding derivative bounds. For $M\ge L$, set $H=1+w$, $\T=\partial_\sigma+dy\partial_y$. We have
\begin{equation}\label{grav_tail7}
\frac{\T(H^p\exp(-p w/(L+w)^2))}{H^p\exp(-p w/(L+w)^2)}-dp
 =-\frac{dp}{1+w}+\frac{dp\,w}{(L+w)^2}
 =O_j(L^{-1}Z^{-2}),
\end{equation}
For the last bound in \eqref{grav_tail7}, write the difference as
\[
 -\frac{dp}{1+w}+\frac{dpw}{(L+w)^2}
 =\frac{dp((1-2L)w-L^2)}{(1+w)(L+w)^2}.
\]
On $M\ge L$ the right side is $O(LM^{-2})$, also after a fixed number of scaled derivatives. Moreover $R_*H^{-p}/c_R-1=O(M^{-s})$ with its scaled derivatives, and $(1+w/L)^{-6}=O(Z^{-6})$. The contribution of the bracket in \eqref{Eq.cutoff} to the transport derivative is therefore $O(Z^{-6}M^{-s})$. The same calculation for $V^\circ$ costs $O(Z^{-6}M^{\alpha-s})$ before division by $\pv$. For the nonlinear terms use \eqref{grav_tail4} and \eqref{e.keys}; since $\min(s,1/2)-4\theta>s/2$, on $M\geq L$ we have $M^{-\min(s,1/2)+3\theta}\le L^{-\theta}M^{-s/2}$. This proves \eqref{grav_tail2}.
\end{proof}

We also allow an added viscosity $\varepsilon(R_{yy},V_{yy})$, $0\le\varepsilon\le1$, and a small, uniformly Schwartz forcing with prescribed negative frequencies. Assume smallness of the initial perturbation in $\mathcal Y_{n+4}$ and of $e$ on the interval in question. For the pointwise estimates take the forcing coefficients small in the uniform norm.
\begin{lem}\label{e.point}
We have
\begin{align}
 &\Rea R\gtrsim\pr,\qquad b/y\gtrsim1,\qquad a\asymp\pa,\qquad \abe\asymp\pa Z^{2\iota},\label{e.sign}\\
 &\sum_{j\le6}Y^j\big(|\partial_y^jr|/\prb+|\partial_y^j v|/\pv\big)
 +\sum_{j\le4}Y^j\big(|\partial_y^j V|/\pu+|\partial_y^j a|/\pa\big)\lesssim 1 .\label{e.pointwise}
\end{align}
The first sum tends uniformly to zero as the smallness parameters and $1/L_0$ tend to zero. In this limit and as $Y\to\infty$,
\begin{equation}\label{grav_point3}
b_y,\ b/y\to d,\qquad
 \Dt h/h\to 2dp,\qquad
 \Dt\abe/\abe\to d(2\alpha-1).
\end{equation}
The ratios $\Dt h/h,\Dt\abe/\abe$ have bounded derivatives up to order two with weights $Y^j$.
\end{lem}
\begin{proof}
By \eqref{grav_tail4}, $B/y,B_y=O(Y^{-s+2\theta})$ outside a fixed interval. On bounded intervals use \eqref{Eq.positive}, \eqref{e.far} and convergence of the reference pair. Let $J=y\partial_y$. Commuting $J^j$ with $\T$ and using Lemma \ref{e.remainder} at the lower orders gives, for $j\le6$ in the exterior,
\begin{equation}\label{grav_point4}
\frac{|(\Dt-dp)J^jr|}{\prb}
   +\frac{|(\Dt-d\alpha)J^jv|}{\pv}
 \lesssim Y^{-s/2}.
\end{equation}
For viscosity use $j+3\le n$, and for $B\partial_y$ use \eqref{e.keys}. Also
\begin{equation}\label{grav_point5}
\Dt\log Z=O(Y^{-s/2}),\quad
 \Dt\log\prb=dp+O(Y^{-s/2}),\quad
 \Dt\log\pv=d\alpha+O(Y^{-s/2}).
\end{equation}
Indeed, $\Dt\log(Y/L)=b y/Y^2-d=B y/Y^2-d/Y^2$; the three estimates in \eqref{grav_point5} then follow by differentiating the explicit weights and using $B/y=O(Y^{-s+2\theta})$. On a characteristic $\dot y=b$ in $Y\ge M_0$, $Y$ grows at least exponentially, so $\int Y^{-s/2}\dd\sigma\lesssim M_0^{-s/2}$. Apply \eqref{grav_point4} to $J^jr/\prb$ and $J^jv/\pv$, using \eqref{grav_point5} to cancel the linear terms $dp$ and $d\alpha$. Integration from entrance at $Y=M_0$ (or from the initial time if the characteristic starts outside) bounds each quotient by its entrance value times $\exp(CM_0^{-s/2})$ plus $CM_0^{-s/2}\exp(CM_0^{-s/2})$. At the initial time use $\prb\gtrsim Y^{-1}$ and $\pv\gtrsim Y^{-1/2}$ with the initial norm. Take $M_0$ large first and then the perturbation small on $Y\le M_0$. This proves the assertion on the first sum. For $\iota=1$ it gives
\begin{equation}\label{grav_point6}
\sum_{j=0}^6 Y^j|\partial_y^j(R-R_\infty)|\lesssim L^p/Z\qquad (Y\ge L).
\end{equation}
The lower bound on $\Rea R^\circ$ follows from \eqref{Eq.positive} on compact sets and from the argument of $(1+w)(1+w/(2L))/(1+w/L)^2$ elsewhere. Indeed for $y>0$ both $\arg(1+iy)-\arg(1+iy/L)$ and $\arg(1+iy/L)-\arg(1+iy/(2L))$ belong to $[0,\pi/2]$, and the exponent $p$ is strictly less than one.

For the lower bound on $a$, take $x\in[K,2K]$ in \eqref{Eq.A} and minimize over the constant $V(y)$. For $K\to\infty$ every limit of $K^{-\alpha}V(Kx)$, $1\le x\le2$, has the form $c_V(\ii x)^\alpha(1+\ii\lambda x)^{-6}$, $0\le\lambda\le1$. In fact, for $v_\lambda(x)=c_V(ix)^\alpha(1+i\lambda x)^{-6}$, by \eqref{Eq.tails},
\begin{align}
 \frac{v_\lambda'(x)}{v_\lambda(x)}
 &=\frac{\alpha+i(\alpha-6)\lambda x}{x(1+i\lambda x)}\ne0,\notag\\
 \inf_{\substack{0\le\lambda\le1\\z\in\mathbb C}}\int_1^2|v_\lambda(x)-z|^2\dd x
 &=\frac12\min_{0\le\lambda\le1}\int_1^2\int_1^2|v_\lambda(x)-v_\lambda(x')|^2\dd x\dd x'>0 .
\end{align}
The variance is bounded below uniformly in $\lambda$. In the integral for $a(y)$, we have $|y-x|\lesssim Y$ on $K\le x\le2K$. The change of variables $x=Kx'$ thus gives $a(y)\gtrsim K^{2\alpha+1}/Y^2\asymp\pa$, including when $y$ lies in this integration interval. For bounded $K$ use nonconstancy on a fixed compact interval of the reference profile and its convergence under truncation.

Assume for the moment $|V|\le C_1\pu$. Since $\pu\asymp K^\alpha Z^{-2+\iota}$,
\begin{equation}\label{grav_point8}
\int_{|x|\le4M}|V(x)|^2\dd x\lesssim_{C_1} M\pv(M)^2,\qquad
 \int_{|x|\ge4M}\frac{|V(x)|^2}{x^2}\dd x
      \lesssim_{C_1}\pv(M)^2/M.
\end{equation}
For \eqref{grav_point8} split at $L$: the squared bound for $V$ is $O_{C_1}(Y^{2\alpha})$ before the cutoff and $O_{C_1}(L^{2\alpha}Z^{-4+2\iota})$ afterwards. In particular, the integral of $|V|^2$ on the whole exterior is $O_{C_1}(L^{1+2\alpha})$ for both values of $\iota$. To estimate derivatives of $a$ on a block $Y\asymp M$, split its defining integral at $|x-y|\asymp M$ using a smooth cutoff. In the near part use the difference quotient as the average of $V_y$ along the segment and differentiate in the shifted variable $x-y$. The already proved bounds for $V$ with weight $\pv$, including its derivatives to order five, give $C M^{-1}\pv(M)^2$ after multiplication by $M^j$ for $j\le4$. In the far part differentiate the kernel and use \eqref{grav_point8} and the bounds for the derivatives of $V(y)$. The derivatives of the dividing cutoff have the same scaling. Both contributions are bounded by $C_{C_1} M^{-1}\pv(M)^2\asymp C_{C_1}\pa(M)$. Thus $\sum_{j\le4}Y^j|\partial_y^ja|\lesssim_{C_1}\pa$. Consequently, for $j\le4$,
\begin{equation}\label{grav_point9}
\frac{|J^j(aR)|+G_L |J^j(R-R_\infty)|}{\pu}
 \lesssim_{C_1} K^{-s}.
\end{equation}
Indeed $\pa\pr/\pu\lesssim K^{-s} Z^{-\iota}$, and for gravity use \eqref{grav_point6} when $Y\ge L$. The viscous error after division by $\pu$ is $O(\varepsilon Y^{-2}Z^{3/2-\iota})$. Since $\Dt\log\pu=d\alpha+O(Y^{-s/2})$, integration from the entrance at $M_1$ gives
\begin{equation}
 \frac{|V|}{\pu}\le e^{C M_1^{-s/2}}
 \left(\left.\frac{|V|}{\pu}\right|_{\rm entrance}
 +C_{C_1}M_1^{-s}+CM_1^{-s/2}\right).
\end{equation}
Here $K$ grows at least exponentially after entrance, for $L_0\ge M_1$. Fix $C_1$ four times the entrance bound and take $M_1$ large. This improves the assumed bound. The commutators for $J^jV$ have coefficients $J^k(B/y)=O(Y^{-s/2})$, $k\ge1$, and the same integration gives \eqref{e.pointwise}.

Finally we differentiate the integral defining $a$ along the characteristics. In the integral use $x$ for the second spatial variable, and differentiate $V(y)-V(x)$ along the two velocities $b(y)$ and $b(x)$. Integration by parts in $x$ gives the contribution $b_y(x)$ from the measure; differentiating $(y-x)^{-2}$ gives the contribution $-2(b(y)-b(x))/(y-x)$. The boundary terms vanish by the decay estimates. We obtain
\begin{equation}\label{glue56}
\begin{split}
 \Dt a={}&\frac1\pi\Rea\int
       \frac{\overline{V(y)-V(x)}\big(\Dt V(y)-\Dt V(x)\big)}{(y-x)^2}\dd x\\
  &+\frac1{2\pi}\int
       \frac{|V(y)-V(x)|^2}{(y-x)^2}
       \left(b_y(x)-2\frac{b(y)-b(x)}{y-x}\right)\dd x .
 \end{split}
\end{equation}
Replacing $\Dt V$ by $d\alpha V$ and $b$ by $dy$ gives $d(2\alpha-1)a$. For $|x|\le M_2$ the error divided by $\pa$ is at most $C_{M_2}(1+\pv^2)/K^{1+2\alpha}=o(1)$. For larger $|x|$ use \eqref{grav_point8}, \eqref{grav_point9} and the bound on $B_y$. The relative error tends to zero upon letting $M_2\to\infty$. The same splitting with two scaled derivatives yields the asserted derivative bounds. Since $\Dt G_L=d(2\alpha-1)G_L$, this proves the last limit in \eqref{grav_point3}. The other limits follow from \eqref{Eq.RV} and \eqref{e.pointwise}.
\end{proof}

% ---------------------------------------------------------------------

We now prove the energy estimate for \eqref{grav_tail1}. The weight of the half derivative of $X$ must satisfy $g(a+G_L)=Ph$ in order that the two leading coupling terms cancel. In this proof $g$ denotes this weight, not gravitational acceleration. We choose a smooth bounded even function $\phi$ with derivative supported in a fixed annulus and put
\begin{equation}\label{grav_energy1}
P_0=Y^{-1-2\theta}\prb^{-2},\quad W_0=Y^{-1-2\theta}\pv^{-2},\quad
 P=Y^{2n}P_0\e^{-\phi},\quad g=Ph/\abe .
\end{equation}
By Lemma \ref{e.point},
\begin{equation}\label{grav_energy2}
g\asymp Y^{2n-2\theta}\pv^{-2},\qquad
 |\partial_y^j g|\lesssim Y^{-j}g\quad (1\le j\le4).
\end{equation}
Indeed, $h\asymp\pr^2$, $a+G_L\asymp\pa Z^{2\iota}$ and $\pr^2/\prb^2=Z^{2\iota}$. Thus $g\asymp Y^{2n-1-2\theta}/\pa\asymp Y^{2n-2\theta}\pv^{-2}$. In the last equivalence we used $Y\pa\asymp\pv^2$ by \eqref{e.weights}. The same cancellation of $Z^{2\iota}$ is needed in the exterior when gravity is present.

\begin{lem}\label{e.positive}
Let $X=\partial_y^n v$ with $v$ of negative frequencies. If $g$ satisfies \eqref{grav_energy2} up to order two and $Q_g(X)=\int g\Rea(\ii\bar X X_y)\dd y$, then
\begin{equation}\label{glue60}
Q_g(X)\ \ge\
 c\sum_M M^{-2\theta}\pv_M^{-2}|v|_{n+1/2,M}^2
  -C\sum_M M^{-2\theta}\pv_M^{-2}|v|_{0,M}^2 .
\end{equation}
Moreover $Q_g(X_y)\ge-C\|(r,v)\|_{n,L}^2$.
\end{lem}
\begin{proof}
Let $\sum_M\chi_M^2=1$ be a smooth dyadic partition subordinate to the blocks in \eqref{Eq.dyadic}. Write $X_M(x)=M^n(\chi_M X)(Mx)$ and $g(Mx)=M^{2n-2\theta}\pv_M^{-2}p_M(x)$. On the enlarged unit block, $p_M$ is bounded above and below by positive constants, and its first two derivatives are bounded uniformly in $M$ by \eqref{grav_energy2}. Cross terms containing $\chi_M'$ or $(\sqrt{p_M})'$ have zero real part since $\Rea(\ii\bar X X)=0$. Therefore

\begin{equation}\label{glue61}
Q_g(X)=\sum_M M^{-2\theta}\pv_M^{-2}
   \int\Rea\big(\ii\overline{\sqrt{p_M}X_M}
                 \partial_x(\sqrt{p_M}X_M)\big)\dd x .
\end{equation}
By Plancherel's theorem the integral is
\begin{equation}
 \|\sqrt{p_M}X_M\|_{\dot H^{1/2}}^2
 -2\|\Pi_+(\sqrt{p_M}X_M)\|_{\dot H^{1/2}}^2 .
\end{equation}
In fact the multiplier of $\ii\partial_x$ is $-\xi$, so that the negative frequencies contribute positively. Multiplication by $\sqrt{p_M}$ need not preserve the negative frequencies. Extend this multiplier from the support of $X_M$ using a smooth cutoff in the enlarged block; its $H^1$ norm is uniformly bounded. Apply \eqref{glue29} with $k=1/2,l=0$ to $\Pi_-X_M$, and the $H^{1/2}$ multiplication bound to $\Pi_+X_M$. The second squared norm is therefore bounded by $C\|X_M\|_2^2+C\|\Pi_+X_M\|_{H^{1/2}}^2$. We claim
\begin{equation}\label{glue62}
\|\Pi_+ X_M\|_{H^k}
 \lesssim_{k,n}\sum_{J\le M}\frac JM |v|_{0,J}
                  +\sum_{J>M}\frac MJ |v|_{0,J}.
\end{equation}
By the product rule, $\chi_M\partial_y^n v$ is a linear combination of $\partial_y^j((\partial_y^{n-j}\chi_M)v)$, $0\le j\le n$. In unit coordinates the coefficients multiplying the input $v(M\cdot)$ are smooth compactly supported functions with uniformly bounded derivatives. Since $v$ has negative frequencies, the proof of \eqref{glue27} applies with the localized $L^2$ input bound: the local part is estimated by the Hilbert--Schmidt bound, and the far part by the differentiated projection kernel. For $J$ far from $M$, the scaled kernel is bounded by $C MJ/(M+J)^2$, which is at most $C\min(J/M,M/J)$. The outside derivatives $\partial_y^j$ cost $M^{-j}$ in the rescaling, already accounted for by $M^n$ in $X_M$. This proves \eqref{glue62}. The two powers for $M^\theta\pv_M$ are $\alpha+\theta$ and $-1/2+\theta$, both strictly between $-1$ and $1$. Consequently, multiplying \eqref{glue62} by $M^{-\theta}/\pv_M$ and taking the square sum gives a bound by the weighted square sum of $|v|_{0,J}$.

On each scaled block multiplication by $\sqrt{p_M}$ has a bounded inverse on its support. Its $\dot H^{1/2}$ norm therefore controls that of $X_M$, up to $C\|X_M\|_2^2$. The localization of $\partial_y^n v$ can be replaced by the derivatives of the localized $v$: the terms with derivatives on the cutoff have order at most $n-1$. Finite overlap of the enlarged blocks and the following interpolation inequality bound all the resulting lower order terms:
\begin{equation}
 |v|_{n,M}^2\le\epsilon |v|_{n+1/2,M}^2+C_{\epsilon,n}|v|_{0,M}^2 .
\end{equation}
Choose $\epsilon$ sufficiently small to absorb the term of order $n+1/2$. This proves \eqref{glue60}. For $X_y$ repeat the argument at order $n+1$ with the extra factor $M^{-2}$ in the sum, since the weight $g$ has not been increased by $M^2$. Interpolation of $H^{n+1}$ between $H^n$ and $H^{n+3/2}$ absorbs the higher norm and leaves a negative term bounded by $C\sum_M M^{-2-2\theta}\pv_M^{-2}|v|_{n,M}^2\le Ce^2$. This proves the last assertion. The reverse upper bound for $Q_g(X)$ follows on each scaled block by $H^{1/2},H^{-1/2}$ duality and finite overlap.
\end{proof}

With $D_0$ sufficiently large and $\mathcal Q_g=Q_g$ define
\begin{equation}\label{grav_energy3}
\mathcal E=\int P|U|^2\dd y+\mathcal Q_g(X)
       +D_0\int (P_0|r|^2+W_0|v|^2)\dd y
 \asymp \|(r,v)\|_{n,L}^2 .
\end{equation}
The bilinear form associated with $\mathcal E$ is its real polarization with the weights held fixed. 
\begin{lem}\label{Lem.weightenergy}
For $n$ sufficiently large there exist $\phi$ and $D_0$ such that, for $L_0$ large and $e$ sufficiently small, the energy \eqref{grav_energy3} satisfies \eqref{grav_energy7} with $\omega=d\theta/16$ and a remainder satisfying \eqref{e.compact}.
\end{lem}
\begin{proof}
For the coefficients in Lemma \ref{Lem.top} we choose $n$ and $\phi$ such that
\begin{equation}\label{glue67}
\begin{split}
 \lambda_R&=2\Rea B_n^{\rm top}-b_y-\Dt\log P\ge d\theta,\\
 \lambda_V&=2A_n-\Dt\log g\ge d\theta .
 \end{split}
\end{equation}
With $\phi=0$ the two limiting values at zero are $(2n-1)b_*'(0)+O(1)$ and $2nb_*'(0)+O(1)$, where the constants are independent of $n$. At infinity use \eqref{grav_point3} and \eqref{grav_point5}. The limits of $\Dt\log P,\Dt\log g$ are respectively
\begin{equation}
 d(2n-1-2\theta-2p),\qquad d(2n-2\theta-2\alpha).
\end{equation}
Combining with $B_n^{\rm top}\to(n-p)d$ in real part and $A_n\to(n-\alpha)d$, both differences in \eqref{glue67} tend to $2d\theta$. First choose $n$ so that both lower bounds hold near zero for the stationary profile. On the remaining compact annulus add $b\phi'$ to both differences by choosing $\phi'$ odd, nonnegative for positive $y$ and sufficiently large on that annulus. This is possible since $b_*(y)/y>0$ by \eqref{Eq.positive}. After $n$ and $\phi$ have been fixed the strict bounds persist for sufficiently small perturbations, by Lemma \ref{e.point} and convergence on compact sets. At order zero use $\T=\partial_\sigma+dy\partial_y$ and the two differences
\begin{equation}
 -2dp-d-\T\log P_0,\qquad -2d\alpha-d-\T\log W_0 .
\end{equation}
Both tend to $2d\theta$ at infinity. We first give the order zero estimate, applying the equations
\[
 (\T-dp)r=\Delta\NN_R-\ell_R^\circ,\qquad
 (\T-d\alpha)v=\Delta\NN_V-\ell_V^\circ
\]
before adding viscosity and forcing. Multiplication by $2P_0\bar r$ and $2W_0\bar v$ respectively, followed by taking real parts and integration by parts in $y$, gives the two preceding differences as the coefficients of the dissipative terms. They are bounded below by $d\theta$ outside a fixed interval. The contribution on the interval is estimated in local $L^2$. By Lemma \ref{e.remainder}, the normalized nonlinear terms on the exterior blocks are bounded by $CeM^{-\min(s,1/2)+3\theta}$; the truncation errors there are bounded by $CL^{-\theta}M^{-s/2}$. Taking the square sum with the factor $M^{-\theta}$ in the norm yields
\[
 \frac{\dd E_0}{\dd\sigma}+d\theta E_0\leq\mathfrak R_0+CeL^{-\theta},
 \qquad E_0=\int(P_0|r|^2+W_0|v|^2)\dd y .
\]
Here $|\mathfrak R_0|\lesssim e^2$, and $\mathfrak R_0/e^2\to0$ under the local convergence in \eqref{e.compact}: the compact part converges by the local convergence and the exterior tail tends uniformly to zero by the strictly positive power of $M$ in the decay estimates. With viscosity, integration by parts gives nonpositive derivative terms plus terms bounded by $C\varepsilon(e^2+e)$, using the weight derivatives and \eqref{grav_tail5} for the reference fields. An additional source contributes twice the order zero energy pairing.

For the leading terms of the energy, an integration by parts in \eqref{grav_tail1} gives
\begin{equation}\label{glue69}
\begin{split}
 \frac{\dd}{\dd \sigma}\left(\int P|U|^2\dd y+Q_g(X)\right)
={}&-\int \lambda_R P |U|^2\dd y-Q_{\lambda_V g}(X)\\
 &+2\Rea\int\big(P\bar U G+\ii g\bar F X_y\big)\dd y\\
 &-\Rea\int\ii g_y\bar X(\abe U+F)\dd y .
 \end{split}
\end{equation}
The terms containing $U X_y$ cancel since
\begin{equation}
 2\Rea\int\big(-\ii Ph\bar U X_y+\ii g\abe\bar U X_y\big)\dd y=0.
\end{equation}
In the term $Q_g$, the contribution of $b_y$ from integration by parts cancels the commutator $[\Dt,\partial_y]=-b_y\partial_y$. This is why $\lambda_V$ has no separate $b_y$ term. For viscosity, the $U$ equation gives $-2\varepsilon\int P|U_y|^2\dd y+\varepsilon\int P_{yy}|U|^2\dd y$. The second term is bounded by $C\varepsilon e^2$. The differentiated reference fields give $C\varepsilon e$ by \eqref{grav_tail5} and the decay of $V^\circ$. For the half derivative term, two integrations by parts give
\begin{equation}\label{glue71}
\int g\Rea\{\ii(\bar X_{yy}X_y+\bar X X_{yyy})\}\dd y
     =Q_{g_{yy}}(X)-2Q_g(X_y).
\end{equation}
By \eqref{grav_energy2}, $g_{yy}$ costs $M^{-2}$ relative to $g$ on a block of size $M$ and has the corresponding derivative bounds. The upper bound for $Q_g$ proved above gives $|Q_{g_{yy}}(X)|\lesssim e^2$ (positivity of $g_{yy}$ is not required for this upper bound), and the last assertion of Lemma \ref{e.positive} gives $-2Q_g(X_y)\lesssim e^2$. The viscosity therefore contributes at most $C\varepsilon(e^2+e)$ to the energy estimate.

Let $\omega=d\theta/16$. The weight $(\lambda_V-4\omega)g$ has the same bounds as $g$ in \eqref{grav_energy2} through order two, by \eqref{glue67} and Lemma \ref{e.point}. Apply \eqref{glue60} with weight $(\lambda_V-4\omega)g$ and use \eqref{glue67}. We obtain, with $E_0=\int(P_0|r|^2+W_0|v|^2)\dd y$,
\begin{equation}\label{glue72}
\int\lambda_R P|U|^2+Q_{\lambda_V g}(X)
 \ \ge\ 4\omega\left(\int P|U|^2+Q_g(X)\right)-C_0 E_0(u).
\end{equation}
We take $D_0$ large enough that $D_0d\theta/2>C_0$. Adding $D_0$ times the order zero estimate to \eqref{glue69} and using \eqref{glue72} absorbs $C_0 E_0$ and leaves at least $4\omega D_0 E_0$ on the left. We include $D_0\mathfrak R_0$ in the remainder and absorb the viscous $\varepsilon e^2$ term into $C\varepsilon e$ since $e\le1$. Writing $u=(r,v)$, for an additional source $\Ff$ we obtain
\begin{equation}\label{grav_energy7}
\frac{\dd\mathcal E}{\dd\ssigma}+4\omega\mathcal E\le
 \mathfrak R+C e(L^{-\theta}+\varepsilon)
     +2\mathcal E(u,\Ff).
\end{equation}
The remainder $\mathfrak R$ satisfies the following bounds along sequences with $L\to\infty$ for which the smallness parameters tend to zero:
\begin{equation}\label{e.compact}
 |\mathfrak R|\lesssim e^2,\qquad
 \frac{\mathfrak R}{e^2}\to0\quad\text{if}\quad
 \frac{(r,v)}{e}\to0 \ \text{in }H^{n-1}_{\rm loc}\times H^n_{\rm loc}.
\end{equation}
For the term containing $F$ in \eqref{glue69}, pair $X_y$ with $F$ on the rescaled block in $H^{-1/2}$ and $H^{1/2}$. The two normalized quantities for $F,G$ are
\begin{equation}
 M^{n-\theta}|F|_{1/2,M}/\pv_M,\qquad M^{n-\theta}|G|_{0,M}/\prb(M).
\end{equation}
After subtracting the truncation errors, their $\ell^2$ norm over $M>M_0$ is bounded by $CeM_0^{-\min(s,1/2)+2\theta}$ by \eqref{grav_tail2}. The mixed term with $g_y\abe$ costs at most $C\pr^2\pv/(M\prb)\lesssim M^{-\min(s,1/2)}$ on each block. On bounded blocks this term tends to zero after division by $e^2$ since $X/e\to0$ strongly in $L^2_{\rm loc}$. All other terms tend to zero by the last assertion of Lemma \ref{e.remainder} or by local convergence at lower orders. This proves \eqref{e.compact}.
\end{proof}

Let $\mathcal E_*$ denote the quadratic form \eqref{grav_energy3} with $L=\infty$, $R=R_*$ and $a=\mathcal A(V_*,V_*)$, so in particular $G_L=0$. The estimates above give $\mathcal E_*\asymp\|u\|_{\mathcal X}^2$. We also write $\mathcal E_*(u,v)$ for its real polarization. We use an orthonormal basis for this inner product to control the compact remainder in \eqref{grav_energy7}. The basis can be chosen so that each function used in the feedback has rapid decay and no positive frequencies.
\begin{lem}\label{Lem.dense}
The Schwartz pairs with Fourier support compactly contained in $(-\infty,0)$ are dense in $\mathcal X$. The same conclusion holds in the symmetric space.
\end{lem}
\begin{proof}
Let $u\in\mathcal X$. For $m$ sufficiently large and $\epsilon,b>0$ put
\begin{equation}\label{Eq.dense}
 u_\epsilon(y)=(1+i\epsilon y)^{-m}u(y),\qquad u_{\epsilon,b}(y)=e^{-iby}u_\epsilon(y).
\end{equation}
The Fourier transform of $(1+i\epsilon y)^{-m}$ is supported in $(-\infty,0]$, as follows from the integral representation
\[
 (1+i\epsilon y)^{-m}=\frac{1}{(m-1)!}\int_0^\infty t^{m-1}e^{-t}e^{-i\epsilon ty}\dd t
\]
for positive integers $m$. Multiplication by the factor thus preserves nonpositive Fourier support. On each block the factor and all its scaled derivatives are uniformly bounded in $\epsilon$, and it tends to one locally with all derivatives. By the product estimate in the local Sobolev norms (also at order $n+1/2$) and dominated convergence in the square sum \eqref{Eq.dyadic},
\begin{equation}
 \lim_{\epsilon\downarrow0}\|u_\epsilon-u\|_{\mathcal X}=0,\qquad
 \supp\widehat u_{\epsilon,b}\subset(-\infty,-b].
\end{equation}
For fixed $\epsilon>0$, the factor in \eqref{Eq.dense} costs $O_{\epsilon,m}(M^{-m})$ on exterior blocks with its scaled derivatives. Taking $m$ large before taking the limits, we may require $y^k u_\epsilon$ to lie in the inhomogeneous spaces $H^n\times H^{n+1/2}$ for any prescribed finite set of nonnegative integers $k$. At the half derivative we use the difference quotient characterization of $H^{1/2}$ and the product bound with the smooth weight. Choose enough such moments to dominate the weighted norm \eqref{Eq.dyadic}. For fixed $\epsilon$, multiplication by $e^{-iby}$ tends strongly to the identity in these moment norms as $b\downarrow0$, and hence also in $\mathcal X$. For fixed $\epsilon,b>0$ we approximate the Fourier transform of $u_{\epsilon,b}$ by first cutting it off at large frequencies and then mollifying it at scale less than $b/2$. The approximation converges in the finitely many Fourier-side norms corresponding to the Sobolev orders and polynomial moments above. Each approximant is smooth with compact support in $(-\infty,0)$, so its inverse Fourier transform is Schwartz.

In the symmetric space take the real linear projection $u(y)\mapsto (u(y)+\overline{u(-y)})/2$. This preserves the Fourier support and is bounded in $\mathcal X$. The density assertion follows.
\end{proof}
Since $\mathcal X$ is a separable Hilbert space, by Lemma \ref{Lem.dense} and Gram--Schmidt orthogonalization we obtain an $\mathcal E_*$-orthonormal sequence $\{F_j\}_{j\geq1}$ of these pairs with dense span.

Set $\mathbf B_j u=\mathcal E_*(u,F_j)$, $u=(r,v)$. On fixed blocks the weights of $\mathcal E$ converge, with their derivatives, to the weights of $\mathcal E_*$ as $L_0\to\infty$ and the smallness parameters tend to zero. Outside a fixed finite union of blocks, both pairings with $F_j$ are bounded by $e$ times a quantity tending to zero as that union is enlarged. Indeed the weights grow at most polynomially, uniformly in $L$, whereas all the derivatives of $F_j$ decay faster than any power of $M$. For the half derivative term one may integrate the derivative of the first factor onto the weight and $F_j$, or use the local duality bound in Lemma \ref{e.positive}. Thus for each fixed $j$,
\begin{equation}\label{e.obs}
 |\mathcal E(u,F_j)-\mathbf B_j u|=o(1)e.
\end{equation}
\begin{lem}\label{Lem.absorb}
Let $\mathfrak R$ be as in Lemma \ref{Lem.weightenergy}. There exist $J,C_0$ independent of $L_0$ such that
\begin{equation}\label{e.absorb}
 \mathfrak R\le\omega\mathcal E+C_0|\mathbf B u|^2,\qquad
 \mathbf B u=(\mathbf B_1 u,\ldots,\mathbf B_J u).
\end{equation}
\end{lem}
\begin{proof}
Suppose that no estimate of the form \eqref{e.absorb} holds for sufficiently large $L_0$ and sufficiently small perturbations. For every $k$ we can then take $L_0\geq k$, smallness parameters at most $1/k$, and $u_k$ with $e_k=\|u_k\|_{n,L}>0$ such that
\[
 \frac{\mathfrak R_k}{e_k^2}>\omega\frac{\mathcal E(u_k)}{e_k^2}
          +k\sum_{j=1}^k|\mathbf B_j(u_k/e_k)|^2 .
\]
By \eqref{grav_energy3} and \eqref{e.compact}, the left hand side is uniformly bounded and $\mathcal E(u_k)/e_k^2\gtrsim1$. In particular, $\mathbf B_j(u_k/e_k)\to0$ for every fixed $j$.

The normalized sequence is bounded in $H^n\times H^{n+1/2}$ on compact intervals. Pass to a subsequence converging weakly in these local spaces and strongly in $H^{n-1}_{\rm loc}\times H^n_{\rm loc}$. The weights converge on each finite union of blocks, and weak lower semicontinuity on this union followed by enlargement gives a limit in $\mathcal X$ with norm at most one. To verify its Fourier support, the block bounds also give a uniform polynomial growth bound on $u_k/e_k$; thus the distributional convergence holds against Schwartz test functions, and the closed frequency constraint is preserved. The local weak convergence and the uniform tail estimate used in \eqref{e.obs} give $\mathbf B_j(u_k/e_k)\to\mathbf B_j(u)$, where $u$ is the limit. All its observations are zero, so $u=0$ by completeness of the sequence $F_j$. Now \eqref{e.compact} gives $\mathfrak R_k/e_k^2\to0$, contradicting the lower bound $\omega\mathcal E(u_k)/e_k^2\gtrsim\omega$. This proves \eqref{e.absorb} with finitely many observations and constants independent of $L_0$.
\end{proof}

For the $J$ given by Lemma \ref{Lem.absorb}, we introduce a negative feedback on these $J$ components. We also introduce a free function $f$ taking values in $\R^J$, which will subsequently be chosen so that $f=\mathbf B u$ and the entire added term vanishes. Take
\begin{equation}\label{grav_energy9}
\mathbf H a_0=C_H\sum_{j\le J}(a_0)_jF_j,\qquad
 \Ff=\mathbf H(f-\mathbf B u)
\end{equation}
\begin{lem}\label{Lem.damp}
Let $C_H>C_0+1$. Under the hypotheses of Lemma \ref{Lem.weightenergy}, for $\Ff$ as in \eqref{grav_energy9} we have
\begin{align}
 \partial_\sigma\mathcal E+2\omega\mathcal E
 &\le C\mathcal E^{1/2}\big(|f|+L^{-\theta}+\varepsilon\big),\label{e.damp}\\
 e(\sigma)&\le C e^{-\omega(\sigma-\sigma_i)}e(\sigma_i)
 + C\int_{\sigma_i}^\sigma e^{-\omega(\sigma-t)}
       (|f(t)|+L(t)^{-\theta}+\varepsilon)\dd t .\label{e.int}
\end{align}
\end{lem}
\begin{proof}
By Lemma \ref{Lem.absorb}, \eqref{e.obs} and \eqref{grav_energy9},
\begin{align}
 \mathfrak R+2\mathcal E(u,\Ff)
 &\leq\omega\mathcal E+C_0|\mathbf Bu|^2+2C_H\langle\mathbf Bu,f-\mathbf Bu\rangle
 +o(1)e(e+|f|)\notag\\
 &\leq\omega\mathcal E-(2C_H-C_0)|\mathbf Bu|^2+Ce|f|+o(1)e^2.\label{Eq.absorbed}
\end{align}
In \eqref{Eq.absorbed} we used $|\mathbf Bu|\lesssim e$, by the uniform bounds on the finitely many functionals in \eqref{e.obs}. Since $2C_H-C_0>0$, the term with $|\mathbf B u|^2$ has a favorable sign. Taking the smallness parameters sufficiently small, the term $o(1)e^2$ is absorbed by $\omega\mathcal E$. Together with \eqref{grav_energy7}, this gives \eqref{e.damp}. Dividing by $2\sqrt{\mathcal E}$ where the energy is positive, we get
\begin{equation}\label{Eq.sqrte}
 \partial_\sigma\big(e^{\omega\sigma}\sqrt{\mathcal E}\big)
 \le C e^{\omega\sigma}(|f|+L^{-\theta}+\varepsilon).
\end{equation}
Integrating \eqref{Eq.sqrte} from $\sigma_i$ to $\sigma$ gives \eqref{e.int}.

At a zero of the energy one can first use $(\mathcal E+\epsilon^2)^{1/2}$ and then take $\epsilon\downarrow0$.
\end{proof}

\endgroup

% ---------------------------------------------------------------------
\subsection{Proofs of Lemmas \ref{Lem.feedback} and \ref{Lem.range}}\label{S.man}

\begingroup
\let\Rea\relax \newcommand{\Rea}{\operatorname{Re}}
\let\ii\relax \newcommand{\ii}{\mathrm i}
\let\dd\relax \newcommand{\dd}{\,\mathrm d}
\let\pv\relax \newcommand{\pv}{\mathfrak v}
\let\pu\relax \newcommand{\pu}{\mathfrak u}
\let\prb\relax \newcommand{\prb}{\mathfrak r_{\!b}}
\let\NN\relax \newcommand{\NN}{\mathcal N}
\let\WW\relax \newcommand{\WW}{\mathcal W}
\let\ssigma\relax \newcommand{\ssigma}{\varsigma}
\let\T\relax \newcommand{\T}{\mathcal T}
\let\Ff\relax \newcommand{\Ff}{\mathcal F}
\let\eL\relax \newcommand{\eL}{\mathcal E}
\def\ssigma{\sigma}\def\cdotb{\bullet}

We first construct solutions of the equations with feedback. We add $\varepsilon\partial_y^2$ to both equations and use Lemma \ref{Lem.damp} to obtain estimates independent of $\varepsilon$. At fixed $L_0$ let $W=(R-R_\infty,V)$ and take $\ell=5/4$, $m=n+8$. Put
\begin{equation}\label{grav_visc1}
\|W\|_{\WW_m}^2=\sum_M M^{2\ell}|W|_{m,M}^2,\qquad
 \|W\|_{\WW_m^-}^2=\sum_M M^{2\ell+2}|W|_{m-1,M}^2 .
\end{equation}
\begin{lem}\label{Lem.visc}
For fixed $\varepsilon>0$, $W(0)\in\WW_m$ and continuous $f$, the regularized equations with \eqref{grav_energy9} admit a unique local solution in $C([0,T],\WW_m)$. The solution continues as long as the lower order bounds in Lemma \ref{e.point} hold with the required smallness.
\end{lem}
\begin{proof}
The nonlinear right hand side, with $dy\partial_y$ included on the left, is locally Lipschitz from $\WW_m$ to $\WW_m+\WW_m^-$. To see this, replace $R$ by $R-R_\infty$ inside each difference quotient. For $f,h_1$ components of $W$, split $\mathcal A$ using an enlarged cutoff on the product in \eqref{e.project}. Then
\begin{align}
 |\mathcal A_{\rm near}(f,h_1)|_{m-1,M}
 &\lesssim_m M^{-1}(|f|_{m,M}|h_1|_{2,M}+|h_1|_{m,M}|f|_{2,M}),\notag\\
 |\mathcal A_{\rm far}(f,h_1)|_{m,M}
 &\lesssim_m M^{-2}\|f h_1\|_1 .\label{e.vis}
\end{align}
The near part belongs to $\WW_m^-$ and the far part to $\WW_m$, since $\ell<2$. In the transport term use $B(0)=0$ and $B_y=C+2\Rea(\bar R DV)$. On finite time intervals $B$ is bounded in $H^m$ on rescaled blocks and $B\partial_yW$ belongs to $\WW_m^-$. The gravity term belongs to $\WW_m$. The sum has negative frequencies by \eqref{e.hol}.

For $\T w=\varepsilon w_{yy}$ substitute $y=e^{d\sigma}\xi$. The propagator in $\xi$ is the heat kernel at time $\varepsilon(1-e^{-2d\sigma})/(2d)$. On an interval starting at $\sigma_i$, the corresponding heat time in the coordinate $\xi=e^{-d\sigma}y$ is $\varepsilon(e^{-2d\sigma_i}-e^{-2d\sigma})/(2d)$. Its size is comparable to $\varepsilon(\sigma-\sigma_i)$ on each finite interval $0\le\sigma_i\le\sigma\le T$, with constants depending on $T$. In view of
\begin{equation}
 \|W\|_{\WW_m}^2\asymp\sum_{j\le m}\|Y^{\ell-1/2+j}\partial_y^j W\|_2^2 ,
\end{equation}
the weights of the norm $\WW_m^-$ are $Y^{\ell+1/2+j}$ for $j\le m-1$. For $j=m-1$ this is the weight of the $m$-th derivative in $\WW_m$. Thus one derivative on the Gaussian, the bounds for its polynomial moments, and Young's inequality give a bound $C_{\varepsilon,T}(1+(\sigma-\sigma_i)^{-1/2})$ for the propagator from $\WW_m^-$ to $\WW_m$. The propagator on $\WW_m$ itself is bounded without the singular factor. The nonlinear term is locally Lipschitz into the sum of the two spaces. In the Duhamel formula the norm of the time integral on an interval of length $h$ is therefore bounded by $C_{\varepsilon,T}(h+\sqrt h)$ times the supremum norm of the source on that interval. Taking $h$ sufficiently small gives a contraction on a ball in $C([\sigma_i,\sigma_i+h],\WW_m)$. At fixed $\varepsilon$ the following bound permits continuation,
\begin{equation}\label{grav_visc4}
\|\NN+\Ff\|_{\WW_m+\WW_m^-}\le C_{m,T}(1+\|W\|_{\WW_m}) .
\end{equation}
Indeed in the near term of \eqref{e.vis} only one factor can have more than $m/2$ derivatives. The low norms satisfy $\sum_{j\le3}Y^j|\partial_y^j W|\lesssim_T Y^{-1}$ by Lemma \ref{e.point} and \eqref{grav_tail5}. In the far term both factors are in $L^2$. Also $|B|_{m,M}\lesssim_T 1+|W|_{m,M}$ by integration of $B_y$, which is $O_T(Y^{-2})$ on the tail. This gives \eqref{grav_visc4}. On a finite interval on which the lower order bounds hold, insert \eqref{grav_visc4} into the Duhamel formula and subdivide the interval so that $C_{m,\varepsilon,T}(h+\sqrt h)<1/2$. The supremum of the $\WW_m$ norm on each subinterval is then bounded by a constant times one plus the norm at its left endpoint. There are finitely many subintervals, so the local solution cannot cease to exist there by divergence of its $\WW_m$ norm. For $\iota=0$ the weighted supremum $|V|/\pu$ used in the continuity argument can first be controlled with the initial $Y^{-2}$ bound. Indeed $a=O_T(Y^{-2})$ by the two parts of \eqref{e.vis} and $V_{yy}=O_T(Y^{-2-\ell})$. Integrating the $V$ equation on exterior characteristics gives continuity in the $Y^2$ weighted supremum after transport. For $\iota=1$ the initial space already gives $|V|/\pu=O_T(Y^{1-\ell})$.
\end{proof}

\begin{lem}\label{Lem.diff}
Assume the smallness condition in Lemma \ref{Lem.feedback}. The equation with the additional term $\mathbf H(f-\mathbf B u)$ has a unique small solution $u$ for all $\sigma\ge0$. At the same $L_0$, we have
\begin{align}
 \mathfrak d_{n+4}(u)&\lesssim\|v_i\|_{\mathcal Y}+\|f\|_\delta+L_0^{-\theta},\notag\\
 \mathfrak d_{n+2}(u^{(1)}-u^{(2)})&\lesssim
 \|v_i^{(1)}-v_i^{(2)}\|_{\mathcal Y}+\|f^{(1)}-f^{(2)}\|_\delta .\label{e.difference}
\end{align}
\end{lem}
\begin{proof}
We first establish estimates for the solutions of Lemma \ref{Lem.visc}, uniformly for sufficiently small $\varepsilon>0$. For a single solution $z=u$ use orders $n\le j\le n+4$. For the difference $z=u^{(1)}-u^{(2)}$ of two solutions with the same $L_0$, take the principal coefficients of the first solution and use $n\le j\le n+2$. Write $e_j=\|z\|_{j,L}$. The equations for the highest derivatives of the difference are obtained from \eqref{grav_tail1} and \eqref{glue38} by using the second solution in place of the reference fields and omitting the truncation residual. When the two viscosities are equal, their difference contributes the same viscosity on $z$, with no viscosity residual from the reference fields. The extra terms with undifferentiated $\Delta b$ satisfy
\begin{align}
 M^j\left(\frac{|\Delta b\,\partial_y^{j+1}R^{(2)}|_{0,M}}{\prb}
 +\frac{|\Delta b\,\partial_y^{j+1}V^{(2)}|_{1,M}}{\pv}\right)
 &\lesssim e_j M^{-1+\theta}K^{1-s+2\theta}
 \lesssim e_jM^{-s+3\theta}.
\end{align}
Here we used $j+2\le n+4$ in estimating the differentiated second solution and the bound on $\Delta B=\Delta b$ from the proof of \eqref{grav_tail4}. The other coefficient differences are estimated by the same multilinear bounds as in Lemma \ref{e.remainder}, with one factor equal to the difference of the solutions. On fixed blocks the highest derivatives of that factor are either controlled by local convergence or occur under the opposite-frequency projection, and the tails are bounded by $M^{-\min(s,1/2)+3\theta}$. Thus \eqref{e.compact} holds for the difference and, by the same estimates with one factor replaced by the variation, for the linearization. For $j>n$, a sequence with $e_{j-1}/e_j\to0$ converges to zero after normalization in $H^{j-1}_{\rm loc}\times H^{j-1/2}_{\rm loc}$. Interpolation with the uniform bound in $H^j_{\rm loc}\times H^{j+1/2}_{\rm loc}$ improves the convergence of the velocity component to $H^j_{\rm loc}$, as required in \eqref{e.compact}. The contradiction argument of \eqref{e.absorb} at order $n$ and the corresponding argument at order $j>n$ therefore give, with the same finite set of observations at order $n$ for the three problems,
\begin{equation}
 \mathfrak R_n\le\omega\mathcal E_n+C_0|\mathbf B z|^2,\qquad
 \mathfrak R_j\le\omega\mathcal E_j+C_j e_{j-1}^2\quad(j>n).
\end{equation}
Here $\mathcal E_j$ is the energy at order $j$. In the second inequality, failure for every $C_j$ would give a sequence with $e_{j-1}/e_j\to0$ but $\mathfrak R_j/e_j^2$ bounded away from zero, which contradicts the preceding compactness. We take the order-$n$ observations to be a common finite set by applying the contradiction argument to the union of the three classes of normalized perturbations. With source $\mathbf H(\widetilde f-\mathbf B z)+F_0$ the proof of Lemma \ref{Lem.damp} yields
\begin{equation}\label{data_diff7}
\frac{\dd}{\dd\ssigma}\eL_j+2\omega\eL_j
 \le C_j\big(\mathbf1_{j>n} e_{j-1}^2+
              |\widetilde f|^2+\|F_0\|_{j,L}^2+r_j^2\big).
\end{equation}
In this formula $r_j=L^{-\theta}+\varepsilon$ for one solution and $r_j=0$ for a difference or a variation. Indeed, in the latter two equations with a common viscosity the viscous contribution is bounded above by $C_j\varepsilon e_j^2$ as in Lemma \ref{Lem.weightenergy}, without the term from the reference fields. It is absorbed into the left hand side for small $\varepsilon$. The symbol $F_0$ denotes an additional inhomogeneity, either in the linearized equation or in a difference equation with otherwise identical principal part. The term arising from $F_0$ is bounded by $C_j e_j\|F_0\|_{j,L}$ by the energy pairing; apply Young's inequality. At orders $j>n$, both feedback terms involving $\mathbf B z$ are estimated using $|\mathbf B z|\le Ce_n\le Ce_{j-1}$.

Multiplying \eqref{data_diff7} by $e^{2\delta\sigma}$, $0<\delta<\omega<d\theta$, and integrating gives
\begin{align}
 e^{2\delta\sigma}\mathcal E_j(\sigma)&+
 2(\omega-\delta)\int_0^\sigma e^{2\delta t}\mathcal E_j(t)\dd t \notag\\
 &\le\mathcal E_j(0)+C_j\int_0^\sigma e^{2\delta t}
 (\mathbf1_{j>n}e_{j-1}^2+|\widetilde f|^2+\|F_0\|_{j,L}^2+r_j^2)\dd t.\label{e.weighted}
\end{align}
First take $\delta=0$. Integrating \eqref{data_diff7} with the factor $e^{2\omega\sigma}$ gives a bound at order $n$ by the initial norm and the squares of $\sup |f|$, $L_0^{-\theta}$ and $\varepsilon$. Inducting on $j$ gives the bound through order $n+4$. By taking the data, $L_0^{-1}$ and $\varepsilon$ small enough, the bounds improve the smallness assumptions in Lemma \ref{Lem.visc} and Lemma \ref{e.point}; hence the regularized solutions continue for all $\sigma\geq0$. The bounds in Lemma \ref{e.point} follow in the same argument by the ordered choice of the large exterior entrance radius and the small perturbation.

We now compare the two regularized solutions with viscosities $\varepsilon$ and $\varepsilon'$, having the same $L_0$, initial values and $f$. Retain the viscosity $\varepsilon\partial_y^2$ acting on their difference, as in the estimate for equal viscosities. The additional source is
\[
 F_0=(\varepsilon-\varepsilon')\partial_y^2(R^{\varepsilon'},V^{\varepsilon'}).
\]
For $n\le j\le n+2$, we have
\[
 \|\partial_y^2(R^{\varepsilon'}-R^\circ,V^{\varepsilon'}-V^\circ)\|_{j,L}
 \lesssim\|u^{\varepsilon'}\|_{j+2,L}\lesssim1 .
\]
The first estimate follows blockwise with a factor $M^{-2}$ in the scaled Sobolev norms, for both components. For the reference fields, \eqref{grav_tail5} gives $|\partial_y^2R^\circ|_{j,M}/\prb(M)\lesssim_j M^{-2}Z^{\iota-2}$ (where $Z=Z_L$ in this weight), and \eqref{Eq.cutoff} gives $|\partial_y^2V^\circ|_{j+1/2,M}/\pv(M)\lesssim_j M^{-2}$ by scaled differentiation. The weighted square sum converges uniformly in $L$. Consequently $\|F_0\|_{j,L}\lesssim_j|\varepsilon-\varepsilon'|$, with no growth in $L$. There is no truncation residual, and the initial difference and $\widetilde f$ vanish. In \eqref{data_diff7} this gives
\[
 \frac{\dd}{\dd\sigma}\mathcal E_j+2\omega\mathcal E_j
 \le C_j\big(\mathbf1_{j>n}e_{j-1}^2+|\varepsilon-\varepsilon'|^2\big).
\]
Starting at order $n$ and inducting to $n+2$, integration yields $\sup_{0\le\sigma\le S}\|u^\varepsilon-u^{\varepsilon'}\|_{n+2,L}\lesssim_S|\varepsilon-\varepsilon'|$ for every $S<\infty$. The norms at fixed $L_0$ on this interval are equivalent to fixed weighted norms. This gives strong convergence through order $n+2$ and weak bounds at order $n+4$ by lower semicontinuity. In the nonlocal terms, use the strong convergence on any finite union of blocks and the uniform exterior kernel estimates of \eqref{e.far} to pass to the limit in the integrals. The viscosity term tends to zero locally by the uniform bound two orders higher. The limiting solution attains the prescribed initial data by the strong convergence, and the frequency constraint is preserved by distributional convergence.

For the decay estimate at order $j$, now take $0<\delta<\omega$ and integrate \eqref{data_diff7} against the factor $e^{2\omega\sigma}$. The convolution kernel $e^{-2(\omega-\delta)\sigma}$ is integrable. Induction on $j$ gives, uniformly through order $n+4$,
\[
 e_j(\sigma)\lesssim_j
 e^{-\delta\sigma}(\|v_i\|_{\mathcal Y}+\|f\|_\delta+L_0^{-\theta})+\varepsilon .
\]
Passing to the limit at each fixed $\sigma$ in the norm by lower semicontinuity gives the first inequality in \eqref{e.difference}, with no need to differentiate the limiting solution at its highest order.

For two data sets at the same $L_0$, apply \eqref{data_diff7} to their regularized difference with equal viscosities, so $F_0=r_j=0$, and $\widetilde f=f^{(1)}-f^{(2)}$. Integration with the same kernel and induction to order $n+2$ followed by the inviscid limit give the second inequality in \eqref{e.difference}. The same calculation at order $n$ for two inviscid solutions bounded at order $n+2$ gives uniqueness in the asserted small class. If the initial data have more derivatives, apply \eqref{glue33} with one factor in the highest norm and the remaining factors at lower order. The bound $\mathcal E_j'\le C_{j,T}(1+\mathcal E_j)$ on each finite interval is independent of the viscosity, so the higher order bounds persist in the limit. For smooth data the bound $\mathfrak d_j<\infty$ follows by induction for each fixed $j$. Fix the bound at order $j-1$. In the energy at order $j$, terms with only lower derivatives are bounded by $C_j e^{-\delta\sigma}$ in the normalized source norm. Terms with a highest derivative have the tail gain of \eqref{grav_tail2} and the compactness of \eqref{e.compact}. Absorb them from a sufficiently large time onwards. This argument makes no smallness assumption on all the higher derivatives at once.
\end{proof}

For the solution in Lemma \ref{Lem.diff} we write $\mathcal U(v_i,f)=u$ and $\Phi(v_i,f)=\mathbf B u$. For $U=(R,V)$ let
\begin{equation}\label{data_diff8}
\mathcal P(U)=\big(CR-\ii|R|^2V_y-BR_y,\ aR-BV_y\big).
\end{equation}
\begin{lem}\label{Lem.cubic}
Let $U$ and $U+Z$ be two solutions as in Lemma \ref{Lem.diff}. For the real symmetric polarization of \eqref{data_diff8}, we have
\begin{align}
 &\mathcal P(U+Z)-\mathcal P(U)-\mathcal P'(U)Z
 =3\mathcal P(U,Z,Z)+\mathcal P(Z,Z,Z),\notag\\
 &\|\mathcal P(U+Z)-\mathcal P(U)-\mathcal P'(U)Z\|_{n,L}
 \lesssim\|Z\|_{n+2,L}^2 .\label{e.taylor}
\end{align}
\end{lem}
\begin{proof}
The expressions $a,C,B$ are quadratic in the two fields; for $B$ this follows by integrating its defining derivative from zero. Consequently $\mathcal P$ is a real homogeneous cubic map. Its symmetric trilinear polarization satisfies $\mathcal P'(U)Z=3\mathcal P(U,U,Z)$; expanding the three slots at $U+Z$ gives the first identity in \eqref{e.taylor}.
To verify the estimate, for two input pairs $U_j=(R_j,V_j)$ put
\begin{equation}
 a_{12}=\Rea\mathcal A(V_1,V_2),\qquad
 C_{12}=\Rea\big(\mathcal A(R_1,V_2)+\mathcal A(R_2,V_1)\big).
\end{equation}
We take $B_{12}(0)=0$, $\partial_y B_{12}=C_{12}+\Rea(\bar R_1 DV_2+\bar R_2 DV_1)$. With $A_i=1$ for $U$, $A_i=\|Z\|_{n+2,L}$ for $Z$, the estimates used in \eqref{grav_tail4} give
\begin{align}
 |a_{12}R_3|_{n+1,M}/\pv+|C_{12}R_3|_{n+1,M}/\prb+
 |\Rea(\bar R_1R_2)\partial_y V_3|_{n+1,M}/\prb
 &\lesssim M^{-\min(s,1/2)+3\theta} A_1A_2A_3,\\
 |B_{12}\partial_yR_3|_{n+1,M}/\prb+
 |B_{12}\partial_yV_3|_{n+1,M}/\pv
 &\lesssim M^{-s+3\theta} A_1A_2A_3.
\end{align}
We apply \eqref{e.keys} in the first line. In the second line, for an input $U$ in the differentiated factor use \eqref{grav_tail5} on $R^\circ$ and the perturbation norm on $R-R^\circ$, so the weight for the differentiated $R$ is $\prb$ even when $\iota=1$. For an input $Z$ the same weight is supplied directly by its norm. The bound for $B_{12}$ follows by integrating its derivative as in \eqref{grav_tail4}. The $H^{n+1}$ estimates leave at least the one half derivative over the $H^n$ norm required for the velocity component in \eqref{Eq.dyadic}. Multiplication by $M^{-\theta}$ and the square sum prove \eqref{e.taylor}, since every remainder term contains at least two factors $Z$ and $\|Z\|_{n+2,L}\lesssim1$.
\end{proof}

\begin{lem}\label{Lem.observe}
On the ball of data in Lemma \ref{Lem.diff}, $\Phi:\mathcal Y\times\mathcal F_\delta\to\mathcal F_\delta$ is $C^{1,1}$ with a bound independent of $L_0$. More precisely,
\begin{equation}\label{Eq.obsder}
 \|D\Phi(d_1)-D\Phi(d_2)\|\le C\|d_1-d_2\|_{\mathcal Y\times\mathcal F_\delta}.
\end{equation}
\end{lem}
\begin{proof}
Work in the interior of the ball of data. For $d_0=(v_i,f)$ and $h_0$ such that all three data belong to the ball, put $u_\pm=\mathcal U(d_0\pm h_0)$ and $u=\mathcal U(d_0)$. Set $z=u_++u_--2u$. The initial condition of $z$ vanishes; the three inputs in the feedback also cancel. Subtract the linearization of $\mathcal P$ about $U=(R^\circ,V^\circ)+u$ from each of the two nonlinear differences. The gravity term is linear, so only the two cubic Taylor remainders occur in $F_0$. By Lemmas \ref{Lem.diff} and \ref{Lem.cubic}, the forcing at the linearization about $u$ satisfies
\begin{align}
 \|F_0(\sigma)\|_{n,L}
 &\lesssim\sum_\pm\|(u_\pm-u)(\sigma)\|_{n+2,L}^2
 \lesssim e^{-2\delta\sigma}\|h_0\|^2,\notag\\
 \|\Phi(d_0+h_0)+\Phi(d_0-h_0)-2\Phi(d_0)\|_\delta
 &\lesssim\mathfrak d_n(z)\lesssim\|h_0\|^2 .\label{e.second}
\end{align}
We used \eqref{data_diff7} in the last inequality. Put $D_h\Phi(x)=\Phi(x+h)-\Phi(x)$. By \eqref{e.second},
\begin{equation}\label{Eq.differentiation}
 \big\|2^{j+1}D_{2^{-j-1}h}\Phi(x)-2^jD_{2^{-j}h}\Phi(x)\big\|_\delta
 \le C2^{-j}\|h\|^2.
\end{equation} Subtracting the two centered differences at $x+(h+k)/2$ in the directions $(h+k)/2$ and $(h-k)/2$ gives
\begin{equation}\label{Eq.mixed01}
 \|D_h D_k\Phi(x)\|_\delta\lesssim\|h\|^2+\|k\|^2.
\end{equation}
For $0<\|k\|\le\|h\|$ set $m=\lceil\|h\|/\|k\|\rceil$. By \eqref{Eq.mixed01},
\begin{align}
 \|D_hD_k\Phi(x)\|_\delta
 &\le \sum_{j=0}^{m-1}\|D_{h/m}D_k\Phi(x+jh/m)\|_\delta\notag\\
 &\lesssim m^{-1}\|h\|^2+m\|k\|^2\lesssim\|h\|\|k\|.\label{Eq.mixed02}
\end{align} By \eqref{Eq.differentiation},
\begin{align}
 D\Phi(x)h&=\lim_{j\to\infty}2^jD_{2^{-j}h}\Phi(x),\qquad
 \|D_h\Phi(x)-D\Phi(x)h\|_\delta\lesssim\|h\|^2,\\
 \|(D\Phi(x+k)-D\Phi(x))h\|_\delta
 &\le\limsup_{j\to\infty}2^j\|D_kD_{2^{-j}h}\Phi(x)\|_\delta\lesssim\|h\|\|k\|.
\end{align}
Applying \eqref{Eq.mixed02} to $2^{-j}h,2^{-j}k$ and multiplying by $2^j$ gives additivity of the limit. The Lipschitz bound for $\Phi$ from Lemma \ref{Lem.diff} gives boundedness of this additive map, hence real linearity. The quadratic-error estimate then proves Fr\'echet differentiability, and the estimate for increments of the derivative proves \eqref{Eq.obsder}. In these calculations all the intermediate arguments lie in the convex hull of the four data $x,x+h,x+k,x+h+k$; by restricting to small increments at each interior point the estimates apply on the ball. The bound for the derivative extends continuously to its boundary.
\end{proof}

\begin{proof}[Proof of Lemma \ref{Lem.feedback}]
By Lemmas \ref{Lem.diff} and \ref{Lem.observe}, it remains to prove \eqref{Eq.stablesg} and the estimate for $D\mathcal R$.
First prescribe a Schwartz pair $z_0$ and take $u(0)=\lambda z_0$, $L_0^{-\theta}=o(\lambda)$, $f=0$. Divide the equations for the perturbation by $\lambda$. On every bounded time interval, \eqref{e.int} and \eqref{e.difference} give uniform bounds at orders $n$ and $n+4$, respectively. The equations give bounds for the time derivatives on compact spatial intervals at order $n-2$. In passing to the limit in the nonlocal terms we first restrict the integrals to finitely many blocks and then use the tail bounds in \eqref{grav_tail2}. The normalized residual tends to zero and the coefficients converge locally to those of the untruncated problem. By local compactness, a diagonal subsequence and lower semicontinuity of the norm, the limit satisfies
\begin{equation}\label{e.semigroup}
 z_\sigma=(\mathscr L-\mathbf H\mathbf B)z,\qquad z(0)=z_0,\qquad
 \|z(\sigma)\|_{n,\infty}\le C e^{-\omega\sigma}\|z_0\|_{n,\infty}.
\end{equation}
Here the convergence of the initial weighted norms follows from the rapid decay of $z_0$. The frequency constraint is preserved as in the proof of Lemma \ref{Lem.absorb}. For solutions bounded at order $n$ the linear difference estimate at order $n-2$ gives $\mathcal E_{n-2}'\le C\mathcal E_{n-2}$, hence uniqueness. By density (Lemma \ref{Lem.dense}), the solution operators extend to $\mathcal X$ and satisfy the semigroup law by uniqueness. For Schwartz initial data the limiting solution is bounded at order $n+4$ on every finite interval. The dyadic product and projection estimates used in \eqref{grav_tail2} and the drift bound give
\[
 \|(\mathscr L-\mathbf H\mathbf B)z\|_{n,\infty}\lesssim\|z\|_{n+2,\infty}.
\]
In particular the factor $y$ in the transport term is compensated by the factor $M^{-1}$ from the derivative on each rescaled block. Integrating the limiting equation in the norm of $\mathcal X$ proves strong continuity at zero for these data. By density and \eqref{e.semigroup}, $S$ is strongly continuous on $\mathcal X$.

For a bounded measurable input $f$ on a finite interval the solution with initial value $z_0$ is
\[
 z(\sigma)=S(\sigma)z_0+\int_0^\sigma S(\sigma-t)\mathbf H f(t)\dd t .
\]
Indeed the formula holds for step functions and extends by approximation in $L^1$ on the interval, using \eqref{e.semigroup} and uniqueness of the linear equation. If $f$ is defined on $(-\infty,0]$ with $|f(s)|\lesssim e^{-\delta s}$, a solution bounded by $Ce^{-\delta s}$ in $\mathcal X$ is uniquely determined by the formula with lower limit $-\infty$ and no initial term. To see this, apply the finite-interval formula from $-b$ and let $b\to\infty$; the homogeneous term at zero is bounded by $Ce^{-(\omega-\delta)b}$.

We next prove that, as $\lambda\to0$ and $L_0^{-\theta}=o(\lambda)$,
\begin{equation}\label{e.response}
 \sup_{\|(v_i,f)\|\le1}\|
  \lambda^{-1}\Phi(\lambda v_i,\lambda f)-O(\cdot)v_i-K*f\|_\delta=o(1).
\end{equation}
Suppose otherwise and take a violating sequence $(v_{i,j},f_j)$ with observation times $\sigma_j$. First assume $\sigma_j\to\sigma_0<\infty$. After extraction, $v_{i,j}$ converges weakly in $\mathcal X$ and $e^{\delta\cdot}f_j$ converges weak star in $L^\infty$. By \eqref{e.difference} the normalized perturbations are bounded at order $n+4$ and locally compact at order $n+2$. On bounded time intervals the normalized residual is $O(L_{0,j}^{-\theta}/\lambda_j)$ and the quadratic error tends to zero. The forcing converges in distributions in time. Thus the limit solves the linear problem with the weak limit of the data and the limiting forcing. The observations converge uniformly on compact time intervals: on finitely many spatial blocks this follows from local compactness, and outside these blocks from the rapid decay of $F_k$ in \eqref{e.obs}. The term $O(\sigma_j)v_{i,j}$ converges by strong continuity of the adjoint semigroup on the Hilbert space $\mathcal X$ and weak convergence of $v_{i,j}$. For each observation time the convolution is a weak-star pairing against the integrable kernel $K(\sigma-t)e^{-\delta t}\mathbf 1_{0\le t\le\sigma}$. This kernel is continuous in $\sigma$ in $L^1$ on bounded intervals. Consequently the convolution at $\sigma_j$ also converges to the linear response at $\sigma_0$, contradicting the choice of the sequence.

Now assume $\sigma_j\to\infty$. Set
\[
 z_j(s)=\frac{u_j(\sigma_j+s)}{\lambda_j e^{-\delta\sigma_j}},\qquad
 q_j(s)=e^{\delta(\sigma_j+s)}f_j(\sigma_j+s),\qquad -\sigma_j\le s\le0 ,
\]
and extend $q_j$ by zero to $s<-\sigma_j$. Extract a weak-star limit $q$ in $L^\infty(-\infty,0]$. On every fixed interval $[-b,0]$, \eqref{e.difference} bounds $z_j(s)$ at order $n+4$ by $Ce^{-\delta s}$. The normalized cutoff residual is bounded there by
\[
 C\frac{L_{0,j}^{-\theta}}{\lambda_j}e^{-(d\theta-\delta)\sigma_j}e^{-d\theta s}.
\]
The quadratic error has an additional factor $\lambda_j e^{-\delta\sigma_j}$ on each fixed interval. We pass to the limit on such intervals as above and then use a diagonal subsequence. The limit $z$ satisfies
\[
 z_s=(\mathscr L-\mathbf H\mathbf B)z+e^{-\delta s}\mathbf Hq(s),\qquad
 \|z(s)\|_{\mathcal X}\le Ce^{-\delta s}\quad (s\le0).
\]
By the formula on the negative half-line and convergence of the observations,
\begin{align*}
 \lim_{j\to\infty}\mathbf Bz_j(0)=\mathbf Bz(0)
 &=\int_0^\infty e^{\delta r} K(r)q(-r)\dd r,\\
 e^{\delta\sigma_j}(K*f_j)(\sigma_j)
 &=\int_0^\infty e^{\delta r}K(r)q_j(-r)\dd r .
\end{align*}
Since $e^{\delta r}K(r)\in L^1(0,\infty)$, the last integral has the same limit by weak-star convergence. Finally $e^{\delta\sigma_j}|O(\sigma_j)v_{i,j}|\lesssim e^{-(\omega-\delta)\sigma_j}$. This again contradicts the choice of the sequence and proves \eqref{e.response}.

Take $\lambda=L_0^{-\theta/2}$. By \eqref{e.difference}, \eqref{Eq.obsder} and \eqref{e.response},
\begin{align}
 \|D\mathcal R(0)\|
 &\le\sup_{\|h\|\le1}\|\lambda^{-1}\mathcal R(\lambda h)\|_\delta
   +C\lambda^{-1}L_0^{-\theta}+C\lambda=o(1),\\
 \|D\mathcal R(v_i,f)\|&\le\|D\mathcal R(0)\|+C(\|v_i\|_{\mathcal Y}+\|f\|_\delta)=o(1).
\end{align}
\end{proof}

\endgroup

We first describe the obstruction to solving the Volterra equation. In the complexified spaces, at each zero $\lambda$ of $\det\Delta$ take the quotient of vector-valued holomorphic germs by the image of multiplication by $\Delta$. Reduction over the ring of germs to diagonal factors $(z-\lambda)^{m_j}$ gives dimension $\sum_j m_j$. Define $\pi$ by the classes of the Laplace transform at these points, pairing conjugate points on returning to real scalars. Only finitely many derivatives are used.
\begin{lem}\label{Lem.volterra}
Let $\Delta$ be given by \eqref{Eq.detmatrix}, with $\det\Delta\ne0$ on $\rr z=-\delta$. For $g\in\mathcal F_\delta$, the equation
\begin{equation}\label{Eq.volterra}
 f(\sigma)-\int_0^\sigma K(\sigma-t)f(t)\dd t=g(\sigma)
\end{equation}
has a solution in $\mathcal F_\delta$ if and only if $\pi g=0$. In this case $f$ is unique and $\|f\|_\delta\lesssim\|g\|_\delta$.
\end{lem}
\begin{proof}
Suppose $\pi g=0$ and extend $g$ by zero. Put
\begin{equation}\label{e.vol}
 r_\delta=\F^{-1}_{\xi\to t}\{\Delta(-\delta+i\xi)^{-1}-I\},\qquad
 f(t)=g(t)+e^{-\delta t}\big(r_\delta*(e^{\delta\cdot}g)\big)(t).
\end{equation}
By \eqref{Eq.stablesg}, $e^{\delta t}(1+t)K(t)\in L^2(0,\infty)$. Since $\Delta^{-1}$ is uniformly bounded on $\rr z=-\delta$, we get by Plancherel's theorem and the Cauchy-Schwarz inequality that
\begin{align}
 \|r_\delta\|_{L^1}
 &\lesssim\|(1+|t|)r_\delta\|_{L^2}
 \lesssim\|\Delta(-\delta+i\,\cdot)^{-1}-I\|_{H^1}\notag\\
 &\lesssim\|e^{\delta t}(1+t)K(t)\|_{L^2(0,\infty)}<\infty.\label{Eq.rL1}
\end{align}
On a line $\rr z=b$ sufficiently far to the right, the same formula gives the causal Neumann series. To shift the line first take $g$ of compact support. Test the difference against a smooth function of compact support. The horizontal integrals tend to zero by rapid decay of the transform of the test function. At every pole $z=\lambda$ of $\Delta^{-1}$, the principal part of $\Delta^{-1}\widehat g$ depends only on the class of $\widehat g$ modulo $\Delta$ times holomorphic germs; it vanishes if that class is zero. For general $g$, truncate at time $A$. The finitely many jets at the poles converge as $A\to\infty$ by the integrability of $t^k e^{-(\rr\lambda+\delta)t}$, so the residue terms for the truncated functions tend to zero when $\pi g=0$. On both vertical lines the convolutions converge locally by dominated convergence. Hence by \eqref{e.vol} and \eqref{Eq.rL1}, $f$ vanishes for $t<0$, $(I-K*)f=g$ on the positive half-line. Since convolution of an $L^1$ kernel with a bounded function is continuous, $f$ is continuous on $[0,\infty)$ (with the right limit at zero), and
\begin{equation}
 \|f\|_\delta\le (1+\|r_\delta\|_1)\|g\|_\delta.
\end{equation}
Conversely, if $f\in\mathcal F_\delta$ solves \eqref{Eq.volterra}, then $\Delta(z)\widehat f(z)=\widehat g(z)$ for $\rr z>-\delta$. The holomorphy of $\widehat f$ implies $\pi g=0$. For uniqueness, if $f=K*f$, choose $h>0$ so that $\int_0^h|K(t)|\dd t<1$. Taking the supremum on $[0,h]$ gives $f=0$ there. Iteration on $[jh,(j+1)h]$ gives $f=0$ on the whole half-line.
\end{proof}

\begin{proof}[Proof of Lemma \ref{Lem.range}]
Lemma \ref{Lem.volterra} gives the range condition for \eqref{Eq.volterra}. We prove that $\Pi$ maps $\mathcal Y$ onto $\R^N$.
It suffices to prove surjectivity on $\mathcal X$, since the smooth functions with compact frequency support in $(-\infty,0)$ are dense in $\mathcal X$ by Lemma \ref{Lem.dense}. For $b_0$ large and $c\in\C^J$ take
\begin{equation}
 v_{b_0}=\int_0^\infty e^{-b_0 t} S(t)\mathbf H c\dd t .
\end{equation}
For $\rr z>-\delta$, Fubini's theorem and the semigroup law give
\begin{equation}
 \widehat O(z)v_{b_0}
 =\frac{\widehat K(b_0)-\widehat K(z)}{z-b_0}c
 \equiv-\frac{\Delta(b_0)c}{z-b_0}\quad\bmod\Delta .
\end{equation}
Let a linear functional on the direct sum of the quotient spaces annihilate the image of $\mathcal X$. Since $\Delta(b_0)$ is invertible, it vanishes on the classes of $(z-b_0)^{-1}c$ for all large $b_0$ and $c\in\C^J$. Expanding $(z-b_0)^{-1}=-\sum_{k\ge0} z^k/b_0^{k+1}$ on fixed neighborhoods of the finitely many zeros, the functional vanishes on the classes of $z^kc$ for every $k\ge0$. Each class is determined by a finite jet, and polynomial Hermite interpolation prescribes these jets independently at the distinct zeros. Hence the annihilator is zero, which proves surjectivity in the complexified space. Since the maps commute with conjugation, the real map is also onto. In particular we can choose a right inverse $J$ with the Fourier support in Theorem \ref{Thm.local}.
\end{proof}

\begin{lem}\label{Lem.codim}
For any admissible profile, the integer $N$ in \eqref{Eq.N} is at least four for symmetric data and at least seven without symmetry.
\end{lem}
\begin{proof}
Let $(R,V)=(R_*,V_*)$. The following vectors belong to $\mathcal X$ and are eigenvectors of $\mathscr L$
\begin{equation}\label{Eq.eigen}
\begin{array}{|c|l|}
 \hline
 0&(-R,V),\quad(yR_y-R,yV_y)\\ \hline
 \beta-1&(0,1)\\ \hline
 1&((d-\beta)R-dyR_y,\,(\beta-1)V-dyV_y).\\ \hline
\end{array}
\end{equation}
The first two follow by differentiating $((ac)^{-1}R(cy),aV(cy))$ at $a=c=1$. The third is a constant addition to $V$ and the fourth follows by varying the singular time in the rescaled solution. Without symmetry we also have the eigenvectors $(iR,iV),(0,i),(R_y,V_y)$ with eigenvalues $0,\beta-1,b_*'(0)$, respectively. For the last one translate $y$ by $\eta$ and use $\dot\eta=b_*(\eta)$ to keep $b(0)=0$. By \eqref{Eq.positive}, $b_*'(0)>0$. All these vectors belong to $\mathcal X$: by \eqref{Eq.tails} their components are bounded in the rescaled Sobolev norms by $CM^p$ and $CM^\alpha$, respectively, and $\sum_M M^{-2\theta}<\infty$.

By \eqref{Eq.asta} at zero and \eqref{Eq.tails},
\begin{equation}\label{Eq.modevalues}
 V(0)=-\frac{a(0)}{(\beta-1)D(0)}\ne0,\qquad
 \lim_{y\to\infty}\frac{yV_y}{V}=\alpha>0,\qquad R(0)\ne0 .
\end{equation}
For the two symmetric eigenvectors of eigenvalue zero, a linear combination vanishing at zero in both components has zero coefficients: use first the second component and then the first. Since $1<\beta<2$, the eigenvalues $0,\beta-1,1$ are distinct. The third and fourth eigenvectors in \eqref{Eq.eigen} are nonzero (for the fourth use its second component at zero). Thus the four symmetric eigenvectors are independent. The three additional vectors are antisymmetric under $v(y)\mapsto\cl{v(-y)}$, so a relation between symmetric and antisymmetric vectors would split into two relations. In the antisymmetric space the only possible collision is $b_*'(0)=\beta-1$. In this case $(R_y,V_y)$ and $(0,i)$ remain independent since $R_y\not\equiv0$ by \eqref{Eq.tails}. We obtain seven independent eigenvectors in the full space, without requiring all their eigenvalues to be distinct. If $\mathscr L v=\lambda v$ and $\rr\lambda\geq0$, by \eqref{Eq.stablesg} we have
\begin{align}
 v&=e^{-\lambda\sigma}S(\sigma)v+\int_0^\sigma e^{-\lambda s}S(s)\mathbf H\mathbf Bv\dd s,\label{Eq.evduh}\\
 \mathbf Bv&=\int_0^\infty e^{-\lambda s}K(s)\mathbf Bv\dd s,\qquad
 \Delta(\lambda)\mathbf Bv=0.\label{Eq.evdet}
\end{align}
By \eqref{Eq.evduh}, $\mathbf Bv=0$ implies $v=0$. For a zero $\lambda$ choose a basis of $\mathbb C^J$ whose first $k$ vectors span $\ker\Delta(\lambda)$. Each of the first $k$ columns of $\Delta(z)$ in this basis is divisible by $z-\lambda$. Consequently
\begin{equation}
 \operatorname{ord}_\lambda\det\Delta\ge\dim\ker\Delta(\lambda)
 \ge\dim\ker(\mathscr L-\lambda)\qquad(\rr\lambda\ge0).
\end{equation}
Counting dimensions in \eqref{Eq.N} by \eqref{Eq.eigen}, \eqref{Eq.modevalues} and \eqref{Eq.evdet}, we get $N\geq4$ in the symmetric space and $N\geq7$ in the full space.
\end{proof}

\begingroup
\let\R\relax \newcommand{\R}{\mathbb R}
\let\HH\relax \newcommand{\HH}{\mathbb H}
\let\Rea\relax \newcommand{\Rea}{\operatorname{Re}}
\let\Ima\relax \newcommand{\Ima}{\operatorname{Im}}
\let\ii\relax \newcommand{\ii}{\mathrm i}
\let\dd\relax \newcommand{\dd}{\,\mathrm d}
\let\ol\relax \newcommand{\ol}{\overline}
\let\ssigma\relax \newcommand{\ssigma}{\varsigma}
\def\ssigma{\sigma}\def\cdotb{\bullet}
% ---------------------------------------------------------------------
\subsection{Proof of Theorem \ref{Thm.local}}\label{S.phys}\label{e.propag}

We first approximate the surface and the physical velocity by the data in \eqref{Eq.initial}. We then select a pair on the manifold \eqref{Eq.graph}, reconstruct the solution in physical variables, and identify its trace at the singular time.
\begin{lem}\label{e.entire}
We fix $L_0$ and a compact set of symmetric initial pairs $(R^0,V^0)$ obtained by adding sufficiently small negative frequency Schwartz functions to $(R^\circ,V^\circ)(0)$. For any fixed integer $m\ge n+4$ one can choose the graph $g$ and the physical velocity $Q$ in \eqref{Eq.initial} continuously on this set so that, with $\Psi$ the new conformal map,
\begin{equation}\label{entire1}
\Psi'=1/R^i,\qquad V^i=Q\circ\Psi,\qquad
 \|(R^i-R^0,V^i-V^0)\|_{\mathcal Y_m}<\epsilon .
\end{equation}
The norm $\mathcal Y_m$ is the initial norm at order $m$.
\end{lem}
\begin{proof}
Set $D_0=1/R^0$, $\Psi_0'=D_0$, $X=\Ima\Psi_0(\ii y)$ and $\Rea\Psi_0(\ii y)=-g_0(X)$. Expansion of the truncation at infinity gives, with scaled derivatives,
\begin{equation}\label{entire3}
D_0=1/R_\infty+A w^{-2}+O(Y^{-3}),\qquad
 V^0=O(Y^{\alpha-6}),\qquad A\in\R .
\end{equation}
In particular
\begin{equation}\label{entire4}
X_y=\Rea D_0\asymp 1,\qquad g_0'(X)=\Ima D_0/\Rea D_0.
\end{equation}
Thus $g_0-c=O(\langle X\rangle^{-2})$ since the coefficient of $w^{-2}$ is real. Cut off $g_0-c$ evenly at $|X|=B$ and multiply its Fourier transform by a smooth even cutoff equal to one near zero. Taking $B$ large, then taking the frequency cutoff large, gives
\begin{equation}\label{entire5}
\sup_M M^{3/2}\|g-g_0\|_{C^{m+4}_M}<\epsilon_1
\end{equation}
Here $C^k_M$ refers to the rescaled interval. The first error is $O(B^{-1/2})$ and the second tends to zero in every Schwartz seminorm for fixed $B$. The cutoffs can be fixed for the compact family, using its uniform tail bounds. Both operations depend continuously on $g_0$ in the indicated weighted norm.

We write $\|f\|_{a,k}=\sup_M M^a|f|_{k,M}$. Let $\mathcal H U$ be the holomorphic Schwarz integral with real part $U$ on the boundary, vanishing at infinity. For real even $U$,
\begin{equation}\label{entire6}
\|\mathcal H U\|_{1,k}\le C_k\|U\|_{3/2,k}.
\end{equation}
Indeed the neighboring intervals are bounded by the $H^k$ estimate for $\Pi_-$, and the other intervals give
\begin{equation}
 C_k\sum_{J<M/4}M^{-1}J^{-1/2}+C_k\sum_{J>4M}J^{-3/2}\lesssim_k M^{-1}.
\end{equation}
Solve $\mathcal N(U,g)=0$ with
\begin{equation}\label{entire7}
\Psi=\Psi_0+D_0\mathcal H U,\qquad
 \mathcal N(U,g)=\Rea(D_0\mathcal H U)
      +g\big(X+\Ima(D_0\mathcal H U)\big)-g_0(X).
\end{equation}
Since $\Rea\mathcal H U=U$, \eqref{entire4} implies
\begin{equation}\label{entire8}
\partial_U\mathcal N(0,g_0)\dot U
             =\frac{|D_0|^2}{\Rea D_0}\dot U .
\end{equation}
For $k=m+2$, the term linear in $\Ima\mathcal H U$ has a coefficient $O(M^{-2})$. Terms containing two factors $\mathcal H U$ are $O(M^{-2})$ in the rescaled $H^k$ norm. Hence the map is continuously differentiable into the space with norm $\|\cdot\|_{3/2,k}$. The inverse in \eqref{entire8} is uniformly bounded. The implicit function theorem gives $\|U\|_{3/2,k}\le C\epsilon_1$. The map in \eqref{entire7} is also continuous in the reference pair and the derivative in \eqref{entire8} has a uniform inverse on the compact family. By uniqueness of the small solution in the implicit function theorem, the resulting $U$ depends continuously on the reference pair in the same norm. With $D_i=\Psi'$ this gives
\begin{equation}\label{entire9}
\|D_i-D_0\|_{2,m+1}+\|1/D_i-R^0\|_{2,m+1}\le C\epsilon_1 .
\end{equation}
Thus $\Rea D_i>0$ on the closed half-plane. The identity $\Ima\log D_i=\arctan g'(\Ima\Psi)$ and the Schwarz integral successively give all higher derivatives.

We choose $N>m+6$. For $B_0$ large put
\begin{equation}\label{entire11}
W(w)=(1+w/B_0)^{-N-5}V^0(w).
\end{equation}
The error tends to zero in the initial norm by dominated convergence on dyadic blocks. Write $\Omega=\Psi(\HH)$, using the right half-plane for $\HH$, and let
\begin{equation}\label{entire12}
Q^a=W\circ\Psi^{-1},\qquad Q^\eta(z)=Q^a(z+\eta),\qquad \eta>0.
\end{equation}
Translation to the right is allowed since the boundary is a graph. The second approximation tends to the first, including the derivatives through $m+1$, with weight $\langle z\rangle^{N+1}$. To verify this, first restrict to a compact set and then use \eqref{entire11} and the linear growth of $\Psi$. Fix $a$ strictly to the left of all the domains and put $P_N(z)=(z-a)^N$, $\Omega_{\eta/2}=\Omega-\eta/2$. By Cauchy's formula
\begin{equation}\label{entire13}
Q^\eta(z)=\frac1{2\pi\ii P_N(z)}
 \int_{\partial\Omega_{\eta/2}}
       \frac{P_N(\xi)Q^\eta(\xi)}{\xi-z}\dd\xi .
\end{equation}
After differentiation the tails are uniformly small in the same weighted norms, by \eqref{entire11}. Quadrature over a finite interval gives a rational function. Move each pole $b$ on the translated boundary horizontally to the left and then to $a$, in finitely many steps, using
\begin{equation}\label{entire14}
\frac1{z-b}=\frac1{z-b'}\sum_{\ell=0}^\infty
                \left(\frac{b-b'}{z-b'}\right)^\ell,\qquad
 \left|\frac{b-b'}{z-b'}\right|\le1/2 .
\end{equation}
At each step choose the displacement less than half the distance of $b'$ from $\Omega$. The error, with any fixed number of derivatives, is a geometrically decreasing quantity times a polynomial in the truncation order. Partial fractions now give powers $(z-a)^{-j}$, $j\ge N+1$, with real coefficients by reflection. Use
\begin{equation}\label{entire15}
\frac1{(z-a)^j}=\int_0^\infty
   \frac{\omega^{j-1}}{(j-1)!} e^{-\omega(z-a)}\dd\omega.
\end{equation}
A smooth cutoff below $2h$ and above $1/h$ gives the desired Laplace integral. For the high frequency error integrate by parts $m+3$ times and use $\Rea(z-a)\gtrsim1$. For the low frequency error the $k$-th derivative is bounded by $C_k h^{j+k}(1+h|z-a|)^{-j-k}$ by scaling and integration by parts. These estimates also apply after composition with $\Psi$, by \eqref{entire9}. This gives a velocity of the form \eqref{Eq.initial} for each reference pair.

It remains to make the velocity choice continuous on the compact set of reference pairs. For a fixed $Q$ with density in $C_c^\infty((0,\infty);\R)$, the map from a reference pair to $Q\circ\Psi$ is continuous in the norm of \eqref{Eq.data} at order $m$. On bounded intervals this follows from the continuous dependence of $\Psi$ just proved and the chain rule. On exterior blocks, $\Rea\Psi$ is uniformly bounded on the boundary and $|\Ima\Psi(iy)|\asymp |y|$ for $|y|$ large. Integration by parts in the Laplace integral gives arbitrary powers of decay for $Q$ and its derivatives there. The scaled derivatives of $\Psi$ grow at most like $M$ by \eqref{entire3} and \eqref{entire9}, so the exterior contribution to the weighted norm tends to zero uniformly on the compact family.

At each reference pair choose a real compactly supported Laplace density so that the velocity error is less than $\epsilon/4$. By the preceding continuity this same density gives an error less than $\epsilon/2$ in a neighborhood of that pair, using the conformal map of the new pair. Choose a finite subcover and a continuous nonnegative partition of unity on the compact set subordinate to this cover. Take the corresponding weighted sum of the finitely many densities. For each reference pair the weights are constant with respect to the spatial variables; composition with its conformal map is linear in the physical velocity. Hence the velocity error is less than $\epsilon/2$ everywhere on the compact set. The sum of the densities is real and its support lies in a fixed compact subset of $(0,\infty)$. Taking $\epsilon_1$ sufficiently small in \eqref{entire9} gives \eqref{entire1} and proves the asserted continuous choice.
\end{proof}

\begin{lem}\label{e.analytic}
The solutions given by Lemma \ref{Lem.feedback} with zero total forcing and the data of Lemma \ref{e.entire} are real analytic in the space variables on $0\le t<1$. On every fixed compact interval of the rescaled boundary, the radius of analyticity has a positive lower bound as $t\uparrow1$.
\end{lem}

We first work on $0\le\sigma\le S<\infty$. In the zero gravity case let
\begin{equation}\label{analytic1}
\|Z\|_X^2=\sum_M M^{-2\theta}
       (|r|_{n,M}^2+M|v|_{n+1/2,M}^2),\qquad Z=(r,v).
\end{equation}
The equivalence constants with the energy norm may depend on $S,L_0$. Write $U=(R,V)$ and
\begin{equation}\label{analytic2}
\begin{split}
 B&=-\ii\{\Pi_-(\bar R V)-\Pi_+(\bar V R)\},\qquad b=dy+B,\\
 \mathcal N(U)&=(C R-\ii |R|^2 V_y-BR_y,\ aR-B V_y),\\
 \mathcal L_0 U&=(-dpR,-d\alpha V).
 \end{split}
\end{equation}
The integral defining $B$ is normalized at zero for symmetric data. The equation is
\begin{equation}\label{analytic3}
(\partial_\sigma+dy\partial_y+\mathcal L_0)U=\mathcal N(U).
\end{equation}
\begin{lem}\label{Lem.polar}
Let $2\theta<1/2$. For the symmetric trilinear form associated with $\mathcal N$ in \eqref{analytic2} and $U_i,\partial_yU_i\in X$, we have
\begin{equation}\label{analytic4}
\|\mathcal N(U_1,U_2,U_3)\|_X
 \le C\sum_{i=1}^3\big(\|U_i\|_X+\|\partial_y U_i\|_X\big)
                                      \prod_{j\ne i}\|U_j\|_X .
\end{equation}
\end{lem}
\begin{proof}
If $A_i=\|U_i\|_X$ and $H_{ij}=A_i(A_j+\|\partial_yU_j\|_X)+A_j(A_i+\|\partial_yU_i\|_X)$, the coefficient of $R$ in the second equation satisfies
\begin{equation}\label{analytic7}
\begin{array}{ll}
 |a_{ij}|_{2,M}\lesssim M^{-2+2\theta} A_iA_j,&
 |a_{ij}|_{n+1/2,M}\lesssim M^{-1+2\theta}H_{ij},\\
 |C_{ij}|_{n,M}\lesssim M^{-1/2+2\theta}H_{ij},&
 |B_{ij}|_{n,M}\lesssim M^{-1/2+2\theta} A_iA_j,\\
 |B_{ij}|_{n+1/2,M}\lesssim M^{1/2+2\theta}H_{ij}.&
 \end{array}
\end{equation}
These follow from \eqref{e.project}, putting the derivative on one of the two factors. For a product $F$ of one $R$ and one $V$ factor and a neighboring cutoff $\chi_M$ the corresponding estimates for $B$ are
\begin{equation}\label{analytic8}
|\Pi_\pm(\chi_M F)|_{n+1/2,M}\lesssim M^{1/2+2\theta}H_{ij}.
\end{equation}

\begin{equation}\label{analytic9}
|(M\partial_y)^k\Pi_\pm((1-\chi_M)F)(y)|
 \lesssim_k A_iA_j\sum_J\frac{M^kJ^{1/2+2\theta}}{(M+J)^{k+1}}
 \lesssim_k M^{-1/2+2\theta}A_iA_j .
\end{equation}
We give the product estimates needed to pass from these coefficient bounds to \eqref{analytic4}. On each rescaled block,
\[
 |R_i|_{n,M}\le M^\theta A_i,\qquad |V_i|_{n+1/2,M}\le M^{-1/2+\theta}A_i,
\]
and the same bounds hold for their $y$ derivatives with $A_i$ replaced by $\|\partial_y U_i\|_X$. When estimating $a_{ij}R_l$, use the first bound of \eqref{analytic7} for $a_{ij}$ multiplying the highest derivatives of $R_l$, and the second bound for the highest derivatives of $a_{ij}$. In the first case,
\[
 |R_l|_{n+1/2,M}\lesssim M^{1+\theta}(A_l+\|\partial_y U_l\|_X).
\]
For $B_{ij}\partial_yV_l$, the high norm of $B_{ij}$ is multiplied by $|\partial_yV_l|_{2,M}\lesssim M^{-3/2+\theta}A_l$, by differentiating in the rescaled variable. The low norm of $B_{ij}$ is multiplied by the high norm of $\partial_yV_l$. Thus the normalized second component satisfies
\begin{align*}
 &M^{1/2-\theta}|a_{ij}R_l-B_{ij}\partial_yV_l|_{n+1/2,M}\\
 &\qquad\lesssim M^{-1/2+2\theta}
 \big(H_{ij}A_l+A_iA_j(A_l+\|\partial_yU_l\|_X)\big).
\end{align*}
For the first component, use the bounds of order $n$ in \eqref{analytic7} for $C_{ij}R_l$ and $B_{ij}\partial_yR_l$. For $R_i\bar R_j\partial_yV_l$ use the rescaled $H^n$ product bound. After multiplication by $M^{-\theta}$, each term is bounded by the same right hand side. Taking the square sum over $M$ gives \eqref{analytic4}, since $2\theta<1/2$.
\end{proof}
For positive gravity we work on a finite interval in the original conformal coordinates, without the linear dilation. The first component is a constant plus a function in $H^n$, and the second is in $H^{n+1/2}$. We use the sum of these Sobolev norms and the absolute value of the constant. In the differentiated terms the constant occurs only as an undifferentiated factor. The projections of products containing the velocity are bounded in these Sobolev spaces, and we estimate $\mathcal A$ by \eqref{e.project}: for the highest norm put the additional derivative on one factor and use the Sobolev product estimate. In particular the term $B_{ij}\partial_y V_l$ in the second component is estimated with the highest derivatives either on $V_l$ or on $B_{ij}$, using the lower norm of the other factor. This gives \eqref{analytic4} also in this norm, and the additional gravity term in \eqref{Eq.RV} is linear. By \eqref{e.weights} and \eqref{e.sign}, the Taylor coefficient in the original conformal variables is bounded below by a positive constant on the finite interval.

\begin{lem}\label{Lem.factorial}
Let $S<\infty$ and let $U$ be as in Lemma \ref{e.analytic}. There exist $C_S,A_S>0$ such that in the variables above
\begin{equation}\label{Eq.factorial}
 \sup_{0\le\sigma\le S}\|\partial_y^k U(\sigma)\|_X
 \le C_S A_S^k k!,\qquad k\ge1 .
\end{equation}
\end{lem}
\begin{proof}
For the linearized problem
\begin{equation}\label{analytic5}
(\partial_\sigma+dy\partial_y+\mathcal L_0+\mu) Z
      =\mathcal N'(U) Z+F,\qquad \mu\ge0 ,
\end{equation}
the cancellation in Lemma \ref{Lem.top} and the bounds for lower derivatives give an equivalent norm satisfying
\begin{equation}\label{analytic6}
\frac{\dd}{\dd\sigma} E_\sigma(Z)
 \le(C_S-\mu)E_\sigma(Z)+C_S\|F\|_X .
\end{equation}
No smallness is used on this finite interval. In particular the negative scalar term contributes exactly $-\mu E_\sigma$. For $U(0)$,
\begin{equation}\label{analytic11}
\|\partial_y^k U(0)\|_X\le C k! A^k,\qquad k\ge0.
\end{equation}
Indeed $G(z)=-g(z)+\ii z$ has a local holomorphic inverse on disks of uniform radius on the real curve since $|G'|\ge1$ there and the second derivative is bounded in a strip. On the inverse disks the reflection rule for the map on the other side of the imaginary axis is $G(\overline{G^{-1}(\Psi(-\bar w))})$. The strip width is uniform: $g$ and its derivatives are bounded on every fixed strip about the real line, and $\Psi'$ is bounded up to the boundary by \eqref{entire9}. Shrink the strip so that the inverse disks and $1/\Psi'$ are well defined.

We explain the weighted estimates at infinity. The boundary bounds in \eqref{entire3} and \eqref{entire9} give decay of $\Psi'-1/R_\infty$ and its scaled derivatives through order $m$ at least of order $M^{-2}$. For the Cauchy integral on a strip of fixed width on the original side, split into a neighboring block and its complement. On the neighboring block the rescaled Sobolev bounds and the boundedness of the projection and Poisson extension give the same bounds at orders through $n+1$. On the complement, differentiating the kernel $j$ times gives $CM^{-j-1}\|\Psi'-1/R_\infty\|_1$. Thus the scaled derivatives through order $n+1$ of $\Psi'-1/R_\infty$ are $O(M^{-1})$, uniformly in a strip of fixed width. Since $g-c$ decays with all its derivatives on strips, the reflection rule differs from $-2c-\overline{\Psi(-\bar w)}$ by a rapidly decreasing function at infinity, also after taking any of these finitely many scaled derivatives. The same bounds therefore hold on the other side. Taking reciprocals gives the bounds for $R-R_\infty$. For $V=Q\circ\Psi$, integration by parts in the compactly supported Laplace integral, followed by the chain rule, gives arbitrary powers of decay for these scaled derivatives throughout the strip. Apply Cauchy's estimate on a shorter strip to each of the finitely many derivatives in the norm $X$. The resulting factor for $k$ further derivatives is bounded by $C k! A^k$ uniformly on the blocks. The decay just proved makes the weighted square sum finite, which gives \eqref{analytic11}.

For $Z_k=\partial_y^k U/k!$, $k\ge1$,
\begin{equation}\label{analytic13}
(\partial_\sigma+dy\partial_y+\mathcal L_0+dk) Z_k
  =\mathcal N'(U)Z_k+
   \sum_{\substack{i+j+l=k\\ i,j,l<k}}\mathcal N(Z_i,Z_j,Z_l).
\end{equation}
Here the sum contains the polarized nonlinearity. The terms in which one index is $k$ are exactly $\mathcal N'(U)Z_k$; the remaining terms have all indices strictly smaller than $k$. For positive gravity the same differentiation is performed without the dilation term $dk$ and the gravity term is retained in the linearized equation. By Lemma \ref{Lem.polar}, \eqref{analytic6} and \eqref{analytic13}, $e_k=E_\sigma(Z_k)$ satisfies
\begin{equation}\label{analytic14}
 e_k'\le C_S e_k+C_S
    \sum_{\substack{i+j+l=k\\ i,j,l<k}}
                      \big(e_i+(i+1)e_{i+1}\big)e_j e_l .
\end{equation}
For this argument we only need a finite number of differentiated equations at a time; all the differentiated norms are finite by the higher order estimates in Subsection \ref{S.feedback}. Choose $B$ large enough that $e_0\le B$ and $e_1\le B/4$. Increase $A_0\ge1$ to obtain strict upper bounds at the initial time from \eqref{analytic11}. We use
\begin{equation}\label{analytic16}
 \sum_{i+j+l=k}\frac{i+2}{(i+1)^2(j+1)^2(l+1)^2}
              \le \frac{C}{k+1}.
\end{equation}
Indeed at least one index is not less than $k/3$. If it is $i$, bound $(i+2)/(i+1)^2$ by $C/(k+1)$ and sum the two inverse squares. If it is $j$ or $l$, the inverse square at that index gives $C/(k+1)^2$, whereas the sum of $(i+2)/(i+1)^2$ up to $k$ is bounded by $C\log(k+2)$.

For $k\ge2$ we claim
\[
 e_k(\sigma)\le \frac{B(A_0 e^{C_1\sigma})^{k-1}}{(k+1)^2}.
\]
To prove this for orders up to any fixed integer, consider a first equality. In each term of \eqref{analytic14}, at least two of $i,j,l$ are positive. If $i+1=k$, the factor $e_{i+1}$ is controlled at the equality time itself. In all cases, after inserting the proposed bounds, the exponent of $A_0e^{C_1\sigma}$ in the product is at most $k-1$. By \eqref{analytic16} the sum is bounded by $CB^3(A_0e^{C_1\sigma})^{k-1}/(k+1)$. On the other hand, the derivative of the proposed upper bound is $C_1(k-1)$ times the bound. Since $(k+1)/(k-1)\le3$, we obtain a strict contradiction at the first equality for $C_1$ sufficiently large in terms of $C_S$ and $B$, independently of the number of differentiated equations. Multiplying by $k!$ and taking the supremum on the interval proves \eqref{Eq.factorial}.
\end{proof}

In the following calculation $z$ denotes the complexification of $y$ and $D=-\ii\partial_z$. Put
\begin{equation}\label{strip2}
R^\#(z)=\ol{R(\bar z)},\quad V^\#(z)=\ol{V(\bar z)},\quad
 G_+=\Pi_+|V|^2,\qquad H_+=\Pi_+(\bar R V+\bar V R).
\end{equation}
In the upper half-plane the four functions on the right are known from their real traces. When necessary the projections are defined modulo constants by subtraction at a fixed point. Taking differences of the two projections gives
\begin{equation}\label{strip3}
\begin{split}
 b&=dz-\ii(R^\# V-H_+),\qquad a=(D V^\#)V-D G_+,\\
 C&=(D V^\#)R+(D R^\#)V-D H_+,\\
 R_\sigma+bR_z&=(C+dp)R-\ii R R^\# V_z,\qquad
 V_\sigma+bV_z=d\alpha V+a R .
 \end{split}
\end{equation}
For positive gravity add $G_L(R-R_\infty)$ in the last equation. On compact intervals the known coefficients have bounded derivatives to all fixed orders, by the local projection estimate, the far kernel with one subtraction, and $p+\alpha<1$. For the constant in the first equation use $b(0)=0$. Let $M_0$ be larger than the interval in question and extend by zero
\begin{equation}\label{strip6}
r(y)=\exp(-A y^2-1/(M_0^2-y^2)),\qquad \omega_0=r-y r',
\end{equation}
By \eqref{e.sign}, $b/y$ is bounded below by a positive constant, and $b_y(0)=\lim_{y\to0}b(y)/y>0$ uniformly for large $\sigma$. On the support of $r$,
\[
 -r'/r=2Ay+\frac{2y}{(M_0^2-y^2)^2},\qquad
 \omega_0=r\left(1+2Ay^2+\frac{2y^2}{(M_0^2-y^2)^2}\right).
\]
On a fixed sufficiently small interval about zero use the lower bound of $b_y$, which holds uniformly there by the bound on $b_{yy}$. On its complement use $b/y\gtrsim1$ and increase $A$ to dominate the bounded negative part of $b_y$. The lower bounds for $a$ and $|R|$ on the compact interval also follow from \eqref{e.sign}. Therefore
\begin{equation}\label{strip7}
r b_y-b r'\ge 3c\omega_0,\quad a\ge c,\quad |R|\ge c\qquad
 (|y|\le M_0,\ \sigma\ge\sigma_0)
\end{equation}
Set $z_\lambda=y+\ii\lambda r(y)$, $\dot\lambda=c\lambda$, $U_\lambda=U(\sigma,z_\lambda)$. For a positive integer $K$ let
\begin{equation}\label{strip9}
B_\lambda=\sum_{j=0}^{K-1}\frac{(\ii\lambda r)^j}{j!}\partial_y^j U(\sigma,y),
 \qquad Z=U_\lambda-B_\lambda .
\end{equation}
With $\|Z\|_n=\|Z_1\|_{H^n}+\|Z_2\|_{H^{n+1/2}}$ we work first where $\|Z\|_n\le\lambda^2$, $K\ge3$. Taylor's formula in the equation gives a defect $O_K(\lambda^K)$ in $H^{n+1}$ for $B_\lambda$ with the moving time derivative. Also
\begin{equation}\label{strip10}
\left\|\partial_\lambda B_\lambda-
       \frac{\ii r}{1+\ii\lambda r'}\partial_y B_\lambda\right\|_{H^{n+2}}\le C_K\lambda^{K-1}.
\end{equation}
\begin{lem}\label{Lem.traceplus}
Let $K\ge3$. Assume $U$ is holomorphic up to the curve $z_\lambda$ and $\|Z\|_n\le\lambda^2$ on this curve and on all the intermediate curves. Then for the remainder in \eqref{strip9},
\begin{equation}\label{strip11}
\|\Pi_+ Z\|_{H^{n+2}}\le C_K\lambda^K.
\end{equation}
\end{lem}
\begin{proof}
Fix $\sigma$. The equation in $\lambda$ has leading coefficient $\ii p_1+q_1$ with
\begin{equation}\label{strip12}
p_1=\frac{r}{1+\lambda^2 r'^2}\ge0,\qquad q_1=\lambda r'p_1 .
\end{equation}
Integrating by parts in the Taylor remainder in $\lambda$ and using the bounded $L^2$ norm on the support of $r$ gives
\begin{equation}\label{strip13}
\|Z\|_{H^{-K-1}}\le C_K\lambda^K .
\end{equation}
In fact $\partial_\lambda U_\lambda=(\ii p_1+q_1)\partial_y U_\lambda$. Iterating this identity $K$ times gives a differential operator of order at most $K$ with smooth coefficients supported in the interval. Moving its derivatives to the spatial test function proves the negative norm bound for the integral Taylor remainder. In the projected equation the off-diagonal operator $\Pi_+l\partial_y\Pi_-$ for $l=\ii p_1+q_1$ maps $H^{-K-1}$ to $H^{n+2}$ uniformly for small $\lambda$: after inserting the Sobolev weights its Fourier kernel is bounded by
\[
 C\langle\xi\rangle^{n+2}\langle\eta\rangle^{K+2}
     |\widehat l(\xi-\eta)|\,\mathbf 1_{\xi>0>\eta}.
\]
Since $|\xi-\eta|=|\xi|+|\eta|$ on the support, this kernel is square integrable by the uniform smoothness and compact support of $l$. On positive frequencies the leading operator $\ii p_1\partial_y$ has nonpositive real part up to an order-zero commutator: pair it after differentiation with $\Pi_+Z$ using $|D|^{1/2}$ and $p_1\ge0$. The real transport term $q_1\partial_y$ costs only a lower order norm by integration by parts. The other differentiated terms have the same bound by smoothness of the coefficients. Together with \eqref{strip10} and \eqref{strip13}, the resulting inequality for $\|\Pi_+ Z\|_{H^{n+2}}$ has right hand side at most $C_K(\|\Pi_+ Z\|_{H^{n+2}}+\lambda^{K-1})$. The initial remainder vanishes at $\lambda=0$, so integration gives \eqref{strip11}.
\end{proof}

We write $\partial_\bullet=\partial_\sigma+c\lambda\partial_\lambda$ and set
\begin{equation}\label{strip15}
u+\ii j=\frac{b(\sigma,z_\lambda)-\ii c\lambda r}{1+\ii\lambda r'} .
\end{equation}
\begin{lem}\label{Lem.curve}
Assume \eqref{strip7} and the hypotheses of Lemma \ref{Lem.traceplus}. For $0<\lambda$ sufficiently small there is an energy $E$ satisfying \eqref{strip20}, with $\dot E=\partial_\bullet E$ and $C$ independent of $K$.
\end{lem}
\begin{proof}
We first verify the sign of the imaginary transport coefficient. The uniform Sobolev bounds on all intermediate curves, together with the identity $\partial_\lambda U_\lambda=\ii r(1+\ii\lambda r')^{-1}\partial_y U_\lambda$, give Taylor's formula at each $y$, with the second order remainder bounded by $C\lambda^2r(y)^2$. The same bound holds for $b$ by its holomorphic expression in \eqref{strip3}. In choosing the upper bound for $\lambda$, we may decrease it after fixing $K$ so that the low norms of all the Taylor polynomials are bounded by twice the corresponding fixed low-order bounds on the real line. Taking the imaginary part in \eqref{strip15} gives
\[
 j=\frac{\Ima b(\sigma,z_\lambda)-\lambda r'\Rea b(\sigma,z_\lambda)-c\lambda r}{1+\lambda^2(r')^2}
  =\frac{\lambda(rb_y-br'-cr)+O(\lambda^2(r+|r'|))}{1+\lambda^2(r')^2}.
\]
Since $r+|r'|\lesssim\omega_0$, by \eqref{strip7} the error is absorbed by $c\lambda\omega_0$ for sufficiently small $\lambda$. In particular the estimate remains valid near the endpoints where $r$ vanishes. The differences of the other holomorphic coefficients are bounded by $C\lambda r$, and replacing $1+\ii\lambda r'$ by $1$ costs $C\lambda|r'|$. Thus, with $a$ now including $G_L$,
\begin{equation}\label{strip16}
j\ge c\lambda\omega_0,\qquad
 |T-|R|^2|+|a_\lambda-a|\le C\lambda\omega_0,\qquad
 T=\frac{R(\sigma,z_\lambda)R^\#(z_\lambda)}{1+\ii\lambda r'} .
\end{equation}
We use Lemma \ref{Lem.traceplus} to estimate the positive frequencies. Set $U_1=\partial_y^n Z_1$, $X_1=\partial_y^n Z_2$. Subtract the equation for the Taylor polynomial from \eqref{strip3} on the moving curve. In the difference of the transport terms, use the transport coefficient of $U_\lambda$ on $Z$; the remaining term has a factor $Z$ multiplying a derivative of $B_\lambda$. The same decomposition applies to the product containing $V_z$ in the first equation. The coefficient $a=(DV^\#)V-DG_+$ depends on the unknown velocity but not its derivative, so in the second equation the highest derivative of $Z_1$ occurs only in the product $a_\lambda Z_1$, where $a_\lambda$ includes gravity. All differentiated coefficients involving $Z_2$ in that equation require at most $n+1/2$ derivatives of $Z_2$. Using the product estimates on the fixed compact interval, the differentiated equations become
\begin{equation}\label{strip17}
\begin{split}
 (\partial_\bullet+(u+\ii j)\partial_y) U_1&=-\ii T\partial_y X_1+f_1,\\
 (\partial_\bullet+(u+\ii j)\partial_y) X_1&=a_\lambda U_1+f_2,\\
 \|f_1\|_{L^2}+\|f_2\|_{H^{1/2}}&\le C\|Z\|_n+C_K\lambda^K .
 \end{split}
\end{equation}
Here $C_K\lambda^K$ comes from the Taylor defect. For these estimates the norms through order $n+2$ of the Taylor polynomials on the compact interval are bounded by a constant independent of $K$ by taking the upper bound for $\lambda$ sufficiently small after fixing $K$.

With $g=|R|^2/a$ on the real line take
\begin{equation}\label{strip18}
E=\int \bigl(|U_1|^2+\Rea(\ii g\bar X_1 X_1')\bigr)\dd y+
 C_0\left(\|Z_1\|_{H^{n-1}}^2+\|Z_2\|_{H^n}^2\right).
\end{equation}
Extend $g$ smoothly as a positive function beyond the support of $r$. All coefficients used in this energy estimate can be restricted to a fixed enlargement of that support, since $Z$ vanishes outside. For $l=g$ or $j$, write $W=\Pi_-W+\Pi_+W$, where $W=U_1$ or $X_1$. The diagonal negative-frequency term satisfies
\[
 \Rea\int\ii l\overline{\Pi_-W}(\Pi_-W)'\dd y
 \ge\int l|\Lambda^{1/2}\Pi_-W|^2\dd y-C\|W\|_{L^2}^2
\]
by the commutator estimate for $\Lambda^{1/2}$ with a smooth coefficient. In each cross term with a positive frequency factor, move the derivative onto that factor or onto $l$. By \eqref{strip11}, $\|\Pi_+ W\|_{H^1}\le C_K\lambda^K$. In replacing $\Lambda^{1/2}\Pi_-W$ by $\Lambda^{1/2}W$ in the integral on the right, bound the cross term by moving one half derivative:
\[
 |\langle \Pi_-W,\Lambda^{1/2}(l\Lambda^{1/2}\Pi_+W)\rangle|
 \lesssim \|W\|_2\|\Pi_+W\|_{H^1}.
\]
Together with the corresponding bound for the positive-frequency diagonal term, this gives
\begin{equation}\label{strip19}
\Rea\int\ii l\bar W W'\dd y
 \ge\int l|\Lambda^{1/2}W|^2\dd y-C\|W\|_{L^2}^2-C_K\lambda^{2K}.
\end{equation}
Since $g$ is positive and bounded above and below on the support, choose $C_0$ large enough to obtain coercivity of \eqref{strip18} up to the last error in \eqref{strip19}. The upper bound follows by $H^{1/2},H^{-1/2}$ duality.

We explain the cancellation at the highest order. Differentiating the second term of \eqref{strip18}, the contributions from $X_{1,\bullet}$ can be written as $2\Rea\int\ii g\overline{X_{1,\bullet}}X_1'$ plus a term with $g_y$ and the term containing $g_\bullet$. For real transport $-uX_1'$, the first integrand is purely imaginary; the term with $g_y$ and that containing $g_\bullet$ are bounded by $C\|X_1\|_{H^{1/2}}^2$ by duality. For transport $-\ii jX_1'$ the highest term is $-2\int gj|X_1'|^2$. In the first energy term the corresponding transport contributes $-2\Rea\int\ii j\bar U_1 U_1'$; by \eqref{strip19} this is at most $-2\int j|\Lambda^{1/2}U_1|^2+C\|U_1\|_2^2+C_K\lambda^{2K}$. The leading mixed terms from the two equations in \eqref{strip17} combine as
\begin{equation}\label{strip21}
2\Rea\int\ii (g\ol{a_\lambda}-T)\bar U_1 X_1'\dd y
 \le\int gj|X_1'|^2\dd y+C\|U_1\|_{L^2}^2.
\end{equation}
In fact \eqref{strip16} gives $|g\ol{a_\lambda}-T|\le C\lambda\omega_0$ and hence $|g\ol{a_\lambda}-T|^2\lesssim j$, including at points where $j=0$. The terms containing $f_1,f_2$ cost at most $C\|Z\|_n^2+C_K\lambda^{2K}$ by \eqref{strip17} and duality. In the two lower order energy terms the derivative of $Z_2$ in the first equation costs at most $\|Z_2\|_{H^n}$, and the derivative of the coefficient $a_\lambda$ in the second costs at most $\|Z\|_n$ by the product estimates used in \eqref{strip17}. The complex transport terms have the same nonpositive sign up to the errors in \eqref{strip19}, with $W$ replaced by the lower derivatives. Combining these bounds and using coercivity yields
\begin{equation}\label{strip20}
c_1\|Z\|_n^2-C_K\lambda^{2K}\le E\le C\|Z\|_n^2,\qquad
 \dot E\le C E+C_K\lambda^{2K}.
\end{equation}
The constant $C$ is independent of $K$.
\end{proof}

\begin{proof}[Proof of Lemma \ref{e.analytic}]
Lemma \ref{Lem.factorial} proves the first assertion. Take $\sigma_0$ large enough for \eqref{strip7} to hold and fix an arbitrary $\sigma_1>\sigma_0$. We choose
\[
 \lambda(\sigma)=\lambda_* e^{c(\sigma-\sigma_1)},\qquad \sigma_0\le\sigma\le\sigma_1,
\]
where $\lambda_*>0$ will be independent of $\sigma_1$. By Lemma \ref{Lem.factorial}, if $\lambda_*$ is small, the solution at $\sigma_0$ is holomorphic on a neighborhood of the closed region between the real line and this curve. The initial Taylor error is $O_K(\lambda(\sigma_0)^K)$. Take $K\ge3$ such that $2Kc>C$ in \eqref{strip20}. Integration of \eqref{strip20} gives, while the holomorphic extension and the bootstrap bounds are available,
\begin{align}
 E(\sigma)&\le e^{C(\sigma-\sigma_0)}E(\sigma_0)
 +C_K\lambda(\sigma)^{2K}\int_{\sigma_0}^{\sigma}e^{-(2Kc-C)(\sigma-s)}\dd s
 \le C_K'\lambda(\sigma)^{2K},\label{Eq.curveint}\\
 \|Z(\sigma)\|_n&\lesssim_K\lambda(\sigma)^K\le\tfrac12\lambda(\sigma)^2 .
\end{align}
For the homogeneous term use $e^{C(\sigma-\sigma_0)}\lambda(\sigma_0)^{2K}=\lambda(\sigma)^{2K}e^{-(2Kc-C)(\sigma-\sigma_0)}$. We take $\lambda_*$ small depending on $K$ so that the last inequality holds. Applying the calculation with $\lambda$ replaced by $s_0\lambda$, for every $0<s_0\le1$, gives the same strict bound on all intermediate curves up to the common time of the bootstrap.

We prove that the curves are reached up to $\sigma_1$. Suppose there is a first obstruction at a finite time $\sigma_*\le\sigma_1$. By Lemma \ref{Lem.factorial}, there is an open strip about the real axis with fixed positive width up to a time strictly larger than $\sigma_*$. Thus we need only consider a compact part of the top curve at positive distance from this strip. On this part, by \eqref{strip16} there is a strict positive lower bound for the normal velocity of $b$ relative to that of the curve. Indeed, for $F(\sigma,z)=\Ima z-\lambda(\sigma)r(\Rea z)$, on the curve
\[
 \partial_\sigma F+\Rea b\,\partial_{\Rea z}F+\Ima b\,\partial_{\Ima z}F
 = (1+\lambda^2(r')^2)j>0 .
\]
Since $\sigma_*$ is finite and $r$ is bounded below on the compact part, the lower bound is uniform for $\sigma$ sufficiently close to $\sigma_*$ from below. The simultaneous bounds on all intermediate curves give uniform bounds for $U$ and its first two complex spatial derivatives throughout the region below this part of the top curve, by Sobolev embedding and the chain rule for $z_\lambda$. The known coefficients $R^\#,V^\#,G_+,H_+$ of \eqref{strip3} are holomorphic at positive height. On a fixed compact subset of the open upper half-plane containing this part of the curve, they and their derivatives are bounded and continuous in time also on a finite interval past $\sigma_*$, by the real solution and the projection formulas.

We give the local continuation argument, since a shrinking disk at a fixed center would not suffice to reach an expanding curve. Choose a point on the top curve at a time $\sigma'<\sigma_*$ close to $\sigma_*$, and a disk of small radius $\rho$ inside the region, with its center at distance $\rho+\epsilon$ from the point along the inward normal. The radius $\rho$ can be chosen independently of $\sigma'$ and $\epsilon>0$ sufficiently small, by the uniform curvature bound and the positive distance to the real line. Translate the center with the constant complex velocity $b$ evaluated at the initial center. In the coordinates of this moving disk, the first order coefficient in \eqref{strip3} is
\[
 \begin{pmatrix} b-b(\sigma',z_c)& \ii R R^\#\\0&b-b(\sigma',z_c)\end{pmatrix},
\]
where $z_c$ denotes the initial center. Replace the second component of the unknown by $H V$, with $H>0$ fixed large. The off-diagonal entry then becomes $\ii R R^\#/H$. We may make its norm arbitrarily small on these disks by increasing $H$.

Here are the estimates giving uniform time of existence on such disks. For holomorphic functions of the disk variable write $\|f\|_l=\sum_{k\ge0}|f_k|l^k$ for the Taylor coefficients about the moving center. The uniform bound of the first spatial derivative on the initial disk gives
\[
 \|U(\sigma',z_c+\cdot)-U(\sigma',z_c)\|_\rho
 \lesssim \|U(\sigma',z_c+\rho e^{\ii\theta})-U(\sigma',z_c)\|_{H^1(\mathbb T)}
 \lesssim \rho .
\]
The first inequality follows by Cauchy--Schwarz on the circle Fourier coefficients. It also holds for the known coefficients and for the weighted unknown $(R,HV)$ with a constant depending on $H$. In particular the estimate is uniform as $\epsilon\downarrow0$. The norm is an algebra norm. Choose a speed $v>0$ smaller than a fixed fraction of the positive relative normal velocity. First choose $H$ large, and then $\rho$ small, so that the matrix above in the weighted unknown has norm less than $v/4$ at the initial time. By continuity of the known coefficients, this norm remains below $v/2$ provided the weighted unknown remains sufficiently close, in the Taylor norm, to its initial center value and the time interval is sufficiently short.

We solve the local equations with radius $l=\rho-v(\sigma-\sigma')$. For the weighted unknown, denoted temporarily by $W$, the coefficient estimates give
\begin{equation}\label{strip5}
 \frac{\dd^+}{\dd\sigma}\|W-W(\sigma',z_c)\|_l
 \le -\tfrac v2\|\partial_z W\|_l+C_H .
\end{equation}
To verify this inequality, multiply the equations for the Taylor coefficients by $l^k$ and sum; differentiation of $l^k$ gives exactly $-v\|\partial_z W\|_l$, and products are bounded by convolution of the absolute coefficients. The zeroth order terms in \eqref{strip3} are polynomials in the unknowns with bounded known coefficients on the disk, so they contribute at most $C_H$ in this ball of the algebra. This argument first applies to the equations truncated at degree $N$, with the products projected to degrees at most $N$; the projections do not increase the coefficient norm. The initial variation is $O_H(\rho)$. Taking first $\rho$ sufficiently small and then a time $h>0$ sufficiently short, with $vh<\rho/4$, makes the variation strictly smaller than the bound required in deriving \eqref{strip5}. The constants and $h$ do not depend on $N,\epsilon$ or $\sigma'$ near $\sigma_*$. The polynomial solutions converge along a subsequence on every strictly smaller moving disk by the uniform bounds and the equation. The same coefficient estimate on smaller disks for their difference (or for the difference of two analytic solutions) gives uniqueness, by reducing the radius at a speed exceeding the first order coefficient norms over a short time. Thus these disks give a holomorphic solution for a uniform short time.

We verify that the translated, shrinking disks extend above the desired curve. Restrict further to a smaller time $h$ independent of $\sigma'$ and $\epsilon$. If $n_c$ is the outward unit normal at the initial point of the top curve, the relative outward velocity of the disk center is at least a positive constant: replacing the coefficient at the point by its value at the center changes the velocity by at most $C(\rho+\epsilon)$. We decrease $\rho$ so that this error is less than one quarter of the relative normal velocity bound. For the top point at the same real abscissa at time $\sigma'+s$, its distance to the translated center is at most
\[
 \rho+\epsilon-2vs+C s^2/\rho \qquad (0\le s\le h),
\]
after decreasing $v$ if necessary. This follows by expanding the Euclidean distance about the vector $(\rho+\epsilon)n_c$; the linear term is the normal component of the velocity of the top point minus that of the center. Choose $h$ so that $Cs^2/\rho\le vs/2$ in this interval. For $\epsilon<vh/16$, the distance is strictly less than $\rho-vs$ for $h/4\le s\le h$. Hence the disks contain these top points in their interiors throughout this smaller time interval. This argument is uniform on the compact subarc.

For gluing the disk solutions, take disk centers spaced sufficiently closely along that arc and in a finite chain of interior disks reaching the real strip. The radii can be taken bounded below by a fixed positive number on this compact set. At the initial time the disks at consecutive centers have an overlap containing a disk of fixed smaller radius. By decreasing $h$ so that the translation distances and losses of radius are sufficiently small, these overlap disks persist for $0\le s\le h$. The local equations on consecutive disks have the same known coefficients. Analytic uniqueness on the persistent overlap and the identity theorem in the spatial variable give agreement wherever the two disks intersect. The chain agrees with the solution in the real strip by the same uniqueness. For completeness, the disk whose center is initially on the inward normal at distance $\rho+\epsilon$ from a point of the curve also contains the normal segment from the corresponding new top point to distance $\rho/2$ below it, for $h/4\le s\le h$. Indeed the distance estimate above is strict at the top point, and at the other end of the segment the distance is at most $\rho/2+\epsilon+C h$, which is strictly less than $\rho-vh$ for small $h$. Convexity of a disk gives the assertion between the two ends. Use compactness of the subarc and time interval to take finitely many sufficiently close centers with these strict margins, covering this entire inner collar of the new top. The portion below the collar at positive height is covered by smaller interior disks: their centers can be taken in the old region at distance at least $\rho/4$ from its top, since the top moves by $O(h)$. Choose their radii less than $\rho/8$ and also less than half their distance to the real line. With centers spaced by less than one quarter of those radii, they still cover this portion upon translation and shrinking if $h$ is sufficiently small relative to the radii. Overlap with the top disks on the inner collar and with the real strip at the bottom is maintained. All the choices here are on a compact set at a fixed finite obstruction time and independent of the small distance $\epsilon$ to tangency. We may take $\sigma'=\sigma_*-h/2$ by decreasing $h$ to stay in the time interval under consideration. The construction then supplies a neighborhood of the closed region at and slightly beyond $\sigma_*$. It agrees with the old continuation for $\sigma<\sigma_*$ by uniqueness. The strict bounds in \eqref{Eq.curveint} persist across $\sigma_*$ by continuity on the compact set of intermediate curves, using Taylor's formula in the finite-time real strip for intermediate heights tending to zero. This contradicts the first obstruction.

We have proved holomorphic extension up to the curve $z=y+\ii\lambda_* r(y)$ at $\sigma_1$. To obtain disks of a common positive radius around points of a given real compact interval, choose $M_0$ in \eqref{strip6} strictly larger than that interval. The minimum of $r$ on a slightly larger compact interval is positive. The region below the curve and the original holomorphic half-plane therefore contain disks of a fixed positive radius about the points in question, independently of $\sigma_1$. This proves the second assertion.
\end{proof}

\endgroup

% ---------------------------------------------------------------------

\begin{lem}\label{Lem.select}
For every sufficiently large $L_0$ the symmetric manifold \eqref{Eq.graph} contains data of the form \eqref{Eq.initial}. The corresponding solution is real analytic for $0\le t<1$.
\end{lem}
\begin{proof}
Approximating one pair on the manifold does not in general preserve the $N$ range conditions. Fix $r_0>0$ so small that the family $\{Ja:|a|\le r_0\}$ lies in the small ball of data. For each sufficiently large $L_0$, Lemma \ref{e.entire} applied to the corresponding compact family gives data of the form \eqref{Eq.initial} with conformal traces
\begin{equation}\label{Eq.familyanalytic}
 (R,V)(0)=(R^\circ,V^\circ)(0)+Ja+e(a),\qquad
 \sup_{|a|\leq r_0}\|e(a)\|_{\mathcal Y}\leq\epsilon,
\end{equation}
where $e$ is continuous on the closed ball and $\epsilon>0$ can be arbitrarily small.

Since $\Pi J=I$, $(I-J\Pi)e(a)\in\ker\Pi$. Take $\epsilon$ small enough that this term lies in the domain of $a_{L_0}$. The decomposition
\[
 Ja+e(a)=(I-J\Pi)e(a)+J(a+\Pi e(a))
\]
and \eqref{Eq.graph} show that the data in \eqref{Eq.familyanalytic} belong to the manifold if and only if
\begin{equation}\label{Eq.brouwerdata}
 a=a_{L_0}((I-J\Pi)e(a))-\Pi e(a).
\end{equation}
By \eqref{Eq.decaypert},
\[
 \sup_{|a|\leq r_0}|a_{L_0}((I-J\Pi)e(a))-\Pi e(a)|
 \leq CL_0^{-\theta}+C\epsilon .
\]
Take $L_0$ large so the first term is at most $r_0/2$, and then $\epsilon$ small so the second is at most $r_0/2$. The right hand side of \eqref{Eq.brouwerdata} is a continuous self-map of the closed ball. By Brouwer's fixed point theorem, \eqref{Eq.brouwerdata} has a solution. Lemma \ref{e.analytic} then gives analyticity of the corresponding solution on each compact subinterval of $[0,1)$.
\end{proof}

\begin{lem}\label{Lem.reconstruct}
Let $(R,V)$ solve \eqref{Eq.RV} with the data in \eqref{Eq.graph} and satisfy \eqref{Eq.decaypert}. In physical variables $z_\zeta=1/\widehat R$ and $z_t=-\widehat Q/\widehat R$ recover a solution of \eqref{Eq.Euler} for $t<1$. The pressure is positive and the Taylor coefficient satisfies \eqref{Eq.phnormal} and \eqref{Eq.Taylor}.
\end{lem}
\begin{proof}
We give the reconstruction for symmetric data. On $\zeta=i\xi$ put
\begin{equation}\label{Eq.phdef}
 \widehat N=\Pi_-|\widehat V|^2,\qquad
 \widehat Q=\Pi_-(\cl{\widehat V}\widehat R+\cl{\widehat R}\widehat V),\qquad
 i\widehat B=\widehat Q-\cl{\widehat V}\widehat R,
\end{equation}
where $\Pi_-$ denotes projection onto negative frequencies. In the nonsymmetric case add the imaginary constant in $\widehat Q$ which gives $\widehat B(0)=0$. By \eqref{Eq.phdef}, the calculation in Lemma \ref{Lem.neg} gives
\begin{align}
 \widehat R_t+\widehat Q\widehat R_\zeta&=\widehat Q_\zeta\widehat R,\label{Eq.phR}\\
 \widehat V_t+\widehat Q\widehat V_\zeta&=\widehat R\widehat N_\zeta+
             (g_{\rm ref}/C_\infty)(\widehat R-C_\infty).\notag
\end{align}
We first recover the conformal map. By \eqref{e.sign} and \eqref{Eq.reconstruct}, the two boundary functions $\widehat R$ and $\widehat V$ are bounded uniformly in $t$, and for each $t<1$ we have $\rr\widehat R\ge c_t>0$. Moreover, $|\widehat R|\le C\rr\widehat R$ on the boundary uniformly in $t$. The Poisson extensions are holomorphic by their nonpositive Fourier support. The same sector bound and positivity hold in $\HH$ by the Poisson formula. In addition, averaging the boundary lower bound $c((1-t)^d+|\xi|)^p$ over an interval of size $\Re\zeta$ on which $|\xi|\gtrsim |\zeta|$ gives $\rr\widehat R\gtrsim ((1-t)^d+|\zeta|)^p$ for $|\zeta|\le1$; away from zero $\rr\widehat R\gtrsim1$. The interval has Poisson mass bounded below by a positive constant. Thus $z_\zeta=1/\widehat R$ is holomorphic, and $\rr z_\zeta\ge c>0$ in $\HH$ uniformly in $t$. Integrating this last inequality along a line segment in the half-plane gives
\[
 |z(t,\zeta)-z(t,\zeta')|\ge c|\zeta-\zeta'|.
\]
In particular the primitive is one-to-one and proper on the closed half-plane. The boundary coordinate $x_1=\operatorname{Im} z(t,i\xi)$ is strictly increasing since $\partial_\xi x_1=\rr z_\zeta\ge c$. Its range is the real line, and the boundary is a graph. The image of $\HH$ is the component on the fluid side of the graph.

By the first equation of \eqref{Eq.phR},
\[
 \partial_t(1/\widehat R)=\partial_\zeta(-\widehat Q/\widehat R).
\]
Since $\widehat B(t,0)=0$, the integration constant for $z$ can be chosen as in the first formula below so that $z_t=-\widehat Q/\widehat R$. Define the pressure by
\begin{equation}\label{eq.pressure}
 z(t,0)=\int_t^1\cl{\widehat V(t',0)}\dd t',\qquad
 P(t,z(t,\zeta))=\rr\widehat N-\tfrac12|\widehat V|^2+
                   (g_{\rm ref}/C_\infty)\rr\zeta .
\end{equation}
On the boundary, \eqref{Eq.phdef} gives $z_t+\widehat Bz_\xi=-\cl{\widehat V}$. In the convention $z=-x_2+i x_1$, the right hand side is exactly the complex form of the physical velocity, so this identity gives the kinematic condition. By holomorphy of $\widehat V\circ z^{-1}$ the velocity is divergence free and irrotational. For a fluid particle we have
\[
 \frac{\dd\zeta}{\dd t}=\widehat Q-\cl{\widehat V}\widehat R.
\]
In the complex convention just specified, $-\partial_2P-i\partial_1P=2\partial_zP$. Differentiating the pressure in \eqref{eq.pressure} and using the second equation of \eqref{Eq.phR}, we get
\[
 \frac{\dd\widehat V}{\dd t}
 =\widehat R(\widehat N_\zeta-\cl{\widehat V}\widehat V_\zeta)
      +(g_{\rm ref}/C_\infty)(\widehat R-C_\infty)
 =2\partial_zP-g_{\rm ref}.
\]
This is the momentum equation.

The pressure vanishes on $\zeta=i\xi$, since $2\rr\widehat N=|\widehat V|^2$ there. In the interior $2\rr\widehat N=\mathcal P(|\widehat V|^2)$ and $\widehat V=\mathcal P\widehat V$; the strict variance inequality in Lemma \ref{Lem.signP} gives $P>0$, also when $g_{\rm ref}=0$. Differentiating that variance at the boundary in the inward conformal direction gives $\mathcal A(\widehat V,\widehat V)$, and the inward normal derivative in the physical variables is obtained by multiplying by $|\widehat R|$. Hence
\begin{equation}\label{Eq.phnormal}
 -\p_{\bf n} P=|\widehat R|\big(\mathcal A(\widehat V,\widehat V)+g_{\rm ref}/C_\infty\big).
\end{equation}
For $|\xi|\le1$ the estimates of Subsection \ref{S.ener} give
\begin{equation}
 |\widehat R|\asymp ((1-t)^d+|\xi|)^p,\qquad
 \mathcal A(\widehat V,\widehat V)\asymp ((1-t)^d+|\xi|)^{2\alpha-1}.
\end{equation}
Along the boundary $\partial_\xi x_1=\rr(1/\widehat R)\asymp ((1-t)^d+|\xi|)^{-p}$ by the sector bound. Since $|z(t,0)|\lesssim (1-t)^\beta$ from \eqref{eq.pressure}, integration gives
\[
 (1-t)^\beta+|x_1|\asymp ((1-t)^d+|\xi|)^\nu
\]
in the core. Thus $p+2\alpha-1=\nu(2q-1)$ gives the inner bound in \eqref{Eq.Taylor}. Away from the core, $|\widehat R|\asymp1$ and the difference integral is comparable to $\langle\xi\rangle^{-2}$. The lower bound follows by integration over two fixed intervals on which the velocities are separated. This proves \eqref{Eq.Taylor}.
\end{proof}

\begingroup
\let\ii\relax \newcommand{\ii}{\mathrm i}
\let\pu\relax \newcommand{\pu}{\mathfrak u}
\let\ssigma\relax \newcommand{\ssigma}{\varsigma}
\let\T\relax \newcommand{\T}{\mathcal T}
\let\hz\relax \newcommand{\hz}{\widehat}
\def\ssigma{\sigma}\def\cdotb{\bullet}
\begin{lem}\label{Lem.farfield}
For the solution in Lemma \ref{Lem.reconstruct} the height at infinity is constant and \eqref{Eq.Vfar} holds uniformly in $t$. For the symmetric data of Lemma \ref{Lem.select} we have
\begin{equation}\label{Eq.height}
 \sup_{0\le t<1}|\eta(t,x_1)-c|\lesssim\langle x_1\rangle^{-2}.
\end{equation}
\end{lem}
\begin{proof}
We derive the far-field bounds in the physical variables. For $F=|\xi|\ge4(1+L_0)$ we distinguish the estimates before improving the decay. By \eqref{e.pointwise}, after rescaling we have
\[
 |\widehat R|\lesssim1,\qquad
 |\widehat V|\lesssim F^{-2+\iota}.
\]
If $\iota=1$, \eqref{grav_point6} also gives $|\widehat R-C_\infty|\lesssim F^{-1}$. The bounds hold for scaled derivatives through the orders in Lemma \ref{e.point}; for smooth data each fixed higher order follows by the same integration of the $J^j$ equations in \eqref{grav_point4}--\eqref{grav_point9}, using the higher order bounds in Lemma \ref{Lem.diff}. The constants may depend on the order. In particular, for $\iota=0$ we do not need a bound of order $F^{-1}$ for $\widehat R-C_\infty$ at this stage.

In computing $\widehat C$, subtract $C_\infty$ from $\widehat R$ inside $\mathcal A$. In either case $(\widehat R-C_\infty)\widehat V$ and $|\widehat V|^2$ are bounded in $L^1$ uniformly in $t$: for $\iota=0$ use boundedness of $\widehat R$ and the $F^{-2}$ bound on $\widehat V$; for $\iota=1$ use both $F^{-1}$ bounds. The part of the differentiated projection outside the neighboring interval is then bounded by $CF^{-2}$, and taking scaled derivatives costs only a constant for each fixed order. On the neighboring interval the products and their scaled derivatives are $O(F^{-2})$ and the differentiated projection costs $F^{-1}$. The local product containing $\partial_\xi\widehat V$ is also $O(F^{-2})$. Thus
\[
 F^j(|\partial_\xi^j\widehat C|+|\partial_\xi^j\widehat a|)\lesssim_j F^{-2}.
\]
For $\widehat B$ use the Cauchy--Schwarz inequality on the distant part of the projection of $\widehat R\widehat V$ and the scaled estimates on the neighboring interval. The gauge constant in the symmetric case vanishes. In the nonsymmetric case it is bounded, since, with $l=(1-t)^d$,
\begin{equation}
 |\bar{\widehat V}\widehat R|\lesssim(l+|\xi|)^{1-s},\qquad
 |\partial_\xi(\bar{\widehat V}\widehat R)|\lesssim(l+|\xi|)^{-s}\quad(|\xi|<1).
\end{equation}
Subtract the value at zero for $|\xi|\le l$ and integrate directly for $l<|\xi|\le1$. This gives $|\widehat B|\lesssim1$, and the identity for $\partial_\xi\widehat B$ gives $F^j|\partial_\xi^j\widehat B|\lesssim_j F^{-1}$ for $j\ge1$.

The boundary equations read
\begin{equation}\label{grav_phys8}
\begin{aligned}
\hz R_t+\hz B\hz R_\xi&=\hz C\hz R-\ii|\hz R|^2\hz V_\xi,\\
\hz V_t+\hz B\hz V_\xi&=\hz a\hz R+(g_{\rm ref}/C_\infty)(\hz R-C_\infty).
\end{aligned}
\end{equation}
The first right hand side and its scaled derivatives are $O(F^{-2})$. Since $\widehat B$ is bounded and $0\le t<1$, the characteristic through a point with sufficiently large $|\xi|$ stays in $|\xi'|\asymp F$ up to time zero. Integrating the first equation along such a characteristic from the initial $F^{-2}$ bound improves $\widehat R-C_\infty$ to $O(F^{-2})$. Commuting the first equation with $(\xi\partial_\xi)^j$, all extra terms have a coefficient obtained by differentiating $\widehat B/\xi$, bounded by $C_jF^{-1}$, and involve derivatives of $\widehat R-C_\infty$ of order at most $j$. Induction and Gronwall's inequality give the same improvement at each available order. Integrating the second equation, now with the improved bound on $\widehat R-C_\infty$, gives
\begin{equation}\label{grav_phys9}
F^j\big(|\partial_\xi^j(\hz R-C_\infty)|+
                |\partial_\xi^j\hz V|\big)\lesssim_j F^{-2}\qquad(j\ge0)
\end{equation}
up to the available order.

It follows that the height at infinity is constant. In fact $\partial_1\eta$ is bounded by the sector bound for $\widehat R$ and the boundary velocity is $O(\langle x_1\rangle^{-2})$ by \eqref{grav_phys9}. Here $|x_1|\asymp|\xi|$ for large $|\xi|$, since $z_\zeta$ is uniformly comparable to a constant outside the core and its integral on any fixed bounded interval is uniformly bounded by the integrability of $((1-t)^d+|\xi|)^{-p}$. Equation \eqref{Eq.kinematic} gives $|\eta(t,x_1)-\eta(0,x_1)|\lesssim\langle x_1\rangle^{-2}$ after integration in time. For the symmetric entire data the initial estimate $\eta(0,x_1)-c=O(\langle x_1\rangle^{-2})$ follows from \eqref{entire3} or directly from \eqref{Eq.initial}. For general data, integrating the decay of the initial conformal derivative in \eqref{Eq.cutdecay} and the initial norm gives $O(\langle x_1\rangle^{-1})$. Thus the graph retains the stated decay.
 
Both $\widehat V$ and $\widehat R-C_\infty$ now have $L^1\cap L^2$ boundary traces and nonpositive Fourier support, so their bounded holomorphic extensions are represented by the Cauchy integral. Indeed for either trace $f$, its Fourier transform vanishes for positive frequencies, and the Fourier formula for the Poisson extension agrees with
\[
 \frac1{2\pi}\int_\R\frac{f(i\xi)}{\zeta-i\xi}\dd\xi,\qquad \rr\zeta>0 .
\]
This follows first for smooth integrable transforms by the Laplace representation of $(\zeta-i\xi)^{-1}$ and then by $L^2$ approximation. Continuity at frequency zero implies the vanishing mean. In particular
\begin{equation}\label{Eq.Vint}
 \int_\R\widehat V(t,i\xi)\dd\xi=0,\qquad
 \int_{|\xi|\leq|\zeta|/2}|\xi\widehat V(t,i\xi)|\dd\xi\lesssim\log(2+|\zeta|).
\end{equation}
The same bounds hold for $\widehat R-C_\infty$. For either trace subtract $1/\zeta$ from the Cauchy kernel by the vanishing mean. Write $B=|\zeta|$. For $|\xi|\le B/2$, the difference of the kernels is bounded by $C|\xi|/B^2$, giving $CB^{-2}\log(2+B)$. For $|\xi|>B/2$ the subtracted constant term contributes $CB^{-2}$ by \eqref{grav_phys9}. If $\Re\zeta\ge B/4$, the remaining kernel is at most $4/B$ and gives the same bound. Otherwise $|\operatorname{Im}\zeta|\asymp B$. On $|\xi-\operatorname{Im}\zeta|\ge B/4$ use the kernel bound $4/B$; on the neighboring interval subtract the value of the trace at $\operatorname{Im}\zeta$. Its derivative is $O(B^{-3})$, and integration of the difference costs $CB^{-2}$. The integral of the constant against the Cauchy kernel over this symmetric interval is bounded independently of $\Re\zeta>0$. We obtain
\begin{equation}\label{Eq.Vfar}
 |\widehat V(t,\zeta)|\lesssim |\zeta|^{-2}\log(2+|\zeta|)\qquad (|\zeta|\ge2).
\end{equation}
The same bound for $\widehat R-C_\infty$ yields
\[
 |z_\zeta(t,\zeta)-1/C_\infty|\lesssim |\zeta|^{-2}\log(2+|\zeta|).
\]
Integrate radially on rays in the half-plane from a fixed large semicircle. The boundedness of $z$ on the fixed semicircle follows by integrating from $z(t,0)$: the sector and Poisson bounds for $\widehat R$ give $|z_\zeta|\lesssim 1+|\zeta|^{-p}$ there and along the radial segments, and $p<1$. Since the exterior decay bound is integrable in the radial variable, $z(t,\zeta)-\zeta/C_\infty$ is bounded uniformly at infinity. This affine remainder will also be used in the energy conservation proof.
\end{proof}

\begin{lem}\label{Lem.endtrace}
For the solution in Lemma \ref{Lem.reconstruct}, the rescaled fields satisfy \eqref{traceinc} up to the available orders. For $g_{\rm ref}\ge0$ and the data in Lemma \ref{Lem.select}, the terminal traces extend holomorphically to $|\xi'-\xi|<c|\xi|$ and satisfy \eqref{eq.modulus} for $0<|\xi|\le1$.
\end{lem}
\begin{proof}
To estimate the terminal trace at fixed physical conformal coordinate, put $J=y\partial_y$ and $\mathcal T=\partial_\sigma+dy\partial_y$. The identity $\mathcal T((1-t)^{d-\beta}R)=(1-t)^{d-\beta}(CR-\ii|R|^2 V_y-BR_y)$ and the second equation in \eqref{Eq.RV} imply
\begin{equation}\label{traceinc}
\begin{aligned}
|J^j\T \log((1-t)^{d-\beta}R)|&\lesssim_j Y^{-s/2},\\
 |J^j(\T-d\alpha)V|&\lesssim_j\pu(K^{-s}+Y^{-s/2}).
\end{aligned}
\end{equation}
Indeed $B/y=O(Y^{-s/2})$, $|R V_y|\lesssim Y^{-s}$ and the additional source is controlled by \eqref{Eq.gravity} and the bound for $R-R_\infty$. On $Y\le L$, $K\asymp Y$ and $\pu\lesssim Y^\alpha$. The same estimates hold after commuting $J^j$.

We next prove a complex estimate near each nonzero point of the terminal conformal boundary. We first work on bounded intervals, for both values of $\iota$. For $0<\xi\le F_0$ put $M=\xi e^{d\sigma}$, $y=M(1+\eta')$ and change the independent time by $d\sigma'=M^{-s}d\sigma$. Use $M^{-p}R,M^{-\alpha}V$ in a fixed neighborhood of $\eta'=0$. The dilation cancels and for $\iota=1$ the gravity term becomes
\begin{equation}
 (M/L)^{1-2\alpha}(M^{-p}R-M^{-p}R_\infty).
\end{equation}
Its constant part is $O((M/L)^{s-\alpha})$. For $\iota=0$ this term vanishes. In estimating the time derivative of the rescaled pressure coefficient, use
\begin{equation}
 M^{-\alpha}G_L |R(\sigma,Mx)-R_\infty|\lesssim M^{-s}(M^{-1}+|x|)^{\alpha-s}.
\end{equation}
The last factor is integrable near zero and against the distant kernel. We explain why the real coefficient bounds on a compact subinterval of $|\eta'|<1$ are uniform for all large $M$. The normalized fields and their spatial derivatives are bounded by \eqref{e.pointwise}, and the pressure and conformal factors have positive lower bounds by \eqref{e.sign}. In the projection estimates split into a neighboring interval and its complement as in the proof of Lemma \ref{Lem.farfield}. After rescaling, the mixed product and the velocity squared are bounded by $C(M^{-1}+|x|)^{1-s}$ and $C(M^{-1}+|x|)^{2\alpha}$, respectively, where $x=y/M$. At infinity the kernels of the differentiated or subtracted projections are $O(|x|^{-2})$. At the origin the subtraction in the drift, normalized by $B(0)=0$, is bounded by integrating the derivative bound $CM^s$ over $|x|\le M^{-1}$ and $C|x|^{-s}$ over $M^{-1}<|x|<1/4$. Both bounds are uniform because $s<1$. In particular $|B|\lesssim Y^{1-s}$, by performing the same splitting at scale $Y$. The normalized drift is $M^{s-1}B$, and the normalized pressure coefficient is $M^{1-2\alpha}a$. Their local spatial derivatives and the known holomorphic coefficients in \eqref{strip2} are bounded uniformly by these projection estimates and the local derivative estimates.

For the time derivative of the normalized pressure coefficient use its difference integral in $x$ and differentiate in $\sigma'$. The dilation cancels in the normalized velocity equation. From \eqref{e.pointwise}, \eqref{grav_point9}, the drift bound just proved, and the gravity estimate above,
\[
 |\partial_{\sigma'}(M^{-\alpha}V(\sigma,Mx))|
 \lesssim (M^{-1}+|x|)^{\alpha-s}.
\]
For gravity in the exterior $Y>L$, use \eqref{grav_point6} and the fact that $\alpha-s>-1$. The differentiated difference integral is uniformly integrable near $x=0$ since $\alpha-s>-1$, and at infinity since $2\alpha-s<1$. On the neighboring interval the same normalized equations bound the differentiated difference quotient. The time derivative of the normalized conformal factor is bounded by its equation. These estimates give a uniform bound for the time derivative of the energy weight.

We detail the short time version of the curve estimate. Follow the real transport with the center of an interval about $\eta'=0$ and change its half-width $l$ according to $l'=-Al$ in the new time. After recentering and division by $l$, the drift vanishes at the center and has derivative at least one for $A$ sufficiently large. Restrict to a time interval of fixed positive length on which the enlarged interval remains in the patch and $l$ is bounded above and away from zero. Its length depends only on the uniform coefficient bounds. Use \eqref{strip6} on the unit interval with fixed small $\lambda$; \eqref{strip7} holds uniformly. In this calculation use $K=1$ in \eqref{strip9}, subtracting the real trace, and assume a small fixed bound for $\|Z\|_n$ on all intermediate curves, instead of $\lambda^2$. The proof of Lemma \ref{Lem.traceplus} still applies: \eqref{strip10} is bounded and a single integration in $\lambda$ gives \eqref{strip13} with $K=1$, hence the positive frequency estimate is $O(\lambda)$ in $H^{n+2}$. The defect of the real trace in the equation on the curve is $O(\lambda)$ in $H^{n+1}$. Taylor's formula in $\lambda$ gives the second order error $O(\lambda^2r^2)$ in $b$, since the fixed bootstrap bound gives uniform low derivative bounds. Thus the endpoint sign in \eqref{strip16} and the cancellation in \eqref{strip21} hold unchanged (with no $\lambda$-velocity term in \eqref{strip15}). The proof of \eqref{strip20} gives
\begin{equation}
 \|Z(\sigma')\|_n\le C e^{C\sigma'}(\|Z(0)\|_n+\lambda).
\end{equation}
Take $\lambda$ small enough that this estimate is strictly below the fixed bootstrap bound on the short interval, simultaneously at all intermediate heights. The moving disk argument in the proof of Lemma \ref{e.analytic} applies: the strict outward relative velocity follows from \eqref{strip16}, and near the endpoints of the curve Lemma \ref{Lem.factorial} supplies a strip at every finite obstruction time. This proves extension up to the curves, rather than only an estimate assuming their existence. The time interval is independent of the initial radius, although the resulting radius may depend on it.

Choose a fixed $M_0>F_0$ so large that the remaining time $M_0^{-s}/(ds)$ is shorter than this uniform interval and the real transport displacement stays within the smaller patch. At the crossing $M=M_0$, Lemma \ref{e.analytic} gives a uniform positive radius in $y$ (on bounded crossing times use Lemma \ref{Lem.factorial}). Dividing this radius by the fixed $M_0$ gives a uniform positive radius in the patch variable. The crossing time is nonnegative since $\xi\le F_0$. The preceding estimate extends the fields on a disk of fixed positive radius about $\eta'=0$ up to the terminal time. Since the physical conformal coordinate there is $\xi(1+\eta')$, this is a disk of radius $c\xi$, with bounds $C\xi^p$ and $C\xi^\alpha$ for the physical conformal factor and velocity. For $\iota=1$ and $|\xi|$ large use physical time and patches of unit size. By \eqref{grav_phys9} and $\widehat a+g_{\rm ref}/C_\infty\gtrsim1$ all the coefficient bounds are uniform. In differentiating $\widehat a$ the only possible interior singularity is $O(((1-t)^d+|\xi|)^{\alpha-s})$ for $\widehat V_t$, uniformly locally integrable. The initial radii are uniform by reflection. Using the same finite number of steps proves the assertion at infinity. For $\iota=0$ we give the estimate at infinity separately below. In the middle region the terminal holomorphic extensions satisfy
\begin{equation}\label{eq.modulus}
 \sup_{|\xi'-\xi|<c|\xi|}\left(|\xi|^{-p}|\widehat R_T(\xi')|
        +|\xi|^{-\alpha}|\widehat V_T(\xi')|\right)\lesssim1,\qquad 0<|\xi|\le1 .
\end{equation}
Here the terminal extension is obtained by normal convergence, since its real trace is unique.
\end{proof}
\begin{lem}\label{Lem.zeroFar}
Let $g_{\rm ref}=0$ and take the symmetric data of Lemma \ref{Lem.select}. There exist $B_0,c>0$ such that for $|\xi_0|=B\ge B_0$ the boundary traces in \eqref{grav_phys8} extend holomorphically to $|\xi-\xi_0|<c$, uniformly for $0\le t\le1$. Moreover,
\begin{equation}\label{Eq.zerostrip}
 \sup_{|\xi-\xi_0|<c}\left(|\hz R|+|\hz R|^{-1}+B|\hz V|\right)\lesssim 1 .
\end{equation}
\end{lem}
\begin{proof}
Here $B$ is fixed on each patch and is unrelated to the drift $\hz B$. Since $\hz a\asymp B^{-2}$ on $|\xi-\xi_0|\le4$, in the estimate of Lemma \ref{Lem.curve} the weight $|\hz R|^2/\hz a$ can grow like $B^2$. Put
\begin{equation}\label{Eq.zeroW}
 W=B\hz V,\qquad a_B=B^2\hz a,\qquad
 T_B=|\hz R|^2 .
\end{equation}
By \eqref{grav_phys8} and \eqref{Eq.zeroW},
\begin{equation}\label{Eq.zeropatch}
 \begin{aligned}
 (\p_t+\hz B\p_\xi)\hz R&=\hz C\hz R-\ii B^{-1}T_B\p_\xi W,\\
 (\p_t+\hz B\p_\xi)W&=B^{-1}a_B\hz R,\qquad
 a_B\asymp T_B\asymp1 .
 \end{aligned}
\end{equation}
Both off-diagonal terms have the same factor $B^{-1}$. We give the coefficient estimates needed to apply the proof of Lemma \ref{Lem.endtrace} to \eqref{Eq.zeropatch}.

Let $D=-\ii\p_\xi$ and use the notation of \eqref{strip2} with hats in the physical coordinates. On the upper half of $|\xi-\xi_0|<3$ the known coefficients satisfy, for every fixed $k$,
\begin{equation}\label{Eq.zeroknown}
 \|\hz R^\#\|_{C^k}+\|B\hz V^\#\|_{C^{k+1}}+
 \|\hz H_+\|_{C^{k+1}}+\|B^2D\hz G_+\|_{C^k}\lesssim_k1 .
\end{equation}
Indeed localize the traces to $|\xi-\xi_0|\le B/2$ with a smooth cutoff equal to one for $|\xi-\xi_0|\le B/3$. By \eqref{grav_phys9}, on this interval the rescaled derivatives of $\hz V,\hz R-C_\infty$ and $|\hz V|^2$ are respectively $O(B^{-2}),O(B^{-2})$ and $O(B^{-4})$. Apply the Cauchy projection on the rescaled interval. On the complement use
\begin{equation}
 \int_{|y-\xi_0|\ge B/3}\frac{|f(y)|}{|y-\xi|^{1+j}}\dd y
 \lesssim_j B^{-1-j}\|f\|_1,\qquad |\xi-\xi_0|<3,\quad j\ge0,
\end{equation}
with $f=\hz R-C_\infty,\hz V,\cl{\hz R}\hz V+\cl{\hz V}\hz R,|\hz V|^2$. Their $L^1$ norms are bounded by \eqref{grav_phys9} and the bounds near zero. For the last term of \eqref{Eq.zeroknown} one has $j\ge1$.

On the real patch we also have
\begin{equation}\label{Eq.zerot}
 \|\p_t a_B\|_\infty+\|\p_t T_B\|_\infty\lesssim1.
\end{equation}
In fact, by \eqref{grav_phys8} and \eqref{traceinc}, for $|y|\le1$,
\begin{equation}
 |\hz V_t(t,iy)|\lesssim ((1-t)^d+|y|)^{\alpha-s},\qquad
 \int_{-1}^1 ((1-t)^d+|y|)^{\alpha-s}\dd y\le\frac{2}{1+\alpha-s}.
\end{equation}
For $|y|\ge2$ the bounds for $\hz V_t$ and its first two scaled derivatives are $O(\langle y\rangle^{-2})$ by \eqref{grav_phys8}, \eqref{grav_phys9} and the differentiated projection estimate above. Differentiate the difference integral for $\hz a$ at fixed $\xi$. The local contribution to $B^2|\p_t\hz a|$ is $O(B^{-3})$, using one derivative on each difference. The remaining part is bounded by
\begin{equation}
 C B^2\int_{|y-\xi|\ge B/4}
 \frac{(B^{-2}+|\hz V(t,iy)|)(B^{-2}+|\hz V_t(t,iy)|)}
 {|y-\xi|^2}\dd y\lesssim1 .
\end{equation}
The bound for $\p_t T_B$ follows directly from \eqref{Eq.zeropatch}.

We check that the principal terms satisfy the hypotheses of Lemma \ref{Lem.curve} uniformly on the far patches. In the upper half-plane use the expressions in \eqref{strip3}, with
\begin{equation}
 a_B=(D(B\hz V^\#))W-B^2D\hz G_+,\quad
 \hz C=B^{-1}\big((D(B\hz V^\#))\hz R+(D\hz R^\#)W\big)-D\hz H_+ .
\end{equation}
The upper continuation of the drift is $-\ii(B^{-1}\hz R^\# W-\hz H_+)$. Follow the real transport and shrink the interval as in the proof of Lemma \ref{Lem.endtrace}. With the notation of \eqref{strip15}-\eqref{strip17}, the coefficients of $-\ii X_1'$ and $U_1$ are $B^{-1}T$ and $B^{-1}a_{B,\lambda}$ in physical space. A change of length on a patch multiplies the first coefficient by the inverse length, which is bounded on the short time interval and is included in $T$. Take the ratio $g_1=T|_{\lambda=0}/a_B$ in the energy. By \eqref{Eq.zeroknown}, \eqref{Eq.zerot} and the first order expansion in \eqref{strip16},
\begin{equation}
 g_1\asymp1,\qquad
 B^{-2}|g_1\cl{a_{B,\lambda}}-T|^2\lesssim B^{-2}\lambda^2\omega_0^2\lesssim j .
\end{equation}
Thus \eqref{strip21} holds uniformly. The proof of \eqref{strip11} uses only the equation in $\lambda$ and applies with $K=1$ by the same integration with one derivative. By \eqref{strip20} for the difference from the real trace,
\begin{equation}
 \|Z(t)\|_n\le C e^{C(t-t_0)}(\|Z(t_0)\|_n+\lambda)
\end{equation}
on each short interval, with constants independent of $B$. The argument here starts with a small fixed bound for $\|Z\|_n$ as in the short time estimate following \eqref{traceinc}.

At time zero the graph in \eqref{Eq.initial} has bounded derivatives on a fixed strip and tends to a constant there faster than any power. Its analytic parametrization $x_1\mapsto-\eta(0,x_1)+\ii x_1$ and its local inverse have uniform radii near infinity. Schwarz reflection in this parametrization extends the initial conformal map across the imaginary axis. Its derivative is bounded above and below on a smaller strip by \eqref{grav_phys9} and reflection. Integration by parts in the second integral of \eqref{Eq.initial} gives $B|\hz V|\lesssim1$ there. Applying the short time estimate a fixed finite number of times, decreasing the radius at each step, proves \eqref{Eq.zerostrip} for $t<1$. Here the drift is bounded and all centers visited from a far patch have size comparable to $B$. The terminal extension follows by normal convergence on a smaller disk.
\end{proof}

\endgroup

\begin{lem}\label{Lem.finite}
The solution in Lemma \ref{Lem.reconstruct} satisfies
\begin{equation}
 E(t)=E(0)<\infty,\quad
 \mathbf 1_{\Omega(t)}u(t)\to\mathbf 1_{\Omega(1)}u(1)\ \text{in }L^2(\R^2),\quad t\uparrow1.
\end{equation}
For $g>0$ or for the symmetric data in \eqref{Eq.initial}, $\eta(t)-c\to\eta(1)-c$ in $L^2(\R)$.
\end{lem}
\begin{proof}
By Lemmas \ref{Lem.reconstruct} and \ref{Lem.farfield}, the velocity is bounded, the conformal Jacobian is bounded by $C(1+|\zeta|^{-2p})$ near zero and is bounded at infinity, and \eqref{Eq.Vfar} holds. The kinetic energy is uniformly finite since $p<1$. For $g_{\rm ref}>0$ the relative potential energy is finite by the decay of the height in Lemma \ref{Lem.farfield}.

Extend the fluid energy density and its flux by zero and subtract the stationary reference density $g_{\rm ref}(x_2-c)\mathbf 1_{\{x_2<c\}}$. The local energy equation becomes
\begin{align}
 &\partial_t\left(\mathbf 1_{\Omega(t)}\left(\tfrac12|u|^2+g_{\rm ref}(x_2-c)\right)
                -g_{\rm ref}(x_2-c)\mathbf 1_{\{x_2<c\}}\right)\notag\\
 &\qquad+\operatorname{div}_x\left(\mathbf 1_{\Omega(t)}u
         \left(\tfrac12|u|^2+P+g_{\rm ref}(x_2-c)\right)\right)=0 .
 \label{Eq.incenergy}
\end{align}
Indeed the interface moves with normal speed $u\cdot{\bf n}$, and the only remaining interface term is $P u\cdot{\bf n}=0$. The subtracted density has zero time derivative. The difference of the two potential densities is nonnegative and its integral is
\[
 g_{\rm ref}\int_\R\int_c^{\eta(t,x_1)}(x_2-c)\dd x_2\dd x_1
   =\frac{g_{\rm ref}}2\int_\R|\eta(t,x_1)-c|^2\dd x_1 .
\]
Here the inner integral is oriented also when $\eta<c$.

The factor multiplying $u$ in the flux is uniformly bounded. In fact, by \eqref{eq.pressure} it equals
\[
 \rr\widehat N-g_{\rm ref}\rr(z(t,\zeta)-\zeta/C_\infty)-g_{\rm ref}c.
\]
The first term is bounded by the Poisson formula and the affine remainder is bounded by Lemma \ref{Lem.farfield}, including the core. Multiply \eqref{Eq.incenergy} by a smooth cutoff which equals one on $|x|\le M$ and vanishes on $|x|\ge2M$, and integrate between two times less than one. The $L^2(\R^2)$ norm of its gradient is bounded independently of $M$. The flux term is bounded by $C\int\|\mathbf 1_{\Omega(t)\cap\{|x|\ge M\}}u(t)\|_2\dd t$, which tends to zero by \eqref{Eq.Vfar} and the uniform kinetic energy bound, since $|z(t,\zeta)|\asymp|\zeta|$ at infinity. The density integrals converge by dominated convergence. This proves conservation of \eqref{Eq.energy}.

For strong convergence at $t=1$, the lower Lipschitz bound for $z(t,\cdot)$ implies that $|x|\le\delta$ in the fluid corresponds to $|\zeta|\lesssim\delta+|z(t,0)|$. Since $z(t,0)\to0$, the kinetic energy in this neighborhood is bounded, for $t$ sufficiently close to one, by $C\int_{|\zeta|\lesssim\delta}(1+|\zeta|^{-2p})\dd\zeta\lesssim\delta^{2-2p}$. The velocity tail at infinity is uniformly small as above. On the remaining bounded annulus the velocity and conformal map converge on regular patches by \eqref{traceinc}, holomorphy and the uniform lower Lipschitz bound for the map. The zero extensions converge pointwise except on the terminal interface, which has measure zero. Boundedness gives $L^2$ convergence on this annulus; then let the inner radius tend to zero and the outer radius tend to infinity. Finally, the heights converge pointwise off the vertex. They are uniformly bounded and their difference from $c$ is $O(\langle x_1\rangle^{-1})$ when $g_{\rm ref}>0$ and $O(\langle x_1\rangle^{-2})$ for the symmetric entire data. Dominated convergence yields the asserted $L^2$ convergence in both cases.
\end{proof}

\begin{proof}[Completion of the proof of Theorem \ref{Thm.local}]
By Lemmas \ref{Lem.shoot} and \ref{Lem.codim} we have \eqref{Eq.graph} and the asserted bounds on $N$. Lemmas \ref{Lem.select}, \ref{Lem.reconstruct} and \ref{Lem.finite} give the initial data, the Taylor sign and conservation of energy. To identify the limiting angle, we integrate the estimate in Lemma \ref{Lem.endtrace} along a fixed physical conformal coordinate.
The estimate at fixed $\xi\neq0$ in \eqref{traceinc} controls the variation of $\log\widehat R$ from $|y|=M$ to infinity by $CM^{-s/2}$ and that of $\widehat V$ by $C|\xi|^\alpha M^{-s/2}$ for $|\xi|\leq1$. For instance $\int_{\sigma_M}^\infty |e^{d\sigma}\xi|^{-s/2}\dd\sigma=2M^{-s/2}/(ds)$. First let $\xi\to0$ at fixed $M$ and use \eqref{Eq.decaypert}. Then let $M\to\infty$ and apply \eqref{Eq.tails}. This gives
\begin{equation}
 \widehat R(1,i\xi)\sim c_R(i\xi)^p,\qquad
 \widehat V(1,i\xi)\sim c_V(i\xi)^\alpha,\qquad
 z(1,i\xi)\sim(i\xi)^\nu/(\nu c_R).
\end{equation}
Integrating $z_\zeta=1/\widehat R$ at the origin gives the last asymptotic; its two boundary rays have fluid angle $\pi\nu$. This proves \eqref{Eq.localcorner}. On bounded $y$ intervals we have $(1-t)^{-\beta}z(t,0)\to\cl{V_*(0)}/\beta=Z(0)$ and convergence of the derivatives by \eqref{Eq.reconstruct}. The global bounds $(1-t)^\beta|\kappa|\lesssim\langle y\rangle^{-\nu}$ and $(1-t)\|\nabla u\|_{\rm op}\lesssim\langle y\rangle^{-s}$ on the boundary, together with nonvanishing at a fixed profile point, prove the rates. The maximum principle gives the upper bound for the velocity gradient in the interior.

Finally, if $g>0$ let $\ell=gT^2/g_{\rm ref}$. For $g=0$ take any $\ell>0$. The change $(t,x,u,P)\mapsto(Tt,\ell x,\ell u/T,\ell^2 P/T^2)$ finishes the proof.
\end{proof}

% ---------------------------------------------------------------------
\section{Formation of corners on a drop}\label{Sec.drop}
We carry out the finite-codimensional construction on the circle and choose polynomial data on the resulting manifold. The main difference from Section \ref{Sec.energy} is the single positive Fourier mode allowed in the conformal variable $R$.

\subsection{Proof of Proposition \ref{p.disk}}\label{Subsec.period}
\begingroup\def\Tc{\mathcal T}\def\Da{\mathcal A}
\let\R\relax \newcommand{\R}{\mathbb R}
\let\Rea\relax \newcommand{\Rea}{\operatorname{Re}}
\let\Ima\relax \newcommand{\Ima}{\operatorname{Im}}
\let\ii\relax \newcommand{\ii}{\mathrm i}
\let\dd\relax \newcommand{\dd}{\,\mathrm d}
\let\p\relax \newcommand{\p}{\partial}
\let\ol\relax \newcommand{\ol}{\overline}
\let\Dt\relax \newcommand{\Dt}{\mathcal D}
\let\NN\relax \newcommand{\NN}{\mathcal N}
\let\ssigma\relax \newcommand{\ssigma}{\varsigma}
\let\BB\relax \newcommand{\BB}{\mathbf B}
\let\bH\relax \newcommand{\bH}{\mathbf H}
\let\pdlt\relax \newcommand{\pdlt}{\mathbf P}
\def\ssigma{\sigma}\def\cdotb{\bullet}

By Lemma \ref{Lem.disksym}, it suffices to estimate \eqref{Eq.RV} over one period with the mode $\zeta^{-1}$ in $R$. The estimates are uniform in the period, but their constants may depend on $m$.
\begin{lem}\label{Lem.diskerr}
For the pair in \eqref{Eq.diskref}, \eqref{Eq.diskerror} holds on each block $M\lesssim L$. For solutions of \eqref{Eq.drophol} with small perturbation in the norm \eqref{Eq.dyadic} and the pointwise bounds of \eqref{Eq.diskbounds}, the differentiated equations and the estimates in \eqref{drop_evolve5} hold uniformly in $L$.
\end{lem}
\begin{proof}
We lift the traces to $\R$ using \eqref{Eq.dropmodes}. Under translation by $2\pi L$ both $R$ and $V$ are multiplied by $\omega_m^{-1}$, while $\bar R V$ and $|V|^2$ are $2\pi L$-periodic. For a function of the latter type the differentiated projection kernel on one period is obtained from
\begin{equation}\label{per_real2}
 \sum_{\ell\in\mathbb Z}(x+2\pi L\ell)^{-2}
                  =\frac1{4L^2\sin^2(x/(2L))}.
\end{equation}
The identity follows by subtracting the two meromorphic functions, removing the poles and using the limit at the two imaginary ends. For a twisted trace, the sum for the kernel has factors of modulus one associated with the translations. In particular, in the difference integral \eqref{Eq.diska} one must sum the terms
\[
 \sum_{\ell\in\mathbb Z}
 \frac{|V(y)-\omega_m^{-\ell} V(y')|^2}{(y-y'-2\pi L\ell)^2}
\]
over the integration variable $y'$ on a single period, rather than replace the denominator by the kernel in \eqref{per_real2} while keeping the numerator fixed. In estimating these terms we use the line difference on the nearest lift and the modulus bound on the other lifts.

We describe the localization at the endpoints of a period as well. For the blocks which meet $y=\pm\pi L$ choose their enlarged cutoffs in a lifted interval across the endpoint and multiply the translated traces by their phase factors. The singular term is the line projection on this interval; the other lifts are at distance at least $cL$ from the observation block. Their differentiated kernels of order $l$ are bounded in sum by $C_lL^{-2-l}$. For a block of size $M$ and a nonneighboring block of size $J$ in the same period, the nearest-lift distance is comparable to $M+J$. Integrating the product there costs $J|f|_{0,J}|g|_{0,J}$ by Cauchy--Schwarz. After multiplication of the $l$-th derivative by $M^l$, the nearest kernel and all remaining translates are therefore bounded by
\begin{equation}\label{drop_evolve7}
 C_l\sum_{J\lesssim L}\frac{J}{(M+J)^2}|f|_{0,J}|g|_{0,J}.
\end{equation}
Here the neighboring blocks are omitted in the singular-kernel estimate; the nonsingular translates of those blocks satisfy the same bound. For a factor evaluated at the observation point use the constant subtraction and difference quotient in \eqref{e.project}; in the nearest neighboring blocks use the localized product estimates of Lemma \ref{e.proj}. This gives the periodic versions of the estimates for $\mathcal A$ on the line.

We also need the localized opposite-frequency estimate. If $f$ has nonpositive frequencies on the full circle (equivalently its lift has Fourier transform supported in $(-\infty,0]$), then
\begin{equation}\label{drop_evolve6}
 \|\Pi_+^{\R}((\chi M^j\p_y^j f)(M\cdot))\|_{H^k(\R)}
    \lesssim_{j,k}\sum_{J\lesssim L}\frac{MJ}{(M+J)^2}|f|_{0,J}.
\end{equation}
We use lifted coordinates for the observation block and $\chi$ is a cutoff of unit scale. It suffices to consider $j=0$, since in the scaled variable $\chi\partial^j(f(M\cdot))$ is a sum of derivatives of order at most $j$ of products of derivatives of $\chi$ with $f(M\cdot)$, and differentiation commutes with the line projection. For $j=0$ insert a larger cutoff equal to one near the observation block. The proof of \eqref{glue27} applies to the localized function on the line: for the negative-frequency part use the same rapidly decreasing Fourier kernel as in that proof. For the positive-frequency part use $D\Pi_+^{\R}f=0$ before localization. Its derivatives on the smaller block are thus given by the complementary kernels. In rescaled variables their bounds are $CMJ/(M+J)^2$ on each block, with the same estimates for subsequent scaled derivatives. Sum the other lifts using the bound following \eqref{per_real2}. The undifferentiated local term is controlled by the $L^2$ bound for the projection of the larger cutoff times $f$, as in \eqref{glue27}. All constants are independent of $L$.

The only positive frequency of $R$ is $1/(mL)$. Its coefficient is obtained by integrating over one period against $e^{-\ii y/(mL)}$: the integrand is periodic, so the normalization is $(2\pi L)^{-1}$, not $(2\pi mL)^{-1}$. Thus
\begin{equation}
 |R_+|\le C L^{-1}\sum_{J\lesssim L}J |R|_{0,J}\lesssim L^{p+\theta},
 \qquad M^k|\partial_y^k R_+|\le (M/(mL))^k |R_+|.
\end{equation}
The additional term in $C$ identified in Lemma \ref{Lem.disksym} obeys the required bound, since
\[
 M^\alpha L^{-1}|R_+|
 \lesssim M^{-s+\theta}(M/L)^{1-p-\theta}
 \lesssim M^{-s+\theta}\qquad (M\le CL).
\]
When estimating the differentiated equations, use this bound if no derivative falls on the exceptional mode; otherwise each scaled derivative gives $M/(mL)$. The algebraic endpoint cancellations of Lemma \ref{Lem.top} are valid also for the circle projection by the identity $D\Pi_-+D\Pi_+=D$. The estimate \eqref{drop_evolve6} is used on $V-V^\circ$ in the half-derivative part of the energy, and this function has no positive mode at all.

To estimate the error of the reference pair on $M\le cL$, expand $\zeta$ to obtain
\begin{equation}\label{per_real7}
M^{-p}|R^\circ-R_*|_{j,M}
       +M^{-\alpha}|V^\circ-V_*|_{j,M}\lesssim_j M/L.
\end{equation}
On $M\asymp L$ both sides are bounded. In $\partial_\sigma+dy\partial_y$ the variable $\zeta$ is fixed. Hence $(\partial_\sigma+dy\partial_y)\Omega=d\Omega$ for $\Omega=L(1-\zeta^m)$. The tails \eqref{Eq.tails} give normalized errors $O(M^{-s})$ on the last blocks. On smaller blocks use $\min(1,J/L)\le(J/L)^\theta$ on each input at scale $J$. The distant sums for $C$ are bounded by
\begin{equation}
 C L^{-\theta}\sum_{J\lesssim L}\frac{J^{1+p+\alpha+\theta}}{(J+M)^2}
       +C\sum_{J>L}J^{p+\alpha-1}
 \lesssim L^{-\theta} M^{-s+\theta}.
\end{equation}
The exponent $p+\alpha$ for $C$ is replaced by $2\alpha$ for $a$ and the resulting bound is multiplied by $M^{p-\alpha}$ in the velocity equation. The local error from the pole is bounded by $C L^{p-1} M^\alpha$. This proves the asserted residual bound, including after fixed scaled derivatives.

We write $\Dt=\partial_\sigma+b\partial_y$, $\Tc=\partial_\sigma+dy\partial_y$, $h=|R|^2$, $U=\partial_y^n(R-R^\circ)$ and $X=\partial_y^n(V-V^\circ)$. The product rule in Lemma \ref{Lem.top} gives
\begin{equation}\label{drop_evolve5}
\begin{aligned}
(\Dt-d\alpha+n b_y+2\Rea(\ol R DV))X &=aU+F,\\
 (\Dt-dp+n b_y-C-2\ii\Ima(\ol R DV))U&=-\ii h X_y+G,\\
 M^{-p}(|\Delta\NN_R|_{0,M}+M^n|G+\p_y^n\ell_R^\circ|_{0,M})
 &+M^{-\alpha}(|\Delta\NN_V|_{0,M}+M^n|F+\p_y^n\ell_V^\circ|_{1,M})
 \lesssim eM^{-s+3\theta}.
\end{aligned}
\end{equation}
Thus \eqref{e.keys} holds with the blocks restricted to $M\lesssim L$, by \eqref{drop_evolve6} and \eqref{drop_evolve7}. In particular the constant in the remainder bound is independent of $L$.
\end{proof}

\begin{lem}\label{Lem.diska}
Suppose that the initial perturbation in Proposition \ref{p.disk}, the weighted energy norm and the normalized forcing in \eqref{drop_evolve13} are sufficiently small. The following bounds hold uniformly for $L\ge L_0$:
\begin{equation}\label{Eq.disklower}
 \rr(\zeta R)\gtrsim Y^p,\qquad |R|\lesssim Y^p,\qquad
 cY^{2\alpha-1}\le a\le CY^{2\alpha-1}.
\end{equation}
Moreover \eqref{Eq.disklog} holds as $Y\to\infty$.
\end{lem}
\begin{proof}
We assume that $R,V$ stay within a fixed small relative error in the weights $Y^p,Y^\alpha$ and show that the bounds improve. For $Y$ large, $\Tc\log Y=d(1-Y^{-2})$. Using the estimates for $R,V$ in the proof of Lemma \ref{Lem.diskerr}, dividing the equations by $Y^p,Y^\alpha$ yields along the characteristics an integrable right hand side $O(Y^{-s+3\theta})$ for the errors, plus the normalized forcing. Start either on the initial circle or at a fixed large $Y=M_1$. Integration uses
\begin{equation}
 \Dt\log Y\ge d/2,\qquad \int_{Y\ge M_1}Y^{-s/2}\dd\sigma\le4M_1^{-s/2}/(ds).
\end{equation}
On the bounded blocks use the small energy. Commuting with the scaled derivatives through order six and using the same integration, we get
\begin{equation}\label{Eq.diskclose}
 \sum_{j=0}^6Y^j\left(Y^{-p}|\p_y^j(R-R^\circ)|
       +Y^{-\alpha}|\p_y^j(V-V^\circ)|\right)=o(1)
\end{equation}
as the smallness parameters and $L_0^{-1}$ tend to zero. This improves the assumed bounds. By $\Rea R_*(\Omega)\gtrsim(1+|\Omega|)^p$ the required sign follows. For the lower bound on $a$ at large $Y$, integrate on one of two separated subintervals of $[\eta Y,4\eta Y]$ with $\eta$ fixed small. There
\begin{equation}\label{drop_evolve11}
V(\ii x)/(\eta Y)^\alpha=c_V(\ii x/(\eta Y))^\alpha+O(\eta)+o(1),
\end{equation}
where the last error tends to zero by \eqref{Eq.diskclose} and \eqref{Eq.tails}, taking $M_1,L_0$ sufficiently large. The ranges on the two subintervals are separated by $c(\eta Y)^\alpha$. The denominator on these intervals is bounded by $CY^2$. For at least one of the two intervals all values of $V(x)$ are separated from $V(y)$ by $c(\eta Y)^\alpha$ (decrease the intervals first if necessary); integrating on that interval gives $a\gtrsim Y^{2\alpha-1}$. For bounded $Y$ choose two fixed disjoint intervals on which $V_*$ has separated ranges and use \eqref{per_real7}, \eqref{Eq.diskclose} and the same argument. For the upper bound split at distance $cY$ in the lifted variable. In the neighboring interval apply the derivative bound in \eqref{Eq.diskclose} to the difference quotient and integrate over length $O(Y)$. On the complement within the nearest cell use the bounds $|V(y)|\lesssim Y^\alpha$, $|V(y')|\lesssim Y(y')^\alpha$ and sum over the blocks with the kernel as in \eqref{drop_evolve7}. The remaining lifts contribute at most $CL^{-2}\int_{-\pi L}^{\pi L}(Y^{2\alpha}+Y(y')^{2\alpha})\dd y'\lesssim L^{2\alpha-1}\lesssim Y^{2\alpha-1}$, since $2\alpha<1$. Thus $a\lesssim Y^{2\alpha-1}$. Differentiating this formula after the change of variables $y'=Lx'$ gives
\begin{equation}\label{drop_evolve12}
\Dt a=d(2\alpha-1)a+B a_y+2\Rea\Da(V,(\Tc-d\alpha)V).
\end{equation}
Here $\Da$ is the sesquilinear difference form of \eqref{Eq.A}. Since $|(\Tc-d\alpha)V|_{3,M}\lesssim M^{\alpha-s}$, the last two terms are $O(M^{2\alpha-1-s})$ by the same kernel summation. Therefore in the exterior
\begin{equation}\label{Eq.disklog}
 b_y=d+o(1),\qquad \Dt\log h=2dp+o(1),\qquad
 \Dt\log a=d(2\alpha-1)+o(1).\qedhere
\end{equation}
\end{proof}
For the columns of $\mathbf H$ use \eqref{Eq.periodize} and denote the resulting map by $\bH_L$. Put $u^\flat=(R-R^\circ,V-V^\circ)$, $e=\|u^\flat\|_{n,L}$. Let $\BB_L$ be given by pairing the full lift with the same symmetric functions $F_j$ as in \eqref{e.obs}, using the limiting form $\mathcal E_*$. This pairing is well defined by rapid decay. Given $u^\flat(0)=v_i$ add $\bH_L(F-\BB_Lu^\flat)$ to the right hand side of the system. Define
\begin{equation}\label{Eq.diskPhi}
 \Phi_{L_0}(v_i,F)(\sigma)=\BB_{L(\sigma)}u^\flat(\sigma),\qquad
 (v_i,F)\in\mathcal Y^m_{L_0}\times\mathcal F_\delta .
\end{equation}
\begin{lem}\label{Lem.diskdamp}
If $\|v_i\|_{\mathcal Y^m_{L_0}}+\|F\|_\delta+L_0^{-\theta}$ is sufficiently small, the regularized solution satisfies
\begin{equation}\label{drop_evolve13}
e(\ssigma)\lesssim e^{-\omega\ssigma} e(0)+
 \int_0^\ssigma e^{-\omega(\ssigma-s')}\big(|F(s')|+L(s')^{-\theta}+\varepsilon\big)\dd s',
 \quad\omega=d\theta/16 .
\end{equation}
\end{lem}
\begin{proof}
Use $P_R=Y^{2n-1-2p-2\theta}e^{-\phi}$, $g_1=P_Rh/a$ and integrate $P_R|U|^2+g_1\Rea(\ii\bar X X_y)$ over a period. The densities are periodic. At $y=\pm\pi L$, $B=0$ and the endpoints move with velocity $dy$. Thus the boundary terms from transport cancel those from the moving endpoints. The highest-order mixed terms cancel since $g_1a=P_R h$. By Lemmas \ref{Lem.diskerr} and \ref{Lem.diska}, \eqref{Eq.disklower} and the logarithmic derivatives in \eqref{Eq.disklog} give the damping of Subsection \ref{S.feedback}. The tails of the pairings are uniformly small by rapid decay. We justify the frequency constraint for the local weak limit. After dividing by the corresponding energy norm, the lifted perturbations have uniform weighted block bounds and hence uniform tempered-distribution bounds, since $Y(y)\lesssim1+|y|$ on the full lift. On each fixed compact interval the bounds are the same as on the line for sufficiently large $L$. Weak local convergence therefore gives convergence against Schwartz test functions, by first cutting off their uniformly small tails. Every test with Fourier support compactly contained in $(0,\infty)$ annihilates the lifted perturbations for sufficiently large $L$, because the only exceptional frequency of the first component is $1/(mL)$ and the second component has none. The local weak limit has nonpositive frequencies. The same argument with the reflected real symmetry gives the symmetry of the limit. Consequently the compactness argument giving \eqref{e.absorb} applies on fixed blocks, with the exterior damping uniform by \eqref{Eq.disklog}. Thus the proof of Lemma \ref{Lem.damp} gives \eqref{drop_evolve13}.

For positive viscosity $\varepsilon$ the equation in $y/L$ has diffusion coefficient $\varepsilon/L^2$ on the fixed circle. The product and projection estimates map $H^k$ into $H^{k-1}$. The heat integral gives existence and continuation on finite intervals using the low norm and linear dependence on the high norm. The estimates \eqref{Eq.diskclose} and \eqref{drop_evolve13} close the continuity argument for small $\varepsilon$. We pass to the limit below.
\end{proof}

\begin{lem}\label{Lem.diskdiff}
Let the smallness assumption of Lemma \ref{Lem.diskdamp} hold. Then \eqref{Eq.diskPhi} is well defined and $C^{1,1}$ on the ball of data with a uniform bound. For the inviscid solutions we have
\begin{align}
 \mathfrak d_{n+4}(u^\flat)&\lesssim\|v_i\|_{n+4,L_0}+\|F\|_\delta+L_0^{-\theta},\label{Eq.dhigh}\\
 \mathfrak d_{n+2}(u^\flat_1-u^\flat_2)&\lesssim
 \|v_{i,1}-v_{i,2}\|_{n+2,L_0}+\|F_1-F_2\|_\delta .\label{Eq.dlip}
\end{align}
\end{lem}
\begin{proof}
We first prove difference estimates with constants independent of the period. For $z=u^\flat_1-u^\flat_2$ let $e_j=\|z\|_{j,L}$, $n\le j\le n+2$, and write $\Delta b=b^{(1)}-b^{(2)}$. On a block of size $M$ we have, by \eqref{drop_evolve6} and \eqref{drop_evolve7},
\begin{align}
 |\Delta b|_{0,M}&\lesssim e_j M^{1-s+2\theta},\notag\\
 M^j\left(M^{-p}|\Delta b\,\p_y^{j+1}R^{(2)}|_{0,M}
       +M^{-\alpha}|\Delta b\,\p_y^{j+1}V^{(2)}|_{1,M}\right)
 &\lesssim e_j M^{-s+3\theta}.\label{Eq.ddrift}
\end{align}
Indeed, the term with no derivative on $\Delta b$ uses at most $j+2\le n+4$ derivatives on the second solution. In the other terms use $\p_y\Delta b$ and \eqref{drop_evolve5}. For the exceptional mode of the difference, the computation following \eqref{drop_evolve6} gives
\begin{equation}
 |(\Delta R)_+|\lesssim e_j L^{p+\theta},\qquad
 M^\alpha L^{-1}|(\Delta R)_+|\lesssim e_j M^{-s+\theta}.
\end{equation}
All the sums in the proofs of Lemmas \ref{e.remainder} and \ref{Lem.diff} are thus bounded by the same sums over $M\lesssim L$. In particular, the tails in \eqref{Eq.ddrift} tend to zero uniformly after division by $e_j$.

Let $\mathcal E_j$ be the periodic energy at order $j$, including the lower order terms as in \eqref{grav_energy3}. For a difference use the coefficients of the first solution. For a variation with additional source $F_0$ use the coefficients of the solution at which we linearize. By \eqref{Eq.ddrift}, the cancellation in \eqref{drop_evolve5} and Lemma \ref{Lem.diskdamp}, the analogue of \eqref{data_diff7} is
\begin{equation}\label{Eq.dvar}
 \mathcal E_j'+2\omega\mathcal E_j
 \lesssim_j {\bf1}_{j>n}e_{j-1}^2+|\widetilde F|^2+\|F_0\|_{j,L}^2+r_j^2 .
\end{equation}
For a difference take $\widetilde F=F_1-F_2$, $F_0=0$ and $r_j=0$. For a variation take $r_j=0$ and let $\widetilde F$ be the variation of $F$. For a single solution take $\widetilde F=F$, $F_0=0$, $r_j=L^{-\theta}+\varepsilon$, $n\le j\le n+4$. At orders $j>n$, if a local term cannot be absorbed with an error $C_j e_{j-1}^2$, divide by $e_j^2$ along a sequence with $e_{j-1}/e_j\to0$. Local compactness as in \eqref{e.compact} gives zero, a contradiction. The periodic endpoint contributions cancel as in Lemma \ref{Lem.diskdamp}.

First take $\delta=0$ and integrate \eqref{Eq.dvar} with the factor $e^{2\omega\sigma}$, starting at $j=n$ and then inducting up to $n+4$. Thus, by taking the data, $L_0^{-1}$ and $\varepsilon$ sufficiently small, we improve the smallness assumptions used in Lemmas \ref{Lem.diska} and \ref{Lem.diskdamp}, uniformly on the interval of existence. On every finite time interval the norms on the fixed circle with variable $y/L$ are equivalent to the corresponding Sobolev norms, with constants allowed to depend on $L_0$ and the interval. The continuation argument in Lemma \ref{Lem.diskdamp} therefore gives global regularized solutions.

To pass to the inviscid limit, compare the regularized solutions with viscosities $\varepsilon$ and $\varepsilon'$ and the same initial values and input $F$. Keep the term $\varepsilon\partial_y^2$ on the difference, so the additional source in \eqref{Eq.dvar} is
\[
 F_0=(\varepsilon-\varepsilon')\partial_y^2(R^{\varepsilon'},V^{\varepsilon'}).
\]
The viscous term on the difference costs at most $C_j\varepsilon e_j^2$ in the energy, by integration by parts as in Lemma \ref{Lem.weightenergy}; the endpoint terms cancel by periodicity. There is no reference residual in this difference. For $n\le j\le n+2$ the scaled derivatives supply two factors of $M^{-1}$, and \eqref{Eq.diskref} and the uniform bound at order $n+4$ imply
\[
 \|\partial_y^2(R^{\varepsilon'},V^{\varepsilon'})\|_{j,L}
 \lesssim_j \|(R^{\varepsilon'}-R^\circ,V^{\varepsilon'}-V^\circ)\|_{j+2,L}
       +\left(\sum_{M\lesssim L}M^{-2\theta-4}\right)^{1/2}\lesssim1.
\]
The exceptional mode does not cause a loss, since $\partial_y$ on that mode gives $\ii/(mL)$. Therefore (with zero initial difference and zero $\widetilde F$) \eqref{Eq.dvar} gives
\[
 \mathcal E_j'+2\omega\mathcal E_j
 \lesssim_j \mathbf1_{j>n} e_{j-1}^2+|\varepsilon-\varepsilon'|^2 .
\]
Integrating and inducting in $j$ gives a bound $C_j|\varepsilon-\varepsilon'|$ for the difference in order $n+2$ on every finite time interval, and in particular strong convergence in that norm in the fixed circle variable. All products and projections converge there by the local Sobolev product estimates on the circle, and the viscosity term tends to zero by the bounds two orders higher. The limit attains the given initial data, preserves the frequency constraint and has the order $n+4$ bound by lower semicontinuity.

For decay take $0<\delta<\omega<d\theta$ and again integrate \eqref{Eq.dvar} with the factor $e^{2\omega\sigma}$. The convolution with $e^{-2(\omega-\delta)\sigma}$ is bounded on bounded functions. Induction in $j$ gives the upper bound
\[
 e_j(\sigma)\lesssim_j e^{-\delta\sigma}(\|v_i\|_{n+4,L_0}+\|F\|_\delta+L_0^{-\theta})+\varepsilon,\qquad n\le j\le n+4 .
\]
Pass to the limit at each time by lower semicontinuity, which gives \eqref{Eq.dhigh}. For different data first compare the regularized solutions with the same viscosity, so that $r_j=F_0=0$ and $\widetilde F=F_1-F_2$. The same integration and induction up to $n+2$, followed by the strong inviscid limit, give \eqref{Eq.dlip}. At order $n$ the same difference estimate for inviscid solutions bounded at order $n+2$ proves uniqueness.

For the cubic expression in \eqref{data_diff8} with circle projections, each term in the Taylor remainder contains at least two factors of the difference $Z$. By \eqref{drop_evolve6}, \eqref{drop_evolve7} and $p+\alpha=1-s$,
\begin{equation}\label{Eq.dquad}
 \|\mathcal P_L(U+Z)-\mathcal P_L(U)-\mathcal P_L'(U)Z\|_{n,L}^2
 \lesssim \|Z\|_{n+2,L}^4\sum_{M\lesssim L} M^{-2s+6\theta}
 \lesssim \|Z\|_{n+2,L}^4 .
\end{equation}
We give the estimate leading to \eqref{Eq.dquad}. Polarize the cubic as in Lemma \ref{Lem.cubic}. For input pairs $(R_i,V_i)$, let $A_i=1$ if the input is $U$ and $A_i=\|Z\|_{n+2,L}$ if it is $Z$. The block norms through order $n+2$ are at most $C M^{p+\theta}A_i$ and $C M^{\alpha+\theta}A_i$, respectively. For the polarized pressure, mixed coefficient and drift, use \eqref{drop_evolve7} and the local product estimates of Lemma \ref{e.proj}. The products $a_{12}R_3,C_{12}R_3,\Rea(\bar R_1R_2)\partial_yV_3$ divided by the output weights $M^\alpha,M^p,M^p$ have rescaled $H^{n+1}$ bounds $C A_1A_2A_3 M^{-s+3\theta}$. Here the factor from a derivative or a differentiated projection is $M^{-1}$, and $p+\alpha=1-s$. In the mixed coefficient the extra term from the exceptional mode is bounded using the inequality following \eqref{drop_evolve6}. For $B_{12}$ use $B_{12}(0)=0$ and its differentiated formula, giving $|B_{12}|_{n+1,M}\lesssim A_1A_2 M^{1-s+2\theta}$. Multiplication by $\partial_yR_3$ or $\partial_yV_3$ costs $M^{-1}$ from rescaling and again gives the same bound for the weighted $H^{n+1}$ norm. These estimates use at most $n+2$ derivatives of any input and thus supply the half derivative of the velocity appearing in \eqref{Eq.dyadic}. Taking the weighted square sum gives \eqref{Eq.dquad}, since the expansion contains at least two copies of $Z$ and $\|Z\|_{n+2,L}\lesssim1$.

For $d_0=(v_i,F)$, let $u^\flat_\pm,u^\flat$ correspond to $d_0\pm h_0,d_0$. By \eqref{Eq.dlip} and \eqref{Eq.dquad}, for $z=u^\flat_++u^\flat_--2u^\flat$ we have
\begin{align}
 z(0)&=0,\qquad \widetilde F=0,\qquad
 \|F_0(\sigma)\|_{n,L}\lesssim e^{-2\delta\sigma}\|h_0\|^2,\notag\\
 \|\Phi_{L_0}(d_0+h_0)+\Phi_{L_0}(d_0-h_0)-2\Phi_{L_0}(d_0)\|_\delta
 &\lesssim \mathfrak d_n(z)\lesssim\|h_0\|^2.\label{Eq.dsecond}
\end{align}
In the last inequality we have used \eqref{Eq.dvar} with $j=n$. Applying \eqref{Eq.differentiation}-\eqref{Eq.mixed02} to \eqref{Eq.dsecond} gives the asserted $C^{1,1}$ bound for the observation map. Only the observation map is differentiated; the argument does not require differentiability of the solution map in the highest norm.
\end{proof}

For the initial data we only need the periodizations of the $N$ columns of $J$. If $f$ is one of these columns, then for any $k,l\ge0$,
\begin{equation}\label{Eq.col}
 \sup_{|y|\le\pi L}\big|\p_y^k(f^{[L]}(y)-f(y))\big|\lesssim_{k,l} L^{-l},\qquad
 \|J_L a\|_{\mathcal Y^m_L}\lesssim |a| .
\end{equation}
Indeed the terms with nonzero translation index in \eqref{Eq.periodize} satisfy \eqref{Eq.col} by rapid decay. For $\xi=(1-mj)/(mL)$, since $e^{2\pi\ii L\xi}=\omega_m^{-1}$, the Fourier coefficient is
\[
 \frac1{2\pi L}\int_{-\pi L}^{\pi L}f^{[L]}(y)e^{-\ii\xi y}\dd y
   =\frac1{2\pi L}\sum_{k\in\mathbb Z}\int_{-\pi L+2\pi Lk}^{\pi L+2\pi Lk}f(z)e^{-\ii\xi z}\dd z
   =\frac1{2\pi L}\widehat f(\xi).
\]
In the second equality the factor $\omega_m^k$ is canceled by $e^{2\pi\ii Lk\xi}$. By the compact negative-frequency support of $\widehat f$ only finitely many $j\ge1$ occur. By $\Pi J=I$ the columns are linearly independent. Choose $b>0$ so that their real Gram matrix on $[-b,b]$ is invertible. Write $J_L^*$ for the adjoint using the real $L^2(-b,b)$ pairing. By \eqref{Eq.col}, for $L$ large,
\begin{equation}\label{Eq.diskprojdata}
 \Pi_L=(J_L^*J_L)^{-1}J_L^*,\qquad
 \Pi_LJ_L=I,\qquad |\Pi_L h|\lesssim\|h\|_{n,L}.
\end{equation}

\begin{lem}\label{Lem.diskobs}
For $\Phi_{L_0}$ in \eqref{Eq.diskPhi}, as $L_0\to\infty$,
\begin{equation}\label{drop_evolve14}
 \sup_{|a|+\|F\|_\delta\le1}
 \|D\Phi_{L_0}(0,0)(J_{L_0}a,F)-O(\cdot)Ja-K*F\|_\delta=o(1).
\end{equation}
\end{lem}
\begin{proof}
Let $\lambda=L_0^{-\theta/2}$ and take data $(\lambda J_{L_0}a,\lambda F)$. By \eqref{Eq.dhigh} and \eqref{Eq.dsecond},
\begin{align}
 \|\Phi_{L_0}(0,0)\|_\delta&\lesssim L_0^{-\theta},\notag\\
 \|\lambda^{-1}\Phi_{L_0}(\lambda J_{L_0}a,\lambda F)
   -D\Phi_{L_0}(0,0)(J_{L_0}a,F)\|_\delta
 &\lesssim\lambda+L_0^{-\theta}/\lambda.\label{Eq.dscale}
\end{align}
It suffices, in view of \eqref{Eq.dscale}, to prove convergence of the normalized observation $\lambda^{-1}\Phi_{L_0}(\lambda J_{L_0}a,\lambda F)$ to $O(\cdot)Ja+K*F$ in the weighted norm, uniformly for $|a|+\|F\|_\delta\le1$. Suppose that this convergence fails. Take a violating sequence of inputs $a_j,F_j$ and times $\sigma_j$, with $L_{0,j}\to\infty$. By extraction $a_j\to a$.

First assume $\sigma_j\to\sigma_0<\infty$. Extract a weak-star limit of $e^{\delta\sigma}F_j(\sigma)$ in $L^\infty(0,\infty)$ and denote the corresponding unweighted input by $F$. Divide the perturbations by $\lambda_j$. By \eqref{Eq.dhigh} the resulting fields are bounded at order $n+4$; the scaled equations bound the time derivatives on fixed spatial blocks through order $n-2$. The estimates \eqref{drop_evolve7} and \eqref{Eq.dquad} allow us first to restrict the integrals to finitely many blocks and then to let the number tend to infinity. On those fixed blocks the reference fields converge to $(R_*,V_*)$ by \eqref{per_real7}, the normalized residual tends to zero since $L_{0,j}^{-\theta}/\lambda_j\to0$, and the quadratic error is $O(\lambda_j)$. The periodized initial values converge to $Ja$ by \eqref{Eq.col}. Thus by local compactness and distributional convergence of the forcing the limit solves
\begin{equation}\label{Eq.dline}
 \partial_\sigma z=(\mathscr L-\mathbf H\mathbf B)z+\mathbf H F,\qquad
 z(0)=Ja,\qquad \mathbf Bz=O(\cdot)Ja+K*F .
\end{equation}
Here $\mathbf B_{L(\sigma)}z_j$ converges uniformly on bounded time intervals to $\mathbf Bz$: on fixed blocks use local strong convergence and outside those blocks use the rapid decay of the observation functions. The same proof applies when the test functions in the right hand side are periodized as in \eqref{Eq.col}. For the linear response, $O(\sigma_j)Ja_j\to O(\sigma_0)Ja$ by strong continuity, and the convolution at time $\sigma_j$ pairs $e^{\delta t}F_j(t)$ against the kernel $K(\sigma_j-t)e^{-\delta t}\mathbf 1_{0\le t\le\sigma_j}$, which converges in $L^1$ as $\sigma_j\to\sigma_0$. The violation is therefore impossible.

If $\sigma_j\to\infty$, shift the time to zero. For $-\sigma_j\le s\le0$ put
\[
 z_j(s)=\frac{u_j^\flat(\sigma_j+s)}{\lambda_j e^{-\delta\sigma_j}},
 \qquad q_j(s)=e^{\delta(\sigma_j+s)}F_j(\sigma_j+s).
\]
Extend $q_j$ by zero to $s<-\sigma_j$ and pass to a weak-star limit $q$. By \eqref{Eq.dhigh}, on every fixed interval $[-b,0]$ the normalized fields are bounded at order $n+4$ by $Ce^{-\delta s}$. The residual is bounded by
\[
 C(L_{0,j}^{-\theta}/\lambda_j)e^{-(d\theta-\delta)\sigma_j}e^{-d\theta s}.
\]
The nonlinear quadratic error has an extra factor $\lambda_j e^{-\delta\sigma_j}$. We pass to the limit as above and extract a diagonal subsequence on the negative half-line. The limit satisfies
\[
 z_s=(\mathscr L-\mathbf H\mathbf B)z+e^{-\delta s}\mathbf H q(s),
 \qquad \|z(s)\|_{\mathcal X}\lesssim e^{-\delta s}\quad(s\le0).
\]
By the negative-half-line formula in the proof of Lemma \ref{Lem.feedback}, which follows from \eqref{Eq.stablesg}, the limiting observation is
\[
 \mathbf Bz(0)=\int_0^\infty e^{\delta r}K(r)q(-r)\dd r .
\]
The normalized observations converge to this value by the local convergence and the uniform tail bounds. On the other hand,
\[
 e^{\delta\sigma_j}(K*F_j)(\sigma_j)=\int_0^\infty e^{\delta r}K(r)q_j(-r)\dd r.
\]
Since $e^{\delta r}K(r)$ is integrable, the right hand side tends to the same value. Also $e^{\delta\sigma_j}|O(\sigma_j)Ja_j|\lesssim e^{-(\omega-\delta)\sigma_j}|a_j|$. This again contradicts the violation. Now \eqref{Eq.dscale} gives \eqref{drop_evolve14}.
\end{proof}

\begin{proof}[Proof of Proposition \ref{p.disk}]
For $h\in\ker\Pi_{L_0}$ put
\begin{equation}\label{Eq.diskimplicit}
 \mathcal G(h,F,a)=F-\Phi_{L_0}(h+J_{L_0}a,F).
\end{equation}
By Lemmas \ref{Lem.diskdiff} and \ref{Lem.diskobs},
\begin{align}
 \|\mathcal G(0,0,0)\|_\delta&\lesssim L_0^{-\theta},\notag\\
 \|D_{(F,a)}\mathcal G(h,F,a)-\mathcal D\|_{\rm op}
 &\le o_{L_0\to\infty}(1)+C(\|h\|_{\mathcal Y^m_{L_0}}+\|F\|_\delta+|a|).\label{Eq.disksmall}
\end{align}
Here $\mathcal D$ is precisely \eqref{Eq.isom} on the symmetric space. By \eqref{Eq.inverseVolterra} and \eqref{Eq.disksmall} the map
\begin{equation}
 (F,a)\mapsto(F,a)-\mathcal D^{-1}\mathcal G(h,F,a)
\end{equation}
has Lipschitz constant at most $1/2$ on a fixed small closed ball, by first choosing the ball small and then $L_0$ large. Its value at zero is bounded by $C(L_0^{-\theta}+\|h\|_{\mathcal Y^m_{L_0}})$, by \eqref{Eq.dlip} and \eqref{Eq.inverseVolterra}. Thus for sufficiently small $\|h\|_{\mathcal Y^m_{L_0}}$ and $L_0^{-1}$ the map preserves the ball and is a contraction there. Thus \eqref{Eq.diskgoal} determines a unique small pair $(F(h),a_{L_0}^m(h))$ depending $C^{1,1}$ on $h$. By \eqref{Eq.dlip}, \eqref{Eq.disksmall} and differentiation of \eqref{Eq.diskimplicit},
\begin{align}
 \|F(h)\|_\delta+|a^m_{L_0}(h)|&\lesssim L_0^{-\theta}+\|h\|_{n+2,L_0},\notag\\
 \|DF(h)k\|_\delta+|Da^m_{L_0}(h)k|&\lesssim \|k\|_{n+2,L_0},\qquad k\in\ker\Pi_{L_0}.\label{Eq.diskder}
\end{align}
The added term vanishes by \eqref{Eq.diskgoal}. Equations \eqref{Eq.dhigh}, \eqref{Eq.col} and \eqref{Eq.diskder} give \eqref{Eq.diskdecay}. By \eqref{Eq.diskprojdata},
\begin{equation}\label{Eq.diskdirect}
 \mathcal Y^m_{L_0}=\ker\Pi_{L_0}\oplus J_{L_0}\R^N.
\end{equation}
Hence \eqref{Eq.diskgraph} is a $C^{1,1}$ submanifold of codimension $N$. For higher orders compactness of the error terms gives

\begin{equation}
 \mathcal E_j'+2\omega\mathcal E_j
 \le C_j(\|u^\flat\|_{j-1,L}^2+L^{-2\theta}),\qquad j>n .
\end{equation}
Indeed if the lower norm divided by the top norm tends to zero all the local compact terms divided by the squared top norm vanish. Integration and induction give \eqref{Eq.diskbounds}. The proof of Lemma \ref{Lem.factorial} using \eqref{analytic14} on each fixed time interval applies to the fixed circle after allowing the bounded factors $L^{-1}$ and the simple mode. The undifferentiated constant in $\Pi_-$ commutes with derivatives, and the differentiated pole has norm at most $C^j$ there. This gives propagation of analyticity for analytic initial data.
\end{proof}

\endgroup

\subsection{Proof of Theorem \ref{Thm.drop}}\label{Subsec.polynomial}

\begin{lem}\label{Lem.poly}
For fixed $L_0$ sufficiently large, $f=Ja$, $|a|\le\rho$ and $\rho$ sufficiently small, there exist polynomials $Z_i,P_i$ depending continuously on $f$, with $\rr(-Z_i')>0$ on $\cl{\mathbb D}$, such that
\begin{equation}\label{Eq.polypair}
 \left(-\frac{mL_0}{\zeta Z_i'},P_i\circ Z_i\right)
 =(R^\circ,V^\circ)(0)+f^{[L_0]}+e(f),
 \qquad\|e(f)\|_{\mathcal Y^m_{L_0}}\le\rho^2 .
\end{equation}
The pair in \eqref{Eq.polypair} satisfies \eqref{Eq.dropmodes}.
\end{lem}
\begin{proof}
Let $(R^0,V^0)=(R^\circ,V^\circ)(0)+f^{[L_0]}$. By the uniform bounds in \eqref{Eq.col}, taking $\rho$ sufficiently small independently of $L_0$ gives $\rr(\zeta R^0)\gtrsim Y^p$ on the circle. In fact the reference term has this bound by the extension of $\rr R_*>0$ to $\HH$, and the periodized perturbation is bounded by $C|a|$ there. Since $\zeta R^0$ and $V^0$ are holomorphic beyond the closed disk (use Definition \ref{Def.profile} on the compact image of the disk and the finite Fourier sum for $f^{[L_0]}$), we can define
\begin{equation}
 Z^0(\zeta)=-mL_0\int_0^\zeta\frac{\dd v}{v R^0(v)} .
\end{equation}
By the maximum principle the real part of $\zeta R^0$ is positive on the closed disk, and hence $\rr(-(Z^0)')>0$ there. For fixed $L_0$ this remains true on a slightly larger disk with radius independent of $a$ on the compact parameter ball. By integration along line segments $Z^0$ is one-to-one there. It also satisfies $Z^0(\omega_m\zeta)=\omega_m Z^0(\zeta)$ and is real symmetric, by \eqref{Eq.dropmodes} and $Z^0(0)=0$.

Truncate the Taylor series at an order independent of $a$ so that $Z_i$ is close to $Z^0$ with $n+9$ derivatives on a slightly enlarged disk. The polynomial has the same rotation and reflection symmetries and $\rr(-Z_i')>0$ on that disk. In particular it is one-to-one there. By taking more terms if necessary, the first component of \eqref{Eq.polypair} approximates $R^0$ to within $\rho^2/4$ in the required norm; the reciprocal is regular after multiplication by $\zeta$ and the denominator is bounded away from zero for fixed $L_0$.

For a fixed parameter, $V^0\circ Z_i^{-1}$ is holomorphic on the image of the enlarged disk. The image of a smaller closed disk of radius strictly greater than one has connected complement, by injectivity and continuity up to the boundary. Polynomial approximation on this compact set, followed by Cauchy's formula on the image of the original closed disk, gives approximation with $n+9$ derivatives there. Taking the real symmetric part and replacing the resulting polynomial $P$ by
\begin{equation}\label{Eq.Ppoly}
 P_i(z)=\frac1m\sum_{k=0}^{m-1}\omega_m^k P(\omega_m^k z)
\end{equation}
preserve the approximation: the image is rotation and reflection invariant and the function being approximated has the indicated symmetries. By \eqref{Eq.Ppoly}, $P_i(\omega_m z)=\omega_m^{-1}P_i(z)$. Thus the boundary composition approximates $V^0$ in the required Sobolev norm and satisfies \eqref{Eq.dropmodes}.

We explain continuity in the parameters, needed for the fixed point below. At each parameter choose a polynomial whose error after composition with $Z_i$ is less than $\rho^2/4$. Both $Z_i$ and $V^0$ vary continuously in the boundary norm, the former by uniform Taylor truncation and the latter by linearity of the periodization. Hence this same polynomial gives error less than $\rho^2/2$ on a neighborhood of that parameter. Choose a finite subcover and a nonnegative continuous partition of unity on the parameter ball. Use the weighted sum of those finitely many polynomials for $P_i$; for the given parameter all weights are constants in the spatial variable and composition with $Z_i$ is linear in the polynomial. The error is bounded by $\rho^2/2$, the symmetries are preserved, and the coefficients are continuous. Together with the first component this gives \eqref{Eq.polypair}.
\end{proof}
\begin{lem}\label{Lem.ondisk}
There is a pair of polynomials in Lemma \ref{Lem.poly} for which \eqref{Eq.polypair} belongs to the manifold \eqref{Eq.diskgraph}.
\end{lem}
\begin{proof}
Choose $\rho$ small independently of $L_0$, and then take $L_0$ sufficiently large that $L_0^{-\theta}\le\rho^2$. By \eqref{Eq.diskprojdata} and \eqref{Eq.diskdirect}, for $f=Ja$ we have
\begin{align}
 h(a)&=(I-J_{L_0}\Pi_{L_0})e(Ja),\notag\\
 f^{[L_0]}+e(f)&=h(a)+J_{L_0}\big(a+\Pi_{L_0}e(Ja)\big).
\end{align}
Thus by \eqref{Eq.diskgraph} it suffices to solve
\begin{equation}\label{Eq.diskbrouwer}
 a=a^m_{L_0}(h(a))-\Pi_{L_0}e(Ja).
\end{equation}
By \eqref{Eq.polypair}, \eqref{Eq.col} and \eqref{Eq.diskder},
\begin{equation}
 \sup_{|a|\le\rho}\left(\|h(a)\|_{\mathcal Y^m_{L_0}}+
 |a^m_{L_0}(h(a))|+|\Pi_{L_0}e(Ja)|\right)\lesssim\rho^2 .
\end{equation}
The constants in the last display are independent of $L_0$. The right hand side of \eqref{Eq.diskbrouwer} is continuous by Lemma \ref{Lem.poly} and Proposition \ref{p.disk}, and for $\rho$ sufficiently small maps the closed ball of radius $\rho$ into itself. Brouwer's fixed point theorem then gives a solution of \eqref{Eq.diskbrouwer}.
\end{proof}

\begin{lem}\label{Lem.area}
The area map in \eqref{Eq.diskdata}, restricted to the manifold \eqref{Eq.diskgraph}, has nonzero derivative at the data of Lemma \ref{Lem.ondisk}. Thus its intersection with the corresponding area level has codimension $N$ within that level.
\end{lem}
\begin{proof}
Write $(R,V)$ for these initial values and $z(0)=0$ for the normalization at the center of the disk. On the circle $|\zeta R|\asymp Y^p$ and $\rr(\zeta R)\gtrsim Y^p$ by \eqref{Eq.disklower}. Hence $\zeta R$ has no zeros in the closed disk. The map $R\mapsto z$ is smooth near these data for fixed $L_0$, since the reciprocal of $\zeta R$ is smooth in the corresponding Sobolev space on the circle. The map is one-to-one by the positive real part of $-z_\zeta$. The maximum principle gives $|(\zeta R)(0)|\lesssim L_0^p$; the arclength integral over the circle and the holomorphic mean square inequality $\int_{\mathbb D}|z_\zeta|^2\dd A\ge\pi|z_\zeta(0)|^2$ then yield
\begin{align}
 |z_\zeta(0)|&=\frac{mL_0}{|(\zeta R)(0)|}\gtrsim L_0^{1-p},\notag\\
 |\p\Omega|&\lesssim_m\int_0^{\pi L_0}\langle y\rangle^{-p}\dd y\lesssim_m L_0^\nu,\qquad
 \mathcal S(R)\ge\pi|z_\zeta(0)|^2\gtrsim_m L_0^{2\nu}.\label{Eq.droparea}
\end{align}
For a variation $k=(k_1,k_2)$ of the traces let $\dot z$ denote the variation of the map. Then
\begin{equation}\label{Eq.zarea}
 \dot z(0)=0,\qquad
 \dot z_\zeta=\frac{mL_0 k_1}{\zeta R^2},\qquad
 D\mathcal S(R)k_1=\int_{\p\Omega}\dot z\cdot{\bf n}\dd s .
\end{equation}
The last identity follows by differentiating the area integral, or equivalently by the boundary formula for the first variation of area, with $\dot z$ evaluated at the preimage of the boundary point. For $k=J_{L_0}a$, the holomorphic function $\dot z$ vanishes at zero and hence has mean zero on the circle. Its supremum there is bounded by the integral of the modulus of its tangential derivative. By \eqref{Eq.col} and \eqref{Eq.zarea},
\begin{align}
 \|\dot z\|_{L^\infty(\p\mathbb D)}
 &\le \int_{\p\mathbb D}|\dot z_\zeta|\,|{\dd\zeta}|
 \lesssim_m |a|\int_0^{\pi L_0}\langle y\rangle^{-2-2p}\dd y\lesssim_m |a|,\notag\\
 |D\mathcal S(R)(J_{L_0}a)_1|&\lesssim_m L_0^\nu |a| .\label{Eq.localarea}
\end{align}
Now take $k=(I-J_{L_0}\Pi_{L_0})(R,0)$. By \eqref{Eq.diskref}, \eqref{Eq.diskdecay} and $\sum_M M^{-2\theta}<\infty$, $\|(R,0)\|_{n+2,L_0}\lesssim1$. The tangent vector to \eqref{Eq.diskgraph} in the direction $k$ satisfies
\begin{equation}
 k+J_{L_0}Da^m_{L_0}(h)k=(R,0)+J_{L_0}a',\qquad
 |a'|\le |Da^m_{L_0}(h)k|+|\Pi_{L_0}(R,0)|\lesssim1
\end{equation}
by \eqref{Eq.diskder} and \eqref{Eq.diskprojdata}. Since $\mathcal S((1+\epsilon)R)=(1+\epsilon)^{-2}\mathcal S(R)$, by \eqref{Eq.droparea} and \eqref{Eq.localarea},
\begin{equation}\label{Eq.transarea}
 D\mathcal S(R)(R+(J_{L_0}a')_1)
 =-2\mathcal S(R)+O_m(L_0^\nu)<0
\end{equation}
for $L_0$ sufficiently large. The implicit function theorem gives the assertion.
\end{proof}

Use $\xi=(1-t)^d w$ and $\zeta=\exp(-\xi/(mL_0))$, and put
\begin{equation}\label{Eq.phdrop}
 \widehat R=(1-t)^{dp}R,\quad \widehat V=(1-t)^{\beta-1}V,\quad
 \widehat Q=(1-t)^{d-1}Q,\quad \widehat N=(1-t)^{2\beta-2}N.
\end{equation}
\begin{lem}\label{Lem.diskphysical}
Let $(R,V)$ be obtained by Proposition \ref{p.disk} from \eqref{Eq.diskgraph}. The map $z$ normalized by $z(t,0)=0$ and $z_\zeta=-mL_0/(\zeta\widehat R)$ defines a solution of \eqref{Eq.Euler} with $g=0$. The $m$ points $z(t,\omega_m^j)$ are material points. The estimates \eqref{Eq.dropTaylor} and the asserted curvature and velocity gradient bounds hold for $t<1$.
\end{lem}
\begin{proof}
We define $z(t,0)=0$, $z_\zeta=-mL_0/(\zeta\widehat R)$. By \eqref{Eq.dropmodes} and \eqref{Eq.diskbounds}, $z$ is regular at zero and $\rr(-z_\zeta)>0$ on the closed disk. By \eqref{Eq.drophol} and \eqref{Eq.phdrop},
\begin{equation}\label{Eq.dropz}
 \p_\xi\left(z_t+\frac{\widehat Q}{\widehat R}\right)=0,\qquad
 \left.\left(z_t+\frac{\widehat Q}{\widehat R}\right)\right|_{\zeta=0}=0,\qquad
 z_t=-\frac{\widehat Q}{\widehat R}.
\end{equation}
By \eqref{Eq.diskproj} and \eqref{Eq.dropz}, the material velocity on the circle is $-\cl{\widehat V}$. At $\zeta=\omega_m^j$ the tangential drift vanishes by symmetry. Thus these $m$ points are material. The normalization $z(t,0)=0$ fixes the conformal center.

We take $P=\rr\widehat N-|\widehat V|^2/2$. In the logarithmic coordinate the second equation of \eqref{Eq.drophol}, after rescaling, reads $\widehat V_t+\widehat Q\widehat V_\xi=\widehat R\widehat N_\xi$. Along a fluid particle the velocity in that coordinate is $\widehat Q-\overline{\widehat V}\widehat R$, by \eqref{Eq.dropz}. Consequently the material derivative of the physical complex velocity equals $\widehat R(\widehat N_\xi-\overline{\widehat V}\widehat V_\xi)=2\partial_zP$, as in the proof of Lemma \ref{Lem.reconstruct}. The momentum equation follows; holomorphy gives zero divergence and curl. Although $\widehat R$ has a pole at the disk center, these equations extend there since the physical conformal map and velocity are holomorphic at that point. The Poisson formula on the disk gives $2\rr\widehat N$ as the harmonic extension of $|\widehat V|^2$. Thus the pressure vanishes on the circle and is strictly positive in the fluid by the variance inequality (the velocity is nonconstant, by the profile convergence and \eqref{Eq.diskclose}). Differentiating the same formula in the inward logarithmic conformal direction gives the difference integral in \eqref{Eq.diska}. The normal derivative and arclength satisfy, for $|y|\leq\pi L$,
\begin{equation}\label{Eq.dropdist}
 A=(1-t)^{\beta-2}|R|a,\qquad
 r\asymp (1-t)^\beta\int_0^{|y|}\langle y'\rangle^{-p}\dd y'.
\end{equation}
By \eqref{Eq.parameters}, \eqref{Eq.diskbounds} and \eqref{Eq.dropdist}, we have
\begin{align}
 (1-t)^\beta+r&\asymp (1-t)^\beta Y^\nu,\label{Eq.diskscale}\\
 A&\asymp (1-t)^{\beta-2}Y^{p+2\alpha-1}
 =\big((1-t)^\beta Y^\nu\big)^{2q-1}\asymp\big((1-t)^\beta+r\big)^{2q-1}.\label{Eq.diskTaylorcalc}
\end{align}
Here we have used $\beta(2q-1)=\beta-2$, $p+2\alpha-1=\nu(2q-1)$. Thus \eqref{Eq.dropTaylor} follows from \eqref{Eq.diskscale} and \eqref{Eq.diskTaylorcalc}. For the curvature, differentiate the tangent of the curve with respect to $y$ using $\partial_y z(t,e^{-\ii y/(mL)})=\ii(1-t)^\beta/R$. Dividing by the arclength density gives
\[
 |\kappa|\le (1-t)^{-\beta}|R_y|\lesssim (1-t)^{-\beta}Y^{-\nu}.
\]
For the velocity gradient, the complex derivative in the physical plane has modulus
\[
 |\partial_z(\widehat V\circ z^{-1})|\lesssim (1-t)^{-1}|R V_y|
 \lesssim (1-t)^{-1}Y^{-s}
\]
on the boundary. The inequalities follow from \eqref{Eq.diskclose} and the corresponding bounds for the reference fields. The complex derivative is holomorphic in the fluid, so the upper bound holds also in the interior. The lower bounds for the two suprema follow by evaluating at a fixed point of the rescaled boundary where the respective profile curvature or velocity derivative is nonzero and using local convergence. The curvature is not identically zero because the two limiting rays have angle $\pi\nu<\pi$, and the velocity derivative is not identically zero by \eqref{Eq.tails}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{Thm.drop}]
By \eqref{Eq.droplift} it suffices to prove the result for $g=0$.
Proposition \ref{p.disk} yields \eqref{Eq.diskgraph}. By Lemma \ref{Lem.ondisk} we can choose the data in \eqref{Eq.polypair} on this manifold. Lemma \ref{Lem.diskphysical} gives the solution for $t<1$. We first prove that the limiting conformal map is one-to-one on the closed disk. By \eqref{Eq.diskbounds}, $|\zeta\widehat R|\lesssim1$ and $\rr(\zeta\widehat R)\gtrsim|\zeta\widehat R|$ on the circle. By the minimum principle and integration on chords, for $\zeta_1,\zeta_2\in\cl{\mathbb D}$, $\zeta_1\ne\zeta_2$, we obtain
\begin{equation}\label{Eq.chords}
 \rr\frac{z(t,\zeta_1)-z(t,\zeta_2)}{\zeta_2-\zeta_1}
 =\int_0^1\rr(-z_\zeta)(t,\zeta_2+s(\zeta_1-\zeta_2))\dd s\geq c>0 .
\end{equation}
We prove convergence of the traces away from the marked points. Use the real physical conformal coordinate $\xi$ on the circle, so that $\zeta=e^{-\ii\xi/(mL_0)}$ and $y=e^{d\sigma}\xi$ on the first cell. Differentiation at fixed $\xi$ in the rescaled fields is $\partial_\sigma+dy\partial_y$. The coefficient estimates in Lemmas \ref{Lem.diskerr} and \ref{Lem.diska} and \eqref{Eq.diskclose} give
\[
 |C|\lesssim Y^{-s},\qquad |B|\lesssim Y^{1-s},\qquad a\lesssim Y^{2\alpha-1}.
\]
For example, estimate the differentiated projection of the mixed product by \eqref{drop_evolve7} with input weights $Y^p,Y^\alpha$ and use the local difference estimate; the exceptional mode is bounded by $CL^{p-1}Y^\alpha\lesssim Y^{-s}$. Integrating the differentiated drift from zero gives the bound for $B$ since $s<1$. The same estimates hold through the available low scaled derivatives. The normalized equations in \eqref{Eq.RV} therefore imply
\[
 \left|(\partial_\sigma+dy\partial_y)\log\widehat R\right|\lesssim Y^{-s},
 \qquad
 \left|(\partial_\sigma+dy\partial_y)\widehat V\right|
 \lesssim e^{-d\alpha\sigma}Y^{\alpha-s}.
\]
Use the branch of the logarithm determined by $\rr(\zeta\widehat R)>0$ on the first cell. These estimates hold for the logarithmic spatial derivatives in $y$ through the low orders in \eqref{Eq.diskclose}. At higher fixed orders for smooth data one may use the bounds in \eqref{Eq.diskbounds} in the multilinear estimates with weight loss $M^{3\theta}$, giving $Y^{-s+3\theta}$ instead of $Y^{-s}$ in the normalized equations. This still decays at large $Y$. Away from the marked points $Y\asymp L$ and integration in $\sigma$ gives convergence of the physical traces, smoothly there for smooth data. This step uses the normalized equations, not merely the convergence at fixed rescaled $y$.

On the circle the derivative of the map satisfies
\[
 |z_\zeta(t,\zeta)|\lesssim\sum_{j=0}^{m-1}|\zeta-\omega_m^j|^{-p},
 \qquad |\widehat V(t,\zeta)|\lesssim1 .
\]
For the first inequality use \eqref{Eq.diskbounds}, \eqref{Eq.phdrop} and $Y\asymp(1+L^2|\zeta-\omega_m^j|^2)^{1/2}$ in the $j$th cell (constants may depend on $m$). For the second use $d\alpha=\beta-1$ and $Y\lesssim L$. The derivative bound also holds in the disk, by comparison with the positive harmonic function $\sum_j\rr(1-\overline{\omega_m^j}\zeta)^{-p}$, which is comparable to the sum on the right. To justify comparison, one may first replace each $\omega_m^j$ in that function by $r\omega_m^j$ with $r<1$ sufficiently close to one for each fixed $t<1$, apply the maximum principle with a uniform constant, and let $r\uparrow1$. Its square is integrable on the disk because $p<1$.

The boundary derivatives converge at every unmarked point and are dominated by an integrable function of the circle coordinate. Thus the derivatives converge in $L^1$ on the circle, which gives uniform convergence of $z$ there using the mean-zero normalization $z(t,0)=0$, and hence in the closed disk by the maximum principle. By holomorphy we obtain convergence of derivatives on compact subdisks. The bounded boundary velocities converge away from the marked points; the Poisson formula and dominated convergence give convergence on compact subdisks of the pulled-back velocities. Letting $t\uparrow1$ in \eqref{Eq.chords} proves injectivity on the closed disk. Therefore the limiting map gives a fluid domain and the limiting velocity in it.

To obtain strong convergence of the zero extensions, pull back the squared kinetic energy to the common unit disk. Its integrand is $|\widehat V(t,\zeta)|^2 |z_\zeta(t,\zeta)|^2$. By the preceding estimates this is dominated by $C\sum_j|\zeta-\omega_m^j|^{-2p}$, integrable on the disk, and converges pointwise inside it. The same domination applies when pairing the zero extension of the velocity against any bounded continuous compactly supported test function: after the change of variables the test function is evaluated at $z(t,\zeta)$ and the complex velocity has the two corresponding real components. Thus the velocities converge weakly in $L^2(\R^2)$ by density and uniform boundedness, and their norms converge to the norm of the limiting velocity. This proves the asserted strong convergence.

We identify the angle at $1$. For a fixed small $|\xi|>0$ on the first cell, integrate the estimates for $\log\widehat R$ and $\widehat V$ above from the time at which $|y|=M$ to one. Since $Y\asymp |y|$ there, the variation is bounded by $CM^{-s}$ and $C|\xi|^\alpha M^{-s}$, respectively. For fixed $M$ let $\xi\to0$ and use \eqref{Eq.diskbounds} and \eqref{Eq.roots}. Then let $M\to\infty$ and use \eqref{Eq.tails}. We obtain
\[
 \widehat R(1,i\xi)\sim c_R(i\xi)^p,\qquad
 \widehat V(1,i\xi)\sim c_V(i\xi)^\alpha .
\]
Integrating $\partial_\xi z=\ii/\widehat R$ gives the leading term of $z(1,e^{-\ii\xi/(mL_0)})-z(1,1)$ as $(i\xi)^\nu/(\nu c_R)$. Its bounding rays enclose the fluid angle $\pi\nu$; the fluid side is the image of the right half-plane in the local logarithmic coordinate. The other angles follow by rotation, and the smooth convergence away from the marked points rules out additional corners. At the material point $z(t,1)$, the displacement from its terminal position is $\int_t^1\overline{\widehat V(t',1)}\dd t'$. Dividing by $(1-t)^\beta$ and using the local profile limit gives $\overline{V_*(0)}/\beta=Z(0)$. The rescaled derivatives converge on bounded $y$ intervals by \eqref{Eq.diskbounds}, and integration gives the stated local similarity limit, with the rotations at the other marked points. For data with only $n+8$ derivatives the preceding argument at the available orders gives the angles and the rates. For polynomial data analyticity follows from the proof of Proposition \ref{p.disk}. Incompressibility, the kinematic condition and $P|_{\p\Omega}=0$ give conservation of area and kinetic energy in the falling frame; the kinetic energy is strictly positive since the velocity is nonconstant. If the constructed area is $S_0$, set $\ell=(S/S_0)^{1/2}$ and transform the zero-gravity solution by
\[
 \Omega_{\rm new}(t)=\ell\Omega(t/T),\qquad
 u_{\rm new}(t,x)=\frac{\ell}{T}u(t/T,x/\ell),\qquad
 P_{\rm new}(t,x)=\frac{\ell^2}{T^2}P(t/T,x/\ell).
\]
The dilation is fixed on the entire level $\mathcal S=S_0$ near the polynomial point and maps that level invertibly to $\mathcal S=S$. By \eqref{Eq.transarea} in Lemma \ref{Lem.area} the codimension in the new level $\mathcal S=S$ is still $N$. Finally apply the falling-frame transformation \eqref{Eq.droplift} with the prescribed physical gravity $g$. The shape, symmetry and conserved kinetic energy in the falling frame are those of the rescaled zero-gravity solution.
\end{proof}

% ---------------------------------------------------------------------
\section{The initial value problem with a corner}\label{prof}
\subsection{The self-similar solution issuing from a wedge}\label{continuation}
We prove existence of the wedge profile by applying degree to the map in \eqref{Eq.Unew} and \eqref{Eq.knew}. Throughout this section we use \eqref{Eq.outpar}. Recall the equations \eqref{kin}, \eqref{pressure} and the change of variables \eqref{chart}.
In coordinates $(\zeta,\eta)\in\mathcal S=\R\times(-1,1)$ write $\Phi=(X,Y)$, $Q=\p_{(\zeta,\eta)}\Phi$ and $M=(\det Q)Q^{-1}Q^{-T}$. Use $\nabla_0$ for the flat strip gradient, so $\del=Q^{-T}\nabla_0$ on scalars. We use the same symbols for pullbacks. Write $|\,\cdot\,|_{j,\mu}$ for the $C^{j,\mu}$ norm on unit strip patches including the sides, centered at the indicated $\zeta$, with $\mu=\min(1/8,a/4)$. For traces this notation refers to unit $\zeta$ intervals. All weights are equivalent on a fixed enlargement of a patch. We use the local interior and flat boundary divergence form Schauder estimates \cite{GT}.
 
\begin{lem}\label{strip}
Consider $-\dv_0(M\nabla_0 v)=b+\dv_0 B$ with zero side values, where $M$ is a real symmetric uniformly elliptic matrix on the strip with uniformly bounded patch $C^\mu$ coefficients. Let $W$ be a positive weight equivalent on unit patches, with a uniform equivalence constant. Suppose that along every sequence of translated patches the coefficients and ratios $W(\zeta+\cdot)/W(\zeta)$ admit local limits on the entire strip, and the only homogeneous zero-side solution bounded by a multiple of the limiting weight is zero. Suppose also that at each end the weight is bounded below, or decays more slowly than an available exponential decay rate for finite-energy homogeneous tails. Then
\begin{equation}\label{inverse}
 \sup W^{-1}|v|_{1,\mu}\lesssim\sup W^{-1}(|b|_{0,\mu}+|B|_{0,\mu})
\end{equation}
and the inverse exists in this class. The hypotheses on limits may be taken across a family. The inverse remains bounded for small complex perturbations in the patch $C^\mu$ norm.
\end{lem}
\begin{proof}
The local divergence-form Schauder estimate on a patch bounds $|v|_{1,\mu}$ by the supremum of $v$ and the source norms on an enlarged patch. The equivalence of the weights allows us to take the weighted supremum. It remains to bound $\sup|v|/W$. If this estimate fails, take solutions normalized so that this supremum equals one and the weighted source norms tend to zero. Translate each solution to a point of normalized size at least $1/2$ and divide its values by the weight at the center. On each fixed translated compact substrip the normalized functions are bounded, by the compactness assumption for the ratios of weights. The local estimates and compactness in a smaller H\"older exponent give a subsequential limit on the entire strip, including the sides. It solves the homogeneous equation for the limiting matrix, has zero side values and is bounded by the limiting weight. Its value at the limiting observation point has modulus at least $1/2$. This contradicts the hypothesis. The same argument works for a family of matrices and weights.

We now prove existence. For compactly supported sources use the transverse Poincar\'e inequality
\[
 \int_{\mathcal S}|v|^2\le (2/\pi)^2\int_{\mathcal S}|\partial_\eta v|^2
\]
and Lax--Milgram on $H^1_0(\mathcal S)$. To estimate its decay on the right tail, take a cutoff which vanishes before the homogeneous tail and equals one after a fixed transition interval, and multiply it by $e^{\delta\min(\zeta,A)}$. Denote the product by $\varphi$. Testing the homogeneous equation with $\varphi^2 v$ gives
\[
 \int M\nabla_0(\varphi v)\cdot\nabla_0(\varphi v)
 =\int v^2 M\nabla_0\varphi\cdot\nabla_0\varphi .
\]
This follows by expansion and symmetry of $M$. On the homogeneous tail past the transition, $|\varphi'|\le\delta\varphi$. If $\Lambda$ is an upper ellipticity bound and $\lambda$ a lower bound, the contribution there is at most $\Lambda\delta^2\int|\varphi v|^2$. The transition contributes a constant independent of $A$, and transverse Poincar\'e absorbs the tail term for $\Lambda\delta^2<\lambda(\pi/2)^2$. If the matrix tends to $\operatorname{diag}(b_1,b_2)$, use the sharper bounds $M_{11}\le b_1+\epsilon$ and $M\ge\operatorname{diag}(b_1,b_2)-\epsilon I$ on a sufficiently distant tail. The same calculation works provided $(b_1+\epsilon)\delta^2<(b_2-\epsilon)(\pi/2)^2$, so we may take any $\delta<(\pi/2)\sqrt{b_2/b_1}$. Let $A\to\infty$ and use the local estimates to obtain decay in the patch $C^{1,\mu}$ norm. The left tail is treated by reflection. The hypothesis on $W$ now gives finite weighted norm for the compactly supported problem. Only a strict gap between the weight decay and the tail rate is used; the initial point of the tail may depend on the individual matrix.

For general sources cut them off on intervals of increasing length, with cutoffs having uniform patch $C^{1,\mu}$ bounds. By \eqref{inverse} the compact-source solutions are bounded uniformly in the weighted norm. Take a diagonal limit on compact substrips, passing to the equation weakly; the local bounds at exponent $\mu$ persist. Uniqueness follows from the homogeneous assumption. Finally, in the complexified weighted spaces the term $\dv_0((M_{\rm new}-M)\nabla_0 v)$ has source norm bounded by $C\|M_{\rm new}-M\|_{C^\mu_{\rm patch}}\sup W^{-1}|v|_{1,\mu}$. Compose with the inverse for $M$ and use the Neumann series; for sufficiently small coefficient difference this gives the required inverse.
\end{proof}

Here and below, if $u$ is a logarithmic coordinate and $d\zeta/du=1/\ell$ with $|\p_u^j\ell|\lesssim\ell$ for $j=1,2$, one more $u$ derivative of the data and coefficients in \eqref{inverse} gives the same estimate for $\p_u v$, with the additional product of the differentiated coefficient and $\nabla_0v$. Indeed, pull the equation back by $u\mapsto u+\delta$. The Jacobian is $j=\ell(u)/\ell(u+\delta)$. With $D_j=\operatorname{diag}(j,1)$ the transformed coefficients and sources are $jD_j^{-1}M(u+\delta)D_j^{-T}$, $jb(u+\delta)$ and $jD_j^{-1}B(u+\delta)$. Subtract and use difference quotients. The same proof applies to time when the Jacobian and weights are locally comparable in time.

Let $\mathcal B$ be the space of pairs $(k,U)$ with bounded $C^{1,\mu}$ norm on unit intervals of $u=\log X$ multiplied by $(1+X)^{a/2}$, using the supremum of these norms. For wedge estimates set $\ell=e l$, $L=X\ell$ and
\begin{equation}\label{cart}
 \Phi=(X,\eta h(X)),\qquad d\zeta/du=1/\ell .
\end{equation}

\begin{lem}\label{wedgeinverse}
On bounded balls of $\mathcal B$, uniformly for $e$ in compact subsets of $(0,\tan(\pi/(2(1+q))))$, the Dirichlet solutions are unique with
\begin{equation}\label{west}
 |f-v|_{1,\mu}\lesssim L A_0,\qquad |P|_{1,\mu}\lesssim L^2 A_0^2 .
\end{equation}
The same estimates are uniform as $e\to0$ on a fixed ball. Near $X=0$, $|\del f-e_X|_{0,\mu}\lesssim1-A_0$. The map $\mathcal M_e$ is compact, real analytic in its inputs and jointly continuous with $e>0$.
\end{lem}
\begin{proof}
By \eqref{cart}, we have
\begin{equation}\label{Eq.wedgemat}
 \frac QL=\begin{pmatrix}1&0\\\eta m&h/L\end{pmatrix},\qquad h/L=e^U,\qquad |m|\lesssim\ell .
\end{equation}
The weights for the first and second Dirichlet problems are $LA_0$ and $L^2 A_0^2$, respectively. For the improved estimate at the cusp use the weight $L(1-A_0)$ near zero, equal to $LA_0$ near infinity with a positive smooth interpolation. We verify the hypotheses of Lemma \ref{strip} for these weights. The scalar equation in \eqref{chart} gives $A\asymp A_0$, $1-A\asymp1-A_0$ on bounded balls of $\mathcal B$, including their local scaled first derivatives. For the shape, \eqref{Eq.wedgemat} follows by $\partial_\zeta X=L$ and $\partial_\zeta h=Lm$. Since $\ell=e l$ and $h/L=e^U$, the matrices and their inverses are uniformly bounded and the patch $C^\mu$ bound follows from the $C^{1,\mu}$ bound in $u$. The weight ratios on these patches are controlled by their logarithmic derivatives in $u$, with $\partial_\zeta=\ell\partial_u$.

If $e\to0$ or the patch centers tend to $X=0$, then $\ell\to0$. On every bounded translated strip the variations of $X$, relative to its center value, and of $k,U$ tend to zero. The slope $m=O(\ell)$ tends to zero. Thus the limiting matrices are positive constant diagonal matrices and the normalized weights are constant. The only bounded homogeneous solution with zero side traces is zero: expansion in the transverse Dirichlet sine basis yields longitudinal exponentials of nonzero real rates, neither of which is bounded on the entire line. If $X\to\infty$ and $e$ is bounded below, the decay in the norm $\mathcal B$ gives $U,\partial_u U\to0$ and $h/X,m\to e$. The scaled physical domains in translated strip coordinates converge to the straight wedge; the normalized weights there are proportional to $X^q$ or $X^{2q}$. In log-polar coordinates the homogeneous Dirichlet modes have longitudinal rates $\pm j\pi/(2\theta)$, $j\ge1$. Since
\begin{equation}\label{Eq.wedgegap}
 q<2q<1+q<\frac{\pi}{2\theta},
\end{equation}
neither sign satisfies the bound by $X^q$ or $X^{2q}$ at both wedge ends. This also applies to the third weight, whose far-end exponent is $q$.

At a finite center along a sequence with $e$ bounded below, pass to a local limit of $k,U$ using their uniform $C^{1,\mu}$ bounds. The limiting physical domain still ends in a cusp and is asymptotic to the wedge. The weights vanish at zero and grow at most as $X^{2q}$ at infinity. To prove uniqueness, choose $2q<\kappa<\pi/(2\theta)$, and then an angle slightly larger than $\theta$ on which $\cos(\kappa\phi)$ is positive. For large $|Z|=r$ the domain lies in this sector. On its exterior compare the absolute value of the homogeneous solution with $Cr^{-\kappa}\cos(\kappa\phi)+\varepsilon r^\kappa\cos(\kappa\phi)$. Choose $C$ to dominate on the fixed inner circle and then the outer circle sufficiently large for the second term to dominate there. Both terms are harmonic, and the solution vanishes on the arms. Letting the outer radius tend to infinity and $\varepsilon$ decrease to zero gives decay at infinity. At zero the weight vanishes, and the maximum principle on truncated domains proves uniqueness in the whole domain. For existence, the weights grow at infinity and decay only subexponentially at the cusp in the strip coordinate: there $\ell\asymp e X^{2d}$ and $-\zeta\asymp X^{-2d}/e$, whereas the weights are powers of $X$. All hypotheses of Lemma \ref{strip} are verified, uniformly also as $e\to0$.

For the harmonic equation subtract the boundary lift $v(X)$. The source is $\dv_0(M\nabla_0 v)$ with $|\nabla_0 v|_{0,\mu}\lesssim LA_0$ from the scalar equation in \eqref{chart}. The inverse estimate first gives the bound for $f-v$ and then $|\nabla_0 f|_{0,\mu}\lesssim LA_0$. Thus the scalar pressure source $2\nabla_0 f\cdot M\nabla_0f$ is bounded by $CL^2 A_0^2$, giving the second part of \eqref{west}. Near the cusp subtract $X$ from $f$ and $v$. Since $v-X=-X(1-A)$ and $|v'-1|\lesssim1-A_0$, the source for this difference is bounded by $CL(1-A_0)$. More precisely, subtract the lift $v-X$ multiplied by a cutoff in $X<2$ from $(f-X)$ with the same cutoff; the terms involving the cutoff are supported away from the cusp and satisfy the interpolated weight bound. The inverse estimate and division by the conformal length $L$ give $|\del f-e_X|_{0,\mu}\lesssim1-A_0$ there.

For changes in $e$ or the input functions, freeze the strip coordinates at a given real pair and transform the equations to that strip by the corresponding change of variables. The transformed matrices and lifted sources depend continuously on the inputs in the specified patch norms. They are real analytic, since \eqref{chart} determines $A$ by a scalar analytic implicit equation on $(0,1)$; using $A$ or $1-A$ as the normalized unknown at the respective ends gives uniform implicit bounds there. In complex coordinates use the bilinear extension $2\nabla_0 f\cdot M\nabla_0 f$ of the real pressure source. Lemma \ref{strip} and its perturbation argument thus give analytic dependence of the Dirichlet solutions near each real input.
On the arm we have
\begin{equation}
 \omega(X)=\int_0^{h(X)}f_X(X,Y)\dd Y,\qquad \omega'=mf_X-f_Y .
\end{equation}
By \eqref{west}, \eqref{Eq.Unew} and \eqref{Eq.knew}, in the patch $C^\mu$ norm,
\begin{align}
 |\dot U_{\rm new}|_{0,\mu}&\lesssim
 \begin{cases}1-A_0,&X\to0,\\ C_e A_0,&X\to\infty,\end{cases}
 &|\dot k_{\rm new}|_{0,\mu}&\lesssim
 \begin{cases}\ell/(1-A_0),&X\to0,\\ C_e A_0,&X\to\infty.\end{cases}\label{Eq.wedgetail}
\end{align}
Indeed the harmonic estimate at the cusp gives $\omega/h=1+O(1-A_0)$ there, and $\omega/h=O(A_0)$ at infinity, by integration across the section and $|\del f|\lesssim A_0$. The scalar factors in \eqref{Eq.Unew} have the same bounds as their reference values by \eqref{chart}. These estimates in local $C^\mu$ give the first bound in \eqref{Eq.wedgetail}; its integral from infinity converges and produces $U_{\rm new}$ bounded in $\mathcal B$. On the new graph the weights and estimates just proved therefore apply again. In particular $h_{\rm new}/X\asymp\ell$ and $|(P_{{\rm new},X})_b|_{0,\mu}\lesssim L A_0^2$. Inserting this bound in \eqref{Eq.knew} gives the second bound in \eqref{Eq.wedgetail}. For the regularity gain at finite positive $X$, the identity for $\omega'$ implies that $\omega$ is locally $C^{1,\mu}$ up to the arm, and hence $U_{\rm new}$ and $h_{\rm new}$ are locally $C^{2,\mu}$ by \eqref{Eq.Unew}. The harmonic lift $v$ is locally $C^{1,\mu}$, so the pressure source on this new graph is $C^\mu$ and the zero boundary values and the $C^{2,\mu}$ graph give $P_{\rm new}$ locally $C^{2,\mu}$. Consequently $k_{\rm new}$ is locally $C^{2,\mu}$ as well. These local gain bounds are uniform on each compact positive $X$ interval for inputs in a bounded ball and $e$ in a compact positive interval.

We pass from unit strip patches to unit $u$ intervals. For differences of the trace at distances at most $c\ell$ in $u$, use the strip H\"older bound with the factor $\ell^{-\mu}$; at greater distances use the supremum bound. The weights and $\ell$ are comparable on each unit $u$ interval. Near zero the resulting derivative bounds are $O_e(X^{d(1-2\mu)})$ since $1-A_0\asymp X^d$ and $\ell\asymp e X^{2d}$. Near infinity they are $O_e(X^{-a})$. Integration gives finite limits at zero, approached with a positive power, and decay $O_e(X^{-a})$ at infinity. These estimates give the bound in $\mathcal B$ and uniform small tails in the weighted $C^{1,\mu}$ norm after subtraction of the limiting constants at zero. Together with the local compact embedding of $C^{2,\mu}$ into $C^{1,\mu}$ and compactness of the bounded constants at zero, this proves compactness uniformly on compact positive $e$ intervals. The same weighted integral estimates for the complexified equations and the inverse construction above give real analytic dependence of the map and continuity in $e>0$.
\end{proof}

% ---------------------------------------------------------------------

All a priori estimates in the homogeneous problem are uniform for $0<e\le e_+<\tan(\pi/(2(1+q)))$, with $q$ fixed. Put $\theta_+=\arctan e_+$.

\begin{lem}\label{sign}
At a fixed point, \eqref{eul} holds in similarity variables. On the upper arm
\begin{align}
 &0<m<e,\qquad m'>0,\qquad v'>0,\qquad \omega'>0,\label{mon}\\
 &0< R_1:=\omega/v<\tan(q\theta),\qquad R_1'=(1-mR_1)n_1/(Dv)>0.\label{ratio}
\end{align}
In the fluid $|F|\lesssim X$ and $\rr F_Z>0$.
\end{lem}
\begin{proof}
At a fixed point both functions are locally $C^{2,\mu}$ by the gain in Lemma \ref{wedgeinverse}. Iterating gives smoothness off zero. The vector
\begin{equation}
 (\beta-1)u+((u-\beta Z)\cdot\del)u+\del P
\end{equation}
has zero divergence by \eqref{pressure} and zero curl because $u$ is a potential flow. In this vector formula $Z$ denotes $(X,Y)$. The first component is harmonic and vanishes on the arms by \eqref{kin}: along the arm $(u-\beta Z)\cdot\del=(v-\beta X)\partial_X$ on traces. The component tends to zero at the cusp by the estimates of Lemma \ref{wedgeinverse}, and is $O(X^q)$ at infinity (use $|\del f|\lesssim A_0$, $|\del P|\lesssim LA_0^2$). The uniqueness argument of Lemma \ref{wedgeinverse} with the growing wedge barrier proves that this component vanishes. Zero divergence and curl then imply that the second component is constant, and it vanishes by odd symmetry. This proves the momentum equation. The pressure is superharmonic, vanishes on the arms and tends to zero at the cusp; at infinity it is $O(X^{2q})$. Comparison on truncated domains with an arbitrarily small positive harmonic barrier of degree between $2q$ and $\pi/(2\theta)$ gives $P\ge0$. Since the velocity is nonconstant, the pressure source is not identically zero. The strong maximum principle and the Hopf lemma give $P>0$ and $n_1>0$ on the upper arm.
 
The second momentum equation on the arm yields $D\omega'=(\beta-1)\omega+n_1$. Near zero $\omega/h\to1$. Consequently $\omega,\omega'>0$, and then $m>0$, $(P_X)_b=m n_1>0$ and $v'>0$. Differentiating the first equation of \eqref{kin} gives
\begin{equation}\label{curv}
 Dm'=\omega'+mv' .
\end{equation}
As $m\to e$ at infinity by \eqref{chart}, this proves \eqref{mon}. Rescale by $F(RZ)/R^q$ as $R\to\infty$. The local estimates on annuli and uniqueness on the limiting wedge give the limit $Z^q/\rr((1+ie)^q)$, first for the real part with boundary value $X^q$, then for the conjugate, normalized on the axis. Thus $R_1$ tends to zero at the cusp (where $\omega/h\to1$ and $h/X\to0$) and to $\tan(q\theta)$ at infinity. Subtracting the two arm momentum equations gives the derivative in \eqref{ratio}, using $(P_X)_b=m n_1$. The strict angle condition gives $e\tan(q\theta)<1$. In particular at every point where $R_1\le\tan(q\theta)$ its derivative is positive. If $R_1$ reached that final value at a finite $X$, it would cross above it and could not return from above through it. But convergence to the final value from above would force $mR_1<1$ for all sufficiently large $X$, and hence a positive derivative there, also impossible. This proves \eqref{ratio}.

Use the two boundary size estimates $v<X$ and $\omega<eX$ and comparison with multiples of $X$, using the individual sublinear growth at infinity. Finally $\rr F_Z=(v'+m\omega')/(1+m^2)>0$ on the arm, $F_Z\to1$ at the cusp and $F_Z\to0$ at infinity by Lemma \ref{wedgeinverse}. Symmetry and the maximum principle finish the proof.
\end{proof}

The following local compactness statement will be used to bound the velocity gradient. On a graph patch of fixed size with bounded $C^{1,1}$ norm and tangent angle $\psi$, let $G$ be bounded and holomorphic on one side, continuous to the arc. If $\rr(e^{2i\psi}G)$ is uniformly Lipschitz on the arc, then $G$ is uniformly $C^{1/2}$ on smaller patches. To see this, solve the local harmonic Dirichlet problem with trace $2\psi$ multiplied by a cutoff on the arc and zero elsewhere. Take it as the imaginary part of a holomorphic function $B_1$, normalizing the real part at an interior point. Both parts are uniformly $C^{3/4}$ locally. Indeed the boundary Hölder estimate for the harmonic extension follows also by comparing with the positive harmonic power of degree $3/4$ on a slightly enlarged tangent half-plane sector. Interior gradient estimates give the bound $C\,\operatorname{dist}^{-1/4}$ for both gradients. Integrate along inward segments and along a parallel curve at depth comparable to the distance between the two points. Apply the same argument with exponent $1/2$ to the real part of $e^{B_1}G$, whose trace is now uniformly $C^{3/4}$. This proves the assertion with constants depending only on the stated bounds and patch sizes.

\begin{prop}\label{strain}
There is a constant $C(q,e_+)$ such that every fixed point satisfies $\sup|F_Z|\le C(q,e_+)$.
\end{prop}
\begin{proof}
We write $G=F_Z$ and $\psi=\arctan m$. The cancellation of the pressure in the tangential equation gives
\begin{equation}\label{oblique}
 \rr(e^{2i\psi}G)=\frac{v'-m\omega'}{1+m^2}
 =\frac{(\beta-1)(v-m\omega)}{D(1+m^2)} .
\end{equation}
Suppose $N_j=\sup|G_j|\to\infty$. Since $G_j\to1$ at zero and $G_j\to0$ at infinity by Lemma \ref{wedgeinverse}, the maximum for $N_j>1$ is attained on the boundary, and we may choose it on the upper arm, say at $Z_j=X_j+i h_j$, $h_j=h(X_j)$. Write $L_j=X_j/N_j$. On $|X-X_j|\le X_j/2$, equation \eqref{curv} gives $|m'|\lesssim N_j/X_j$. The right hand side of \eqref{oblique} is bounded by a constant independent of $j$ since $D\ge(\beta-1)X$ and $|v|+|\omega|\lesssim X$. Its derivative is bounded by $CN_j/X_j$, using $|v'|+|\omega'|\lesssim N_j$ and $D'=\beta-v'$. First consider $h_j/L_j\to0$. Use units of length $h_j$ centered at $X_j$ on the axis. From $\omega\le N_j h$ and \eqref{kin},
\begin{equation}
 0<m\le (\beta+N_j)h/((\beta-1)X).
\end{equation}
In particular $|(\log h)'|\lesssim N_j/X_j$ near $X_j$. Integration over $|X-X_j|\le R h_j$ gives $h(X)/h_j\to1$ for every fixed $R$; the same inequality for $m$ gives convergence of the slopes to zero. The second derivatives of the rescaled graphs are bounded by $C h_j/L_j$. The traces on the right in \eqref{oblique}, divided by $N_j$, tend uniformly to zero and have Lipschitz constant at most $C h_j/(N_jL_j)$ in the rescaled variable. The local compactness just proved applies also on the reflected arm. A subsequential limit of $G_j/N_j$ has modulus one at the upper center, is bounded, and has real part zero on both sides. Strip uniqueness gives a purely imaginary constant, zero by symmetry. This is impossible.

It remains to consider a subsequence on which $h_j/L_j$ is bounded below. In coordinates $\xi=(Z-Z_j)/L_j$ consider the upper half of the fluid and the functions
\begin{equation}
 F_j^\sharp(\xi)=F_j(Z_j+L_j\xi)/X_j,\qquad (F_j^\sharp)'=G_j(Z_j+L_j\xi)/N_j .
\end{equation}
The top graphs converge locally in $C^1$, by \eqref{curv}, to a graph over the entire line with angles $0\le\psi\le\theta_+$. The axis either remains a horizontal line or escapes to $-\infty$. In the first case the preceding logarithmic bound on $h$ prevents contact on compact intervals. For each fixed compact set of rescaled abscissae, $X/X_j=1+O(1/N_j)$, so Lemma \ref{sign} gives $|F_j^\sharp|\le C(1+o(1))$ there and $|(F_j^\sharp)'|\le1$. The bounds for the limiting functions are therefore global. At the top, the normalized oblique trace has size $O(N_j^{-1})$ and Lipschitz constant $O(N_j^{-1})$ in the new coordinates. Apply the local compactness statement to the derivative, including the point $\xi=0$ on the moving boundary. Use reflection near the axis if it remains at finite depth. We obtain bounded holomorphic $F^\sharp$ and $G^\sharp=(F^\sharp)'$, with $|G^\sharp(0)|=1$ and
\begin{equation}
 \rr(e^{2i\psi}G^\sharp)=0 \quad\text{on the top}.
\end{equation}
Both components of $F^\sharp$ are nondecreasing along the top by \eqref{mon}. On the axis, if present, $F^\sharp$ is real and nondecreasing by Lemma \ref{sign}.

These facts imply $\int |G^\sharp|^2<\infty$ over the limit domain. Indeed use Green's formula componentwise with test function $\chi_R^2 F^\sharp$, where $\chi_R$ equals one on the radius $R$ disk and vanishes outside the radius $2R$ disk with $|\del\chi_R|\le C/R$. The boundary term is bounded independently of $R$ since $|\p_n F^\sharp|=|\p_{\rm tan} F^\sharp|$ and the total variation of both traces is bounded. Absorb the cross term by Cauchy-Schwarz using $\int|\del\chi_R|^2\lesssim1$. These integrations are justified by first offsetting the boundary on compact sets, using continuity of the derivatives.

If the axis is present, the imaginary part is zero there. On the top it is nonnegative and increasing in the weak sense. A strictly positive value at any point forces infinite energy by integrating the vertical Cauchy-Schwarz lower bound $c/(C+e_+ x)$ over all sufficiently large abscissae $x$. Hence the imaginary trace vanishes on top. The tangential identity $\p_x\rr F^\sharp=m\,\p_x\ii F^\sharp$ there, from the zero oblique trace, then gives $G^\sharp(0)=0$.

If the rescaled axis escapes to infinity, each circle centered at the origin meets the top graph in two points. Indeed the graph is nondecreasing and passes through the origin, so the distance to the origin is strictly increasing on either side as one moves away from it. If either trace component is nonconstant, its values at these two points differ by at least a fixed positive amount for all large $R$. Cauchy-Schwarz on the circular arc in the domain bounds the energy per unit radius below by $c/R$, again impossible. Constant traces contradict $|G^\sharp(0)|=1$.
\end{proof}

\begin{lem}\label{ends}
Uniformly over fixed points,
\begin{equation}
 A\asymp A_0,\qquad 1-A\asymp 1-A_0,\qquad H_1\asymp e l,\qquad
 |F_Z|_{0,\mu}\lesssim A_0,\qquad |\del P|_{0,\mu}\lesssim h A_0^2
\end{equation}
in the coordinates \eqref{cart}.
\end{lem}
\begin{proof}
Set $c_*=1-e_+\tan(q\theta_+)>0$ and $I=A(1-mR_1)$. Equations \eqref{kin} and \eqref{ratio} give
\begin{equation}\label{I}
 \dot I=-I(1-A)/(\beta-A)-(\omega/X)\dot m,\qquad
 \dot{\log A}=-(1-A)/(\beta-A)+m\dot R_1/(1-mR_1).
\end{equation}
Rescale distances and velocities by the same factor to put $I(1)=c_*/2$ temporarily. This is possible since $I$ goes from one to zero. For $X\ge1$, $A\le I/c_*\le1/2$, so the first identity implies power decay with exponent at least $1/(2\beta)$. Now the second identity gives $A\asymp X^{-a}$ there, since $\int_1^\infty A\,d\log X$ is bounded and $R_1$ is bounded and increasing. In particular the far coefficient in these units lies between fixed positive constants. Its original value is one and it changes by the power $-a$ of the length unit. The change of units is thus bounded in both directions. We keep the temporary units until the end estimates are established.

By Proposition \ref{strain} and the integral for $\omega$, 
\begin{equation}\label{Heq}
 0<\dot{\log H_1}=(A+\omega/h)/(\beta-A)\lesssim1,\qquad m\lesssim H_1 .
\end{equation}
Also $\dot H_1\lesssim e A$ by \eqref{ratio}, so $H_1\asymp e$ first for all sufficiently large $X$ and then down to $X=1$. For $X\le1$, $A\ge I\ge c_*/2$, so $H_1\lesssim e X^\delta$ for some $\delta>0$.

Here $A_0$ always denotes the explicit comparison function of the current coordinate. For the far gradient bound in the temporary units first use comparison with the superharmonic function $C X^q$ for each component of $F$, since $v\lesssim X^q$ and $|\omega|\lesssim v$. At infinity add a small growing barrier as before. If $N=\sup |G|/A_0$ were unbounded along a sequence, choose points with ratio at least $N/2$ (each $N$ is finite by \eqref{west}). Their abscissae $X_*$ tend to infinity by Proposition \ref{strain}. In units of $h_*$ about the axis at $X_*$, the functions $G/(N A_0(X_*))$ are locally bounded on fixed small patches and their oblique real traces tend to zero with bounded Lipschitz norms by \eqref{oblique}, \eqref{curv} and $|v'|+|\omega'|\lesssim N A_0(X_*)$ locally. If $h_*/X_*$ stays bounded below, the primitives $F/(h_* N A_0(X_*))$ tend to zero. Boundary compactness contradicts the choice of points. Otherwise the limiting domain is a full strip with horizontal sides by \eqref{Heq}, and the strip argument of Proposition \ref{strain} gives the same contradiction. Reapplying the local regularity estimate gives the asserted patch Hölder bound.

Compare $P$ with $C |Z|^{2q}\cos(\kappa\arg Z)$ for $2q<\kappa<\pi/(2\theta_+)$. Its negative Laplacian dominates $2|G|^2$ and the comparison at infinity uses an arbitrarily small harmonic barrier of degree $\kappa$. This comparison gives $P\lesssim X^{2q}$ globally. We improve it to $P\lesssim h^2 A_0^2$. Indeed in $X_*/2<X<2X_*$ the widths are comparable to $h_*=h(X_*)$ by \eqref{Heq}. With $H_*$ the maximum half-width there, compare with
\begin{equation}
 C A_0(X_*)^2(2H_*^2-Y^2)+ C X_*^{2q}\cos(Y/H_*)\left(e^{-(X-X_*/2)/H_*}+e^{-(2X_*-X)/H_*}\right).
\end{equation}
The last term is $O(h_*^2 A_0(X_*)^2)$ near the middle section. For $X_*\ge1$ this follows from $e^{-c X_*/H_*}\lesssim(H_*/X_*)^2$. For $X_*<1$ take the power $2+2a/\delta$ instead, using $H_*/X_*\lesssim X_*^\delta$. Local estimates at scale $h_*$ yield the claimed gradient bound. Here and below if $h_*\gtrsim X_*$ take a sufficiently small fixed multiple of $X_*$ for the local patches. Uniform boundary regularity follows from $|m'|\lesssim1/X$, \eqref{oblique} and the compactness estimate preceding Proposition \ref{strain}. In particular $G/A_0(X_*)$ is uniformly $C^{1/2}$ at width scale. The coefficients in \eqref{cart} have the required bounds on the far end by \eqref{Heq}, and at zero by the width comparison proved next. For now we use physical patches of radius comparable to $h_*$.

The equation for $1-A$ gives
\begin{equation}
 \frac{d}{d\log X}(1-A)=A(1-A)/(\beta-A)-m n_1/[X(\beta-A)] .
\end{equation}
The subtracted term is $O(X^{2\delta})$, by the pressure gradient bound and $m\lesssim H_1\lesssim eX^\delta$. Also $A/(\beta-A)\ge c_*/(2\beta)$ on $X\le1$. Integrating the scalar equation from $1$ back to $X$ bounds $1-A$ by $C X^{c_*/(2\beta)}+C\int_X^1(X/\xi)^{c_*/(2\beta)}\xi^{2\delta}\dd\xi/\xi$. Then \eqref{kin} bounds $|1-v'|$ by $C(1-A+X^{2\delta})$. Thus $1-A+|1-v'|\lesssim X^{\delta_1}$ for any fixed $0<\delta_1<\min(2\delta,c_*/(2\beta))$. We claim $|\omega/h-1|\lesssim X^{\delta_1}$. On the same slab subtract from $f-X$ its boundary value at $X_*$. The traces are bounded by $C X_*^{\delta_1}|X-X_*|$. A harmonic majorant for the absolute value is
\begin{equation}
 C X_*^{\delta_1} H_*^{-1}\big((X-X_*)^2+2H_*^2-Y^2\big)
\end{equation}
plus the preceding exponential terms with $X_*^2$ replaced by $X_*$. On patches of radius comparable to $h_*$ about the section this gives $C X_*^{\delta_1}h_*$, since $H_*/X_*\lesssim X_*^\delta$. The scaled trace is Lipschitz with the same size. The boundary Hölder estimate and interior gradient bound used above give
$|f_X-1|\lesssim X_*^{\delta_1}(1-|Y|/h_*)^{-1/2}$ along the section. Integration proves the claim.

Consequently $\dot{\log H_1}=2d+O(X^{\delta_1})$, whence $H_1\asymp e X^{2d}$. Since $\frac{d}{d\log X}(1-A)\le d(1-A)$ and $1-A(1)\ge1/2$, $1-A\gtrsim X^d$. For the matching upper bound, write the same scalar equation as
\[
 \frac{d}{d\log X}\log\left(\frac{1-A}{X^d}\right)
 =\frac{A}{\beta-A}-d-\frac{m n_1}{X(\beta-A)(1-A)}.
\]
The first difference is $O(1-A)=O(X^{\delta_1})$; the last term is $O(e^2X^{3d})$ by $H_1\asymp eX^{2d}$, the pressure gradient bound and $1-A\gtrsim X^d$. Both terms are integrable in $\dd X/X$. Integration proves $1-A\asymp X^d$ and \eqref{chartdot} also gives $|\dot k|\lesssim e^2 X^{3d}$. The constants are uniform in the temporary units and the length change is uniformly bounded in both directions, as shown above. The resulting comparisons and patch estimates therefore hold in \eqref{cart} in the original units.

\end{proof}

\begin{prop}\label{degree}
For every $0<e<\tan(\pi/(2(1+q)))$ there exists a fixed point of $\mathcal M_e$.
\end{prop}
\begin{proof}
We prove the uniform estimates
\begin{equation}\label{small}
 \|k\|_{\mathcal B}\le C e^{2-\mu},\qquad \|U\|_{\mathcal B}\le C e^{1-\mu}
\end{equation}
for fixed points, using the scalar version of the norm. The patch $C^\mu$ bound for $\dot k$ is $C\ell^2 A_0/(1-A_0)$ by Lemma \ref{ends}, \eqref{Heq}, $|\dot m|\lesssim1$ and $(P_X)_b=m n_1$. In this estimate $m$ has patch $C^\mu$ norm $O(\ell)$, and $A$, $1-A$ have local Hölder norms comparable to their sizes by \eqref{kin}. The conversion cost $\ell^{-\mu}$ and integration give the first bound.

For the small-angle estimate, take a graph with $H_1\asymp\ell$ and $m=O(\ell)$ in patch $C^\mu$. In the following use of \eqref{inverse}, we need the coefficients in \eqref{cart} uniformly bounded in patch $C^\mu$, the stated wedge limit at infinity uniformly for $e$ bounded below, and constant diagonal limits for $\ell\to0$. At the fixed points these follow from \eqref{Heq}, $m=O(\ell)$ and $0\le e-H_1\lesssim e X^{-a}$ at infinity. For the slope use monotonicity and $H_1\le m\le e$. The same conditions hold directly on the small balls used below. Subtract the lift $v$ from $f$ and split the source into the Laplacian of $v_0$ and the divergence of the gradient of $v-v_0$. Since
\begin{equation}
 |Xv_0''|\lesssim A_0(1-A_0),\qquad
 \|v'-v_0'\|_{C^\mu(u)}\lesssim \|k\|_{\mathcal B} A_0(1-A_0)
\end{equation}
on unit intervals for bounded $k$, the two strip sources are bounded by $C(e+\|k\|_{\mathcal B})L A_0(1-A_0)$. The scalar source includes the area factor $\det Q$. The weight $L A_0(1-A_0)$ has the same ends as $W_3$ of Lemma \ref{wedgeinverse}. We obtain
\begin{equation}
 |\omega/h-v_0'|_{0,\mu}\lesssim (e+\|k\|_{\mathcal B})A_0(1-A_0)
\end{equation}
from the section integral. Substitution in \eqref{chartdot} and the conversion cost give the second bound of \eqref{small}, since $l^{-\mu}(1-A_0)=O(X^{d(1-2\mu)})$ at zero.

For sufficiently small $e$ take the product ball of radii $e^{1/2}$ and $e^{1/4}$. The preceding calculation gives $\|U_{\rm new}\|\lesssim e^{1/2-\mu}$. On this new graph $m=O(\ell)$ in patch $C^\mu$ directly from \eqref{chart}. By \eqref{west} and the zero boundary trace of $P$ the first estimate in \eqref{small} holds for $k_{\rm new}$ too. Thus the map takes the closed ball into its interior and the degree of $I_{\mathcal B}-\mathcal M_e$ there is one by the straight homotopy to the identity. All fixed points lie inside it by \eqref{small}. On a single larger ball containing all fixed points for $0<e\le e_+$, excision and homotopy invariance of Leray-Schauder degree give degree one up to $e_+$. Compactness on every closed positive parameter interval was proved in Lemma \ref{wedgeinverse}.
\end{proof}

\begin{lem}\label{analyticprofile}
Each fixed point is bounded holomorphic in a uniform strip of $\log X$ of positive width, possibly depending on the fixed point. At infinity $k,U=O(X^{-a})$ there after shrinking the width.
\end{lem}
\begin{proof}
Enlarge $\mathcal B$ by allowing a constant at $+\infty$ in the first component, with norm the absolute value of that constant plus the norm after subtracting it everywhere. Lemma \ref{wedgeinverse} applies on this space with output in the original space, since $A\asymp A_0$, $1-A\asymp1-A_0$ and the height has the same asymptotic wedge. Denote the fixed point by $V$. Dilating distances and velocities by the same factor shows that
\begin{equation}
 V_\lambda(u)=\big(k(u+\lambda)-a\lambda,\ U(u+\lambda)+\log(l(u+\lambda)/l(u))\big),
 \qquad (I-\mathcal M_e)V_\lambda=(-a\lambda,0)
\end{equation}
for small real $\lambda$. The dilation of the pressure is the square of the length dilation. This curve is continuous in the enlarged space by the tail bounds in Lemma \ref{wedgeinverse} and local smoothness.

The derivative of $I-\mathcal M_e$ at $V$ is Fredholm of index zero since the derivative of a differentiable compact map is compact (apply the difference quotient on the unit ball). Choose finitely many continuous linear functionals separating its kernel, of the form $\int e^{-(u-b)^2}V_j(u)\,du$ with $b\in\R$ and $j=1,2$. Such functionals separate bounded functions since convolution with a Gaussian is injective. Append them to $I-\mathcal M_e$. The derivative now has closed range of finite codimension and zero kernel. Its inverse on its range is bounded, and extending by zero on a finite-dimensional complement gives a bounded left inverse. Compose the appended map with this left inverse; the derivative of the resulting map on the enlarged space is the identity at $V$. The analytic inverse function theorem proves analyticity of $V_\lambda$ in the enlarged norm, since the curve is continuous there and the values of the appended map on this curve are analytic in $\lambda$. Indeed the appended components evaluated at $V_\lambda$ are analytic by translating the Gaussian in the integral. For the logarithmic correction use the analytic formula for $l$ from \eqref{chart}, whose logarithmic derivative is bounded analytic on a fixed strip by the scalar implicit equation.

Point evaluation gives the assertion first with decay $X^{-a/2}$. To get the full rate, the complex translated pair still solves the displayed equation by analytic continuation. The estimates for the right sides of \eqref{chartdot} in Lemma \ref{wedgeinverse} are $O_e(X^{-a})$ at infinity. Integrate there, subtracting the constant in the first component. The correction $\log(l(u+\lambda)/l(u))$ also has this rate.
\end{proof}

Use material labels at time one given by
\begin{equation}\label{labels}
 \log(y/X)=-\int_X^\infty \frac{A(\xi)}{\beta-A(\xi)}\,\frac{d\xi}{\xi}.
\end{equation}
By \eqref{Eq.wedgevariables}, \eqref{labels} and Lemma \ref{ends}, for some $c>0$ we have
\begin{equation}\label{Eq.labelasy}
 D y'=\beta y,\qquad y\sim X\quad(X\to\infty),\qquad y\sim cX^{1/q}\quad(X\downarrow0).
\end{equation}
Let $X(y)$ be the inverse of the label map in \eqref{labels}, and set
\begin{equation}\label{Eq.hompos}
 x_*(t,y)=t^\beta X(y/t^\beta),\quad
 h_*(t,y)=t^\beta h(X(y/t^\beta)),\quad b_*(t,y)=t^{\beta-1}v(X(y/t^\beta)).
\end{equation}
By \eqref{Eq.labelasy}, $t\p_t X(y/t^\beta)=-D(X(y/t^\beta))$. Thus by \eqref{kin} and \eqref{Eq.hompos},
\begin{align}
 \p_t x_*&=t^{\beta-1}(\beta X-D)=b_*,\qquad
 \p_t h_*=t^{\beta-1}(\beta h-Dh')=-t^{\beta-1}\omega,\label{Eq.homkin}\\
 \p_t b_*&=t^{\beta-2}((\beta-1)v-Dv')=-t^{\beta-2}(P_X)_b,\label{Eq.homdyn}
\end{align}
where the right hand sides are evaluated at $X(y/t^\beta)$. Let
\begin{equation}\label{Eq.homS}
 z_0=u_0-\beta\log t,\qquad S=t y^{-a}=e^{-a z_0},\qquad H=1+S.
\end{equation}
Define $U_*=(K_*,J_*,D_*)$ by
\begin{equation}\label{profile}
 b_*=y^q(1+K_*),\qquad x_*=y+t b_*+y J_*,\qquad
 h_*=\frac{e y}{1+q S}\exp D_* .
\end{equation}
In \eqref{profile} the powers of $t$ cancel after replacing $y$ by $y/t^\beta$, since $\beta q=\beta-1$. Thus the triple depends only on $z_0$. We show that it is bounded holomorphic on a fixed strip and that $U_*=O(S)$ as $\rr z_0\to+\infty$. The derivative $d\log y/d\log X=\beta/(\beta-A)$ is bounded above and below by positive constants on the real line. By Lemma \ref{analyticprofile} and the scalar equation \eqref{chart}, this derivative is holomorphic with bounded first derivative on a uniform strip, after decreasing its width. The inverse function theorem gives local analytic inverses on disks of a fixed radius about real values of $\log y$. They agree on overlaps by uniqueness on the real line. The inverse is therefore analytic on a uniform strip in $z_0$.

The estimates in Lemma \ref{ends} extend to this smaller strip: at zero the scalar implicit equation applied to $(1-A)/X^d$ gives bounded analytic normalized factors bounded away from zero, and $h/X^{1+2d}$ has the same property by \eqref{chart}. Integrating $d\log y/d\log X=1/q+O(X^d)$ gives $y/X^{1/q}$ bounded above and below (and tending to a positive constant on the real line). In particular
\[
 \frac{v(X)}{y(X)^q}=O(1),\qquad \frac{X-v(X)}{y(X)}=O(1)
\]
as $X\to0$, also on the smaller strip. The second bound, rather than separate bounds for $X/y$ and $v/y$, is needed for $J_*$. For the height, $q(1+2d)=1+a$, so $h(X(y))$ is comparable to $y^{1+a}$ and the logarithmic correction in \eqref{profile} is bounded analytic. At infinity, integration of \eqref{labels} gives $y/X=1+O(X^{-a})$ and \eqref{chart} gives $v/X^q=1+O(X^{-a})$ and $h/(eX)=1+O(X^{-a})$. Substitution in \eqref{profile} at time one gives $U_*=O(e^{-a z_0})$. All these bounds hold with any fixed number of derivatives after a further decrease of the strip width, by Cauchy's estimate. On the real line \eqref{Heq} and \eqref{labels} also show
\begin{equation}\label{Eq.homsize}
 x_*\asymp (x_*)_{u_0}\asymp yH,\qquad h_*\asymp(h_*)_{u_0}\asymp y/H .
\end{equation}
For the differentiated bounds use $dy/dX=\beta y/D$ and $Xh'/h=1+\dot{\log H_1}$, which is bounded above and below. The normalized quantities in \eqref{Eq.homsize} are bounded analytic, with positive lower bounds on the real line. By a further uniform decrease of the strip width they remain bounded away from zero there. The identities \eqref{Eq.homkin} and \eqref{Eq.homdyn} provide the reference evolution for Theorem \ref{main}.

% ---------------------------------------------------------------------
\subsection{Estimates for the boundary equations in material coordinates}\label{glue}
Recall \eqref{scales}, \eqref{Eq.weightsout}, \eqref{ans} and \eqref{ODE}. We solve the Dirichlet problems for $f$ and $P$ in \eqref{pp} at each fixed time. To get the full Euler equations, we also need to recover the transverse momentum equation. We do this in Lemma \ref{residual}.
We denote by $\G_t(U)$ the right side for $t\p_t U$ at fixed $s$ in \eqref{ODE}, where $U=(K,J,D)$ is given as a function of $z=s-\beta\log t=z_0+y$. The reference input is $U_*(z_0)$, always evaluated at the same material label. The homogeneous operator $\G_*$ uses $x_0=y$, $h_0=ey$, $b_0=B=y^q$, $E=E_h=\chi=1$ and $g=0$ with the growing wedge weights below. By scaling it is independent of $t$ in $z_0$ coordinates. In particular
\begin{equation}\label{starid}
 -\beta U_*'=\G_*(U_*),\qquad
 (\G_*)_J=-S(\G_*)_K,\qquad
 (\G_t)_J=-\frac{t B}{y E}(\G_t)_K .
\end{equation}
For the remainder of the proof fix one wedge solution. All constants may depend on this choice, the initial data, $q$ and $g$.

The radius of the initial graph need not be monotone. We use an auxiliary change of variables to obtain strip coordinates without changing the boundary data. Write $g_1(v)=x_0(v/e)$, $g_2(v)=v(e^2+v^2)^{-1/2}$ for $v>0$. We smooth only the auxiliary coordinate change, keeping the exact graph in the boundary condition. For a small fixed $\epsilon>0$ put
\begin{equation}
 d_1(v)=\int_\R\frac{\exp(-w^2/\epsilon^2)}{\epsilon\sqrt\pi}\,(g_1-g_2)(v e^w)\,dw.
\end{equation}
For $0<\lambda_0<\min(\lambda,1)$ one has $d_1=O(v^{1+\lambda_0})$ at zero and $d_1=O(1)$ at infinity, with all logarithmic derivatives in a sector, by moving the complex translation to the Gaussian. The first logarithmic derivative has the same bounds uniformly as $\epsilon\downarrow0$ on the real line by \eqref{data0}, \eqref{datainf} and Cauchy's estimate in $s$. In particular the first logarithmic derivative is bounded at infinity. For a sufficiently large fixed $C_1$ use the change
\begin{equation}\label{shear}
 \mathcal T(U_1,Y)=\left(U_1+d_1(v)\exp\left(\frac{g_2(v)^2-U_1^2}{C_1^2 v^2}\right),Y\right),
 \qquad v=|Y|.
\end{equation}
We take the identity on the axis. It maps the reference arm $(g_2(v),v)$ onto $(g_2(v)+d_1(v),v)$. Indeed $g_2(v)/v$ is bounded and $|U_1/v|e^{-U_1^2/(C_1^2v^2)}\le C C_1$. Differentiation in $U_1$ then bounds the difference of its first derivative from one by $C\sup|d_1(v)/v|/C_1$ for $C_1\ge1$. Differentiation in $Y$ gives a bounded derivative, using the bounds for $d_1$ and $v d_1'$. For $C_1$ large the first component is strictly increasing in $U_1$ for every $Y$ and goes to $\pm\infty$ at the two ends of the line. This proves global invertibility and the uniform Lipschitz bounds for the map and its inverse. The map is smooth away from the origin and its derivative tends to the identity at zero and at infinity. More precisely for $j\ge0$, at distance $r>0$ from the origin,
\begin{equation}
 |\del^j(\mathcal T-I)|\lesssim_j r^{-j}\min(r^{1+\lambda_0},1).
\end{equation}
For $v\asymp r$ this follows by direct differentiation. For $v\ll r$ the exponential controls every power of $r/v$. The same estimates hold for small complex relative perturbations of $v$ and perturbations of $U_1$ of size at most $c r$, for sufficiently small $c$. On each half use $v=\pm Y$ in the complex formula. The exponential gives smooth matching of all $\eta$ derivatives on the axis in the polar coordinates below. This only requires analyticity along longitudinal contours, with $\eta$ real.

Use $(\widetilde x,h)=\mathcal T^{-1}(x,h)$ on the arm, and the identity map in place of $\mathcal T$ for the homogeneous problem. Use the same strip notation as in Lemma \ref{strip}, now with
\begin{align}
 &R=yH,\qquad \ell=H^{-2},\qquad L=R\ell,\qquad d\zeta/du_0=1/\ell,\qquad \zeta|_{y=1}=0,\notag\\
 &r=(\widetilde x^2+h^2)^{1/2},\qquad \theta=\arg(\widetilde x+ih),\qquad
 \Phi=\mathcal T(r\cos(\eta\theta),r\sin(\eta\theta)),\quad Q=(\ell\Phi_{u_0},\Phi_\eta).\label{polar}
\end{align}
We denote the strip matrix $(\det Q)Q^{-1}Q^{-T}$ by $\mathsf A$. In complex calculations use the branches near the real values, $2i\theta=\log(\widetilde x+ih)-\log(\widetilde x-ih)$, and bilinear products. We consider inputs close to $U_*$ in uniform longitudinal $C^{1,\mu}$, meaning the supremum of the norms over unit intervals of $s$. We also allow evaluation on contours $s+i\varphi(s)$ with small $C^3$ norm of $\varphi$ and $\p_s^j\varphi=O(e^{-c y})$ for $1\le j\le3$ at infinity (with small prefactor), differentiating along them and keeping the real $\ell$ in $Q$. Closeness is then measured on the contour. The complex reference values use the analytic continuation of $U_*$.

\begin{lem}\label{map}
For all sufficiently small $t>0$ and sufficiently small input neighborhoods, $r\asymp r_{u_0}\asymp R$, $h_{u_0}\asymp h\asymp L$, $\theta\asymp\ell$, $|\theta_{u_0}|\lesssim\ell$ on the real reference surface and its real perturbations. Near zero \eqref{estmain} holds. The real map \eqref{polar} is injective. The matrices $Q/L$, $LQ^{-1}$, $\mathsf A$ are bounded in patch $C^\mu$. The latter bounds also hold on the contours.
\end{lem}
\begin{proof}
We first consider $y$ small. By \eqref{data0}, \eqref{profile} and \eqref{ans}, using $1-\chi=O(y^4)$ and $S/H\leq1$, for $0<\lambda_0<\min(\lambda,1)$ we have on unit longitudinal intervals
\begin{equation}\label{Eq.scerror}
 \left\|\frac{x-x_*}{R}\right\|_{C^{1,\mu}}+
 \left\|\frac{h-h_*}{L}\right\|_{C^{1,\mu}}+
 \left\|\frac{b-b_*}{y^q}\right\|_{C^{1,\mu}}
 \lesssim y^{\lambda_0}+\|U-U_*\|_{C^{1,\mu}} .
\end{equation}
The correction in \eqref{shear} is $O(h^{1+\lambda_0})$ on the arm. In the inner section, by $|Y|\lesssim L$ and Gaussian decay, the correction and its first longitudinal derivative are $O(Ly^{\lambda_0})$ in patch $C^\mu$. Thus \eqref{Eq.scerror} holds with $x$ replaced by $\widetilde x$. The relative errors in $\theta$ and $Q/L$ satisfy the same estimate.

Away from zero, $U_*=O(S)$. As $\epsilon\downarrow0$, the transformed initial arm converges to $(g_2(h_0),h_0)$ in the norm of the position and its $u_0$ derivative divided by $y$. Indeed, on compact intervals we use $C^1$ convergence of Gaussian averages and implicit differentiation. At both ends we use the uniform bounds on $d_1,\p_{\log v}d_1$, in particular the bound $O(v^{1+\lambda_0})$ at zero. We take $C_1$ in \eqref{shear} independent of $\epsilon$. The model radius and its $u_0$ derivative are comparable to $y$. Fix $\epsilon$ small. At infinity, in longitudinal $C^{1,\mu}$,
\begin{equation}\label{Eq.armfar}
 x=c_\infty-gt^2/2+O(y^{-1-p}),\quad h=h_0+O(y^{-p}),\quad b=-gt+O(y^{-1-p}).
\end{equation}
By \eqref{polar},
\begin{equation}\label{Eq.detQ}
 \theta_{u_0}=\frac{\widetilde x h_{u_0}-h\widetilde x_{u_0}}{r^2},\qquad
 \det Q=(\det D\mathcal T)\ell r r_{u_0}\theta .
\end{equation}
On compact positive $y$ intervals, \eqref{ans} and $U_*=O(S)$ give an arbitrarily small $C^1$ perturbation of the initial graph by taking $t$ and the input neighborhood small. The same relative estimates hold outside those intervals by \eqref{Eq.scerror} and \eqref{Eq.armfar}. The derivative of the model radius is positive: both $g_2(v)$ and $v$ are positive and increasing, and the logarithmic derivative of $(g_2(v)^2+v^2)^{1/2}$ divided by that radius is bounded below. Thus its small relative $C^1$ perturbation has $r_{u_0}\asymp r\asymp R$, while $h_{u_0}\asymp h\asymp L$ follows directly from \eqref{ans} and the homogeneous estimates. The angle estimates follow from \eqref{Eq.detQ} and the near and far estimates. In particular $r$ increases from zero to infinity; each point of the transformed fluid has a unique radial label and then a unique polar angle between $-\theta$ and $\theta$. This proves injectivity after composition with $\mathcal T$. Formula \eqref{Eq.detQ} gives a lower bound on $\det Q/L^2$ and an upper bound for $Q/L$; the local H\"older bounds follow by differentiating \eqref{polar} in the displayed scaled variables. The uniform lower bound on the axial derivative of $\mathcal T$ also gives the implicit inverse on the arm in the complex coordinates scaled by $R,L$.

On a contour evaluate $h_0=ey$ at the deformed argument. At infinity the change of $y$ is $O(1)$ with $s$ derivative $O(1/y)$. Since the passage from $s$ to $\zeta$ costs $O(y)$ for the first derivative and $O(y^\mu)$ for the H\"older seminorm, the matrix perturbation from \eqref{Eq.armfar} is small. More precisely, with $\mathsf A_\infty=\operatorname{diag}(\pi/2,2/\pi)$,
\begin{equation}\label{metricend}
 |\mathsf A-\mathsf A_\infty|_{0,\mu}
 \lesssim y^{-a}+y^{-p+\mu}\qquad (y\ge2).
\end{equation}
Indeed before \eqref{shear} the columns in the polar frame are $(\ell r_{u_0},\ell r\eta\theta_{u_0})$ and $(0,r\theta)$. Divide by $r$, using $\ell-1=O(y^{-a})$ and $D\mathcal T-I=O(1/y)$. One more $s$ derivative gives \eqref{metricend} with a factor $C N$ when the longitudinal $C^{2,\mu}$ input norm is at most $N\ge1$. The estimates on fixed intervals and near zero follow by small analytic perturbation after division by the stated scales. Thus the coefficient perturbation in patch $C^\mu$ can be made uniformly small.
\end{proof}

For $y\le1$ set
\begin{equation}
 W_f=\ell B,\qquad W_P=\ell^2 B^2,\qquad W_v=\ell B/H .
\end{equation}
For $y\ge2$ we use either $y^{-p}$ or $y^{-p+\mu}$ for each weight with smooth interpolation. A superscript $c$ will denote the latter choice. For $\G_*$ use the first formulas everywhere with $B=y^q$. Fix
\begin{equation}\label{lambda}
 0<\lambda_1<\min(\lambda_0,a),\qquad 2q+\lambda_1<\pi/(2\theta_{\rm in}),\qquad
 \theta_{\rm in}=\arctan e .
\end{equation}
\begin{lem}\label{winv}
Lemma \ref{strip} applies uniformly to the three weights, also after multiplication by $\min(y^{\lambda_1},1)$ for the finite energy problem.
\end{lem}
\begin{proof}
It suffices to verify the hypotheses for the real reference matrices. At the far end of the finite energy problem, $\ell\to1$, $\theta\to\pi/2$, $r_{u_0}/r\to1$, $\theta_{u_0}\to0$. Thus the limiting strip has diagonal entries $\pi/2,2/\pi$ and $p<1$ is below the first rate. At a center with $y\to0$ and $S\to\infty$ the limit is constant diagonal with constant normalized weights. Indeed in the orthogonal polar frame the columns of $Q/L$ before the shear are $(r_{u_0}/R,r\eta\theta_{u_0}/R)$ and $(0,r\theta/L)$. The off-diagonal entry is $O(\ell)$; the other factors remain bounded above and below, and their variations on translated bounded patches tend to zero since $\partial_\zeta=\ell\partial_{u_0}$. The same is true of all three weight ratios, including the extra factor $y^{\lambda_1}$. The shear tends to the identity by \eqref{shear}. At $y\to0$, $S\to0$, we have $U_*\to0$, $\ell\to1$ and the limit is the straight initial wedge. All normalized weights are powers of the radius of order $q$ or $2q$, possibly increased by $\lambda_1$. Use \eqref{lambda} and the separated Dirichlet modes as in Lemma \ref{wedgeinverse}. If $y\to0$ and $S$ has a finite positive limit, on every fixed translated strip the rescaled label $y/t^\beta$ stays finite and positive. By \eqref{Eq.scerror} with the real reference input, the limiting map is the homogeneous wedge profile at time one, up to a length dilation and a shift of $\zeta$. The limiting weights are proportional to the homogeneous weights, with a factor $y^{\lambda_1}$ in the weighted case evaluated in the new label. They vanish at its cusp and grow at infinity at most like $r^{2q+\lambda_1}$. The barrier argument of Lemma \ref{wedgeinverse} applies, with the growing barrier of degree strictly between $2q+\lambda_1$ and $\pi/(2\theta_{\rm in})$.

At a finite positive label, including a limit $t\to0$, the domain has two ends where the weights vanish, so uniqueness follows by the maximum principle. The homogeneous problem uses just the profile and its two limits in $z_0$. In all cases compactness of normalized coefficients and weight ratios follows from the formulas and the derivative bounds on $U_*$. For existence, at the far end the weights decay with exponential rate $p$ or $p-\mu$ in $\zeta$ (the first strip rate is one). At the cusp for each fixed $t>0$, one has $\ell\asymp t^{-2}y^{2a}$ and hence $-\zeta\asymp t^2 y^{-2a}$; the weights decay only as powers of $-\zeta$. At $t=0$ the left end is a straight wedge with the strict gap \eqref{lambda}. Thus the existence and estimate in Lemma \ref{strip} apply uniformly on the real reference domains. Finally use the perturbation assertion of that lemma with the coefficient difference in the patch $C^\mu$ norm obtained in Lemma \ref{map}, for real inputs as well as on the complex contours.
\end{proof}

At infinity let $|\cdot|^{\rm loc}_{j,\mu}$ be the supremum over $|\eta|\le1$ of the longitudinal $C^{j,\mu}$ norm on unit $s$ intervals at fixed $\eta$. This norm is also used for traces. The full strip $C^\mu$ norm $|\cdot|_{0,\mu}$ on enlarged patches controls $|\cdot|^{\rm loc}_{0,\mu}$. For quantities independent of $\eta$ passing in the reverse direction can cost $C y^\mu$.

\begin{lem}\label{lift}
Suppose the trace $a_b$ on one side is supported in $y\ge4$ and $|a_b|_{1,\mu}^{\rm loc}\lesssim y^{-1-p}$. It has a lift $H_b$ supported in $y\ge2$ with zero opposite trace and
\begin{align}
 |H_b|_{1,\mu}&\lesssim y^{-p+\mu},\qquad
 |H_b|\lesssim y^{-1-p},\notag\\
 |\nabla_0 H_b|^{\rm loc}_{0,\mu}&\lesssim y^{-p},\label{liftest}\\
 -\dv_0(\mathsf A\nabla_0 H_b)&=b_1+\dv_0 B_1,\qquad
 |b_1|_{0,\mu}+|B_1|_{0,\mu}\lesssim y^{-p}.\notag
\end{align}
\end{lem}
\begin{proof}
Partition the trace by a smooth partition of unity on intervals of fixed small size in $\zeta$. On a piece centered at $\zeta_j$ write $Y_j=y(\zeta_j)$, so $y\asymp Y_j$ on a fixed enlargement. The trace multiplied by $Y_j^{1+p}$ in the variable $Y_j(\zeta-\zeta_j)$ has global bounded $C^{1,\mu}$ norm. This follows from $ds/d\zeta=(1+y)\ell$, using supremum bounds for distances greater than one. Extend by the Poisson kernel for $\mathsf A_\infty$ in the half-plane at that side, scaling the normal coordinate by $Y_j$ as well. The maximum principle on real and imaginary parts and boundary and interior Schauder estimates give uniform $C^{1,\mu}$ bounds on unit patches in these rescaled variables. If $H_j$ denotes the extension after undoing the scaling, its estimates are
\[
 |H_j|\lesssim Y_j^{-1-p},\qquad
 |\nabla_0 H_j|_{0,\mu}\lesssim Y_j^{-p+\mu},\qquad
 |\nabla_0 H_j|^{\rm loc}_{0,\mu}\lesssim Y_j^{-p}.
\]
For the second estimate use the factor $Y_j$ for the derivative and $Y_j^\mu$ for the full strip H\"older seminorm. For the third there is no $Y_j^\mu$ loss: at fixed $\eta$, the derivative of $Y_j(\zeta-\zeta_j)$ with respect to $s$ is uniformly bounded since $ds/d\zeta=(1+y)\ell\asymp Y_j$.

Multiply by a cutoff equal to one near the support of the trace and supported in the enlarged patch away from the opposite side. In the transition region all fixed derivatives in the original variables are $O(Y_j^{-1-p})$ by interior or zero-boundary estimates since the nonzero trace is a fixed distance away. This controls the cutoff commutators for $\mathsf A_\infty$. The remaining divergence source is $(\mathsf A_\infty-\mathsf A)\nabla_0 H_b$, bounded in full patch $C^\mu$ by
\begin{equation}
 C(y^{-a}+y^{-p+\mu})y^{-p+\mu}\lesssim y^{-p}
\end{equation}
by the choice of $\mu$. Sum with bounded overlap.
\end{proof}

In the next lemma each bound holds for one additional longitudinal derivative at cost $C N$ if the inputs have longitudinal $C^{2,\mu}$ norm at most $N\ge1$. For the homogeneous problem the longitudinal variable is $u_0$. Here $\psi_0(s)$ is a smooth cutoff from zero on $y\le1/2$ to one on $y\ge2$.
\begin{lem}\label{basic}
We have
\begin{align}
 &|f-b|_{1,\mu}\lesssim W_f^c,\qquad
 |P-\psi_0 g(X-c_\infty+gt^2/2)|_{1,\mu}\lesssim W_P^c,\label{basicest}\\
 &|\del f|_{0,\mu}\lesssim B/R,\qquad |\del P|_{0,\mu}\lesssim\ell B^2/R\qquad (y\le1/2),\label{grad}\\
 &|\del f|^{\rm loc}_{0,\mu}+|\del P-g e_X|^{\rm loc}_{0,\mu}\lesssim y^{-1-p},\qquad |w_b|^{\rm loc}_{0,\mu}\lesssim y^{-p}\qquad(y\ge2),\label{gradfar}\\
 &|f-b-c(X-x)|_{1,\mu}\lesssim W_v^c,\qquad
 |\del f-ce_X|_{0,\mu}+|w_b/h+c|_{0,\mu}\lesssim B/(RH)\qquad (y\le1/2).\label{cancelest}
\end{align}
For the homogeneous problem the near bounds apply everywhere, with $g=0$.
\end{lem}
\begin{proof}
We apply \eqref{inverse} to $f-b$ with divergence source $\mathsf A\nabla_0 b$. On $y\le1/2$, $b_{u_0}=O(B)$, and hence $|\nabla_0 b|_{0,\mu}\lesssim\ell B$. On $y\ge2$, $b+gt=O(y^{-1-p})$ in longitudinal $C^{1,\mu}$ and $\partial_\zeta=(1+y)\ell\partial_s$. This gives $|\nabla_0 b|_{0,\mu}\lesssim y^{-p+\mu}$. The inverse thus gives the first bound in \eqref{basicest} and the bounds of the same order for $\nabla_0 f$. In the pressure equation the source in the strip is $2\nabla_0 f\cdot\mathsf A\nabla_0 f$, of size $\ell^2B^2$ near zero and $y^{-2p+2\mu}$ at infinity. In particular it is bounded by $CW_P^c$.

The coordinate $X$ is harmonic by the cofactor identity, also on the contour. Thus subtracting $\psi_0 g(X-c_\infty+gt^2/2)$ from $P$ produces interior sources supported on the transition interval of $\psi_0$. Lift the remaining boundary value $-\psi_0 g(x-c_\infty+gt^2/2)$ constantly across the strip. By \eqref{Eq.armfar} its derivative in $\zeta$ is $O(y^{-p+\mu})$ in patch $C^\mu$ at infinity. Apply Lemma \ref{winv} to the difference with zero boundary values to obtain the second bound in \eqref{basicest}. Multiplication by $Q^{-T}$, of size $1/L=1/(R\ell)$, gives \eqref{grad}.

The following estimate is uniform for $0\le g\le g_1$ with $g_1$ fixed. The Dirichlet operator in \eqref{inverse} depends on the domain. The explicit gravity terms occur in the boundary values and in the lift at infinity.
At infinity use $U_1=f+gt$ and $U_2=P-g(X-c_\infty+gt^2/2)$. Both traces have local longitudinal $C^{1,\mu}$ norm at most $C y^{-1-p}$. Cut these functions off to the far end and subtract the lifts of Lemma \ref{lift}. All remaining sources have full strip $C^\mu$ norm at most $C y^{-p}$, including the quadratic pressure source since $2(p-\mu)>p$. Apply \eqref{inverse} with far exponent $p$ and near weight $W_f$. The cut off functions already lie in the coarser class, so uniqueness there identifies the new solution. The gradients of the remainders are $O(y^{-p})$ in full strip $C^\mu$. For the lifts the same bound holds longitudinally, uniformly in $\eta$. Multiplication by $Q^{-T}$, of size $y^{-1}$ in the local longitudinal norm here, proves the first assertion of \eqref{gradfar}. To recover $w_b$, integrate $dw=f_Y\,dX-f_X\,dY$ along the curve $\eta\mapsto\Phi(u_0,\eta)$ from the axis, on which $w=0$. Since $|\Phi_\eta|^{\rm loc}_{0,\mu}\lesssim y$, the integral and its longitudinal H\"older seminorm are $O(y^{-p})$.

Near the cusp the estimate for the full gradient is insufficient. To obtain the additional factor $1/H$ in \eqref{cancelest}, we subtract the axial linear term. Set $V=f-b-c(X-x)$. The identity $1-tc=1/M$ yields
\begin{equation}\label{cancelid}
 b_s-cx_s=M^{-1}\big[b_s-qy^{-a}\chi\big(x_{0s}+\tfrac12 gt^2(1-\chi)_s+(yEJ)_s\big)\big].
\end{equation}
The bracket is $O(B)$ for $y\le1$, including its longitudinal $C^\mu$ norm: $x_{0s}$ and $(yEJ)_s$ have size $O(y)$, whereas $(1-\chi)_s=O(y^4)$. Moreover
\[
 c=\frac{qy^{-a}\chi}{M},\qquad
 c_s=\frac{(qy^{-a}\chi)_s}{M^2}.
\]
In particular $|b_s-cx_s|\lesssim B/H$ and $|c_s|\lesssim y^{-a}/H^2\lesssim B/(RH)$ there, with the same bounds in longitudinal $C^\mu$. These estimates use cancellation before taking norms. By Lemma \ref{map}, $|X-x|\lesssim L$ with one longitudinal derivative. Thus for $G_0=(\ell(1+y)[b_s-cx_s+c_s(X-x)],0)$,
\begin{equation}
 \nabla_0 V=\nabla_0 f-c\nabla_0 X-G_0,\qquad
 -\dv_0(\mathsf A\nabla_0 V)=\nabla_0 c\cdot\mathsf A\nabla_0 X+\dv_0(\mathsf A G_0).
\end{equation}
In the homogeneous formulas omit the factor $1+y$ and take $s=u_0$. Near zero the vector $G_0$ has size $C\ell B/H$ and the scalar source satisfies
\[
 |\nabla_0 c\cdot\mathsf A\nabla_0 X|_{0,\mu}
 \lesssim \frac{\ell B}{RH}L\lesssim W_v .
\]
At infinity the terms containing $c$ and its derivatives decay faster than $W_v^c$ by the factor $\chi$; the remaining term $\nabla_0 b$ has the bound already proved. The boundary values of $V$ vanish. Lemma \ref{winv} gives $|V|_{1,\mu}\lesssim W_v^c$. Thus $\del f-ce_X=Q^{-T}(\nabla_0 V+G_0)$ has size $B/(RH)$ near zero. Finally use
\begin{equation}\label{widentity}
 w_b+ch=\int_0^1 [f_Y X_\eta-(f_X-c)Y_\eta]\,d\eta.
\end{equation}
Since both columns of $Q$ are bounded by $CL$ and $h\asymp L$, \eqref{widentity} gives $|w_b/h+c|_{0,\mu}\lesssim B/(RH)$. For the differentiated statements pull back by $s\mapsto s+\delta$ at fixed $\eta$. The strip Jacobian is $j=(d\zeta/ds)(s+\delta)/(d\zeta/ds)(s)$ with $d\zeta/ds=((1+y)\ell)^{-1}$. Its derivative at $\delta=0$ is bounded in patch $C^\mu$ and $O(y^{-1})$ at infinity. The difference quotient following Lemma \ref{strip} gives the coarse differentiated bounds, using \eqref{cancelid} before estimating. For the improved far bounds apply the lift argument to $\p_s U_i$ anew. The new divergence source from differentiating the matrix is bounded by
\begin{equation}
 C N (y^{-a}+y^{-p+\mu}+y^{-1})y^{-p+\mu}\lesssim N y^{-p}
\end{equation}
by \eqref{metricend} and the coarse bound for strip gradients. The differentiated quadratic source has size $C N y^{-2p+2\mu}$. The traces of $\p_s U_i$ cost at most $C N y^{-1-p}$ in the local $C^{1,\mu}$ norm. This proves the differentiated gradient estimates, including the products with $Q^{-T}$ since $\p_s(Q/L)$ is bounded by $C N$. The section integral then gives the estimate for $\p_s w_b$.
\end{proof}

Let $c_1=a(1-2\mu)/2$ and $b_2(\xi)=\exp(-c_1\sqrt{1+\xi^2})$ for real $\xi$. Choose $0<\delta_0<c_1/4$. With $\rho_0>0$ small, choose a positive increasing smooth function $\rho$ such that
\begin{equation}
 \rho_0/2<\rho<\rho_0,\qquad
 k_0(\xi)=\rho'(\xi)=c_2\exp(-\delta_0\sqrt{1+\xi^2}),\qquad
 |\xi|\rho'(\xi)<\rho(\xi)/2 .
\end{equation}
One can take $\rho(0)=3\rho_0/4$ and $c_2$ sufficiently small. For the fixed strip
$\mathcal A=\{Z:|\ii Z|<\rho(\rr Z)\}$ put $\Delta(Z)=\rho(\rr Z)-|\ii Z|$. In the evolution argument $Z$ denotes a complex logarithmic variable. Use $[V]_{j;\xi,d}$ for the full $C^{j,\mu}$ norm on $|\rr Z-\xi|<1$, $\Delta(Z)>d$. For $j=0,1$ let
\begin{equation}
 \|V\|_{\mathcal X_j}=
 \sup_\xi [V]_{j;\xi,0}
 +\sup_{\xi,\,0<d<\rho_0/4} d^{1/2}[V]_{j+1;\xi,d}.
\end{equation}
These are Banach norms on holomorphic functions, also used componentwise. Write $\mathcal X=\mathcal X_1$ and $\mathcal Y=\mathcal X_0$. A subscript weight on a norm means division of each local bound by the weight at $\xi$. We allow a fixed enlargement of the unit intervals throughout.

We fix $\nu=1/4$, put $\sigma_t=1-t^\nu$ and take $t$ small enough that $\sigma_t>3/4$. Work in $z=\sigma_t Z$. Denote by $y_t(Z)$ the analytic inverse of \eqref{two} at $s=\sigma_t Z+\beta\log t$, and put
\begin{equation}
 \Lambda_t(Z)=\sigma_t Z-y_t(Z)=u_0-\beta\log t,\qquad \Lambda_0(Z)=Z .
\end{equation}
In particular $\Lambda_t(Z)=Z+O_{R_0}(t^\nu)$ on $|\rr Z|\le R_0$ with any fixed number of derivatives. The strip width is chosen so that $\Lambda_t$ stays within the analytic strip of $U_*$. Write
\begin{equation}\label{gdef}
 G_t(V)(Z)=\G_t\big((U_*\circ\Lambda_t+V)(\cdot/\sigma_t)\big)(\sigma_t Z),\qquad
 G_0(V)=\G_*(U_*+V),\quad A_t=G_t'(0).
\end{equation}
The subscript zero on $G_0$ refers to the homogeneous limit. In expressions involving the evaluation at $t=0$ of the original Cauchy data we keep the original notation $x_0,h_0,b_0$.
\begin{lem}\label{analyticrhs}
For $\|V\|_{\mathcal X}\le c_3$ with $c_3>0$ small the maps $G_t$ are analytic with
\begin{equation}\label{analyticbound}
 \|G_t(V)\|_{\mathcal Y,b_2+t}\le C,\qquad
 \|G_t(0)-\G_*(U_*)\circ\Lambda_t\|_{\mathcal Y,k_0+t^\nu}
 \le C t^{\gamma_0}
\end{equation}
for some $\gamma_0>0$. The first bound holds also for $t=0$. Derivatives in $V$ of any fixed order satisfy the first bound on a smaller ball. As $t\to0$, $A_t V_t\to A_0 V$ locally uniformly inside $\mathcal A$ whenever $V_t$ is bounded in $\mathcal X$ and tends locally uniformly to $V$. The same continuity holds at each positive $t$ for $G_t$ on the small ball.
\end{lem}

In the physical logarithmic variable write $\rho_t(s)=\sigma_t\rho((s-\beta\log t)/\sigma_t)$. 
\begin{lem}\label{Lem.striptrace}
For the deformations $s\mapsto s+i\lambda\rho_t(s)$, $|\lambda|<1$, the traces defining $G_t$ are restrictions of holomorphic functions on the open strip. If the longitudinal $C^\mu$ bounds of a trace on enlarged patches are at most $C(1-|\lambda|)^{-\alpha}$ for $\alpha\ge0$, its full $C^\mu$ bounds on the smaller patches with $\Delta>d$ are at most $C'd^{-\alpha}$. For $\alpha=0$ the bound is uniform up to the boundary.
\end{lem}
\begin{proof}
Deform by $s\mapsto s+\omega\rho_t(s)$ with complex $\omega$ in a neighborhood of the segment $i(-1,1)$ that may narrow at its ends. For the homogeneous problem use $\rho$ in $z_0$. At $y\gg1$ the derivatives of $\rho_t$ have the required exponential decay since $s-\beta\log t\ge y$. On compact subsegments, the input functions and their derivatives are holomorphic on a neighborhood of the deformed contours. The coefficient and source maps are analytic in $\omega$ in the patch spaces, so Lemma \ref{winv} and its perturbation proof give analytic dependence of the solutions there. At real $\omega$ near zero the deformed equations are just a change of the longitudinal coordinate of the same Dirichlet problems. By uniqueness, the trace is $T_\omega(s)=T_0(s+\omega\rho_t(s))$. Differentiating this identity in $s$ and $\omega$, we obtain
\begin{equation}
 (1+\omega\rho_t')\p_\omega T_\omega=\rho_t\p_s T_\omega.
\end{equation}
The identity extends by analyticity to a connected neighborhood of the imaginary segment, using distributions in $s$ if necessary. At $\omega=i\lambda$ it reads
\[
 \partial_\lambda T_{i\lambda}
 =\frac{i\rho_t}{1+i\lambda\rho_t'}\partial_s T_{i\lambda}.
\]
The map $(s,\lambda)\mapsto s+i\lambda\rho_t(s)$ has positive real Jacobian $\rho_t$. The displayed identity is precisely the Cauchy--Riemann equation in these coordinates. Thus the functions obtained on the different contours are restrictions of one holomorphic function. The real cutoffs in the pressure estimates only represent the same normalized pressure.

Uniform longitudinal $C^\mu$ estimates on the contours imply full $C^\mu$ estimates on unit patches. More generally a bound $C(1-|\lambda|)^{-\alpha}$ gives $C'd^{-\alpha}$ on $\Delta>d$. Indeed use the two contours at $\lambda=\pm(1-d/(2\rho_0))$ in fixed coordinates. After subtracting the value on the nearer contour, the local Cauchy formula on a larger patch bounds the derivative at vertical distance $l$ from that contour by
\begin{equation}
 C d^{-\alpha}\left(1+\int_0^1\frac{r^\mu}{l^2+r^2}\,dr\right)
 \le C' d^{-\alpha} l^{\mu-1}.
\end{equation}
For this derivative estimate, the other contour and the two ends of the larger patch stay a fixed distance away when the observation point is close to the selected contour. Their contributions to the differentiated Cauchy integral are bounded by $Cd^{-\alpha}$; on the selected contour subtract the value at the nearest abscissa and use the H\"older bound. Integrating $l^{\mu-1}$ on a vertical segment gives the vertical H\"older estimate (the integral is bounded by a constant times the segment length to the power $\mu$). For two points in the patch, first compare along the contour through one of them to the abscissa of the other, and then along the vertical line, using the uniform bound on the contour slopes. If necessary, the contour through the first point has gap a fixed multiple of $d$, so the bounds hold on a correspondingly enlarged region. This proves the full H\"older estimate. For $\alpha=0$ let $d\downarrow0$. To estimate the complex derivative use the contour derivative divided by $1+i\lambda\rho_t'$. The same argument applies with weights comparable on enlarged patches.
\end{proof}

\begin{proof}[Proof of Lemma \ref{analyticrhs}]
We first estimate $t$ times the three right hand sides of \eqref{ODE}. On a near patch the pressure terms in $G_t$ are bounded by $C t\ell B/R$ and $C t^2\ell B^2/(yR)$, respectively, by \eqref{grad}. The bound for the last component is $C tB/(RH)$ by \eqref{cancelest}; without the subtraction in \eqref{cancelid}, the bound would only be $C tB/R$. Using $B\asymp y^q$, $R=yH$ and $\ell=H^{-2}$, and including the explicit gravity cutoff terms, the three bounds in strip $C^\mu$ are
\begin{equation}\label{three}
 C(S/H^3+t y^{4-q}),\qquad C(S^2/H^3+t^2 y^3),\qquad C S/H^2 .
\end{equation}
Away from zero the longitudinal bounds are $C t$ for the finite energy problem. Indeed \eqref{gradfar} controls the pressure numerator after subtracting gravity by $O(y^{-1-p})$, $B\asymp yE\asymp y^{-1-p}$, and $w_b/h=O(y^{-1-p})$ with $E_h\asymp y^{-1-p}$. On the near patches conversion to longitudinal norms costs at most $C H^{2\mu}$ as in Lemma \ref{wedgeinverse}. The terms containing $S$ are then $O(S)$ for $S\le1$ and $O(S^{-1+2\mu})$ for $S\ge1$. Since $|S|=|\exp(-a\Lambda_t(Z))|\asymp e^{-a\sigma_t\xi}$ on these patches and $\sigma_t>3/4$, they are bounded by $C b_2(\xi)$. The cutoff terms remain $O(t)$ after this conversion: for example $t y^{4-q}H^{2\mu}\lesssim t y^{4-q-2a\mu}\lesssim t$. One additional derivative costs $C(1-|\lambda|)^{-1/2}$. Lemma \ref{Lem.striptrace} gives the first bound in \eqref{analyticbound}. Analyticity and the derivative bounds follow by the strip Neumann series and Cauchy's formula in complex input directions. In particular for any output $T$ with the stated $\mathcal Y$ estimate one has
\begin{equation}\label{extra}
 [T]_{j;\xi,d}\le C_j(b_2(\xi)+t)d^{1/2-j},\qquad j\ge1 ,
\end{equation}
by spatial Cauchy estimates with gap $d/2$, applying the same displacement to both points of a Hölder quotient.

We prove the second estimate in \eqref{analyticbound}. We compare with the homogeneous solution at the same $t,y,\eta$ and use the same $\zeta(u_0)$. On the real line and the near contours the deformations in $u_0$ are uniformly small. On the far contours the change $u_0=\log y(s)$ is still a small deformation with bounded derivatives. In this comparison $\delta$ denotes the difference from the corresponding homogeneous quantity. By Lemma \ref{map}, near zero,
\begin{equation}\label{Eq.deltaQ}
 \frac{|\delta r|}{R}+\frac{|\delta h|}{L}+\frac{|\delta Q|}{L}
 +|\delta\mathsf A|+\frac{|\delta b|}{y^q}+\frac{|\delta\theta|}{\ell}
 \lesssim y^{\lambda_1}.
\end{equation}
The same estimate holds on a slightly larger strip with any fixed number of derivatives. For $f-b$, $P$ and $f-b-c(X-x)$, subtract the homogeneous pullbacks multiplied by a cutoff equal to one on $y<1/4$ and zero on $y>1/2$. For $P$ we also subtract the far field and the boundary lift. The commutators are bounded on the transition interval, where $W_f,W_P,W_v$ are bounded above and below uniformly for small $t$. On the inner part, subtract the two elliptic equations, with the finite energy matrix on the left. The extra divergence source in the equation for the harmonic difference is a product of $\delta\mathsf A$ and the homogeneous gradient, and the difference of the gradients of the lifts has size $y^{\lambda_1}W_f$. Hence Lemma \ref{winv} with the improved weight gives
\[
 |\delta(f-b)|_{1,\mu}\lesssim y^{\lambda_1} W_f,\qquad
 |\delta\nabla_0 f|_{0,\mu}\lesssim y^{\lambda_1}W_f
 \qquad(y<1/4).
\]
In the pressure equation the difference of the quadratic sources has size $y^{\lambda_1}W_f^2=y^{\lambda_1}W_P$ and the additional divergence source $\delta\mathsf A\nabla_0P_*$ has size $y^{\lambda_1}W_P$. Applying the inverse again gives $|\delta P|_{1,\mu}\lesssim y^{\lambda_1}W_P$ on the same region. These estimates use the strict inequality in \eqref{lambda} for the larger weight.

For the third function use the derivatives in the common coordinate $u_0$, i.e. multiply the finite energy $s$ derivatives in \eqref{cancelid} by $1+y$; this factor differs from one by $O(y)$. The brackets in \eqref{cancelid} then differ by $O(y^{\lambda_1}B)$ by \eqref{data0}, \eqref{ans} and \eqref{Eq.deltaQ}. The relative difference between $M=1+qS\chi$ and $1+qS$ is $O(y^4)$, since $S/H\le1$. Hence by \eqref{cancelid} and the formula for the derivative of $c$ (with the factor $1+y$ when using $s$ derivatives),
\begin{equation}\label{Eq.deltac}
 |\delta(b_s-cx_s)|\lesssim y^{\lambda_1}B/H,\qquad
 |\delta c_s|\lesssim y^{\lambda_1}B/(RH).
\end{equation}
In the equation for $f-b-c(X-x)$, the differences of the scalar and divergence sources have size $y^{\lambda_1}W_v$ by \eqref{Eq.deltac}, \eqref{Eq.deltaQ} and Lemma \ref{basic}. One obtains the corresponding estimate with this weight. In physical gradients the difference of $Q^{-T}$ costs $O(y^{\lambda_1}/L)$, to be multiplied by the homogeneous gradient of the subtracted function (including its lift). Thus $|\delta(\del f-ce_X)|_{0,\mu}\lesssim y^{\lambda_1}B/(RH)$. In \eqref{widentity} both this gradient difference and the relative variations of $\Phi_\eta$ and $h$ have the gain $y^{\lambda_1}$. This proves the same bound for $\delta(w_b/h+c)$. Thus in \eqref{three} the terms containing $S$ gain $y^{\lambda_1}$, also with one more derivative by smoothness of the reference input. Away from zero the difference is $O(t)$ since $S=O(t)$.

For $y\leq t^{1/(2a)}$ we have $y^{\lambda_1}\leq t^{\lambda_1/(2a)}$. On the remaining inner part,
\begin{equation}
 S=ty^{-a}\leq t^{1/2},\qquad
 \min(S,b_2)\leq S^{1/2}b_2^{1/2}\lesssim t^{1/4}k_0 .
\end{equation}
This proves the second bound in \eqref{analyticbound} for $0<\gamma_0<\min\{\lambda_1/(2a),1/4\}$.

Finally, on compact sets in real $Z$ the scaled domains and inputs converge, after rescaling lengths by $t^\beta$ and velocities by $t^{\beta-1}$ at $t\downarrow0$. The bounds of Lemma \ref{basic} pass to the limit on every compact set with the homogeneous weights and common constants. Local elliptic compactness and uniqueness from Lemma \ref{winv} identify the limit. For complex inputs on the real line use the same argument with the small coefficient perturbation. Continuation to the interior of $\mathcal A$ follows by normal families. Cauchy's formula in the input parameter then gives the assertion for $A_t$. At positive times the argument uses the unscaled problem. These arguments work also for bounded locally convergent sequences at $t=0$ for $G_0$.
\end{proof}

\medskip\noindent\textbf{The derivative loss in the linearization.}
The following distinction between variations of position and velocity is used only at the reference input. Put $S_0=e^{-aZ}$, $H_0=1+S_0$ and for a variation $V$ define
\begin{equation}
 \Pi V=\big((S_0 V_K+V_J)/H_0,V_D\big),\qquad
 \mathcal P V=\left(\frac{S_0 H_0}{1+S_0^2}(\Pi V)_1,
 \frac{H_0}{1+S_0^2}(\Pi V)_1,V_D\right).
\end{equation}
These matrices and their derivatives are bounded on a larger strip. Direct multiplication gives $\Pi\mathcal P=\Pi$ and $\mathcal P^2=\mathcal P$. In particular $\Pi(I-\mathcal P)=0$: in the homogeneous problem such a variation changes neither component of the position, rather than fixing the velocity.

\begin{lem}\label{shape}
For each fixed $R_0$ and $|\xi|\le R_0$, $0<d<\rho_0/4$, if $\|V\|_{\mathcal X}\le1$, then
\begin{align}
 [(A_t V)_D]_{1;\xi,d}&\le C_{R_0},\label{Dorder}\\
 [A_t(I-\mathcal P)V]_{1;\xi,d}
 &\le C_{R_0}(1+t^\nu d^{-1/2}).\label{nullorder}
\end{align}
The estimates include $t=0$.
\end{lem}
\begin{proof}
Work on an enlarged central interval, in the scaled position and velocity units of Lemma \ref{analyticrhs}. All reference coefficients have bounded derivatives there. This follows for the fields by longitudinal differentiation and recovery of the normal derivatives by ellipticity. On any contour the first variations of the pullbacks of $f,P$ are bounded in $C^{1,\mu}$ with constants independent of its distance to the strip edge, by the undifferentiated estimates of Lemma \ref{basic} and Cauchy's formula in the inputs. The same holds for the variation of $w_b$, by \eqref{widentity} for its value and the trace identity $(w_b)_s=f_Y x_s-f_X h_s$ for its derivative. These facts use only $C^{1,\mu}$ input norms. They give \eqref{Dorder}.

For the second bound write $\delta$ for variation in direction $(I-\mathcal P)V$. Then $\delta h=0$ and
\begin{equation}
 \delta x/y= E\big[S(\Lambda_t(Z))(1+y)^a-S_0\big]\delta K,\qquad S(z)=e^{-az}.
\end{equation}
The bracket and any fixed number of its derivatives are $O_{R_0}(t^\nu)$, vanishing identically at $t=0$ in the homogeneous convention. Thus $\delta\Phi$ in scaled units has contour $C^{2,\mu}$ norm at most $C_{R_0}t^\nu(1-|\lambda|)^{-1/2}$. The equation for the pressure variation in fixed strip coordinates is
\begin{equation}
 -\dv_0(\mathsf A\nabla_0\delta P)=
 4\nabla_0\delta f\cdot\mathsf A\nabla_0 f
 +2\nabla_0f\cdot\delta\mathsf A\nabla_0 f
 +\dv_0(\delta\mathsf A\nabla_0 P).
\end{equation}
The boundary value is zero. The first source is uniformly $C^\mu$ by the $C^{1,\mu}$ estimates for the velocity variation. The second and the divergence of the third are estimated by $C_{R_0}\|\delta\Phi\|_{C^{2,\mu}}$ on the enlarged interval, since the reference pressure and matrix there have bounded derivatives. Their $C^\mu$ norm is therefore at most $C_{R_0}t^\nu(1-|\lambda|)^{-1/2}$. Local boundary Schauder estimates, with the already bounded $\delta P$, give a $C^{2,\mu}$ bound by $C_{R_0}(1+t^\nu(1-|\lambda|)^{-1/2})$ on a smaller interval. These estimates apply also to the close complex matrices by perturbing the real estimates on nested patches, or by the localized Schauder proof with the leading perturbation absorbed. Varying $Q^{-T}\nabla_0P$ now gives the desired contour estimate. Pass to full norms by the contour argument of Lemma \ref{analyticrhs}.
\end{proof}

% ---------------------------------------------------------------------
\subsection{Proof of Theorem \ref{main}}\label{right}\label{finish}\label{Sec.selection}
Set $r=\log t$ in the linearized problem. At fixed label $y$ an earlier time $\tau=t e^{-h}$, $h\ge0$, corresponds to the point
\begin{equation}\label{transport}
 T_{t,h}Z=\frac{\sigma_t Z+\beta h}{\sigma_\tau},\qquad T_{0,h}Z=Z+\beta h.
\end{equation}
For a closed half-line $I=(-\infty,r_0]$ or the full line let $\mathcal E(I)$ consist of functions of $r$ bounded in $\mathcal X$ and continuous in $r$ locally uniformly on $\mathcal A$. Equip this space with $\sup_{r\in I}\|\cdot\|_{\mathcal X}$. It is complete by convergence on compact subsets and the defining norm inequalities. In integrals we can integrate pointwise on the open strip. All norm estimates below are uniform up to the edges. This convention avoids assuming norm continuity of translations on a Hölder space.

We denote $\xi_h=\rr T_{t,h}Z$ and $k_\tau(\xi)=k_0(\xi)+\tau^\nu$. Differentiation gives
\begin{equation}\label{gap}
 \frac{d}{dh}\{\sigma_\tau\rho(\xi_h)-\sigma_t|\ii Z|\}
 =\beta k_0(\xi_h)+\nu\tau^\nu(\rho(\xi_h)-\xi_h k_0(\xi_h))
 \asymp k_\tau(\xi_h).
\end{equation}
In particular the maps in \eqref{transport} take $\mathcal A$ into itself. Write $\mathcal I_t B$ for the integral
\begin{equation}
 \int_0^\infty e^{-\gamma h} B(r-h,T_{t,h}Z)\,dh ,
\end{equation}
where $\gamma\ge0$. In the time dependent case $t=e^r$ and $B(r-h,\cdot)$ is estimated using $\tau=e^{r-h}$. In the limiting problem $t=\tau=0$ in all coefficients and shifts, with $r$ free. Any bounded scalar cutoff in $h$ of modulus at most one may be included.

\begin{lem}\label{integral}
If $\|B(r-h)\|_{\mathcal Y,k_\tau}\le C_B$ uniformly, then $\|\mathcal I_t B\|_{\mathcal E(I)}\le C C_B$ for locally continuous inputs. The bound is independent of $\gamma\ge0$. For a compact interval of centers $\xi$ and $0<h<\delta<1$, a uniform bound $C_B$ on the full $C^{1,\mu}$ norm of the integrands before composition, on the corresponding enlarged interval, gives a local $\mathcal X$ bound $C_{\rm loc}\sqrt{\delta}\, C_B$ for this piece.
\end{lem}
\begin{proof}
For a patch of threshold $d$ the new threshold is bounded below by a fixed multiple of
\begin{equation}\label{Eq.Dh}
 D_h=d+\int_0^h k_{te^{-l}}(\xi_l)\,dl
\end{equation}
with the center used for $\xi_l$. Indeed, integrate \eqref{gap}, using $\sigma_\tau\in[3/4,1]$ and the initial gap $\sigma_t\Delta(Z)$. The dilation $\sigma_t/\sigma_\tau$ is between $3/4$ and one. Thus the shifted abscissae of two points on the same patch differ by a bounded amount independently of $h$. The weights $k_\tau$ at these points are comparable by their explicit exponential definition, so the same lower bound for the gap holds on the full shifted patch. The width of the strip is bounded, giving $D_h\lesssim1$. By \eqref{extra} with $k_\tau$ in place of $b_2+\tau$, changing variables by \eqref{Eq.Dh}, we use
\begin{equation}\label{Eq.Dintegral}
 \int_d^C D^{-1/2}\dd D\lesssim1,\qquad
 \int_d^C D^{-3/2}\dd D\lesssim d^{-1/2}
\end{equation}
for the first and second derivatives, respectively. For the low norm take $d=0$ in the first estimate in \eqref{Eq.Dintegral}. The zeroth derivative uses $\int_d^C \dd D$. For H\"older quotients apply the same derivative estimates on the shifted patch and use the bound on the dilation. In particular the first derivative is integrable down to $d=0$, even when the observation points approach the boundary. For $\gamma>0$ dominated convergence on each compact subset gives local time continuity: the input is locally continuous and holomorphic, and the norms bound the integrand there. For $\gamma=0$ the same holds since, locally in $(r,Z)$, $k_0(\xi_h)$ decays exponentially as $h\to\infty$ by \eqref{transport}, and $\tau^\nu=t^\nu e^{-\nu h}$. For $h\le\delta<1$ and centers in a compact interval, $k_0(\xi_h)$ has a strictly positive lower bound. Hence $D_h\gtrsim_{\rm loc}d+h$. For the last assertion the low $C^{1,\mu}$ norm of the integral is bounded by $C\delta C_B$. The second derivative costs $(d+h)^{-1}$ by Cauchy's formula on the first derivative; thus the high part of the norm is controlled by
\begin{equation}
 d^{1/2}\int_0^\delta\frac{\dd h}{d+h}
 =d^{1/2}\log(1+\delta/d)\lesssim\sqrt\delta .
\end{equation}
\end{proof}

Consider the linear operator
\begin{equation}\label{lin}
 (\mathcal L_\gamma^t V)(r,Z)=
 \int_0^\infty e^{-\gamma h}\big(A_\tau V(r-h)\big)(T_{t,h}Z)\,dh .
\end{equation}
The superscript $t$ indicates time dependent coefficients on the half-line. The superscript $0$ will indicate the translation invariant operator on either line. Choose a smooth cutoff $\chi_\delta$ equal to one on $[0,\delta/2]$ and zero for $h\ge\delta$, between zero and one. Split the operator into $N_\gamma^t$ with this cutoff and $K_\gamma^t$ with the complementary cutoff. Use the equivalent norm
\begin{equation}
 \|V\|_M=\|V\|_{\mathcal X}+M\|\Pi V\|_{\mathcal X}
\end{equation}
and its time supremum, now with $M$ a large constant.
\begin{lem}\label{near}
One can fix $M$, then $\delta>0$, then an upper bound on $e^{r_0}$, so that
$\|N_\gamma^t\|_M,\|N_\gamma^0\|_M\le1/3$ for all $\gamma\ge0$.
\end{lem}
\begin{proof}
We take $\|V\|_M\le1$. The contribution of $\mathcal P V$ to the unweighted output norm is at most $C/M$ by Lemmas \ref{analyticrhs} and \ref{integral}, with a global constant. Fix $M$ large. For centers outside $[-R_0,R_0]$ and $h\le1$, the ratio
\begin{equation}
 (b_2(\xi_h)+\tau)/k_\tau(\xi_h)
 \lesssim \exp(-(c_1-\delta_0)|\xi_h|)+t^{1-\nu}
\end{equation}
is uniformly as small as desired for large $R_0$ and small $t$, since $|\xi_h|\ge(3/4)|\xi|-2\beta$. This controls all components, including multiplication by $M\Pi$ there.

On the remaining centers, by Lemma \ref{shape}, use \eqref{nullorder} for $(I-\mathcal P)V$ and \eqref{Dorder} for the weighted third component. Their contributions are at most $C_{R_0,M}(\sqrt\delta+t^\nu)$. For \eqref{nullorder}, the part with the bound $C_{R_0}$ is estimated by the last assertion of Lemma \ref{integral}. The part $C_{R_0}t^\nu d^{-1/2}$ in the first derivative has integral bounded by $C_{R_0}t^\nu\int_0^\delta(d+h)^{-1/2}\dd h$; for the second derivative apply Cauchy's estimate on half the gap, giving $C_{R_0}t^\nu d^{1/2}\int_0^\delta(d+h)^{-3/2}\dd h\lesssim_{R_0}t^\nu$. All estimates also hold in the limiting problem with $t=0$. For the first component of the output projection use the last identity of \eqref{starid}. The multiplier of $(A_\tau V)_K(T_{t,h}Z)$ in this component is
\begin{equation}
 \frac{S_0(Z)-S(\Lambda_\tau(T_{t,h}Z))(1+y)^a}{H_0(Z)},\qquad
 y=y_t(Z).
\end{equation}
On the fixed central interval it is $O_{R_0}(h+t^\nu)$ with its first three derivatives. In the limiting problem replace $(1+y)^a$ by one. Thus the weighted contribution here is at most $C_{R_0,M}(\delta+t^\nu)$. Choosing the parameters in the stated order proves the lemma.
\end{proof}

For $h>0$ write
\begin{equation}
 B_t(h)V=(A_{t e^{-h}}V)\circ T_{t,h},\qquad
 B_0(h)V=(A_0 V)(\,\cdot+\beta h).
\end{equation}
Here $A_0$ denotes the derivative in \eqref{gdef} in the following linear estimates.
\begin{lem}\label{away}
For each $\epsilon>0$, $h\ge\epsilon$, the maps $B_t(h)$ are bounded from $\mathcal X$ to uniform full $C^{2,\mu}$ on unit patches of $\mathcal A$, with bound $C_\epsilon$. For fixed such $h$, $B_0(h)$ is compact on $\mathcal X$ and takes bounded locally convergent sequences to norm convergent sequences. For bounded ranges $\epsilon\le h\le H_1$,
\begin{equation}
 \sup_h\|B_t(h)-B_0(h)\|_{\mathcal X\to\mathcal X}\to0 \quad(t\downarrow0).
\end{equation}
The family $B_0(h)$ is continuously norm differentiable on $h>0$ with bounded derivative for $h\ge\epsilon$.
\end{lem}
\begin{proof}
Use the last $\min(\epsilon,1)/2$ interval of integration in \eqref{gap}. On this interval $(te^{-l})^\nu\asymp \tau^\nu$. If $k_0(\xi_h)\le\tau^\nu$, this already bounds the integrand below by a fixed multiple of $k_\tau(\xi_h)$. Otherwise, by the definition of $k_0$ we have $\tau^\nu|\xi_h|\lesssim1$. Moreover, \eqref{transport} gives
\[
 \sigma_{te^{-l}}\xi_l=\sigma_\tau\xi_h-\beta(h-l).
\]
Consequently $|\xi_l-\xi_h|\lesssim1$ on the last interval, so $k_0(\xi_l)\asymp k_0(\xi_h)$. At $t=0$ the latter relation follows directly from the translation by $\beta h$. Thus the integrated gap is bounded below by $c_\epsilon k_\tau(\xi_h)$, even starting at the edge. By \eqref{extra} the $C^{2,\mu}$ bound follows from
\begin{equation}
 C_\epsilon(b_2(\xi_h)+\tau)k_\tau(\xi_h)^{-3/2}
 \lesssim_\epsilon e^{-(c_1-3\delta_0/2)|\xi_h|}+\tau^{1-3\nu/2}.
\end{equation}
For bounded $h$ this bound gives arbitrarily small tails, first by choosing $|\xi|$ large and then $t$ small, since $|\xi_h|\ge (3/4)|\xi|-2\beta H_1$ and $\tau^{1-3\nu/2}\le t^{1-3\nu/2}$. For fixed $h>0$ in the limiting problem, the images of bounded locally convergent sequences under $B_0(h)$ converge in full patch $C^{2,\mu}$ on compact intervals of centers, by Lemma \ref{analyticrhs}, the positive gap, and Cauchy's formula on smaller patches. The tail bound gives convergence in $\mathcal X$ on the entire strip. Montel's theorem therefore gives compactness of $B_0(h)$. To prove operator norm convergence, suppose that $t_j\to0$, $\epsilon\le h_j\le H_1$, and $\|V_j\|_{\mathcal X}\le1$. Pass to subsequences such that $h_j\to h_\infty$ and $V_j$ converges locally uniformly in the open strip. Both $B_{t_j}(h_j)V_j$ and $B_0(h_j)V_j$ then converge to the same limit on compact intervals of centers in full patch $C^{2,\mu}$ by the positive gap and Lemma \ref{analyticrhs}. The tail estimates give convergence of their difference in $\mathcal X$. This proves the operator norm limit. Differentiation in $h$ for $t=0$ is spatial differentiation times $\beta$. The same bound with powers $5/2$ and $7/2$ instead of $3/2$ holds for the first and second such derivatives since $c_1>4\delta_0$. Taylor's formula gives norm differentiability.
\end{proof}

On each time interval, split the operator into its short- and long-time parts:
\begin{equation}
 Q_\gamma^t=(I-N_\gamma^t)^{-1}K_\gamma^t,\qquad
 Q_\gamma^0=(I-N_\gamma^0)^{-1}K_\gamma^0 .
\end{equation}
\begin{lem}\label{precondition}
For every fixed $\gamma>0$, on $I=(-\infty,r_0]$,
\begin{equation}\label{converge}
 \|Q_\gamma^t-Q_\gamma^0\|_{\mathcal E(I)\to\mathcal E(I)}\to0
 \quad\text{as }r_0\to-\infty .
\end{equation}
\end{lem}
\begin{proof}
For the difference $K_\gamma^t-K_\gamma^0$, the integration is over $h\ge\delta/2$. For each $H_1>\delta$, the part with $h>H_1$ has norm at most $C_\delta e^{-\gamma H_1}/\gamma$ by Lemma \ref{away}. On $[\delta/2,H_1]$ use the operator norm convergence in that lemma, uniformly for all $t\le e^{r_0}$. Letting first $r_0\to-\infty$ and then $H_1\to\infty$ proves convergence for the long part. We do not use operator norm convergence of the short-time operators on the whole space, because translations at zero gap need not converge in the H\"older norm.

In the next argument we use families of time-dependent functions with the following property: they can be approximated uniformly in the time supremum of $\mathcal X$ by families bounded in full spatial $C^{2,\mu}$ on unit patches. The bound may depend on the accuracy. Lemma \ref{away} gives this property for the image of the unit ball under $K_\gamma^0$. On such a family the part of $N_\gamma^0$ or $N_\gamma^t$ with $0<h<\epsilon$ tends to zero uniformly, in the latter case taking the upper limit as $r_0\to-\infty$ first. Indeed approximate the input in $\mathcal X$ and apply Lemma \ref{integral} to the error. For a bounded full $C^{2,\mu}$ input, the differentiated estimates of Lemma \ref{basic} and their linearizations give bounded $C^{1,\mu}$ output before composition on central intervals, uniformly up to the edge. For the linearization use Cauchy's formula for input variation on a disk of fixed radius for this bounded family. The last assertion of Lemma \ref{integral} applies. In the tails use the small ratio in the proof of Lemma \ref{near}.

For $h\ge\epsilon$, Lemma \ref{away} gives both uniform operator convergence for the truncated integral and a uniform full patch $C^{2,\mu}$ bound for its image. Thus $N_\gamma^0$ maps uniformly approximable families into uniformly approximable families, by approximating its output by the truncated integral. Also $N_\gamma^t-N_\gamma^0$ tends to zero uniformly on each such bounded family. The image of the unit ball under $(N_\gamma^0)^jK_\gamma^0$ has this property for every fixed $j$. The induction step for convergence in operator norm uses the identity
\begin{align*}
 (N_\gamma^t)^{j+1}K_\gamma^t-(N_\gamma^0)^{j+1}K_\gamma^0
 ={}&N_\gamma^t\big[(N_\gamma^t)^jK_\gamma^t-(N_\gamma^0)^jK_\gamma^0\big]\\
 &+(N_\gamma^t-N_\gamma^0)(N_\gamma^0)^jK_\gamma^0 .
\end{align*}
The first term tends to zero by the induction hypothesis and the bound in Lemma \ref{near}. The second tends to zero by the convergence on the uniformly approximable family just described. Finally, the tails of the Neumann series starting with $j\ge m$ have norm at most $C\sum_{j\ge m}3^{-j}$ in the equivalent norm of Lemma \ref{near}. This proves \eqref{converge}.
\end{proof}

\begin{lem}\label{kernel}
We fix $\gamma_b>0$. On the whole line $Q_{\gamma_b}^0$ is convolution with a compact-operator-valued kernel $Q(h)$ supported on $h\ge\delta/2$. It is continuously differentiable in operator norm with
\begin{equation}
 \|Q(h)\|+\|Q'(h)\|\le C e^{-\gamma_b h/2}\qquad(h\ge0).
\end{equation}
Each $Q(h)$ takes bounded locally convergent sequences to norm convergent sequences. For $\gamma\ge\gamma_b$, $Q_\gamma^0$ has kernel $e^{-(\gamma-\gamma_b)h}Q(h)$, with the same formula on the half-line.
\end{lem}
\begin{proof}
Start with the kernel $K(h)=e^{-\gamma_b h}(1-\chi_\delta(h))B_0(h)$ for $h>0$, extended by zero. Apply $(I-N_{\gamma_b}^0)^{-1}$ in the variable $h$ to $K(\cdot)V$ for $V\in\mathcal X$. The inverse is bounded also in the norm weighted by $e^{\gamma_b h/2}$: for a function $V(h)$, multiplication by $e^{\gamma_b h/2}$ conjugates $N_{\gamma_b}^0$ to $N_{\gamma_b/2}^0$, whose norm is at most $1/3$ by Lemma \ref{near}. The result defines $Q(h)V$. Since $K(h)=0$ for $h\le\delta/2$, each term $(N_{\gamma_b}^0)^jK$ vanishes there by causality. Moreover, $K$ is continuously differentiable in operator norm on the full line, including near $h=0$, by the cutoff and Lemma \ref{away}. Its difference quotients converge uniformly with the exponential weight (use the norm differentiability on compact intervals and the exponential bounds on the tails). Translations commute with $N_{\gamma_b}^0$, so the same convergence holds after application of the weighted inverse. This proves the asserted support, derivative bounds and continuity for $Q$.

For bounded locally convergent inputs the images under $K(\cdot)$ converge in the weighted time supremum norm by Lemma \ref{away}, equicontinuity and exponential decay. The same is true after applying the inverse. Montel's theorem gives compactness at each $h$. For the convolution identity, first apply a finite power of $N_{\gamma_b}^0$ to the convolution with $K$. The short integral may be truncated at $h=\epsilon$ and the order of integration exchanged. Passing to the limit is justified by Lemma \ref{integral} and the approximation argument in Lemma \ref{precondition}, since the image of $K(\cdot)$, including the exponential weight, has a uniform full $C^{2,\mu}$ bound and each finite iterate has uniformly approximable image. Equivalently, for the outer convolution one can use dominated convergence on the open strip with the exponential kernel bound. All convolutions with these kernels are defined on $\mathcal E$ since bounded local convergence is taken to norm convergence. Sum the geometric series using the weighted bound. Exponential tilting multiplies every convolution factor by the corresponding exponential, proving the last assertion.
\end{proof}

\begin{prop}\label{rightinverse}
There exists $0<\gamma<\gamma_0$ such that for all sufficiently negative $r_0$, $I-\mathcal L_\gamma^t$ admits a bounded right inverse on $\mathcal E((-\infty,r_0])$, with norm bounded independently of $r_0$. The right inverse can be chosen to preserve real values on the real axis.
\end{prop}
\begin{proof}
We take $0<\gamma_b<\gamma_0/3$. By Lemma \ref{kernel} the Laplace transform
\begin{equation}
 \widehat Q(\lambda)=\int_0^\infty e^{-\lambda h} Q(h)\,dh
\end{equation}
is compact and analytic for $\rr\lambda>-\gamma_b/2$. It tends to zero in norm as $\rr\lambda\to+\infty$. Integration by parts gives $O((1+|\ii\lambda|)^{-1})$ on any closed vertical strip inside this half-plane. Hence $I-\widehat Q(\lambda)$ is invertible except at isolated points by analytic Fredholm theory. To recall the argument, at any point split off the finite-dimensional kernel and a complement to the range of the same dimension. The block between the two complementary infinite-dimensional spaces stays invertible locally. The finite Schur complement has analytic determinant, giving isolated zeros unless it vanishes identically there. The latter alternative cannot occur by continuation from large positive real part along overlapping disks.

The possible noninvertibility points in $0\le\rr\lambda\le\gamma_b$ have bounded imaginary parts by the uniform decay of $\widehat Q$; the resulting compact subset lies in the analytic half-plane, so there are only finitely many such points. Choose $\gamma_b<\gamma<2\gamma_b$ so the line $\rr\lambda=\gamma-\gamma_b$ avoids them. A closed strip of positive width about the line is then free of poles, again by the uniform estimate for large imaginary parts. There
\begin{equation}
 R(\lambda)=\widehat Q(\lambda)^2 (I-\widehat Q(\lambda))^{-1}
\end{equation}
is $O((1+|\ii\lambda|)^{-2})$ uniformly on a smaller closed pole-free strip. Define
\[
 R_1(h)=\frac{1}{2\pi}\int_\R e^{i\omega h}R(\gamma-\gamma_b+i\omega)\dd\omega .
\]
Choose $\varepsilon>0$ such that both lines $\rr\lambda=\gamma-\gamma_b\pm\varepsilon$ are in this strip. Shift the integration to the line at $-\varepsilon$ for $h>0$ and at $+\varepsilon$ for $h<0$. The integrals on the connecting segments tend to zero by the quadratic decay just proved. Hence $\|R_1(h)\|\le C e^{-\varepsilon|h|}$; no support restriction on $R_1$ is asserted. The inverse of $I-Q_\gamma^0$ on the full line is
\begin{equation}\label{fullinv}
 I+Q_\gamma^0+ R_1* .
\end{equation}
Indeed multiplication of the Fourier transforms gives the inverse identity, and uniqueness for integrable kernels follows by testing with bounded linear functionals. To justify the action on $\mathcal E$, the class of bounded operators taking bounded locally convergent sequences to norm convergent sequences is norm closed and stable under left multiplication by bounded operators. Both $\widehat Q$ and $R=(I-\widehat Q)^{-1}\widehat Q^2$ belong to it, hence so does $R_1(h)$ by norm integration. Thus the integrals acting on time functions are well defined and Fubini applies, by continuity after applying the kernels and the integrable norm bounds.

Extend a source function on the half-line by its endpoint value to the right, apply the full-line inverse \eqref{fullinv}, and restrict the resulting function back to the half-line. Denote this bounded operator by $\mathcal J_0$. The forward operator $Q_\gamma^0$ only uses earlier times; thus $(I-Q_\gamma^0)\mathcal J_0=I$ on the half-line, whether or not the full-line inverse is causal. The norm of $\mathcal J_0$ is bounded independently of $r_0$. By Lemma \ref{precondition}, for sufficiently negative $r_0$,
\[
 (I-Q_\gamma^t)\mathcal J_0=I-(Q_\gamma^t-Q_\gamma^0)\mathcal J_0,\qquad
 \|(Q_\gamma^t-Q_\gamma^0)\mathcal J_0\|<1/2.
\]
Using
\begin{equation}
 I-\mathcal L_\gamma^t=(I-N_\gamma^t)(I-Q_\gamma^t),
\end{equation}
we obtain the desired right inverse
\[
 \mathcal J=\mathcal J_0[I-(Q_\gamma^t-Q_\gamma^0)\mathcal J_0]^{-1}(I-N_\gamma^t)^{-1}.
\]
Its norm is bounded independently of $r_0$ by Lemma \ref{near} and the Neumann series. The forward operator commutes with complex conjugation combined with reflection across the real axis, so averaging $\mathcal J$ with its conjugate if necessary gives a real right inverse. The extension at the right endpoint is not unique and this argument does not give injectivity on the half-line. We will use the projection $I-\mathcal J(I-\mathcal L_\gamma^t)$ onto the kernel in \eqref{Eq.select}.
\end{proof}

% ---------------------------------------------------------------------

We take $\gamma$ as in Proposition \ref{rightinverse} and use the decomposition \eqref{Eq.outsplit}.

Set $E_\tau=G_\tau(0)-\G_*(U_*)\circ\Lambda_\tau$ and $\mathcal R_\tau(W)=G_\tau(W)-G_\tau(0)-A_\tau W$. The equation for $V$ is
\begin{equation}\label{nonlin}
 (I-\mathcal L_\gamma^t)V=\mathcal I_t\left[\tau^{-\gamma}
 \left(E_\tau+\mathcal R_\tau(\tau^\gamma V(\log\tau))\right)\right],
\end{equation}
where $\mathcal I_t$ uses the factor $e^{-\gamma h}$, $\tau=t e^{-h}$, and the earlier argument in \eqref{transport}. This is the difference of the two integral equations at fixed material label, since \eqref{starid} holds and $U_*\to0$ there as $t\downarrow0$.

Let $T=t_+$ and denote the right hand side of \eqref{nonlin} by $N(V)$.
\begin{lem}\label{Lem.outfix}
Let the data satisfy the assumptions of Theorem \ref{main}. Fix $\gamma$ and the right inverse $\mathcal J$ of Proposition \ref{rightinverse}. For $T$ sufficiently small the equation
\begin{equation}
 V=\mathcal JN(V),\qquad
 \|V\|_{\mathcal E((-\infty,\log T])}\le1
\end{equation}
has a unique solution. It gives a solution of \eqref{ODE} satisfying \eqref{rate}. The fields converge smoothly to the prescribed data on compact regular patches as $t\downarrow0$.
\end{lem}
\begin{proof}
By Taylor's formula and Lemma \ref{analyticrhs}, using $b_2+\tau\lesssim k_\tau$, we can apply Lemma \ref{integral} to the constant and quadratic terms in \eqref{nonlin}. This gives \eqref{Eq.roadnonlin} and \eqref{Eq.roadlip} on the closed unit ball of $\mathcal E((-\infty,\log T])$. The local time continuity follows from Lemma \ref{analyticrhs} and dominated convergence on compact subsets. Taking $T$ sufficiently small, by Proposition \ref{rightinverse} we have
\begin{equation}
 C\|\mathcal J\|(T^{\gamma_0-\gamma}+T^\gamma)\leq\frac12 .
\end{equation}
By \eqref{Eq.roadlip}, taking $T$ smaller if necessary, $C\|\mathcal J\|T^\gamma<1/2$. The contraction mapping theorem gives a unique solution of $V=\mathcal JN(V)$ in this ball. By \eqref{Eq.roadinv}, this is uniqueness for \eqref{nonlin} subject to the projection condition $(I-\mathcal J(I-\mathcal L_\gamma^t))V=0$, not for the integral equation without that condition. The fixed point is real on the real axis, solves \eqref{nonlin} and satisfies
\begin{equation}\label{rate}
 \|U(t,\beta\log t+\sigma_t\,\cdot)-U_*\circ\Lambda_t\|_{\mathcal X}\le t^\gamma .
\end{equation}
At fixed $s$, the integral equation implies \eqref{ODE} classically at positive times by continuity. Convergence to the prescribed data on compact label intervals follows from \eqref{rate}, also with spatial derivatives by Cauchy's formula. For the fields use local elliptic compactness, \eqref{basicest} and uniqueness for the initial domain in Lemma \ref{winv}. In particular $f$ at zero time is the real part of $F_0$ and the normalization on the axis identifies the conjugate. These arguments give smooth convergence in space on compact patches away from the tip, including boundary traces in moving coordinates.

The fluid is simply connected by \eqref{polar}. The even harmonic function $f$ has a unique odd companion $w$ fixed by its value on the axis.
\end{proof}

\begin{lem}\label{residual}
For $0<t\le T$ the fixed point of Lemma \ref{Lem.outfix} satisfies both components of \eqref{eul} in the fluid and on the regular boundary.
\end{lem}
\begin{proof}
We first justify time differentiation of the solutions of the Dirichlet problems. On any closed positive time interval the first several longitudinal derivatives of the triple and its time derivative are bounded uniformly in $s$, with constants depending on the interval and the fixed data. Indeed the analytic estimates apply on a smaller strip, and $t\p_t U$ is bounded there by Lemma \ref{analyticrhs}. The coefficients in \eqref{polar} satisfy $|\p_t\log\ell|+|\p_t\log R|\lesssim 1/t$, also after any fixed number of longitudinal derivatives of these time derivatives. At the far end $b_t+g=O(y^{-1-p})$, and at the near end $b_t=O_t(y^q)$. In particular, at fixed $(s,\eta)$, $\Phi_t=O_t(R)$ at the near end and $O_t(1)$ at the far end.

Fix $t_0>0$ and pull the nearby strips back to the strip coordinate at $t_0$, as at the end of Lemma \ref{strip}. The Jacobian of the strip change is $\ell(t_0,s)/\ell(t,s)$. Its derivative is bounded in patch $C^\mu$ for $t$ close to $t_0$. The same holds for the matrix in the frozen strip. Near zero the differentiated radius and angle have sizes $O_{t_0}(R)$ and $O_{t_0}(\ell)$ with their first longitudinal derivatives. At infinity use $x_t=b$ and $h_t=w_b$ with \eqref{gradfar}, as in the proof of \eqref{metricend}. On the frozen strip, let $\mathsf A(t)$ denote the transformed matrix, with $f$ and $b$ pulled back to the same strip. The difference quotient of $f-b$ satisfies a zero boundary equation whose divergence source consists of the difference quotient of $\mathsf A(t)\nabla_0 b(t)$ and
\[
 \frac{\mathsf A(t)-\mathsf A(t_0)}{t-t_0}\nabla_0(f-b)(t_0).
\]
Both are bounded by $C_{t_0}W_f^c(t_0)$ in patch $C^\mu$, using the matrix bounds, $\nabla_0 b_t=O_{t_0}(W_f^c)$ and \eqref{basicest}. The inverse estimate of Lemma \ref{strip} therefore gives uniform weighted $C^{1,\mu}$ bounds for the quotients. Passing to a local limit gives the differentiated equation with the same bound. Uniqueness in the weighted class identifies all subsequential limits, hence the time derivative locally in $C^1$ in the frozen strip coordinates. At fixed physical points subtract $\Phi_t\cdot\del f$ from the derivative of the pullback. By \eqref{grad}-\eqref{gradfar} we have
\begin{equation}
 f_t=O_t(y^q)\quad (y\downarrow0),\qquad f_t+g=O_t(y^{-p+\mu})\quad (y\to\infty).
\end{equation}
The line integral defining the harmonic conjugate $w$ gives its local time differentiability. All differentiations in the interior are classical by interior elliptic estimates. At finite regular boundary points one can differentiate the elliptic equations tangentially and recover normal derivatives from ellipticity. The needed tangential derivatives of the data follow from the smaller analytic strips.

Let $\mathcal R=u_t+(u\cdot\del)u+\del P$. Its curl is zero by irrotationality, and its divergence is $2|\del f|^2+\Delta P=0$ by \eqref{pp}. Thus the axial component is harmonic. The material identities $x_t=b$, $h_t=w_b$ give on the upper arm
\[
 (\partial_t f+u\cdot\del f)_b=\partial_t b=-(P_X)_b
\]
by \eqref{ODE}; reflection gives the same identity on the lower arm. At the near end $|u|\lesssim B$ and $|\del u|\lesssim B/R$ by \eqref{basicest}, \eqref{grad}-\eqref{gradfar} and the section integral from the axis. For each fixed $t>0$, $B/R\lesssim1/t$ and $|\del P|\lesssim\ell B^2/R\lesssim_t B$. Together with the bound for $f_t$, this implies $\mathcal R_X\to0$ at the tip. At infinity $f_t+g\to0$, $P_X-g\to0$, and $(u\cdot\del f)\to0$, by the time derivative estimate, \eqref{gradfar} and boundedness of $u$. Apply the maximum principle to $\mathcal R_X$ on truncated domains and let the two cutoffs tend to the ends. We obtain $\mathcal R_X=0$. The divergence and curl identities now give both spatial derivatives of $\mathcal R_Y$ equal to zero. Since the domain is connected and $\mathcal R_Y$ is odd in $Y$, it vanishes identically.
\end{proof}

\begin{lem}\label{Lem.width}
Let $b_{\rm in}=1$. For the solution of Lemma \ref{Lem.outfix} there exist constants $B_c,H_c>0$ independent of $t$ such that for each fixed $0<t\le T$, as $y\downarrow0$,
\begin{equation}\label{Eq.armratio}
 \frac{x(t,y)}{ty^q}\longrightarrow B_c,\quad
 \frac{t^{2/q}h(t,y)}{x(t,y)^{2/q-1}}\longrightarrow H_c,\quad
 t\del u\longrightarrow\operatorname{diag}(1,-1).
\end{equation}
For arbitrary $b_{\rm in}>0$ we have $c_+=H_cb_{\rm in}^{-2/q}$ in \eqref{cusp}.
\end{lem}
\begin{proof}
For $y$ small, Lemma \ref{map} and \eqref{ans} give \eqref{estmain}. Since $h_s>0$, the free boundary is a graph. By \eqref{chart}, the integrability of $\dot U$ at zero and \eqref{labels}, we can define
\begin{equation}\label{Eq.HB}
 H_c=\lim_{X\downarrow0}\frac{h_*(1,y(X))}{X^{1+2d}}>0,\qquad
 B_c=\lim_{y\downarrow0}\frac{X(y)}{y^q}>0.
\end{equation}
For fixed $t>0$, write \eqref{nonlin} in the form $V=\mathcal L_\gamma^t V+N(V)$. At every fixed time shift $h\ge0$, $T_{t,h}Z\to-\infty$ as real $Z\to-\infty$. The earlier label tends to zero, and $S\to\infty$ there since $\tau=t e^{-h}>0$ is fixed in this limit. On any fixed small input ball the terms in \eqref{three} therefore tend to zero, uniformly in the input. Cauchy's formula gives the same vanishing property for the linearization and the remainder at the earlier time. The homogeneous terms have the same property. On the whole integration interval the error term multiplied by $\tau^{-\gamma}$ is bounded by $C\tau^{\gamma_0-\gamma}(k_0+\tau^\nu)$, whereas the linear and quadratic terms are bounded by $C(b_2+\tau)$ and $C\tau^\gamma(b_2+\tau)$. Thus the integrands, including the factor $e^{-\gamma h}$, are bounded by $Ce^{-\gamma h}$ independently of $Z$. By dominated convergence,
\begin{equation}\label{Eq.remtip}
 \lim_{Z\to-\infty}V(\log t,Z)=0,\qquad
 \lim_{y\downarrow0}\frac{x(t,y)}{x_*(t,y)}
 =\lim_{y\downarrow0}\frac{h(t,y)}{h_*(t,y)}=1 ,
\end{equation}
where we have used \eqref{ans}, \eqref{profile} and \eqref{Eq.outsplit}. By \eqref{Eq.hompos}, \eqref{Eq.HB} and \eqref{Eq.remtip},
\begin{align}
 x(t,y)&\sim B_c t^\beta(y/t^\beta)^q=B_c t y^q,\label{Eq.xexact}\\
 h(t,y)&\sim H_c t^\beta\left(\frac{x(t,y)}{t^\beta}\right)^{1+2d}
 =H_c t^{-2/q}x(t,y)^{2/q-1},\label{Eq.hexact}
\end{align}
since $\beta(1-q)=1$, $1+2d=2/q-1$ and $\beta d=1/q$. By \eqref{Eq.normalize}, \eqref{Eq.xexact} and \eqref{Eq.hexact}, $c_+=H_c b_{\rm in}^{-2/q}$. Since $|u|\lesssim y^q$ uniformly up to $t=0$, the velocity vanishes at the tip in the falling frame. Thus the physical tip is $(gt^2/2,0)$. By Lemma \ref{basic} and \eqref{scales},
\begin{equation}\label{Eq.fgradtip}
 |\del f-ce_X|\lesssim\frac{B}{RH}\longrightarrow0,\qquad
 c=\frac{q y^{q-1}\chi}{1+qt y^{q-1}\chi}\longrightarrow\frac1t \qquad(y\downarrow0).
\end{equation}
The gradient limit in \eqref{cusp} follows from \eqref{Eq.fgradtip} and the Cauchy-Riemann equations.
\end{proof}

For fixed $t>0$ let $y_j\downarrow0$ and put $x_j=x(t,y_j)$, $h_j=h(t,y_j)$ and
\begin{equation}\label{Eq.Pscale}
 P_j(\wt X,\wt Y)=h_j^{-2}P(t,x_j+h_j\wt X,h_j\wt Y).
\end{equation}
\begin{lem}\label{Lem.tipP}
For the pressure in \eqref{Eq.Pscale}, as $j\to\infty$ we have
\begin{equation}\label{Eq.pressuretip}
 P_j\longrightarrow\frac{1-\wt Y^2}{t^2},\qquad
 \frac{-\p_nP(t,x_j,h_j)}{h_j}\longrightarrow\frac2{t^2},
\end{equation}
where the first convergence holds in $C^1$ on compact patches up to the two sides in local boundary coordinates.
\end{lem}
\begin{proof}
By Lemma \ref{Lem.width},
\begin{equation}\label{Eq.thin}
 h_j/x_j=O_t(x_j^{2/q-2})=o(1).
\end{equation}
By the longitudinal derivative estimates, $h_x=O_t(h/x)$ and $h_{xx}=O_t(h/x^2)$. Hence for any fixed $M>0$, by \eqref{Eq.thin},
\begin{equation}
 \left\|\frac{h(t,x_j+h_j\,\cdot)}{h_j}-1\right\|_{C^2([-M,M])}
 \lesssim_{t,M}\frac{h_j}{x_j}+\frac{h_j^2}{x_j^2}\longrightarrow0 .
\end{equation}
Thus the rescaled domains converge locally in $C^{1,\mu}$ to $|\wt Y|<1$. At these points the gravity lift vanishes. By \eqref{basicest} and $L\asymp h$, one has $|P|\lesssim h^2(B/R)^2$. Hence $B/R\lesssim1/t$ and $h/h_j\to1$ on compact sets imply $|P_j|\le C t^{-2}(1+o_{j\to\infty}(1))$ on each fixed patch. The bound for any subsequential limit is independent of the size of the patch. By \eqref{pp}, \eqref{Eq.fgradtip} and \eqref{Eq.Pscale},
\begin{equation}
 -\Delta P_j=2|\del f(t,x_j+h_j\wt X,h_j\wt Y)|^2\longrightarrow\frac2{t^2}.
\end{equation}
Interior and boundary estimates give local compactness in $C^1$ up to the sides. By the uniqueness in Lemma \ref{strip}, the only bounded solution in the limiting strip with zero boundary values is $(1-\wt Y^2)/t^2$. Thus $P_j$ converges to this function along the whole sequence. Let $n_j$ be the outward unit normal to the rescaled boundary. Since

\begin{equation}
 -h_j^{-1}\p_nP(t,x_j,h_j)=-\p_{n_j}P_j(0,1)
 \longrightarrow -\left.\p_{\wt Y}\frac{1-\wt Y^2}{t^2}\right|_{\wt Y=1}
 =\frac2{t^2},
\end{equation}
we obtain \eqref{Eq.pressuretip}.
\end{proof}

At the far end either $|Y|\to\infty$, in which case $X$ is bounded below by the boundary graph $c_\infty-gt^2/2+O(|Y|^{-p})$, or $X\to+\infty$ along any subsequence with bounded $Y$. Thus $\liminf_{y\to\infty}P\ge0$. At the other end $P\to0$ by \eqref{basicest}. The maximum principle and the Hopf lemma for \eqref{pp} give $P>0$ inside and $-\p_nP>0$ at all regular points, also initially. At the tip we set $P=0$ by continuity.

\medskip\noindent\textbf{Energy on the infinite domain.}
In physical coordinates let $X'=X+gt^2/2$, $u'=u+gt e_X$ and write $\Omega'(t)$ for the fluid domain, $X'=\mathcal H(t,Y)$ for the surface.
\begin{lem}\label{Lem.outtrace}
For the solution of Lemma \ref{Lem.outfix} the energy \eqref{energy} is finite and, as $t\downarrow0$,
\begin{equation}\label{Eq.outzero}
 \|\mathbf1_{\Omega'(t)}u'(t)-\mathbf1_{\Omega'(0)}u'(0)\|_{L^2(\R^2)}
 +\|\mathcal H(t)-\mathcal H(0)\|_{L^2(\R)}\longrightarrow0.
\end{equation}
\end{lem}
\begin{proof}
The bound $u'=O(y^{-p})$ at large radius does not give finite kinetic energy. We use the momentum equation in Lemma \ref{residual} and the pressure estimates \eqref{grad} and \eqref{gradfar} to recover the faster decay of the initial velocity.
\begin{equation}
 |(\p_t+u'\cdot\del)u'|=|\del P-g e_X|\lesssim y^{-1-p},\qquad y\ge2.
\end{equation}
The velocity is uniformly bounded on the whole time interval by Lemma \ref{basic} and the section estimate for $w$. Away from the tip, at large radius the physical radius is comparable to the strip label $y$ uniformly in time. A particle starting at radius larger than twice the maximum possible displacement $T\sup|u'|$ plus a fixed large radius therefore stays at comparable radius until time zero. The field is uniformly Lipschitz locally there by \eqref{gradfar}, and the sides are material. Its backward trajectory exists on $[\tau,t]$ for every $\tau>0$, stays in the regular fluid or on its material boundary, and has a limit as $\tau\downarrow0$ by the velocity bound. The local convergence of Lemma \ref{Lem.outfix}, including the boundary in moving coordinates, identifies its initial velocity with $F_0$. Integrate the preceding material acceleration estimate on $[\tau,t]$, then let $\tau\downarrow0$. Since $F_0=O(y^{-1-p})$, we obtain $|u'|\lesssim y^{-1-p}$ uniformly. The argument also applies to boundary particles.

The estimates on $x,h$ give $|\mathcal H-c_\infty|\lesssim(1+|Y|)^{-1-p}$. Consequently
\begin{equation}\label{energy}
 \mathcal E(t)=\frac12\int_{\Omega'(t)} |u'|^2\,dX'\,dY+
 \frac g2\int_\R |\mathcal H(t,Y)-c_\infty|^2\,dY
\end{equation}
is finite. In the physical coordinates the squared zero-extended velocity is dominated by $C(1+|(X',Y)|)^{-2-2p}$, integrable on $\R^2$; the squared relative elevation is dominated by $C(1+|Y|)^{-2-2p}$. The moving graphs converge locally to the initial graph by Lemma \ref{Lem.outfix}; at each fixed point off that graph the indicator and the velocity (when in the fluid) converge. Dominated convergence gives the strong $L^2$ convergence in \eqref{Eq.outzero} and continuity of the energy at zero. The local trace of the velocities at the tip also follows directly from $|u|\lesssim y^q$ and $r\gtrsim y$.
\end{proof}

\begin{lem}\label{Lem.holder}
For the velocity in Lemma \ref{Lem.outtrace} we have
\begin{equation}\label{Eq.outHolder}
 \sup_{0\le t\le T}\|u'(t)\|_{C^q(\cl{\Omega'(t)})}<\infty .
\end{equation}
\end{lem}
\begin{proof}
For $r=|\mathcal T^{-1}(X,Y)|$ small, by $r\asymp yH$, $H\geq1$ and Lemma \ref{basic},
\begin{equation}\label{Eq.Holdertip}
 |u|\lesssim y^q\leq(yH)^q\asymp r^q,\qquad
 |\del u|\lesssim y^{q-1}/H\leq(yH)^{q-1}\asymp r^{q-1}.
\end{equation}
Let $d$ be the distance of two points before \eqref{shear} and $r$ the smaller radius. For $d<r/2$ we join the point at the larger radius to the smaller circle by a curve of constant $\eta$ in \eqref{polar}, then use a circular arc on that circle within the angular section. The radial leg has length at most $C$ times the radial difference since $|r\theta_r|\lesssim1$. On the circle the angular difference between its endpoint and the other point is bounded by the original angular difference plus $C d/r$. The original angular difference is at most $Cd/r$ by the chord bound (the whole angular interval lies in a fixed interval of length strictly less than $2\pi$). Thus the total length is $O(d)$, also after applying the bi-Lipschitz shear. The radii on this curve are comparable to $r$. By \eqref{Eq.Holdertip},
\begin{equation}
 |u(Z_1)-u(Z_2)|\lesssim
 \begin{cases}
 (r+d)^q+r^q\lesssim d^q,&d\geq r/2,\\
 dr^{q-1}\lesssim d^q,&d<r/2 .
 \end{cases}
\end{equation}
Away from zero we use the uniform gradient bound for $d<1$ and the size bound otherwise. Continuity at time zero in the top H\"older norm is not asserted.
\end{proof}

\begin{lem}\label{Lem.outenergy}
For $0\le t\le T$ we have $\mathcal E(t)=\mathcal E(0)$. The mass and momentum equations for the solution of Lemma \ref{residual} hold in distributions up to the moving tip on $0<t<T$.
\end{lem}
\begin{proof}
For $0<t_1<t_2\le T$ integrate
\begin{equation}\label{Eq.outE}
 \p_t \tfrac12|u'|^2+\dv\left[\left(\tfrac12|u'|^2+P-g(X'-c_\infty)\right)u'\right]=0
\end{equation}
with cutoffs at distance $R_1$ from the origin and $r_1$ from the moving tip. More precisely, use the outer cutoff supported on $|(X',Y)|\le2R_1$, equal to one at radius $R_1$, and the inner cutoff vanishing within distance $r_1$ of the moving tip and equal to one at distance $2r_1$. On the outer transition annulus the gradient of the cutoff is $O(R_1^{-1})$, the velocity is $O(R_1^{-1-p})$, and the pressure with gravity subtracted is $O(R_1^{-p+\mu})$ by \eqref{basicest}. Multiplying by the area $O(R_1^2)$ bounds the flux by $C R_1^{-2p+\mu}$. On the inner transition annulus the kinetic and pressure fluxes are bounded on $[t_1,t_2]$, and the cutoff derivatives in space and time are $O(r_1^{-1})$ since the tip has bounded velocity. The area is $O(r_1^2)$, so these errors are $O(r_1)$. Letting $R_1\to\infty$, $r_1\downarrow0$ in \eqref{Eq.outE} gives
\begin{align}
 \left.\frac12\int_{\Omega'(t)}|u'|^2\dd X'\dd Y\right|_{t_1}^{t_2}
 &=g\int_{t_1}^{t_2}\int_{\p\Omega'(t)}(X'-c_\infty)u'\cdot n\dd S\dd t\notag\\
 &=-g\int_{t_1}^{t_2}\int_\R(\mathcal H-c_\infty)\mathcal H_t\dd Y\dd t
 =-\left.\frac g2\|\mathcal H-c_\infty\|_2^2\right|_{t_1}^{t_2}.\label{Eq.outconserve}
\end{align}
Indeed, $|\mathcal H_t|\leq |u'|(1+|\mathcal H_Y|)$ and the integral of $|\mathcal H_Y|$ near zero equals the variation of $x$, uniformly finite by \eqref{estmain}. At infinity use the bounded slope and the far estimates. By \eqref{energy}, \eqref{Eq.outconserve} and Lemma \ref{Lem.outtrace}, $\mathcal E(t)=\mathcal E(0)$. For the mass and momentum equations, test against smooth compactly supported functions and use only the inner cutoff. The fluxes of mass, momentum and pressure and the terms containing the derivative of the moving cutoff are bounded by $C r_1$ as above. The gravity term is locally integrable. On the regular boundary the kinematic condition cancels the moving-boundary terms and $P=0$. Letting $r_1\downarrow0$ proves the distributional equations with no additional term supported on the tip.
\end{proof}

% ---------------------------------------------------------------------

It remains to prove uniqueness and continuous dependence under the normalization in Theorem \ref{main}. We fix the homogeneous solution in Subsection \ref{continuation} and the right inverse in Proposition \ref{rightinverse} at the base data.

We fix a base pair of traces $(x_0,b_0)$ and the constants in \eqref{data0}, \eqref{datainf}. Work on a common open strip of $s$ of positive width and, for a difference $(\delta x_0,\delta b_0)$, use the norm
\begin{equation}\label{Eq.trace}
 \sup_{y\leq1}\left(y^{-1-\lambda}|\delta x_0|+y^{-q-\lambda}|\delta b_0|\right)
 +\sup_{y\geq1}y^{1+p}\left(|\delta x_0|+|\delta b_0|\right).
\end{equation}
The suprema include the strip over the indicated real centers. We may decrease $\lambda$ once. In the following argument $\mathfrak a$ denotes a pair of traces, and $\mathfrak a_*$ the base pair. Only admissible data are used for the physical solutions. The distance of two pairs in \eqref{Eq.trace} will be denoted by $D_{12}$. For the solutions use the norm of the difference of $V$ in $\mathcal E((-\infty,\log t_+])$, with the same $U_*$ and the same coordinates as in \eqref{rate}.

\begin{lem}\label{Lem.datapar}
For all sufficiently close traces the constants in Lemma \ref{analyticrhs} can be chosen uniformly. On a smaller input ball we have
\begin{align}
 \|A_{\tau,1}-A_{\tau,2}\|_{\mathcal X\to\mathcal Y,k_\tau}&\leq C D_{12},\label{Eq.dataAt}\\
 \|\mathcal R_{\tau,1}(W)-\mathcal R_{\tau,2}(W)\|_{\mathcal Y,k_\tau}
 &\leq C D_{12}\|W\|_{\mathcal X}^2,\notag\\
 \|E_{\tau,1}-E_{\tau,2}\|_{\mathcal Y,k_\tau}&\leq C \tau^{\gamma_0/2} D_{12}.\label{Eq.dataEt}
\end{align}
\end{lem}
\begin{proof}
To prove \eqref{Eq.dataEt}, we estimate the difference of the errors for two data sets, rather than bounding the two errors separately. Use an auxiliary strip strictly between the strip of the data and all the contours in the proof of Lemma \ref{analyticrhs}. By Cauchy's estimate each fixed number of $s$ derivatives of the trace perturbations satisfies the same bounds on this auxiliary strip. We keep \eqref{shear} for the base data fixed. On the arm the changes at fixed $U$ in \eqref{ans} are
\begin{equation}
 \delta b=\delta b_0,\qquad\delta x=\delta x_0+\tau\delta b_0,\qquad\delta h=0 .
\end{equation}
For $y\leq1$, $|\delta x|/(y+\tau y^q)+|\delta b|/y^q\leq C D_{12} y^\lambda$, also with the fixed logarithmic derivatives. For $y\geq1$ both errors are $O(D_{12}y^{-1-p})$ with the fixed $s$ derivatives. These are precisely the two types of coefficient errors allowed in the proof of Lemma \ref{analyticrhs}. In the thin part the axial error is measured relative to the radius. Indeed interpolate the two inputs along a segment, and differentiate the polar angle with respect to the interpolation parameter at fixed $h$ (the estimate for a finite difference follows by integration):
\begin{equation}
 \delta\theta=-h\,\delta\widetilde x/(\widetilde x^2+h^2),
 \qquad |\delta\theta|/|\theta|\lesssim|\delta\widetilde x|/r .
\end{equation}
This avoids division of the axial error by the width. In the exterior the smoothed change of variables stays fixed and the displacement is measured on unit boundary patches.

More explicitly, in \eqref{polar} these inequalities bound the changes in the scaled columns of $Q$ by $C D_{12}$ in the local coefficient norms of Lemma \ref{winv}. The same holds for the inverse matrices by the product rule. If $L_*$ is the pulled back Dirichlet operator at the base data and $L$ the new one, the difference of the zero boundary operators is in divergence form with coefficient $\mathsf A-\mathsf A_*$. By Lemma \ref{winv}, for $D_{12}$ sufficiently small,
\begin{equation}
 \|L_*^{-1}(L-L_*)\|\leq CD_{12}<1/2,\qquad
 L^{-1}=\sum_{j=0}^\infty\big(-L_*^{-1}(L-L_*)\big)^j L_*^{-1}.
\end{equation}
The boundary lifts satisfy the same trace bounds. The series converges uniformly on the contours also for small complex variations. The pressure source is a bilinear product of derivatives after complexification. Applying the contour estimates of Lemma \ref{analyticrhs}, including the estimate for the extra derivative on the smaller patches, proves the first bound in \eqref{analyticbound} on this joint ball. Cauchy's estimate in the trace variable and Taylor's formula in $W$ now give \eqref{Eq.dataAt} and the quadratic estimate, since $b_2+\tau\lesssim k_\tau$.

For the last bound only real trace perturbations are needed. The second estimate of \eqref{analyticbound} holds uniformly for them. In its proof the boundary value of the harmonic real component is prescribed independently, and its conjugate is taken with value zero on the axis. Agreement with the prescribed holomorphic $F_0$ is used only when identifying the initial velocity. Hence the bound applies along real segments of traces and their small real extensions, without a compatibility assumption along these segments. We have a bound $C$ for the second directional derivative into $\mathcal Y,k_\tau$ by the first estimate. For any real unit direction take the difference quotient with increment $\tau^{\gamma_0/2}$, restricting to a smaller trace ball and small $\tau$ so that the increment stays in the uniform neighborhood. Taylor's formula with the uniform second derivative bound estimates the first derivative by
\begin{equation}
 2C\tau^{\gamma_0}\tau^{-\gamma_0/2}+C\tau^{\gamma_0/2}.
\end{equation}
Integrating on the segment proves \eqref{Eq.dataEt}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem \ref{main}]
Lemmas \ref{Lem.outfix} and \ref{residual} give existence. By Lemmas \ref{Lem.width} and \ref{Lem.tipP} we have \eqref{cusp}. Lemmas \ref{Lem.outtrace}, \ref{Lem.holder} and \ref{Lem.outenergy} give \eqref{Eq.outzero}, \eqref{Eq.outHolder} and conservation of energy. We prove the assertion on the dependence on the data.
We choose $\gamma_b<\gamma_0/4$ in Proposition \ref{rightinverse}, so that $\gamma<\gamma_0/2$. Write $L_{\mathfrak a}=I-\mathcal L_\gamma^t$ for the operator on the fixed half-line for these data. Let $\mathcal J$ be a real preserving bounded right inverse at $\mathfrak a_*$. Define the normalization by
\begin{equation}\label{Eq.select}
 \mathsf P V=0,\qquad \mathsf P=I-\mathcal J L_{\mathfrak a_*}.
\end{equation}
Since $L_{\mathfrak a_*}\mathcal J=I$, $\mathsf P$ is a bounded projection onto $\ker L_{\mathfrak a_*}$ and $\mathsf P \mathcal J=0$. In particular \eqref{Eq.select} is a linear condition on the full remainder, fixed before varying the data.

We denote the right hand side of \eqref{nonlin} by $N_{\mathfrak a}(V)$. Lemmas \ref{integral} and \ref{Lem.datapar} give, on the unit ball,
\begin{align}
 \|L_{\mathfrak a_1}-L_{\mathfrak a_2}\|&\leq C D_{12},\label{Eq.diffL}\\
 \|N_{\mathfrak a_1}(V)-N_{\mathfrak a_2}(V)\|_{\mathcal E}
 &\leq C (t_+^{\gamma_0/2-\gamma}+t_+^\gamma)D_{12}.\label{Eq.diffN}
\end{align}
For $k\in\ker L_{\mathfrak a_*}$, the equation with $\mathsf P V=k$ is equivalent to
\begin{equation}\label{Eq.Vfixed}
 V=k+\mathcal J\left((L_{\mathfrak a_*}-L_{\mathfrak a})V+N_{\mathfrak a}(V)\right).
\end{equation}
Indeed, applying $L_{\mathfrak a_*}$ and $\mathsf P$ to \eqref{Eq.Vfixed} gives the two equations. Conversely, we use $\mathcal J L_{\mathfrak a_*}=I-\mathsf P$. By \eqref{Eq.diffL} and \eqref{Eq.diffN}, taking $t_+$ small and then the trace neighborhood small, the right hand side of \eqref{Eq.Vfixed} has Lipschitz constant at most $1/2$ in $V$ and preserves the unit ball for $\|k\|_{\mathcal E}\leq1/4$. Subtracting \eqref{Eq.Vfixed} for two pairs of data, we get
\begin{align}
\|V_1-V_2\|_{\mathcal E}
 &\leq\frac12\|V_1-V_2\|_{\mathcal E}+CD_{12}+\|k_1-k_2\|_{\mathcal E},\notag\\
 \|V_1-V_2\|_{\mathcal E}
 &\leq C\big(D_{12}+\|k_1-k_2\|_{\mathcal E}\big).\label{Eq.Lipfixed}
\end{align}
Taking $k_1=k_2=0$ in \eqref{Eq.Lipfixed} proves the asserted uniqueness and continuous dependence. In the reconstruction the boundary positions and velocities are given by \eqref{ans} and the Dirichlet problems, so the same dependence holds on compact regular patches after restricting the analytic strips.
\end{proof}

\begin{rem}
We do not determine the kernel of the fixed linearized operator. If the kernel is zero, the condition in \eqref{Eq.select} is vacuous. The conclusion concerns a selected solution in the integral formulation. Uniqueness among all finite energy solutions with the given corner would also require a result identifying their outgoing profile and placing their remainders in the same class.
\end{rem}

\begin{figure}[htbp]
\centering\includegraphics[width=.96\linewidth]{figures/cusp.pdf}
\caption{The homogeneous outgoing problem with the angle and exponent of profile I. The left panel uses the upward coordinate $-X$. The right panel compares the computed half-width with the initial ray and the tip power law. The coefficient of the dotted curve is fitted at the first plotted scale. The numerical curve is used only for illustration.}\label{Fig.cusp}
\end{figure}

% ---------------------------------------------------------------------
\section{Continuation beyond the singular time}\label{match}

\subsection{Proof of Theorem \ref{cross}}\label{Subsec.join}
We use the normalization in \eqref{Eq.reconstruct} before the final rescaling and translate the formation time to $t=0$. The incoming exponents are
\begin{equation}
 s_i=\nu_i/\beta,\quad d_i=1/s_i,\quad p_i=1-\nu_i,\quad
 \alpha_i=\nu_i-s_i=\nu_i q,\qquad \theta=\pi\nu_i/2 .
\end{equation}
By \eqref{Eq.admissible} and \eqref{Eq.margin}, $0<q<1/3$, $0<\alpha_i<s_i/2$ and $(1+q)\nu_i<1$. Use $\zeta$ in this section for the right half-plane variable, $\zeta=i\xi$ on the boundary. Let $Z_-(t,\zeta)$ denote the physical conformal map, and write
\begin{equation}
 \widehat R=1/\p_\zeta Z_-,\qquad \widehat V=(u_2+i u_1)\circ Z_- .
\end{equation}
Here the velocity on the right is in the original coordinates of \eqref{Eq.phR}. In particular our conjugate velocity in downward coordinates is $-\widehat V$. For $\xi>0$ set $M=\xi(-t)^{-d_i}$ and $L=L_0(-t)^{-d_i}$. The scaled variables, suppressing their logarithmic time argument, satisfy
\begin{equation}
 \widehat R(t,i\xi)=(-t)^{d_i-\beta}R(iM),\qquad
 \widehat V(t,i\xi)=(-t)^{\beta-1}V(iM).
\end{equation}
We use the following estimates from the incoming problem. They are also sufficient hypotheses for the matching argument independently of the method of constructing the incoming solution.

\begin{enumerate}
\item The solution in part \textup{(1)} of Theorem \ref{Thm.local} is symmetric and classical before zero, has the energy and strong traces of Subsection \ref{S.phys}, and converges smoothly on compact regular patches. Write $Z_T,\widehat R_T,\widehat V_T$ for the terminal traces with $Z_T(0)=0$. The boundary is a graph with $\rr(1/\widehat R_T)>0$ off zero. The terminal velocity is holomorphic in the fluid, with the symmetry and tip value specified in Section \ref{first}. We use the incoming gradient and Taylor estimates in Theorem \ref{Thm.local}.
\item For some $\delta,\vartheta>0$, and $2\le M\le L/2$,
\begin{equation}\label{intermediate}
 M^{-p_i}|R(iM)-R_*(iM)|+M^{-\alpha_i}|V(iM)-V_*(iM)|
 \lesssim (-t)^\delta M^\vartheta+ M/L .
\end{equation}
Indeed, by \eqref{Eq.dyadic} and \eqref{Eq.decaypert}, using Sobolev embedding on a fixed annulus,
\begin{equation}
 M^{-p_i}|R(iM)-R^\circ(iM)|+M^{-\alpha_i}|V(iM)-V^\circ(iM)|
 \lesssim M^\vartheta\|(R-R^\circ,V-V^\circ)\|_{n,L}\lesssim M^\vartheta(-t)^\delta.
\end{equation}
By \eqref{Eq.cutoff} and \eqref{Eq.tails}, the normalized profile remainders are bounded and the cutoff factors differ from one by $O(M/L)$. This proves \eqref{intermediate}.
\item For $0<\xi\ll1$ from the time of crossing $M\ge2$ up to zero, the integrated errors in $\log\widehat R$ and in $\widehat V/\xi^{\alpha_i}$ are bounded by $C M^{-s_i/2}$, as follows from \eqref{traceinc}. Indeed $M/L=\xi/L_0$ is constant along this integration, $K\asymp M$ and $u\lesssim M^{\alpha_i}$ in its notation. The factor $(-t)^{\beta-1}M^{\alpha_i}$ equals $\xi^{\alpha_i}$, and $\int_M^\infty v^{-s_i/2}\,dv/v=(2/s_i)M^{-s_i/2}$. The constants are uniform in $\xi$. At infinity \eqref{grav_phys9} and the height estimate of Subsection \ref{S.phys} yield
\begin{equation}\label{decayfar}
 |\mathcal H_-(t,Y)-c_\infty|+|U^{\rm ph}_-(t,\mathcal H_-(t,Y),Y)|\lesssim |Y|^{-2}.
\end{equation}
In the fluid the velocity is $O(|Z|^{-2}\log(2+|Z|))$ by \eqref{Eq.Vfar}. There $Z_-(t,\zeta)-\zeta/C_\infty$ is bounded, where $C_\infty>0$ is the incoming limiting conformal coefficient, distinct from the height $c_\infty$.
\item By Lemmas \ref{Lem.endtrace} and \ref{Lem.zeroFar} we have the following bounds. In physical coordinates at time zero, the graph and boundary velocity on disks $|Y'-Y|<cY$, $0<Y\le1$, have moduli bounded by $C Y$ and $C Y^q$ respectively. On disks $|Y'-Y|<c$, $Y\ge1$, a common bound $C(1+Y)^N$ suffices for some finite $N$. On intermediate compact sets one uses local analyticity.
\end{enumerate}

In \eqref{eq.modulus}, the unknowns controlled on a uniform complex neighborhood in the rescaled boundary variable are $M^{-p_i}R$ and $M^{-\alpha_i}V$, with $\rr(M^{-p_i}R)$ bounded below on the real line locally. Restoring the scales gives $\widehat R=O(\xi^{p_i})$ and $\widehat V=O(\xi^{\alpha_i})$ there. After shrinking the disk $|\widehat R|\gtrsim \xi^{p_i}$ as well, by Cauchy estimates. Hence the derivative of the physical horizontal coordinate is comparable to $\xi^{-p_i}$ on the real center. Derivatives of the complexified real-valued traces are obtained by using the sum or difference with the conjugate reflection. Integrate $1/\widehat R$ and invert the normalized horizontal coordinate on a smaller disk. This gives disks of radius $c\xi^{\nu_i}\asymp c Y$ with the asserted bounds, using the real center height estimate.

At infinity use the last part of the proof of Lemma \ref{Lem.endtrace} for $g>0$ and \eqref{Eq.zerostrip} for $g=0$. The local analytic estimate used there controls the modulus as well as the width on each shorter time step. There are only finitely many steps with uniform constants, and $|\widehat R|$ has uniform upper and lower bounds near the center. Cauchy estimates and the same inversion give fixed width in $Y$ with a polynomial bound (even a bounded scaled velocity suffices). In both arguments take the terminal limit by normal families and real trace convergence. The fixed-width complex neighborhood at infinity comes from the uniform evolution estimate, not from real analyticity of the initial data alone.

\begin{lem}\label{power}
For some $\varepsilon_1>0$ the terminal traces on the positive ray satisfy
\begin{align}
 \widehat R_T(i\xi)&=c_R(i\xi)^{p_i}+O(\xi^{p_i+\varepsilon_1}),&
 \widehat V_T(i\xi)&=c_V(i\xi)^{\alpha_i}+O(\xi^{\alpha_i+\varepsilon_1}),\label{tipRV}\\
 Z_T(i\xi)&=c_0(i\xi)^{\nu_i}+O(\xi^{\nu_i+\varepsilon_1}),&
 c_0&=(c_R\nu_i)^{-1}.\label{tipZ}
\end{align}
\end{lem}
\begin{proof}
Set
\begin{equation}
 W(\xi)=(\xi^{-p_i}\widehat R_T(i\xi),\xi^{-\alpha_i}\widehat V_T(i\xi)),\qquad
 W_*(M)=(M^{-p_i}R_*(iM),M^{-\alpha_i}V_*(iM)).
\end{equation}
For $2\le M\le L/2$ take the crossing time $t=-(\xi/M)^{s_i}$. The relation $M/L=\xi/L_0$ holds at this time and throughout the subsequent evolution at fixed $\xi$. Thus the two estimates above and boundedness of the normalized incoming fields give
\begin{equation}\label{pairing}
 |W(\xi)-W_*(M)|\lesssim \xi^{s_i\delta}M^{\vartheta-s_i\delta}+\xi/L_0+M^{-s_i/2}.
\end{equation}
For the first component of \eqref{pairing} we used \eqref{e.sign} and $|\exp z-1|\leq |z|e^{|z|}$. Combining \eqref{pairing} and \eqref{Eq.tails}, we get
\begin{align}
 \left|W_*(M)-(c_R i^{p_i},c_V i^{\alpha_i})\right|&\lesssim M^{-s_i},\label{Eq.terminalprofile}\\
 \left|W(\xi)-(c_R i^{p_i},c_V i^{\alpha_i})\right|
 &\lesssim \xi^{s_i\delta}M^{\vartheta-s_i\delta}+\xi/L_0+M^{-s_i/2}.\label{Eq.terminalrate}
\end{align}
We take
\begin{equation}\label{Eq.kappachoice}
 \kappa=\frac{s_i\delta}{2(1+\vartheta+s_i\delta)},\qquad M=\xi^{-\kappa},\qquad
 \varepsilon_1=\min\{1,s_i\delta/2,\kappa s_i/2\}>0 .
\end{equation}
For sufficiently small $\xi$, $M\ge2$ and $M/L=\xi/L_0\le1/2$. Substituting \eqref{Eq.kappachoice} into \eqref{Eq.terminalrate}, we have $s_i\delta-\kappa(\vartheta-s_i\delta)\geq s_i\delta/2$ and $M^{-s_i/2}=\xi^{\kappa s_i/2}$. This proves \eqref{tipRV}. Since $1-p_i=\nu_i>0$,
\begin{align}
 Z_T(i\xi)&=\int_0^\xi\frac{i}{\widehat R_T(i\xi')}\dd\xi'
 =\frac{i^{1-p_i}}{c_R}\int_0^\xi(\xi')^{-p_i}\big(1+O((\xi')^{\varepsilon_1})\big)\dd\xi'\notag\\
 &=\frac{(i\xi)^{\nu_i}}{c_R\nu_i}+O(\xi^{\nu_i+\varepsilon_1}).
\end{align}
This proves \eqref{tipZ}.
\end{proof}

\begin{lem}\label{Lem.diam}
There is a universal constant $C$ such that for $f$ holomorphic in the unit disk and $0<b\le B$,
\begin{equation}\label{Eq.diam}
 \sup_{|z|<1}|f(z)|\leq B,\quad\sup_{-1<x<1}|f(x)|\leq b
 \quad\Longrightarrow\quad
 \sup_{|z|\leq\eta}|f(z)|\leq b^{1-C\eta}B^{C\eta},
\end{equation}
provided $0<\eta<1/4$ and $C\eta<1$.
\end{lem}
\begin{proof}
Let $\omega$ be the harmonic measure of the semicircle in the upper half disk. By odd reflection across the diameter and the interior gradient estimate, $\omega(z)\le C|\operatorname{Im} z|$ for $|z|<1/4$. For $\epsilon>0$, the maximum principle gives
\begin{equation}
 \log(|f(z)|+\epsilon)
 \le (1-\omega(z))\log(b+\epsilon)+\omega(z)\log(B+\epsilon).
\end{equation}
Letting $\epsilon\downarrow0$ and arguing similarly in the lower half disk gives \eqref{Eq.diam}.
\end{proof}
\begin{lem}\label{terminal}
Parametrize the terminal graph by $Y=ey$, $e=\tan(\pi\nu_i/2)$. The terminal data obey \eqref{data0}-\eqref{datainf} after the positive velocity normalization
\begin{equation}\label{stretch}
 b_{\rm in}=\frac{-c_V\cos(q\theta)}{(c_0\cos\theta)^q}>0 .
\end{equation}
\end{lem}
\begin{proof}
By \eqref{tipRV}, \eqref{tipZ} and $\pi\alpha_i/2=q\theta$, the expansions in \eqref{Eq.roadtrace} and \eqref{Eq.roadsign} read
\begin{align}
 y&=c_0\cos\theta\,\xi^{\nu_i}\big(1+O(\xi^{\varepsilon_1})\big),\qquad
 x_0(y)=y+O(y^{1+\varepsilon_1/\nu_i}),\label{Eq.x0err}\\
 b_0(y)&=-\rr\widehat V_T(i\xi)=-c_V\cos(q\theta)\xi^{\alpha_i}+O(\xi^{\alpha_i+\varepsilon_1})
 =b_{\rm in}y^q+O(y^{q+\varepsilon_1/\nu_i}).\label{Eq.b0err}
\end{align}
In particular $b_{\rm in}>0$ by \eqref{stretch}. The logarithmic estimate at infinity gives $F_0=O(|Z|^{-1-p})$.

Near zero we use \eqref{Eq.x0err} and \eqref{Eq.b0err} and apply Lemma \ref{Lem.diam} on the disks in the fourth input to $(x_0-y)/y$ and $(b_0-b_{\rm in}y^q)/y^q$ with the branch real on the positive ray. The normalized complex bounds are uniform and the real bounds gain the power $\varepsilon_1/\nu_i$. Shrink the disks to retain at least half that gain. At infinity \eqref{decayfar} gives the real power $-2$ for $x_0-c_\infty$ and $b_0$. For the complex bound with power $N$ choose the shrinkage so $-2+C\eta(N+2)<-1-p$. Thus the two ends have the required bounds on disks of radii $c\min(y,1)$. To see that these disks give a uniform strip in $s$, fix $y>0$ and write $s(y+w)-s(y)=w+\log(1+w/y)$. For $|w|=cy/(1+y)$, with $c>0$ sufficiently small, the linear term $(1+1/y)w$ has modulus $c$ and the error is bounded by $C c^2$. By Rouch\'e's theorem, the inverse exists for $|s-s(y)|<c/2$ and takes values in $|w|<cy/(1+y)$. The local inverses agree on their overlaps by uniqueness and the identity theorem. The required estimates hold on a common narrower strip, without altering the real graph or velocity.
\end{proof}

\begin{lem}\label{Lem.match}
Let the incoming solution be given by part \textup{(1)} of Theorem \ref{Thm.local} and let the outgoing solution be given by Theorem \ref{main} with the data of Lemma \ref{terminal}. Then \eqref{Eq.globalmatch} holds. On each compact regular patch the one-sided limits of $U^{\rm ph},P$ and their spatial derivatives agree. The time derivatives of $U^{\rm ph}$ and $\mathcal H$ also agree.
\end{lem}
\begin{proof}
We join the two solutions in the normalization of \eqref{Eq.reconstruct}. Any conversion to the original time and gravity is made by a single physical rescaling on both sides. By Lemmas \ref{Lem.finite} and \ref{Lem.outtrace}, it suffices to identify the two traces. The outgoing axial component at time zero and the real part of $-\widehat V_T\circ Z_T^{-1}$ have the same values on both arms and vanish at both ends. The maximum principle identifies them. Symmetry fixes the imaginary constant of the conjugate. This also identifies the physical velocity away from the interface with no additional drift. The two energies \eqref{physicalenergy} therefore have the same limit.

In physical coordinates put
\begin{equation}\label{pressurematch}
 \mathcal B_P=P+\tfrac12 |U^{\rm ph}|^2-g(X-c_\infty).
\end{equation}
It is harmonic by potential flow, and its boundary values are
$\tfrac12 |U^{\rm ph}|^2-g(\mathcal H-c_\infty)$. On the incoming side it is uniformly bounded up to time zero. Indeed \eqref{eq.pressure} expresses it as the Poisson extension of $|\widehat V|^2/2$ plus $g(\rr\zeta/C_\infty-X+c_\infty)$. The velocity is uniformly bounded by \eqref{e.pointwise}, \eqref{grav_phys9} and the maximum principle. For $g>0$, integrate $\p_\zeta Z_--1/C_\infty$ on the boundary, using the near bound $C(1+|\xi|^{-p_i})$ and the far bound $C|\xi|^{-2}$. Both are integrable on their respective regions, since $p_i<1$. The additive constant is fixed at infinity. The bound for the conformal correction extends to the interior by Subsection \ref{S.phys}. For $g=0$ no bound on this correction is needed. On the outgoing side boundedness is uniform by \eqref{basicest}, \eqref{gradfar} and the smooth bounds on compact patches.

On every compact regular patch the graph and the velocity from both sides converge spatially smoothly in graph coordinates. For the incoming interior this also follows by local elliptic estimates from the trace convergence and uniform bounds. Local boundary estimates for \eqref{pressurematch} now give subsequential smooth spatial limits up to the regular arcs. Two such limits, regardless of the side, differ by a bounded harmonic function on the terminal fluid with zero trace away from zero. Pull it back by $Z_T$ and then by a disk map. The result has zero boundary limits except possibly at two points corresponding to the tip and infinity. For any fixed $z$ in the unit disk, apply the Poisson formula on the disk of radius $r>|z|$ and let $r\uparrow1$. The Poisson kernels at $z$ are uniformly bounded for $r$ near one. Bounded convergence gives zero, since the two exceptional boundary points have measure zero. Thus pressure and all its spatial derivatives match locally away from the singularity. In particular the equations
\begin{equation}
 \mathcal H_t=U_X^{\rm ph}-U_Y^{\rm ph}\mathcal H_Y,\qquad
 U^{\rm ph}_t=g e_X-(U^{\rm ph}\cdot\del)U^{\rm ph}-\del P
\end{equation}
give matching time derivatives for the graph and velocity, including the moving-coordinate correction when the second is pulled back to a graph patch. Here $U_X^{\rm ph},U_Y^{\rm ph}$ denote components. More precisely, in the coordinates $(X-\mathcal H(t,Y),Y)$ the time derivative of the velocity is the sum of its physical time derivative and $\mathcal H_t\p_X U^{\rm ph}$. Each of these terms has the same one-sided limit on regular patches. Since the traces also agree, the graph and velocity are $C^1$ in time there. No time derivative of the pressure is needed.
\end{proof}

Let $\mathbf 1$ be the fluid indicator and $\mathbf m=\mathbf 1 U^{\rm ph}$.
\begin{lem}\label{Lem.weak}
Under the assumptions of Lemma \ref{Lem.match}, in distributions across $t=0$ we have
\begin{equation}\label{weak}
 \p_t\mathbf 1+\dv\mathbf m=0,\qquad
 \p_t\mathbf m+\dv(\mathbf 1 U^{\rm ph}\otimes U^{\rm ph})+\del(\mathbf 1 P)
 =g\mathbf 1 e_X .
\end{equation}
\end{lem}
\begin{proof}
By Lemma \ref{Lem.outenergy} there is no additional flux at the moving tip for $t>0$.
We test the equations on $t< -\epsilon$ and on $t>\epsilon$, and then let $\epsilon$ tend to zero. The regular free surface is material and $P=0$ there. For fixed $\epsilon>0$, exclude a tube of radius $r$ about the moving tip on $t\ge\epsilon$. On its lateral boundary the fluxes of the mass and momentum are bounded by a constant times $1+|U^{\rm ph}|^2+|P|$ times $1+$ the speed of the tip. The spatial boundary has length at most $2\pi r$, so the flux tends to zero as $r\downarrow0$. This limit is taken before sending $\epsilon$ to zero. By the graph convergence and \eqref{Eq.globalmatch}, for any compact set $K\subset\R^2$,
\begin{align}
 \|\mathbf 1(\epsilon)-\mathbf 1(-\epsilon)\|_{L^1(K)}
 &\lesssim_K\|\mathcal H(\epsilon)-\mathcal H(-\epsilon)\|_{L^2(\R)}\longrightarrow0,\label{Eq.jmass}\\
 \|\mathbf m(\epsilon)-\mathbf m(-\epsilon)\|_{L^2(\R^2)}
 &\leq\sum_{\pm}\|\mathbf m(\pm\epsilon)-\mathbf m(0)\|_{L^2(\R^2)}\longrightarrow0.\label{Eq.jmom}
\end{align}
For the first estimate, the integral in the $X$ direction of the absolute difference of indicators is bounded by $|\mathcal H(\epsilon,Y)-\mathcal H(-\epsilon,Y)|$; integrate over the bounded projection of $K$ onto the $Y$ axis and apply Cauchy--Schwarz. By \eqref{Eq.jmass} and \eqref{Eq.jmom}, the limits of the time boundary terms against any smooth compactly supported test function cancel. The volume integrals over $|t|<\epsilon$ are bounded by $C\epsilon$, because the test functions have compact support and $U^{\rm ph},P$ are locally bounded uniformly near time zero. This gives \eqref{weak} even at the space-time corner. Global energy conservation follows from strong continuity and the separate identities on the two time intervals.
\end{proof}

Let $A_*(v)$ be the Taylor coefficient of the outgoing wedge at unit time and label $v$ in the normalization $b_{\rm in}=1$.
\begin{lem}\label{Lem.maximum}
For $0<q<1/2$ and $b_{\rm in}=1$,
\begin{equation}\label{taylorlimit}
 \lim_{t\downarrow0} t^{2-\beta}\sup_{\p\Omega^{\rm ph}(t)\ {\rm regular}}(-\p_n P)
 =\max_{v>0} A_*(v)>0.
\end{equation}
For sufficiently small $t>0$ all maximizing points are at distance comparable to $t^\beta$ from the tip.
\end{lem}
\begin{proof}
Write $y=t^\beta v$. By \eqref{grad},
\begin{equation}\label{Eq.scaledP}
 |\del P|\lesssim \frac{y^{2q-1}}{(1+t y^{-a})^3}
 =t^{\beta-2}\frac{v^{2q-1}}{(1+v^{-a})^3}.
\end{equation}
As $v\downarrow0$ and $v\uparrow\infty$ the right hand factor in \eqref{Eq.scaledP} tends to zero, since
\begin{equation}\label{Eq.twotails}
 \frac{v^{2q-1}}{(1+v^{-a})^3}
 \le\min\{v^{2-q},v^{2q-1}\},\qquad a=1-q .
\end{equation}
On the remaining part of the surface $|\del P|$ is bounded uniformly in $t$.

On each compact subinterval of $0<v<\infty$ the convergence of the scaled normal derivative is uniform by \eqref{rate}, Lemma \ref{basic} and the scaled compactness proof of Lemma \ref{analyticrhs}, with the $C^1$ convergence of the graphs. Lemma \ref{sign} gives strict positivity at $v=1$. By \eqref{Eq.twotails} this gives \eqref{taylorlimit}. In particular every maximizer for sufficiently small $t>0$ has $y/t^\beta$ in a fixed compact subinterval of $(0,\infty)$. By \eqref{estmain}, its distance from the tip is comparable to $t^\beta$. 
\end{proof}

\begin{proof}[Proof of Theorem \ref{cross}]
Apply Theorem \ref{main} with the data in Lemma \ref{terminal}. By Lemmas \ref{Lem.match} and \ref{Lem.weak} we have \eqref{Eq.globalmatch} and \eqref{weak}. By \eqref{Eq.armratio} and \eqref{Eq.pressuretip} in Lemmas \ref{Lem.width} and \ref{Lem.tipP} we obtain \eqref{cusp}. The incoming bounds in \eqref{twosided} follow from Theorem \ref{Thm.local}. On the outgoing side, by \eqref{grad} and \eqref{cusp},
\begin{equation}
 \frac1t\lesssim\|\del U^{\rm ph}(t)\|_\infty\lesssim\frac1t .
\end{equation}
It remains to apply Lemma \ref{Lem.maximum}. Restoring $b_{\rm in}$ multiplies the limit by $b_{\rm in}^\beta$, since pressure acquires a factor $b_{\rm in}^2$ and normalized time is $b_{\rm in}t$. This proves the lower bound. Finally, under the dilation at the end of Section \ref{Sec.energy}, in coordinates with origin at the tip, we have
\begin{equation}\label{Eq.cuspscale}
 \ell h(t/T,x/\ell)\sim c_+T^{2/q}\ell^{2-2/q}t^{-2/q}x^{2/q-1}\qquad (x\downarrow0).
\end{equation}
Indeed, the acceleration becomes $\ell g_{\rm ref}/T^2=g$, the velocity gradient is divided by $T$ and the normal derivative of pressure is multiplied by $\ell/T^2$. Thus \eqref{cusp} follows with the constant in \eqref{Eq.cuspscale}.
\end{proof}

\begin{rem}
By \eqref{Eq.pressuretip}, \eqref{Eq.scaledP} and \eqref{taylorlimit},
\begin{equation}
 \lim_{y\downarrow0}(-\p_nP)(t,x(t,y),h(t,y))=0\quad(t>0),\qquad
 \lim_{t\downarrow0}\sup_{\p\Omega^{\rm ph}(t)\ {\rm regular}}(-\p_nP)=+\infty.
\end{equation}
The maximum is attained at distance comparable to $t^\beta$ from the tip. By \eqref{Eq.roadxy} the opening vanishes for every $0<t\leq t_+$. The stability and uniqueness of the continuation without the normalization \eqref{Eq.select} remain open.
\end{rem}

% ---------------------------------------------------------------------
\subsection{Particle trajectories through the singular time}\label{particles}
We study trajectories for the velocity field constructed in Theorem \ref{cross}. The uniqueness in this subsection is uniqueness of trajectories for that field, not uniqueness of the continuation.

\begin{prop}\label{outflow}
For the solution constructed in Theorem \ref{main}, the only trajectory in the closed fluid starting at the tip at time zero is the tip itself. The flow from the terminal domain to the outgoing domain at fixed positive time is a homeomorphism of the closed domains, smooth locally away from the tip and area preserving on the interiors.
\end{prop}
\begin{proof}
Normalize the velocity coefficient to one and work in the falling frame. A trajectory $Z(t)$ starting at the origin must satisfy
\begin{equation}\label{trajbound}
 |Z(t)|\le C t^\beta
\end{equation}
by the uniform $C^q$ bound and $u(t,0)=0$. In fact its maximum radius $M$ up to time $t$ satisfies $M\le C t M^q$. On a closed positive time interval the bound $|u|\lesssim |Z|/t$ near zero forbids entering or leaving the tip, by integration of the logarithmic radius. Suppose the trajectory is nontrivial. It then has $X(t)>0$ for all sufficiently small $t$, since the graph is increasing in $|Y|$ near the tip.

We claim that for every fixed $C_0$,
\begin{equation}\label{oneway}
 \limsup_{t\downarrow0}\ \sup_{\substack{0<|Z|\le C_0 t^\beta\\ Z\in\cl\Omega(t)}}
 \frac{t f(t,Z)}{X}\le1 .
\end{equation}
At a sequence with $|Z|/t^\beta$ bounded away from zero this follows by the scaled compactness in Lemma \ref{analyticrhs}. The real part of the profile obeys $f_*(X,Y)\le X$ by the comparison in Lemma \ref{sign}, with the constant one since $v<X$. Also $X$ is comparable to $|Z|$ on the small sections, by Lemma \ref{map} and the smallness of the change \eqref{shear} there.

If $|Z|/t^\beta\to0$, then $y/t^\beta\to0$ and $H\to\infty$, uniformly throughout the portion of the fluid with radius at most a fixed multiple of $|Z|$. This follows from $|Z|\asymp yH$. By \eqref{cancelest},
\begin{equation}
 |t\del f-e_X|\le |tc-1|+C\,t B/(RH)\longrightarrow0
\end{equation}
there. Integrate first on the axis to $X$ and then on the transverse segment to $Y$. These segments lie in the closed fluid by the local graph monotonicity. Their total length is $O(X)$. This proves \eqref{oneway}.

We choose $0<\epsilon<\beta-1$. For $0<t<t_0$ sufficiently small the trajectory satisfies $\dot X\le(1+\epsilon)X/t$, hence
\begin{equation}
 X(t)\ge X(t_0)(t/t_0)^{1+\epsilon}.
\end{equation}
This contradicts \eqref{trajbound}. The contradiction uses $1+\epsilon<\beta$: the lower bound from the trajectory equation decays more slowly than the upper bound $Ct^\beta$.

From a fixed positive time every trajectory has a limit as time decreases to zero, uniformly in the starting point by the bounded velocity. By the result just proved, a nontip trajectory has a regular limit. Near these limits ordinary local uniqueness and smooth dependence apply in moving boundary coordinates. Conversely each regular point at zero has a forward trajectory, and continuation up to the fixed time follows by boundedness, the material boundary and the positive-time tip estimate. The map back to zero is a continuous proper bijection, since it is a uniform limit of continuous maps and the displacement is bounded. Its inverse is continuous. Incompressibility gives the area statement.
\end{proof}

Write $\sigma_*=b_*'(0)>0$ by \eqref{Eq.positive}. To distinguish the incoming transport from the axial velocity in \eqref{profile}, denote it here by $\mathfrak b_*$. Use the initial conformal ordinate $\lambda>0$ at the time $t=-1$ as the incoming surface label in the units of \eqref{Eq.reconstruct}.

\begin{prop}\label{crosslabel}
The two surface flows join to give a homeomorphism of the surface through the singular time. There are positive constants $C_0,C_X,C_Y$ independent of $t,\lambda$ such that the outgoing label $y$ and the position of this particle in the falling frame satisfy
\begin{align}
 y(\lambda)&\sim C_0 \lambda^{\beta/\sigma_*},\label{ylabel}\\
 x(t,\lambda)&\sim C_X t\lambda^{(\beta-1)/\sigma_*},&
 h(t,\lambda)&\sim C_Y t^{-1}\lambda^{(\beta+1)/\sigma_*}
 \quad(\lambda\downarrow0,\ t>0\ \text{fixed}).\label{aslabel}
\end{align}
Uniformly for $0\le t\le t_+$ and small $\lambda$, putting $r_\lambda=\lambda^{1/\sigma_*}$,
\begin{equation}\label{crossscales}
 x(t,\lambda)\asymp r_\lambda^\beta(1+t/r_\lambda),\qquad
 h(t,\lambda)\asymp r_\lambda^\beta/(1+t/r_\lambda).
\end{equation}
In particular, if $\beta-1<\sigma_*<\beta$, the derivative of the position with respect to the initial label vanishes at the center at the singular time, whereas the norm of the difference quotient diverges for each fixed positive time.
\end{prop}

Use logarithmic incoming time $l=-\log(-t)$. A boundary particle satisfies $\dot m=\mathfrak b(l,m)$ with $m(0)=\lambda$ and physical conformal ordinate $\xi=e^{-d_i l}m$. This is the material equation in \eqref{Eq.RV}, \eqref{Eq.phR}. 
\begin{lem}\label{Lem.drift}
For sufficiently small $\vartheta>0$ and $\delta_2=\min(\delta,d_i\vartheta)$, we have \eqref{Eq.bdrift}, \eqref{drift} and $\mathfrak b(l,m)\gtrsim m$ for $m>0$, $l\ge0$.
\end{lem}
\begin{proof}
Lemma \ref{e.point} and \eqref{e.sign} give $\mathfrak b/m\gtrsim1$ and
\begin{equation}\label{Eq.bdrift}
 |\mathfrak b/m-d_i|\lesssim m^{-s_i+2\vartheta}\quad (m\ge1),
 \qquad 2\vartheta<s_i .
\end{equation}
On $0<m\le1$ we also use
\begin{equation}\label{drift}
 |(\mathfrak b(l,m)-\mathfrak b_*(m))/m|\lesssim e^{-\delta_2 l}
\end{equation}
for some $\delta_2>0$. Indeed, $\mathfrak b(l,0)=\mathfrak b_*(0)=0$. By \eqref{Eq.RV}, the derivative of the transport is $d_i+C+2\rr(\bar R D V)$, with no explicit gravity term. By \eqref{Eq.cutoff}, \eqref{Eq.dyadic}, \eqref{Eq.decaypert} and $\min(1,M/L)\leq(M/L)^\vartheta$, taking $\delta_2=\min(\delta,d_i\vartheta)$ we get
\begin{equation}\label{Eq.bdiff}
 M^{-p_i}|R-R_*|_{1,M}+M^{-\alpha_i}|V-V_*|_{1,M}\lesssim e^{-\delta_2 l}M^\vartheta.
\end{equation}
For $M>L$ we use the separate size bounds for the two profiles. On a fixed enlarged interval we have the same estimate with higher derivatives. In \eqref{Eq.A}, use one derivative on each factor in the near part and \eqref{Eq.bdiff} in the far part. Thus
\begin{equation}
 \sup_{0<m\leq1}|\p_m(\mathfrak b-\mathfrak b_*)|
 \lesssim e^{-\delta_2l}\left(1+\sum_{M=2,4,\ldots}M^{p_i+\alpha_i+2\vartheta-1}\right)
 \lesssim e^{-\delta_2l},
\end{equation}
since $p_i+\alpha_i+2\vartheta-1=-s_i+2\vartheta<0$. This proves \eqref{drift}. The same argument applies on any fixed compact interval.
\end{proof}

\begin{proof}[Proof of Proposition \ref{crosslabel}]
By Lemma \ref{Lem.drift}, $m(l)\ge m(l_0)e^{c(l-l_0)}$ for $l\ge l_0$ and
\begin{equation}
 \int_{l_0}^\infty|\partial_l\log\xi|\,\dd l
 \lesssim m(l_0)^{-s_i+2\vartheta}\int_0^\infty e^{-c(s_i-2\vartheta)l}\dd l<\infty,\qquad m(l_0)\ge1.
\end{equation}
A positive particle reaches $m=1$ if it starts below one. Write $l_1$ for that hitting time. After entry into $m\ge1$, exponential growth of $m$ and the tail bound imply existence of a positive finite terminal ordinate. Hence no noncentral surface particle reaches the tip. The center is material by symmetry and approaches the tip with speed tending to zero. The other surface points have locally smooth flow up to time zero. The limiting surface map is continuous and proper by the bounded velocity, injective by local uniqueness at regular points and the center assertion, and onto by taking backward paths from regular points. This proves the topological assertion with Proposition \ref{outflow}.

As $\lambda\downarrow0$, $l_1\to\infty$ and
\begin{equation}
 \log(1/\lambda)-\sigma_* l_1
 =\int_0^{l_1}\frac{\mathfrak b(l,m)-\mathfrak b_*(m)}m\,dl
 +\int_0^{l_1}\left(\frac{\mathfrak b_*(m)}m-\sigma_*\right)dl .
\end{equation}
The first integral converges to the integral on $[0,\infty)$ of $\p_m\mathfrak b(l,0)-\sigma_*$ by dominated convergence: for fixed $l$ one has $m(l)\to0$, while \eqref{drift} gives the integrable bound $C e^{-\delta_2 l}$. For the second integral translate time by $l_1$. The paths converge locally to the stationary transport trajectory through one, by local convergence and uniqueness of the limiting equation. The integrand is dominated by $C e^{c(l-l_1)}$ since $m\le e^{c(l-l_1)}$ before entry and $\mathfrak b_*$ is smooth at zero. Similarly, after the same time translation, the integrand of $\int_{l_1}^\infty(\mathfrak b/m-d_i)\,dl$ converges pointwise to the corresponding stationary integrand and is bounded by $C e^{-c(s_i-2\vartheta)(l-l_1)}$ by \eqref{Eq.bdrift}. Thus this integral also converges. Consequently
\begin{equation}
 \xi_T=e^{-d_i l_1}\exp\left(\int_{l_1}^\infty(\mathfrak b/m-d_i)\,dl\right)
 \sim C\,\lambda^{d_i/\sigma_*}.
\end{equation}
Equation \eqref{tipZ} gives \eqref{ylabel} since $d_i\nu_i=\beta$. Now \eqref{estmain} gives \eqref{crossscales}. The precise cusp asymptotics in the proof of Theorem \ref{main} give \eqref{aslabel} because $\beta q=\beta-1$ and $\beta(2-q)=\beta+1$. Under the additional inequalities in the proposition, $\beta/\sigma_*>1$ and $(\beta-1)/\sigma_*<1$, which proves the last assertion.
\end{proof}

% ---------------------------------------------------------------------
\subsection{Several remarks}\label{Sec.remarks}
\begin{rem}[Stability]\label{Rem.full}
We conjecture that the formation of a corner of type I is stable under all sufficiently small smooth finite energy perturbations in a sufficiently strong weighted topology, if one allows the time, position, velocity of the vertex, orientation and scale to vary. It is natural to ask whether the zeros counted in \eqref{Eq.N} are exhausted, including their algebraic multiplicities, by the directions in \eqref{Eq.eigen} and the three additional directions following it. Even an affirmative answer requires a separate argument relating the parameters to perturbations in physical coordinates. In particular, $N\geq7$ is not a lower bound for the number of physical instabilities.
\end{rem}

\begin{rem}[Can the jet break?]
We conjecture that the jet of the selected continuation does not pinch off in finite time. The vanishing opening at the tip does not imply that the width can reach zero at a section a positive distance from the tip. Indeed, on the right arm
\begin{equation}\label{Eq.widthlaw}
 h(t,y)=ey\exp\left(\int_0^t\frac{w(s,x(s,y),h(s,y))}{h(s,y)}\dd s\right).
\end{equation}
As long as the segment from the axis to the arm is contained in the fluid, by oddness of $w$ and \eqref{Eq.widthlaw} we have
\begin{equation}\label{Eq.compression}
 \log\frac{h(t,y)}{ey}
 =\int_0^t\int_0^1\p_Yw(s,x(s,y),\lambda h(s,y))\dd\lambda\dd s.
\end{equation}
For fixed $y>0$, if $h(t,y)\to0$ as $t\uparrow T_1$, then the right hand side of \eqref{Eq.compression} tends to $-\infty$. The local estimate \eqref{cusp} gives no lower bound for this integral at a later singularity.
\end{rem}

\begin{rem}[Formation from rest]
For $g>0$ we conjecture that one can take $u(0,\cdot)=0$ in a corner formation result with the local limit of profile I, allowing for a change of inertial frame near the vertex. By \eqref{Eq.energy} a nonconstant initial elevation is necessary. If $g=0$ a finite energy solution starting from rest has zero kinetic energy as long as energy is conserved.

For $g>0$, let $(X(t),\eta(t,X(t)))$ be a surface particle and put $a(t,x_1)=-P_{x_2}(t,x_1,\eta(t,x_1))$. Since $P_{x_1}=a\eta_{x_1}$ on the graph, integrating the momentum equations from rest gives
\begin{align}
 u_1(t,X(t),\eta(t,X(t)))&=-\int_0^t a(s,X(s))\eta_{x_1}(s,X(s))\dd s,\label{Eq.fromrestX}\\
 u_2(t,X(t),\eta(t,X(t)))+gt&=\int_0^t a(s,X(s))\dd s .\label{Eq.fromrestY}
\end{align}
By \eqref{Eq.fromrestX} and \eqref{Eq.fromrestY}, as long as $a>0$,
\begin{equation}
 \frac{-u_1(t,X(t),\eta(t,X(t)))}{u_2(t,X(t),\eta(t,X(t)))+gt}
 =\frac{\int_0^t a(s,X(s))\eta_{x_1}(s,X(s))\dd s}{\int_0^t a(s,X(s))\dd s}.
\end{equation}
For a particle moving towards the center from the right, this weighted average is positive. In Theorem \ref{Thm.local} we choose the initial velocity together with the graph. It remains open whether the two constraints \eqref{Eq.fromrestX} and \eqref{Eq.fromrestY} can be met starting from rest.
\end{rem}

\begingroup
\let\R\relax \newcommand{\R}{\mathbb R}
\let\C\relax \newcommand{\C}{\mathbb C}
\let\Rea\relax \newcommand{\Rea}{\operatorname{Re}}
\let\Ima\relax \newcommand{\Ima}{\operatorname{Im}}
\let\calB\relax \newcommand{\calB}{\mathcal B}
\let\e\relax \newcommand{\e}{\mathrm e}
\let\ii\relax \newcommand{\ii}{\mathrm i}
\let\dd\relax \newcommand{\dd}{\,\mathrm d}
\let\p\relax \newcommand{\p}{\partial}
\let\ol\relax \newcommand{\ol}{\overline}
\let\sym\relax \newcommand{\sym}{\mathcal S}
\let\HHt\relax \newcommand{\HHt}{\mathsf H}
% ---------------------------------------------------------------------
\section{Construction of the first self-similar profile}\label{S.profileI}
\subsection{The linearized equations on the imaginary axis}\label{Subsec.axis}
We prove Lemma \ref{Lem.profile} for profile \textup{I}. The far-field powers of the approximate profile are given by an explicit recurrence. The approximation on the whole boundary also uses fitted rational functions with the stored coefficients specified below. We verify the residual, prove a bound for the inverse of the continuous linearized operator, and then impose the two conditions at the origin. All finite decimals defining the inputs are rational numbers. Let $p_{\rm b}=(\nu_{\rm b},\beta_{\rm b},\zeta_{\rm b})$ be given by \texttt{params} in \texttt{profile-I/num/b5.json}. Approximately,
\begin{equation}\label{family4}
p_{\rm b}\simeq(.26041701132606549,\ 1.27633176795947266,\ .91667523797673906).
\end{equation}
Let $(v_i,\delta_i,\Rea a_i,\Ima a_i)$ be the vectors in \texttt{f0\_4.json} and \texttt{f1\_4.json}, the latter divided by $40$. For $|\theta|_\infty\le h_*=3\cdot10^{-29}$ write
\begin{equation}\label{family5}
p=(\nu,\beta,\zeta)=p_{\rm b}+\theta_1\delta_1+\theta_2\delta_2,\qquad
 A_{\theta}=\theta_1 a_1+\theta_2 a_2.
\end{equation}
The two $\beta$ components of $\delta_i$ are $1,0$, and the second $\nu$ component is less than $-.0005$. From the rational entries of the three input vectors, $0.2604<\nu<0.2605$ and $1.2763<\beta<1.2764$ throughout the square. In particular, $0.2039<s<0.2042$.

We first derive the far-field powers and their coefficients. Put $c=(1-\beta)^{-1}$, $\mathrm s(x)=\sin(\pi x/2)$, $\mathrm c(x)=\cos(\pi x/2)$, $e_j=2\nu-js$, $z_0=1/\nu$, $d_0=1$ and $f_0=v_0=0$. Here $v_j$ in the expansion is a scalar. For $1\le j\le16$ take
\begin{equation}\label{family6}
\begin{aligned}
f_1&=c/e_1,\qquad
 f_j=\frac{1}{j-1}\left(\sum_{i=1}^{j-1}i z_i v_{j-i}
  -\frac{\sum_{i=1}^{j-1} v_i v_{j-i}\mathrm c((2i-j)s)}{2\mathrm c(e_j)}\right)\quad(j\ge2),\\
 v_j&=e_j f_j-\sum_{i=1}^{j-1}d_i v_{j-i},\qquad
 z_j=\frac{e_j f_j\mathrm s(e_j)-\sum_{i=1}^{j-1}i z_i d_{j-i}\mathrm s((2i-j)s)}{j\mathrm s(js)},\qquad
 d_j=(\nu-js)z_j .
\end{aligned}
\end{equation}
The denominators in \eqref{family6} do not vanish. Indeed, $0<js<2$ for $1\le j\le9$ and $2<js<4$ for $10\le j\le16$. Also $e_1>0$, $-1<e_j<1$ for $2\le j\le7$ and $-3<e_j<-1$ for $8\le j\le16$.

\begin{lem}\label{Lem.series}
Let $Z^0,F^0$ be given by
\begin{equation}\label{family7}
Z^0=\sum_{j=0}^{16} z_j\zeta^{1-j}w^{\nu-js},\qquad
 F^0=\sum_{j=1}^{16} f_j\zeta^{2-j}w^{2\nu-js}
\end{equation}
and let $K^0,B^0$ be defined by \eqref{Eq.KB} for this pair. With the coefficients in \eqref{family6}, we have, as $y\to+\infty$,
\begin{equation}\label{Eq.cancel16}
 y^{1-2\nu}K^0(iy)=O(y^{-17s}),\qquad
 y^{-2\nu}B^0(iy)=O(y^{-17s}) .
\end{equation}
\end{lem}
\begin{proof}

Let $V^0=(F^0)'/(Z^0)'$. Comparing coefficients in $(Z^0)'V^0=(F^0)'$, we get
\begin{equation}
 V^0(w)=\sum_{j=1}^{16}v_j\zeta^{1-j}w^{\nu-js}+O(|w|^{\nu-17s}),\qquad
 \sum_{i=0}^{j-1}d_i v_{j-i}=e_j f_j .
\end{equation}
The terms of order $y^0$ in \eqref{Eq.cancel16} vanish. Dividing out $\zeta^{2-j}$, the coefficient of $y^{-js}$ in the first expression is
\begin{align}
 &\beta\sum_{i=0}^j z_i d_{j-i}\mathrm s((2i-j)s)-e_j f_j\mathrm s(e_j)\notag\\
 &\qquad=\sum_{i=1}^j i z_i d_{j-i}\mathrm s((2i-j)s)-e_j f_j\mathrm s(e_j)=0,\label{Eq.coeffK}
\end{align}
where we interchanged $i$ and $j-i$ and used $\beta s=\nu$ and \eqref{family6}. For the second expression we use $\beta(d_i/\nu-z_i)=-i z_i$, where $i$ is the summation index. The coefficient after the same division is
\begin{equation}\label{Eq.coeffB}
 \left((j-1)f_j-\sum_{i=1}^{j-1}i z_i v_{j-i}\right)\mathrm c(e_j)
 +\frac12\sum_{i=1}^{j-1}v_i v_{j-i}\mathrm c((2i-j)s)=0 .
\end{equation}
For $j=1$, \eqref{Eq.coeffB} holds for any $f_1$. For $2\leq j\leq16$ we used the second identity in \eqref{family6}. Combining \eqref{Eq.coeffK} and \eqref{Eq.coeffB} proves \eqref{Eq.cancel16}.
\end{proof}

To remove the singularities of the individual powers at $w=0$, we replace $w^v$ by $\sum_{l=0}^{m-1}(-2)^l\binom vl(w+2)^{v-l}$, where $m=\max(1,\lceil v+3.1\rceil)$. We use the principal branch. By the binomial expansion, the error at infinity is $O(|w|^{v-m})=O(|w|^{-3.1})$, with an additional factor $|w|^{-j}$ after $j$ differentiations. All of the shifted powers are holomorphic on the closed right half-plane. To these sums we add two rational functions of the form
\begin{equation}\label{family8}
\mathcal R(w)=\sum_j c_j\frac{\Rea p_j}{w+p_j}
 \prod_{l<j}\frac{w-\bar p_l}{w+p_l}.
\end{equation}
List the real poles in file order, then append $v-\ii d_*,v+\ii d_*$ for each width $v$ and location $d_*$. For each pair of real entries $a,b$ following the real pole coefficients take
\begin{equation}\label{family9}
c_- = a-c_+,\qquad c_+=(a-\ii b)/(2(1-\ii v/d_*)).
\end{equation}
For $x=(x_Z,x_H)$ write $\mathcal A(p,x)=2^\nu(x_Z,x_H+cx_Z)$. Use the two columns
\begin{equation}\label{family10}
\mathcal A(p_{\rm b},x_{\rm b})
 +\sum_{i=1}^2\theta_i\,\dd\mathcal A(p_{\rm b},x_{\rm b})[\delta_i,v_i]
\end{equation}
on the poles of \texttt{b5.json} and $\mathcal A(p_{\rm b},x_{\rm j})$ on the poles of \texttt{j5.json}. Denote the resulting functions by $Z_{\rm a},F_{\rm a}$.

For $a,\kappa_0,d,P,Q$ in \texttt{wave.json} set
\begin{equation}\label{family11}
{\mathcal P}=(P,Q+(1-\beta_{\rm b})^{-1}P),\qquad
 \Psi(w)=w^a\exp(-\kappa_0/w)\frac{{\mathcal P}(w)}{(1+(w/d)^4)^{44}} .
\end{equation}
Reflect $A_\theta\Psi$ from the upper quadrant by conjugation. Let $T_\theta$ be the sum of the principal parts at $d(1\pm\ii)/\sqrt2$ of the two branches. At the upper pole, for instance, multiply by $(w-d(1+\ii)/\sqrt2)^{44}$, truncate the Taylor polynomial at order $43$ and divide back. In the upper quadrant put
\begin{equation}\label{family12}
(\xi_*,f_*)(w)=A_\theta\Psi(w)-T_\theta(w)-
 \frac{1}{\pi}\int_0^\infty\frac{\Ima(A_\theta\Psi(t))}{t-w}\dd t,\qquad
 \Rea w>0,\quad\Ima w>0 .
\end{equation}
Use reflection below. The upper boundary value of the integral divided by $\pi$ on the positive axis has imaginary part $\Ima(A_\theta\Psi)$. Since the sum of the principal parts is real on the positive axis, \eqref{family12} has real boundary values there and extends by reflection. Subtraction of $T_\theta$ removes the two poles. For the expansion of the integral near zero, one can rotate its initial segment slightly below the real axis, extending the density holomorphically there as the difference of the two reflected branches divided by $2\ii$. For a fixed small rotation, $|t-w|\gtrsim|t|+|w|$ on that segment for $w$ in the upper quadrant near zero. The exponential in the density decays on the rotated ray, so expansion of the Cauchy kernel to any finite order gives a finite Taylor expansion with remainder of the next order. This does not require convergence of the infinite Taylor series at zero. Put
\begin{equation}\label{family13}
Z_{\rm t}=Z_{\rm a}+\xi_*,\qquad F_{\rm t}=F_{\rm a}+f_*.
\end{equation}

Let $u=\langle y\rangle$, $t=|y|/u$ and $v_j=\partial_y^j v(\ii y)$. Define
\begin{equation}\label{axis1}
S_{d,j}^{p}(v)=\|t^p u^{d+j}v_j\|_{\infty},\qquad
 L_{d,j}^{p}(v)=\|t^p u^{d+j-1/2}v_j\|_{L^2(\R)} .
\end{equation}
For $p=0$ we omit the superscript. Derivatives through order three are distributional. For $j>3$ the derivatives on the open half-axes multiplied by $y^p$ agree with the weighted distributional derivatives for integers $p\ge j-3$ whenever the displayed bounds hold. In fact a cutoff at scale $\epsilon$ gives an error bounded by $C\epsilon^{p-j+3+1/2}\|v_3\|_{L^2(-2\epsilon,2\epsilon)}$ when paired with a test function.

\begin{lem}\label{Lem.trial}
For the trial pair in \eqref{family13}, the notation $\calB$ denotes its Bernoulli residual. In the table below we use $L_{1-s,j}$ for the first row, $L_{s,j}$ for the second and the additional powers $2,1$, respectively, at $j=4$. On the parameter square the upper bounds are
\begin{equation}\label{axis3}
\begin{array}{|c|c|c|c|c|c|}
 \hline
 L &0&1&2&3&4\\ \hline
 K_{\rm t}&10^{-50}&10^{-47}&6\cdot10^{-41}&10^{-33}&3\cdot10^{-26}\\ \hline
 \calB_{\rm t}&5\cdot10^{-49}&10^{-46}&6\cdot10^{-40}&10^{-32}&2\cdot10^{-25}\\ \hline
\end{array}
\end{equation}
Also $|K_{\rm t}(0)|<10^{-52}$. For the reference pair
\begin{equation}\label{axis2}
Z=Z_{\rm a},\quad F=F_{\rm a}+\epsilon\,w/(1+w)^2,\qquad
 \epsilon=K_{\rm a}(0),
\end{equation}
we have $K(0)=0$ and $|\epsilon|<10^{-41}$.
\end{lem}
\begin{proof}
The correction in \eqref{axis2} is used only to ensure $K(0)=0$ for the reference coefficients. It does not change $Z$. Since $\partial_w(w/(1+w)^2)|_{w=0}=1$, by \eqref{Eq.KB} we have $K(0)=K_{\rm a}(0)-\epsilon=0$. We give the estimates used in the computer assisted verification of \eqref{axis3} in Appendix \ref{App.guide}. The evaluation of the last two residuals uses the numerator
\begin{equation}\label{axis9}
K=\Rea(\beta Z\bar D-E),\qquad
 H_{\mathcal B}=\Rea(\gamma F D\bar D-\beta ZE\bar D)+|E|^2/2 ,
\end{equation}
where $E=F'$. We divide by $|D|^2$ after the cancellations in \eqref{axis9}.

We use the following Taylor remainder estimate in the interval bounds. Let $f(z)=\sum_{k\geq0}a_kz^k$ be holomorphic on a neighborhood of $|z|\leq r$ and $\sup_{|z|\leq r}|f(z)|\leq U$. For $j=0,1$, $n\geq1$ and $0<r'<r(n+1-j)/(n+1)$, by Cauchy's estimate we have
\begin{align}
\sup_{|z|\leq r'}\left|\p_z^j\left(f(z)-\sum_{k=0}^{n-1}a_kz^k\right)\right|
 &\leq U\sum_{k=n}^\infty\binom{k}{j}j!\frac{(r')^{k-j}}{r^k}\notag\\
 &\leq U\binom nj j!\frac{(r')^{n-j}}{r^n}
 \left(1-\frac{r'(n+1)}{r(n+1-j)}\right)^{-1}.\label{axis7}
\end{align}
Indeed, for $k\geq n$ the ratio of two consecutive terms is
\begin{equation}
 \frac{r'}r\frac{k+1}{k+1-j}\leq\frac{r'}r\frac{n+1}{n+1-j}<1 .
\end{equation}
For instance, taking $r'=r/5$ in \eqref{axis7} gives the bound
\begin{equation}
 U\binom nj j!\,r^{-j}5^{j-n}\left(1-\frac{n+1}{5(n+1-j)}\right)^{-1}.
\end{equation}
For the Taylor models in \texttt{fields.py}, the default radii in the rescaled variable are $r'=1.05$ and $r=5$. On a disk of radius $R$ centered on the imaginary axis at distance $d_p>R$ from $-p$, we have
\begin{equation}\label{axis6}
\left|\frac{\Rea p}{w+p}\right|\le\frac{\Rea p}{d_p-R},\qquad
 \left|\frac{w-\bar p}{w+p}\right|\le\sqrt{1+l_p^2}+l_p,\qquad
 l_p=\frac{2R\Rea p}{d_p^2-R^2}.
\end{equation}
For the oscillatory factor in \eqref{family11} we use the following identity for $\ell=a,a-2$. Let $P_0=1$ and write
\begin{equation}\label{Eq.oscjet}
 \frac1{j!}\p_w^j(w^\ell e^{-\kappa_0/w})=w^{\ell-2j}e^{-\kappa_0/w}P_j(w).
\end{equation}
Differentiating \eqref{Eq.oscjet} gives
\begin{equation}\label{axis12}
(j+1)P_{j+1}(w)=\kappa_0P_j(w)+(\ell-2j)wP_j(w)+w^2P_j'(w).
\end{equation}
In particular $P_1(w)=\kappa_0+\ell w$. For $\Psi$ we take $\ell=a$ in \eqref{Eq.oscjet}. For the factor obtained after division by $w^2$ we take $\ell=a-2$ in \eqref{axis12}, as in \texttt{powosc} in \texttt{tangent.py}. In multiplying expansions with absolute constant, linear and quadratic bounds $(p_i,l_i,r_i)$ and radius $h_*$ the new quadratic bound is
\begin{equation}\label{axis14}
p_1 r_2+l_1(l_2+h_*r_2)+r_1(p_2+h_*l_2+h_*^2r_2).
\end{equation}
These rules, Lemma \ref{Lem.series}, and integration of the squared Taylor polynomials with their remainders give the tests for \eqref{axis3}.
\end{proof}

In the following linear equation, let $q=1-2s$, $a=2\beta$, $\gamma=a-1$, $S=a+\gamma$. Put
\begin{equation}\label{coeff1}
\ell=\Rea D,\quad M=|D|^2,\quad
 b=\frac{\Ima(\beta Z+V)}{\ell},\qquad
 \rho=\frac{\Rea(\ii b V'-(\beta-1)V)}{\ell}.
\end{equation}
We linearize at the reference pair in Lemma \ref{Lem.trial}. We retain the real part of $D$ in the linearization; the reference pair does not solve the full equations. In fact $\beta Z-\bar V=\ii bD+K/\ell$. Set $m=1/\rho$ and write $\sigma=b_y(0)$. The coefficient enclosures used in the inverse calculation give $b/y,m>0$, $.43013126<\sigma<.43013127$ and
\begin{equation}\label{hankel2}
\begin{array}{ll}
 b=\sigma y+O(y^3),\quad m=m_c+O(y^2)&(y\to0),\\
 b=d y+O(y^{1-s}),\quad m=m_\infty y^{-q}+O(y^{-q-s})&(y\to\infty),
 \end{array}
\end{equation}
with $m_c,m_\infty>0$ and two scaled derivatives of the errors. Here $d=1/s$. Denote the Hilbert transform with kernel $1/(\pi y)$ by $\mathsf H$ and put $\Lambda=\mathsf H\partial_y$. On real even functions consider
\begin{equation}\label{hankel3}
A X+\Lambda r=k,\qquad T r-X/m=g,\qquad
 AX=aX-(bX)_y,\qquad Tr=\gamma r-br_y .
\end{equation}
We require
\begin{equation}\label{hankel4}
X\in L^2(\dd y/m),\quad r,yr_y\in L^2(m\dd y),\quad
 \Lambda^{1/2} r\in L^2(\dd y).
\end{equation}
Eliminating $X$ gives $Lr=k+A(mg)$, where
\begin{equation}\label{hankel5}
c=mb^2,\quad v=mb,\quad
 Lr=A(mTr)+\Lambda r=(c r_y)_y-S v r_y
              +\gamma(am-v_y)r+\Lambda r .
\end{equation}

\begin{lem}\label{l.fred}
Let $\mathcal Y$ have the three norms of $r$ in \eqref{hankel4} and let $\mathcal Z=L^2(\dd y/m)$, both on the even subspace. The operator $L$ from $\{r\in\mathcal Y:Lr\in\mathcal Z\}$ with its graph norm to $\mathcal Z$ is Fredholm of index zero.
\end{lem}
\begin{proof}
Use $t=\log y$ for $y>0$. Choose $m_*$ by smoothing the function $\log m_c-q(t-\log R)_+$ and exponentiating, where $R=(m_\infty/m_c)^{1/q}$. Then $J_*=\partial_t\log m_*\in[-q,0]$. Let $B_*=b_*/y$ equal $\sigma$ until $J_*=-q$, then increase slowly to $d$. Pair $L_*r$ with $-yr_y+\varepsilon r$, $\varepsilon=1/4$. The contribution of $\Lambda$ is $\varepsilon\|\Lambda^{1/2}r\|_2^2$ by dilation invariance. For the local part, up to terms bounded by $C|\partial_t B_*|$ in matrix norm, the matrix in $(yr_y,r)$ with measure $m_*\dd y$ is
\begin{equation}\label{hankel6}
Q=\begin{pmatrix}
 B_*(S-B_*(C+\varepsilon))&
 \gamma(2B_* C-\gamma)/2\\
 \gamma(2B_* C-\gamma)/2&
 \gamma C+\varepsilon(a\gamma+B_* C)
 \end{pmatrix},\qquad C=(1+J_*)/2 .
\end{equation}
At $B_*=\sigma$, use $s\le C\le1/2$, the bounds on $\sigma$ in \eqref{hankel2}, and the preceding intervals for $\beta,s$. The diagonal entries exceed $1.55,1.24$ and the off-diagonal entry is less than $1.13$ in modulus. At $C=s,B_*=d$, using $d=1/s$, the corresponding bounds are $8,1.24,.39$. In particular, the determinants in the two cases exceed $1.55\cdot1.24-1.13^2>0$ and $8\cdot1.24-.39^2>0$, respectively. For $C=s$ the second derivative of the matrix with respect to $B_*$ is $\operatorname{diag}(-2(s+\varepsilon),0)$, so the same positive lower bound holds for $\sigma\le B_*\le d$. Choose $\|\partial_t B_*\|_\infty$ sufficiently small to absorb the terms omitted in \eqref{hankel6}. Hence the form is coercive. The pairing is justified by the bounded difference quotient
\begin{equation}\label{hankel10}
P_h r(y)=\frac{r(\e^{-h}y)-r(\e^hy)}{2h}+\varepsilon r(y)
\end{equation}
and passage to the limit after changing variables $y\mapsto e^{\pm h}y$ in the two terms. The dilation contribution to the homogeneous half derivative vanishes for each $h$ by unitarity.

To prove surjectivity, first solve the reference equation without $\Lambda$. Put $B=b_*/y$, $J_m=\partial_t\log m_*$, $W=\sqrt{y/m_*}\,m_*Tr$ and $U=\sqrt{ym_*}r$. For input $f$ the equations become
\begin{equation}\label{hankel12}
(-\partial_t+c_1)W=\sqrt{|y|/m}\, f/B,\qquad
 (-\partial_t+c_2)U=W/B ,
\end{equation}
where $c_1=a/B-1/2-B_t/B-J_m/2$ and $c_2=\gamma/B+(1+J_m)/2$. Both limits at each end are positive. The two kernels $\mathbf1_{v>t}\exp(-\int_t^v c_i)$ are bounded by $C\mathbf1_{v>t}e^{-c(v-t)}$. The convolution bound on the two kernels gives $W,U\in H^1(\R_t)$. By the second equation, $U\in H^2(\R_t)$ as the coefficients and their first derivatives are bounded. In particular $W,U$ are bounded near $t=-\infty$. Since $b_*\asymp y$ and $m_*\asymp1$ there, $b_*r,b_*X=O(y^{1/2})$. Thus the local equations extended to the two half-axes have no boundary measure at zero.

Add the regularized multiplier $\Lambda_\delta=\Lambda/(1+\delta\Lambda)$ by continuation from zero. For fixed $\delta>0$ the perturbation maps the local graph domain to $\mathcal Z$ boundedly. Near zero use the $L^2$ bound, and away from zero use the weighted Hilbert transform on the cutoff derivative. The weights are admissible since $q<1$, the matrix of distant block bounds being $C2^{-|i-j|/2+q(i-j)/2}$. The resolvent is uniformly bounded there by
\begin{equation}\label{hankel13}
(1+\delta\Lambda)^{-1}=\int_0^\infty\e^{-u}\exp(-u\delta\Lambda)\dd u
\end{equation}
The dilation part of the pairing for $\Lambda_\delta$ is nonnegative since its symbol $\lambda$ satisfies $\lambda-r\lambda'\ge0$ for $r=|\xi|$. Thus the local norms are uniformly controlled and for fixed $\delta$ the equation bounds the two logarithmic derivatives. The method of continuity gives existence. Weak limits as $\delta\downarrow0$ solve the equation. For the half derivative restrict first to compact frequency annuli and then increase them, using $\langle\Lambda_\delta r,r\rangle\lesssim\|f\|_{\mathcal Z}^2$. This proves invertibility for the reference coefficients.

Let $\theta=c/c_*$. Then
\begin{equation}\label{hankel7}
\begin{aligned}
Lr-\theta L_*r
   ={}&\{\theta_y c_*-S(v-\theta v_*)\}r_y\\
      &+\gamma\{am-v_y-\theta(am_*-(v_*)_y)\}r
          +(1-\theta)\Lambda r .
\end{aligned}
\end{equation}
The first two terms are compact in the reference graph norm. Their normalized coefficients vanish at the ends and on compact subintervals away from zero the equation gives a local $H^2$ bound. For the last term localize at $|y|\sim M$. Near zero the prefactor is $O(M^2)$ and the derivative costs $O(M^{-1})$. At infinity the prefactor is $O(M^{-s})$ and the cost of passing from the input to the output weight with one derivative is $O(M^{q-1})$. The distant differentiated kernels are bounded by $C(M+J)^{-2}$ and are summable by the Cauchy-Schwarz inequality. Thus the two tails tend to zero in operator norm. The same estimates with the two operators exchanged identify the graph domains. Since $\theta$ is bounded above and below by positive constants the lemma follows.
\end{proof}

By Lemma \ref{l.fred}, it suffices to prove that the kernel is trivial. Let $\Phi=bX$ and
\begin{equation}\label{Eq.extnorm}
 \|f\|_{\mathcal A_\lambda^j}=\sum_{h\le j}\|y^{\lambda-1/2}(y\partial_y)^h f\|_{L^2(y>1)}.
\end{equation}
\begin{lem}\label{Lem.loggain}
Assume that $(X,r)$ solves \eqref{hankel3} and satisfies \eqref{hankel4}, with $k,g$ smooth and compactly supported. Then
\begin{equation}
 X\in\mathcal A_{3/2}^1\cap L^1(\R),\qquad r\in\mathcal A_{1/2}^1,\qquad
 (r,bX)\in L^2(\R).
\end{equation}
\end{lem}
\begin{proof}
On the logarithmic axis, the constant terms of $A,T$ divided by $b/y$ tend to $2\nu-1,\gamma/d$, respectively. For either equation, in the variable $t=\log y$ the operator after division by $b/y$ is $-\partial_t+c(t)$, with $c(t)$ tending to the corresponding constant. If $\lambda+\lim_{t\to\infty}c(t)>0$, multiplication by $e^{\lambda t}$ gives an inverse on the exterior by integration from the right, with a kernel bounded by $C e^{-c_0(v-t)}$ for $v\ge t$ and $t$ sufficiently large. The homogeneous solution is excluded by the original weighted norm; hence an improvement of the weight of the source gives the same improvement for the solution and gains one logarithmic derivative.

By \eqref{hankel2} and \eqref{hankel4}, $X\in\mathcal A_{1-s}^0$ and $r\in\mathcal A_s^1$. We claim that $\Lambda r\in\mathcal A_{1+\lambda}^0$ whenever $0<\lambda<1$, $r\in\mathcal A_\lambda^1$ and $r$ is locally in $L^2$. On adjacent dyadic intervals use the $L^2$ estimate for $\Lambda$ with a cutoff, whose derivative is $O(M^{-1})$ on an interval of size $M$. On nonadjacent intervals of sizes $M,J\ge1$ the kernel is bounded by $C(M+J)^{-2}$. By Cauchy--Schwarz, after including the input and output weights the block bound is
\begin{equation}
 C\frac{M^{1+\lambda}J^{1-\lambda}}{(M+J)^2}.
\end{equation}
This is summable over the dyadic ratios because $0<\lambda<1$. The part of $r$ in $|y|\le1$ contributes $O(M^{-2})$ before multiplication by the output weight, and its weighted dyadic norm is bounded by $C M^{\lambda-1}\|r\|_{L^2(|y|\le1)}$. This proves the claim, first with $\lambda=s$ and then with $\lambda=1/2$. Hence
\begin{align}
 X=A^{-1}(k-\Lambda r)&\in\mathcal A_{1+s}^1,\qquad X/m\in\mathcal A_{3s}^1,\label{Eq.extX}\\
 r=T^{-1}(g+X/m)&\in\mathcal A_{1/2}^1,\qquad X\in\mathcal A_{3/2}^1,\label{Eq.extr}
\end{align}
where we used $3s>1/2$ and applied \eqref{Eq.extX} with $s$ replaced in the weight by $1/2$. By \eqref{Eq.extr}, $X\in L^1$ and $r,\Phi\in L^2$.
\end{proof}

We use the Hilbert transform in \eqref{hankel3}. In the projected system below, $D$ denotes the scalar coefficient in the displayed formulas, not the derivative of the conformal map. Put
\begin{equation}\label{hankel16}
\begin{aligned}
&P=I-\ii\mathsf H,\qquad
 \mathfrak a=y/b,\qquad D=y/(mb^2)=\kappa/y+\mathfrak t,\qquad
 \kappa=(m_c\sigma^2)^{-1},\\
 &f=(\mathfrak a-1/\sigma)/y,\qquad
 \eta=(1+y^2)^{-1},\qquad
 K_F h(y)=\frac1\pi\int_\R\frac{F(y)-F(z)}{y-z}h(z)\dd z .
\end{aligned}
\end{equation}
Writing $P$ for twice the negative frequency projection we have
\begin{equation}\label{hankel17}
\begin{aligned}
R&=P r,\qquad Q=P\Phi,\qquad
 Q_0=\frac1\pi\int_\R \Phi/y\dd y
     =\frac\sigma\pi\int_\R(k/a-f\Phi)\dd y,\\
 J&=Q-\ii Q_0\eta,\qquad Y=R+\ii J,\qquad
 r=\Rea Y+\Ima J,\qquad \Phi=\Rea J.
\end{aligned}
\end{equation}
By Lemma \ref{Lem.loggain}, $X$ is integrable and $Q,R$ are in $L^2$. To integrate the first equation of \eqref{hankel3}, test it against $\chi(y/R)$, where $\chi$ is smooth, compactly supported and equal to one near zero. The transport term tends to zero since $\Phi\in L^2$ and $\|\partial_y\chi(y/R)\|_2=O(R^{-1/2})$. Similarly the term involving $\Lambda r$ tends to zero since $\|\Lambda(\chi(y/R))\|_2=O(R^{-1/2})$. Letting $R\to\infty$ gives $a\int X=\int k$. Using $X=\mathfrak a\Phi/y$ gives the second expression for $Q_0$. Before projection the equations read
\begin{equation}\label{hankel18}
y\Phi_y=a\mathfrak a\Phi+\mathsf H(yr_y)-yk,\qquad
 yr_y=\mathfrak a(\gamma r-g)-D\Phi .
\end{equation}
The Hilbert transform commutes with dilations, hence also with $y\partial_y$ in distributions. Moreover $P(\Phi/y)=(Q-\ii Q_0)/y$, by writing the difference of the two Cauchy kernels and using the integrability of $\Phi/y$. This equality is in distributions and its right hand side is in $L^2$ near zero. Applying $P$ to \eqref{hankel18} now gives
\begin{equation}\label{hankel19}
\begin{aligned}
y J_y&=a\mathfrak a J+\ii y R_y+H_1,\qquad
 y R_y=\gamma\mathfrak a R-DJ+H_2,\\
 H_1&=\ii a K_{\mathfrak a}\Phi-P(yk)+\ii Q_0 L_A,\qquad
 L_A=a\mathfrak a\eta-y\eta_y,\\
 H_2&=-\mathfrak a Pg+\ii K_{\mathfrak a}(\gamma r-g)
              -\ii K_{\mathfrak t}\Phi+\ii Q_0 L_D,\qquad
 L_D=\kappa/y-D\eta=(\kappa y-\mathfrak t)\eta .
\end{aligned}
\end{equation}
Indeed, the subtraction of $\ii Q_0\eta$ leaves $J/y=P(\Phi/y)+\ii Q_0(1-\eta)/y\in L^2$ near zero. The term $\kappa/y$ thus has no independent residue; the remaining contribution is the regular function $L_D$ in \eqref{hankel19}. With $U=(Y,J)^{\mathsf t}$ we get
\begin{equation}\label{hankel20}
\mathbf L U:=y\partial_y U-MU=
 \binom{\ii H_1}{H_1+\ii H_2},\qquad
 M=\begin{pmatrix}0&\ii a\mathfrak a\\
                 \ii\gamma\mathfrak a&S\mathfrak a-\ii D\end{pmatrix}.
\end{equation}
On the positive half-line use
\begin{equation}\label{hankel21}
\mathcal H=L^2((0,\infty);\C^2),\qquad
 \|U\|_*^2=\int_0^\infty(\gamma|Y|^2+a|J|^2)\dd y .
\end{equation}
\begin{lem}\label{Lem.back}
Let $\mathcal H$ be given by \eqref{hankel21}. For any $h\in\mathcal H$ there exists a unique $U\in\mathcal H$ satisfying $\mathbf LU=h$ on $(0,\infty)$. Moreover,
\begin{equation}\label{Eq.Gbound}
 \|Gh\|_*\leq 2\|h\|_*,\qquad G=\mathbf L^{-1}.
\end{equation}
\end{lem}
\begin{proof}
For $t=\log y$, using \eqref{hankel20}, we get for solutions of the homogeneous equation
\begin{equation}\label{hankel23}
\frac{\dd}{\dd t}(\gamma|Y|^2+a|J|^2)=2aS\mathfrak a|J|^2\ge0 .
\end{equation}
Thus the backward evolution $E(t,v)$ has norm at most one for $t\le v$. For $\widetilde h(t)=h(e^t)$ the inverse is
\begin{equation}\label{hankel24}
\widetilde U(t)=-\int_t^\infty E(t,v)\widetilde h(v)\dd v
\end{equation}
For almost every $t$, the integral in \eqref{hankel24} converges absolutely by Cauchy--Schwarz with weight $e^v$. Differentiation in distributions on compact intervals gives the equation; the homogeneous evolution is smooth on each such interval even though $D$ is singular as $t\to-\infty$. By \eqref{hankel23} and Minkowski's inequality, writing $|\cdot|_*$ for the norm in $\C^2$ in \eqref{hankel21},
\begin{align}
 e^{t/2}|\widetilde U(t)|_*&\leq\int_0^\infty e^{-v/2}e^{(t+v)/2}|\widetilde h(t+v)|_*\dd v,\notag\\
 \|U\|_*&\leq\left(\int_\R e^t|\widetilde h(t)|_*^2\dd t\right)^{1/2}\int_0^\infty e^{-v/2}\dd v=2\|h\|_*.
\end{align}
This proves \eqref{Eq.Gbound}. If $h=0$, by \eqref{hankel23} the function $|\widetilde U(t)|_*$ is nondecreasing. Its square is integrable against $e^t\dd t$, so $U=0$.
\end{proof}

To isolate the integral terms involving the unknowns, define the kernels on $y,z>0$ by
\begin{equation}\label{hankel26}
\begin{aligned}
K_{A,o}(y,z)&=\frac{2z(\mathfrak a(y)-\mathfrak a(z))}{\pi(y^2-z^2)},&
 K_{A,e}(y,z)&=K_{A,o}(z,y),\\
 K_{T,o}(y,z)&=\frac{2(z\mathfrak t(y)-y\mathfrak t(z))}{\pi(y^2-z^2)},&
 q_0(z)&=-2\sigma f(z)/\pi .
\end{aligned}
\end{equation}
The terms depending on $r,\Phi$ are
\begin{equation}\label{hankel27}
\begin{aligned}
K_1&=a K_{A,o}\Phi+L_A q_0\Phi,\qquad
 K_2=\gamma K_{A,e}r-K_{T,o}\Phi+L_D q_0\Phi,\\
 \mathbf C(r,\Phi)&=(-K_1,\ii K_1-K_2).
\end{aligned}
\end{equation}
We verify that the kernels in \eqref{hankel26} are square integrable. On $z\sim y\gg1$, the difference quotient of $\mathfrak a$ is $O(y^{-1-s})$, while $\mathfrak t=O(y^{-2s})$ and $\mathfrak t'=O(y^{-1-2s})$. Thus the squared integrals on comparable dyadic blocks of size $M$ are $O(M^{-2s}+M^{-4s})$. For separated dyadic blocks of sizes $M\ge4J$, $J\ge1$, the bounds on $K_{A,o}$ and its transpose are $C J^{1-s}/M^2$ and $C J^{-s}/M$, respectively. The corresponding bound on $K_{T,o}$ is $C(JM^{-2-2s}+J^{-2s}/M)$. Squaring, multiplying by the block area $MJ$ and summing first over $M\ge4J$ gives $C(J^{-2s}+J^{-4s})$. At zero, $\mathfrak a$ and $\mathfrak t/y$ are smooth even functions, so their divided differences in $y^2,z^2$ are bounded. This cancels the apparent denominators for $y,z\le1$. In a mixed bounded and large region the denominators are of order the square of the large variable, and the kernels are $O(M^{-1})$ there. Finally $L_A,L_D,q_0\in L^2(0,\infty)$ directly by \eqref{hankel2}. This proves the square integrability including the rank-one terms in \eqref{hankel27}. For $\mathcal X=L^2((0,\infty);\R^2)$ the recovery map $\mathbf P(Y,J)=(\Rea Y+\Ima J,\Rea J)$ has norm at most $p_*=\sqrt{1/\gamma+1/a}<1.03$. A null vector satisfies
\begin{equation}\label{Eq.nullproj}
 (I-\mathbf P G\mathbf C)(r,\Phi)=0.
\end{equation}
\begin{lem}\label{Lem.defect}
Let $W:\mathcal X\to\mathcal H$ be of finite rank with range in the domain of $\mathbf L$. Then for $x\in\mathcal X$,
\begin{equation}\label{ax.test}
 \|(I-\mathbf P G\mathbf C)x\|\ge (d_W-2p_*\|\mathbf C-\mathbf L W\|_{\rm op,*})\|x\|,
 \qquad d_W=\inf_{\|x\|=1}\|(I-\mathbf P W)x\|.
\end{equation}
In particular if $d_W>2p_*\|\mathbf C-\mathbf LW\|_{\rm op,*}$, then the operator $L$ in Lemma \ref{l.fred} is invertible.
\end{lem}
\begin{proof}
By Lemma \ref{Lem.back},
\begin{align}
 \|(I-\mathbf PG\mathbf C)x\|
 &\geq\|(I-\mathbf PW)x\|-\|\mathbf PG(\mathbf C-\mathbf LW)x\|\notag\\
 &\geq\big(d_W-2p_*\|\mathbf C-\mathbf LW\|_{\rm op,*}\big)\|x\| .
\end{align}
By \eqref{Eq.nullproj} this gives $r=\Phi=0$ for every null vector. Lemma \ref{l.fred} gives surjectivity.
\end{proof}
The rational functions used to construct $W$ have denominators
\begin{equation}\label{rational1}
F(y)=\prod_{j=1}^n\big((y-c_j)^2+h_j^2\big),\qquad
 h_j>0,\qquad F(-y)=F(y).
\end{equation}
Define
\begin{equation}\label{rational2}
B_F(z)=\prod_{j=1}^n\frac{z-c_j-\ii h_j}{z-c_j+\ii h_j},\qquad
 q_F(y)=\Rea B_F(y),\qquad
 \theta_F'(y)=\sum_{j=1}^n\frac{2h_j}{(y-c_j)^2+h_j^2}.
\end{equation}
Let $x_j$ be the positive zeros of $q_F$ and $w_j=\pi/\theta_F'(x_j)$. For strictly proper rational functions of the same parity with denominator $F$,
\begin{equation}\label{rational3}
\int_0^\infty u(y)v(y)\dd y=\sum_{j=1}^n w_j u(x_j)v(x_j).
\end{equation}
Indeed the even and odd cardinal bases normalized in $L^2(0,\infty)$ are
\begin{equation}\label{rational4}
e^\pm_j(y)=\frac{q_F(y)}{q_F'(x_j)\sqrt{w_j}}
 \left(\frac1{y-x_j}\mp\frac1{y+x_j}\right).
\end{equation}
To verify orthogonality, on the full axis use $2q_F^2=\Rea(1+B_F^2)$. Integrate $(1+B_F(\zeta)^2)/((\zeta-x)(\zeta-z))$ on an upper semicircle for nodes of either sign. For $x\ne z$ both poles are removable. For $x=z$ the indentation contributes the derivative at the node, giving $\int_\R q_F^2/(y-x)^2\dd y=\pi\theta_F'(x)$. Since $\theta_F'>0$ and the argument of $B_F$ increases by $2n\pi$ on the real axis, there are $2n$ distinct real nodes. By the symmetry of $F$, $B_F(0)$ is real and the nodes occur in opposite pairs. The two cardinal families in \eqref{rational4} contain $n$ functions each. For each parity, they span the rational functions with numerator of degree less than $2n$ and denominator $F$, as follows by polynomial interpolation at the nodes. Combining the full-axis integrals at opposite nodes, the cardinal functions are orthonormal on the positive half-axis. Expansion in this basis gives \eqref{rational3}.

Approximate $\mathfrak a,\mathfrak t$ by their rational interpolants, denoting the resulting operators by hats. The divided differences in \eqref{hankel26} then have finite rank, since the numerators are divisible by $y^2-z^2$ after clearing denominators. Use the cardinal basis of the input space, with isometric inclusion $V$, and set $W=W_0 V^*$. For the trial space with denominator $E$ use
\begin{equation}\label{rational6}
Y=Y_e+\ii Y_o,\qquad
 J=\phi(Q_e+\ii Q_o),\qquad
 \phi(y)=\frac{y}{1+\ii y},\qquad
 Y_e,Q_e\in\mathcal R_E^+,\quad Y_o,Q_o\in\mathcal R_E^- .
\end{equation}
The factor multiplying the last component cancels the pole of $D$. Evaluation with common denominator $E^2 F(1+y^2)^2$ gives matrices $M,C,P,V_0$ for $\widehat{\mathbf L}$, $\widehat{\mathbf C} V$, $\mathbf P$ and the input inclusion, respectively, with the row weights of \eqref{hankel21} included where appropriate. For the stored solution matrix $B_0$ the identities are
\begin{equation}\label{rational9}
\widehat\delta=\|M B_0-C\|_F,\quad
 V_0^{\mathsf t}V_0=I,\quad
 V^*\mathbf P W_0=V_0^{\mathsf t}P B_0,
 \qquad
 \|W_0\|_{\mathrm{HS},*}\le\sqrt a\,\|B_0\|_F .
\end{equation}
Set $U=P B_0$, $K=V_0^{\mathsf t}U$. Let $R$ approximate $(I-K)^{-1}$. By \eqref{rational9} and
\begin{equation}
 (I+URV_0^{\mathsf t})(I-UV_0^{\mathsf t})=I+U\big(R(I-K)-I\big)V_0^{\mathsf t},
\end{equation}
we have
\begin{equation}\label{rational10}
d_W\ge\frac{1-\|U\|_F\,\|R(I-K)-I\|_F}{1+\|U R\|_F}.
\end{equation}
The bound is on the full space and includes vectors perpendicular to the trial space. The interval tests give
\begin{equation}\label{rational12}
\begin{aligned}
&\|B_0\|_F<135,\qquad \widehat\delta<.0005,\qquad d_W>.0108,\\
 &\|\widehat L_A\|_{2,+}<16,\quad \|\widehat L_D\|_{2,+}<118,\quad
 \|\widehat f\|_{2,+}<16.
\end{aligned}
\end{equation}
The next estimate controls the operator error from replacing the coefficients by their rational interpolants.
\begin{lem}\label{Lem.HSkernel}
Let $w>0$ on $\R$ be Lipschitz with $\|w'\|_\infty\leq1$. Let $e$ be locally absolutely continuous. If the right hand side below is finite, then $K_e$ in \eqref{hankel16} is Hilbert-Schmidt and
\begin{equation}\label{rational14}
\pi^2\|K_e\|_{\mathrm{HS}}^2\le
 2\int_\R w|e'|^2\dd y+20\int_\R |e|^2/w\dd y .
\end{equation}
\end{lem}
\begin{proof}
For $z=y+h$, $|h|<w(y)/2$ and $0\leq t\leq1$, we have $|h|< w(y+th)$. By the Cauchy-Schwarz inequality and $x=y+th$,
\begin{align}
 \int_\R\int_{|h|<w(y)/2}\frac{|e(y+h)-e(y)|^2}{h^2}\dd h\dd y
 &\leq\int_0^1\int_\R\int_{|h|<w(x)}|e'(x)|^2\dd h\dd x\dd t\notag\\
 &=2\int_\R w(x)|e'(x)|^2\dd x .
\end{align}
If $|y-z|\geq w(y)/2$, then $w(z)\leq3|y-z|$. Thus
\begin{equation}
 \iint_{|y-z|\geq w(y)/2}\frac{|e(y)-e(z)|^2}{(y-z)^2}\dd y\dd z
 \leq (8+12)\int_\R\frac{|e(y)|^2}{w(y)}\dd y .
\end{equation}
This proves \eqref{rational14}.
\end{proof}
Applying Lemma \ref{Lem.HSkernel} with $w(y)=((|y|-y_s)^2+h_s^2)^{1/2}$, $h_s=2\cdot10^{-5}$ and pole location $y_s$, we estimate the kernel errors. For $f$ in \eqref{hankel16} we first subtract the value at zero. On the entire parameter square we get
\begin{equation}\label{square27}
\|\mathbf C-\mathbf L W\|_{\rm op,*}
 \le 1.00001\widehat\delta+.000029+.000284<.000814 .
\end{equation}
The first additive error bounds the interpolation error in $\mathbf C$; the second bounds the error in $\mathbf L W$.
\begin{lem}\label{Lem.axisinv}
For the parameters in \eqref{family5}, $L$ in Lemma \ref{l.fred} is an isomorphism from its graph domain onto $\mathcal Z$. In particular \eqref{hankel3} has a unique solution satisfying \eqref{hankel4} for smooth compactly supported even $k,g$.
\end{lem}
\begin{proof}
By \eqref{rational10}, \eqref{rational12} and \eqref{square27},
\begin{equation}
 d_W-2p_*\|\mathbf C-\mathbf L W\|_{\rm op,*}
 \geq .0108-2(1.03)(.000814)>.009 .
\end{equation}
By Lemma \ref{Lem.defect}, $L$ is invertible. By \eqref{hankel5} we take $r=L^{-1}(k+A(mg))$ and $X=m(Tr-g)$.
\end{proof}

% ---------------------------------------------------------------------
\subsection{Higher order estimates for the inverse}\label{S.center}

For $j\le5$ put
\begin{equation}\label{high1}
p_j=(0,0,0,0,2,4)_j,\qquad d_j^*=(0,0,0,0,1,3)_j,\qquad
 c_j^*=(1,10^5,10^{11},10^{18},10^{26})_j\quad(j\le4).
\end{equation}

\begin{equation}\label{high2}
X_j=L_{1-s,j}^{p_j}(X),\quad R_j=L_{s,j}^{d_j^*}(r),\quad
 K_j=L_{1-s,j}^{p_j}(k),\quad G_j=L_{s,j}^{d_j^*}(g).
\end{equation}
For the displacement and potential use
\begin{equation}\label{high3}
\sym f(w)=\frac1\pi\int_\R\frac{f(y)}{w-\ii y}\dd y,\qquad
 \xi_c=D\sym(X/M),\qquad h_c=\sym r.
\end{equation}
Here $D=Z'$, $M=|D|^2$. We pair $y,-y$ in \eqref{high3}.

\begin{lem}\label{Lem.high}
Let $(X,r)$ be given by Lemma \ref{Lem.axisinv}. Assume that
\begin{equation}\label{Eq.highin}
 K_j,G_j\le c_j^* E_0\quad(0\le j\le4),\qquad
 \|\mathfrak a g\|_{L^2(|y|<20)}\le60 E_0 .
\end{equation}
Then \eqref{high25} holds and the bounds for $X_j,R_j,\xi_c,h_c$ in units of $E_0$ are given by
\begin{equation}\label{high4}
\resizebox{.916\linewidth}{!}{$
 \begin{array}{|c|r|r|r|r|r|r|}
 \hline
 &0&1&2&3&4&5\\ \hline
 X_j&2.5\cdot10^8&6.6\cdot10^{13}&5.8\cdot10^{20}&2.47\cdot10^{27}&2.26\cdot10^{35}&1.56\cdot10^{41}\\ \hline
 R_j&1.2\cdot10^5&3\cdot10^{12}&3.11\cdot10^{18}&4.20\cdot10^{26}&4.01\cdot10^{31}&1.90\cdot10^{37}\\ \hline
 L_{\alpha,j}^{p_j}(\xi_c)&5.76\cdot10^{10}&1.68\cdot10^{16}&1.34\cdot10^{23}&5.78\cdot10^{29}&5.19\cdot10^{37}&4.31\cdot10^{43}\\ \hline
 L_{s,j}^{d_j^*}(h_c)&3.97\cdot10^5&9.9\cdot10^{12}&1.03\cdot10^{19}&1.39\cdot10^{27}&1.33\cdot10^{32}&6.27\cdot10^{37}\\ \hline
\end{array}$}
\end{equation}
\end{lem}
The proof uses the inverse in Lemma \ref{Lem.axisinv}, the pointwise bounds for the reference coefficients given below, and weighted Hilbert transform estimates. We first establish the latter. Set $\|f\|_{[\mu]}=\|u^{\mu/2}f\|_2$.

\begin{lem}\label{Lem.Hweight}
Let $f$ be real-valued with $\|f\|_{[\mu]}<\infty$. If $|\mu|<1$, then for $a_0=\pi|\mu|/2$,
\begin{equation}\label{high5}
\|\HHt f\|_{[\mu]}\le
 \sqrt{\frac{1+\sin a_0}{1-\sin a_0}}\|f\|_{[\mu]},
 \qquad
 \|\sym f\|_{[\mu]}\le \sqrt{\frac2{1-\sin a_0}}\|f\|_{[\mu]} .
\end{equation}
If $|\mu+2|<1$ and $f$ is even, then \eqref{high5} holds with $a_0=\pi|\mu+2|/2$.
\end{lem}
\begin{proof}
First take $f$ smooth, real and compactly supported. For $|\mu|<1$, close the contour for $(1+w)^\mu(\sym f(w))^2$ in the right half-plane. On the semicircle of radius $R$ the integral is $O(R^{\mu-1})$ and tends to zero. There is no pole, so the integral on the imaginary axis is zero.

For $|\mu+2|<1$ assume $f$ is even. Now close the contour for $(1+w)^{\mu+2}(\sym f(w))^2/(1-w^2)$. The integral over the semicircle tends to zero, and the residue at $w=1$ is $-2^{\mu+1}(\sym f(1))^2$. Since the path up the imaginary axis closes clockwise, we obtain
\begin{equation}
 \Rea\int_\R u^\mu\exp(\ii(\mu+2)\arctan y)(\sym f(\ii y))^2\dd y
 =\pi 2^{\mu+2}(\sym f(1))^2\ge0.
\end{equation}
Here $\sym f(1)$ is real by evenness.

In both cases, write the phase in the boundary integral above as $\psi(y)$, so $|\psi(y)|\le a_0$. By $|1-\cos(a_0)e^{\ii\psi}|\le\sin a_0$ and the non-negativity of the real part of the contour integral, we have
\begin{align*}
 \|f\|_{[\mu]}^2-\|\HHt f\|_{[\mu]}^2
 &=\Rea\int_\R u^\mu(\sym f)^2\dd y\\
 &\ge-\sin(a_0)\big(\|f\|_{[\mu]}^2+\|\HHt f\|_{[\mu]}^2\big).
\end{align*}
Solving this inequality proves \eqref{high5} for smooth compactly supported data. Approximation in $\|\cdot\|_{[\mu]}$, preserving evenness in the second case, gives the general result. For the even data, the Schwarz integral in the interior is identified by pairing $y,-y$: the paired kernel decays as $|y|^{-2}$, which is square integrable against the reciprocal weight for $\mu>-3$.
\end{proof}
For smooth compactly supported data, commuting $y^i$ with $\mathsf H\partial_y^j$, $i\le j$, gives the integral of $\partial_y^j f$ times a polynomial of degree at most $i-1$ in the integration variable, by the difference-of-powers identity. It is zero by $j$ integrations by parts. For the weighted estimates, apply this identity to cutoffs of the original data and pass to the limit in the corresponding weighted derivative norms; each derivative of the cutoff at $|y|\asymp M$ costs one power of $M^{-1}$. In the even case with $i=j$ the paired Schwarz kernel has order $|y|^{-2}$ at infinity, so the same approximation is valid in the weight $u^\mu$, $|\mu+2|<1$. The commutation is thus used only with vanishing polynomial contributions.

Here $R=1/D$, $T^\circ=(\beta Z-\bar V)/D$ and $\mathfrak R=(\beta-1)V-T^\circ V'$. The following bounds for the coefficients on the imaginary axis are the input enclosures for the higher order estimates.
\begin{equation}\label{coeff4}
\begin{aligned}
\ell u^{1-\nu}>.30,\quad |D|u^{1-\nu}>.50,\quad
 \rho u^{-q}>.021,\quad b/y>.0009,\quad (y/b)\rho u^{-q}<32 .
\end{aligned}
\end{equation}
In the following table column $j$ of a row with exponent $d$ is an upper bound for $S_{d,j}$ of the indicated coefficient.
\begin{equation}\label{coeff5}
\resizebox{.916\linewidth}{!}{$
\begin{array}{|c|r|r|r|r|r|r|r|r|}
 \hline
 &d&0&1&2&3&4&5&6\\ \hline
 D&1-\nu&25&7\cdot10^5&7\cdot10^{10}&1.2\cdot10^{16}&3\cdot10^{21}&8\cdot10^{26}&3\cdot10^{32}\\ \hline
 R&\nu-1&2&1200&5\cdot10^7&6\cdot10^{12}&10^{18}&3\cdot10^{23}&7\cdot10^{28}\\ \hline
 M^{-1}&2\nu-2&4&80&7\cdot10^6&5\cdot10^{11}&10^{17}&2\cdot10^{22}&7\cdot10^{27}\\ \hline
 \ell^{-1}&\nu-1&4&1600&1.4\cdot10^8&1.6\cdot10^{13}&4\cdot10^{18}&1.3\cdot10^{24}&5\cdot10^{29}\\ \hline
 b,T^\circ&-1&6&28&2.4\cdot10^6&1.6\cdot10^{11}&4\cdot10^{16}&7\cdot10^{21}&3\cdot10^{27}\\ \hline
 \rho&-q&1.5&650&7\cdot10^7&6\cdot10^{12}&1.3\cdot10^{18}&2.5\cdot10^{23}&\\ \hline
 V&-\alpha&4&500&2.1\cdot10^7&2.2\cdot10^{12}&4\cdot10^{17}&9\cdot10^{22}&3\cdot10^{28}\\ \hline
 \mathfrak R&s-\alpha&1&1.5\cdot10^4&6\cdot10^8&10^{14}&1.5\cdot10^{19}&4\cdot10^{24}&\\ \hline
\end{array}$}
\end{equation}
At order zero, set
\begin{equation}
 \mathcal R_0=49000K_0+11400G_0+515\|\mathfrak a g\|_{L^2(|y|<20)}\le10^5 E_0 .
\end{equation}
Using the source terms of \eqref{hankel19} in \eqref{ax.test} with the lower bound $.009$ and separating the intervals at $10$ gives the initial bounds below.
\begin{align}
 \|r\|_{L^2(|y|\le10)}&\le\mathcal R_0,\qquad
 \|X\|_{L^2(|y|\le10)}\le1200\mathcal R_0+9\cdot10^5E_0,\\
 \||y|^{-q/2}r\|_{L^2(|y|>10)}&\le .51\mathcal R_0+1.5E_0,\qquad
 \||y|^{q/2}X\|_{L^2(|y|>10)}\le .067\mathcal R_0+2.8E_0 .
\end{align}
For $1\le j\le5$ put $P_j=L_{s,j}^{\max(1,d_j^*)}(r)$, $B_i=S_{-1,i}(b)$ and $A_i=S_{-q,i}(\rho)$. 
\begin{lem}\label{Lem.outer}
For smooth sources satisfying \eqref{Eq.highin}, we have \eqref{high6} and \eqref{high7} for $1\le j\le5$. Here $X_j^{\rm out}$ is restricted to $|y|\ge .1$ for $1\le j\le3$ and equals $X_j$ for $j=4,5$.
\end{lem}
\begin{proof}
Differentiating the second equation in \eqref{hankel3} $j-1$ times and multiplying by $y/b$ yields
\begin{equation}\label{high6}
P_j\le1112(\gamma R_{j-1}+G_{j-1})+32 X_{j-1}
 +1112\sum_{i=1}^{j-1}\binom{j-1}i(B_i R_{j-i}+A_i X_{j-1-i}).
\end{equation}
Since \eqref{high5} with $\mu=-q$ has Hilbert transform bound $3.1$, the first equation gives
\begin{equation}\label{high7}
X_j^{\rm out}\le1810(a X_{j-1}+K_{j-1}+3.1P_j)
  +1520\sum_{i=1}^j\binom ji B_i X_{j-i}.
\end{equation}
For $j=4,5$ we have $R_j=P_j$. Indeed $p_j-d_j^*=1$ absorbs the additional factor $1/|b|$ for the Hilbert transform term. Both right hand sides involve only derivatives of the sources through order $j-1\le4$.
\end{proof}

For $0\le j\le3$ set $r_j=\partial_y^j r$ and $w_0=am-v_y$. By \eqref{hankel5},
\begin{equation}\label{high12}
\begin{aligned}
{\mathcal L}_j r_j&=\Lambda r_j+c r_{j+2}+d_j r_{j+1}+f_j r_j=F_j,\\
 d_j&=(j+1)c'-Sv,\qquad f_j=\binom{j+1}2 c''-jSv'+\gamma w_0,\\
 F_j&=\p_y^j(k+w_0g-vg')-\sum_{l=0}^{j-1}C_{jl}r_l,\\
 C_{jl}&=\binom{j+1}{l-1}c^{(j+2-l)}-S\binom{j}{l-1}v^{(j+1-l)}
                  +\gamma\binom jl w_0^{(j-l)}.
\end{aligned}
\end{equation}
We take $\chi=\mathbf1_{[-.15,.15]}*(20\mathbf1_{[-.025,.025]})^{*2}$.

\begin{lem}\label{Lem.inner}
For smooth sources satisfying \eqref{Eq.highin}, let $r_j$ solve \eqref{high12} and $U_j=\|y r_j\|_{L^2(|y|<.4)}$. For $j=1,2,3$ we have \eqref{high11}, \eqref{high14} and
\begin{equation}\label{high21}
R_j\le1.005^j W_j+10.1P_j,\qquad j=1,2,3 .
\end{equation}
\begin{equation}\label{high22}
\begin{aligned}
X_j\le X_j^{\rm out}+1.09\bigg(&2.5W_j+
 \sum_{i=0}^j\binom ji[m]_iG_{j-i}+
 \gamma\sum_{i=1}^j\binom ji[m]_iR_{j-i}
 +\sum_{i=2}^j\binom ji[v]_iR_{j+1-i}\bigg).
\end{aligned}
\end{equation}
Here $W_j$ is given by \eqref{high14}.
\end{lem}
\begin{proof}
Pair the equation \eqref{high12} for $\chi r_j$ with $-y(\chi r_j)'+\varepsilon\chi r_j$. The contribution of $\Lambda$ is $\varepsilon\|\Lambda^{1/2}(\chi r_j)\|_2^2$: differentiating the identity
\begin{equation*}
 \|\Lambda^{1/2}[(\chi r_j)(\lambda\,\cdot)]\|_2^2
 =\|\Lambda^{1/2}(\chi r_j)\|_2^2\qquad(\lambda>0)
\end{equation*}
at $\lambda=1$ gives the vanishing of the term involving $-y(\chi r_j)'$. Integration by parts in the local terms gives the coefficient $(c+yc')/(2y^2)-d_j/y-\varepsilon c/y^2$ of $|y(\chi r_j)'|^2$ and the mixed term with coefficient $-f_j+\varepsilon(d_j-c')/y$. For $\varepsilon=1/4$, add the zero integral $p\int(y(\chi r_j)^2)'/2=0$. The remaining matrix entries are
\begin{equation}
 2Q_{12}=p-f_j+\varepsilon(d_j-c')/y,\qquad Q_{22}=\varepsilon f_j+p/2 .
\end{equation}
For $D_0=.43013126479735$ choose
\begin{equation}
 p=.718(j(j+1)D_0^2-jSD_0+\gamma(a-D_0)+\varepsilon(SD_0-2jD_0^2)).
\end{equation}
The input enclosures for these three matrices give lower eigenvalue bounds $.8648,.5134,.0997$ on $|y|\le.2$. Thus the positivity of the nonlocal part is an exact identity, while coercivity of the local part uses these bounds. In the commutator use $\|[\Lambda,\chi]\|_{2\to2}\le40$ by Fourier convolution. On $|z|\le.06$, $|y|\ge.1$ integrate by parts to move one derivative from $r_j$ to the kernel. The corresponding constant is bounded by
\begin{equation}\label{high18}
\pi^{-1}\sqrt{.2\cdot.12}\cdot1.01(50/.04^2+2/.04^3)R_{j-1}<3200R_{j-1}.
\end{equation}
Here $R_{j-1}$ includes the norm of the input. The other distant part is integrable against the weighted norm. 
For a coefficient $f$ denote the supremum of its $i$-th derivative by $[f]_i$ and write $[f]=[f]_0$. On $|y|\le.4$ for the first two rows and $|y|\le.2$ for the other rows use
\begin{equation}\label{high9}
\begin{array}{|c|r|r|r|r|r|}
 \hline
 &0&1&2&3&4\\ \hline
 b&.17&.45&.45&1.6&4.1\\ \hline
 \rho&1.5&.40&1.2&1.8&9\\ \hline
 m&.71&.10&.50&.80&5\\ \hline
 v&.064&.30&.04&.16&.62\\ \hline
 c&.006&.054&.26&.31&1.7\\ \hline
 w_0&1.51&.28&1.41&2.5&\\ \hline
\end{array}
\end{equation}
In the first interval $|y/b|\le3$. In particular for $1\le j\le3$ the transport estimate is
\begin{equation}\label{high11}
U_j\le 3.15\left(\gamma R_{j-1}+G_{j-1}+1.5X_{j-1}
 +\sum_{i=1}^{j-1}\binom{j-1}i\{[b]_i R_{j-i}+[\rho]_i X_{j-1-i}\}\right).
\end{equation}
On the smaller interval, $|v/y|\le.32$. It follows that $\|F_j\|_2\le\mathcal F_j$ for $0\le j\le3$ with
\begin{equation}\label{high13}
\begin{aligned}
\mathcal F_j=1.05\left(K_j+\sum_{i=0}^j\binom ji[w_0]_iG_{j-i}
 +.32G_{j+1}+\sum_{i=1}^j\binom ji[v]_iG_{j+1-i}
 +\sum_{l=0}^{j-1}[C_{jl}] R_l\right).
\end{aligned}
\end{equation}
The order $j+1$ source term in \eqref{high13} comes from $vg^{(j+1)}$. On the cutoff interval $|v/y|\le.32$, so it is controlled by $G_{j+1}$, with the factor $y$ comparable to $t$ on this interval at $j=3$. In particular the interior argument uses at most four derivatives of $g$.

The cutoff error contains $2c\chi' r_{j+1}$, $(c\chi''+d_j\chi')r_j$ and $[\Lambda,\chi]r_j$. In the first term use the equation at order $j-1$ to bound $cr_{j+1}$ on $.1<|y|<.2$. The commutator bound on the cutoff annulus and the distant integrals in \eqref{high18} give, with $\delta_1=.86$, $\delta_2=.51$, $\delta_3=.099$,
\begin{equation}\label{high14}
\left(\|\chi r_j\|_2^2+\|y(\chi r_j)'\|_2^2\right)^{1/2}\le
 W_j=\frac{1.04}{\delta_j}\big(\mathcal F_j+40\mathcal F_{j-1}+2000 U_j+6500 R_{j-1}\big).
\end{equation}
Since $\chi=1$ on $[-.1,.1]$ and $X=\gamma m r-vr_y-mg$, we obtain \eqref{high21} and \eqref{high22}.
\end{proof}

\begin{proof}[Proof of Lemma \ref{Lem.high}]
For smooth sources, we first apply Lemmas \ref{Lem.outer} and \ref{Lem.inner} successively for $j=1,2,3$. For $j=4,5$ we use only Lemma \ref{Lem.outer}, with $X_j^{\rm out}=X_j$ and $P_j=R_j$. Therefore the hypotheses in \eqref{Eq.highin}, which stop at four derivatives of the sources, suffice also for the estimates at order five. Substituting the zeroth order estimates into the recurrences gives the first two rows of \eqref{high4}.
Write $(x*y)_j=\sum_{i=0}^j\binom ji x_i y_{j-i}$. By Lemma \ref{Lem.Hweight}, the last two rows of \eqref{high4} are bounded by
\begin{equation}\label{high23}
2.3\,D_{\rm row}*(M^{-1})_{\rm row}* X_{\rm row},
 \qquad 3.3\,R_{\rm row}.
\end{equation}
Indeed $q/2+2\nu-2=(2(2\nu-s)-3)/2$. Use the even variant of \eqref{high5} if the whole power of $u$ has been used to commute $y^j$ through the Schwarz integral. All the recurrences use the unrounded bounds before displaying \eqref{high4}. The corresponding central values satisfy
\begin{equation}\label{high25}
\begin{gathered}
|\xi_c(0)|\le3\cdot10^{11} E_0,\qquad
 |\xi_c'(0)|\le5\cdot10^{19}E_0,\qquad |h_c''(0)|\le2\cdot10^{19}E_0,\\
 \sup_{\Rea w\ge0,\ w\ne0}
 \left|\frac{h_c'(w)-h_c'(0)-wh_c''(0)}{w^2}\right|
 \le 10^{25}E_0 .
\end{gathered}
\end{equation}
For general data, cut off at infinity, subtract the quadratic Taylor polynomial before cutting off near zero, and then mollify. The cutoff error in the third derivative is bounded by the local $L^2$ norm of the third derivative of the input on an interval tending to zero, by Taylor's formula with integral remainder. At order four the additional power of $t$ compensates the derivative of the cutoff. Passing to a weak limit gives the same estimates.
\end{proof}

Set $\eta=(1+y^2)^{-1}$ and $\Pi_0 k=k-k(0)\eta$. With the trial functions in \eqref{family13} put
\begin{equation}\label{nonlinear2}
x_*=\xi_*,\qquad h_{\rm o}=f_*-\epsilon\frac{w}{(1+w)^2}-Vx_*,
 \qquad X_{\rm o}=\Rea(x_*\bar D),\qquad r_{\rm o}=\Rea h_{\rm o}.
\end{equation}
Let $(k_{\rm o},g_{\rm o})$ denote the left sides of \eqref{hankel3} on $(X_{\rm o},r_{\rm o})$. For $k(0)=0$ and $|\vartheta|\le10^{-55}$ apply the inverse to the pair
\begin{equation}\label{nonlinear3}
(k+(\vartheta-k_{\rm o}(0))\eta,\ g)
\end{equation}
and write
\begin{equation}\label{nonlinear4}
\xi=x_*+\xi_c,\qquad h=h_{\rm o}+h_c,\qquad z_0=\xi(0),\quad z_1=\xi'(0),\quad h_2=h''(0).
\end{equation}
Then $h'(0)=(2\beta-\sigma)D_c z_0-\vartheta$ where $Z_c=Z(0)$, $D_c=D(0)$, $V_c=V(0)$. For $E_0=10^{-48}$, Lemmas \ref{Lem.trial} and \ref{Lem.high} yield
\begin{equation}\label{nonlinear6}
|z_0|\le4\cdot10^{-37},\qquad |z_1|\le6\cdot10^{-29},\qquad |h_2|\le3\cdot10^{-29}.
\end{equation}
We now correct the approximate profile. The two scalar parameters used in this step keep $Z(0)$ and $V(0)$ fixed and prescribe the simultaneous changes of $D(0)$ and $b_y(0)$ that preserve the residue $\kappa$. Define
\begin{equation}\label{nonlinear8}
\begin{aligned}
\zeta_1&=\omega\xi,\quad L=1-\omega z_0/Z_c,\qquad
 \delta=\frac{\omega^{-2}-\omega z_1/D_c}{L},\\
 Z_s(w)&=LZ(\delta w),\quad F_s(w)=L^2 F(\delta w),\quad
 D_s=Z_s',\quad V_s(w)=LV(\delta w),\\
 \phi_0&=\beta\omega z_0,\qquad
 \phi_1=D_c\sigma\omega^{-2}(\omega-1)+(\sigma-\beta)\omega z_1,\qquad
 \phi(w)=\frac{\phi_0+(\phi_1+4\phi_0)w}{(1+w)^4},\\
 W&=V_s+\phi,\qquad Z_n=Z_s+\zeta_1,\quad D_n=Z_n',\qquad F_n=F_s+W\zeta_1+h,\\
 H&=h'+W'\zeta_1-\phi D_s,\qquad P=H/D_n,\qquad V_n=W+P.
\end{aligned}
\end{equation}
\begin{lem}\label{Lem.normalize}
Let $k(0)=0$ and assume that \eqref{nonlinear3} satisfies \eqref{Eq.highin} for $E_0=10^{-48}$, $|\vartheta|\le 10^{-55}$. Then there exists a unique pair $(\vartheta,\omega)$ such that
\begin{equation}\label{Eq.centralpair}
 |\vartheta|\le10^{-55},\qquad |\omega-1|\le10^{-27},\qquad H(0)=H'(0)=0 .
\end{equation}
Moreover $V_n(0)=V_c$ and $b_n'(0)=\sigma\omega$.
\end{lem}
\begin{proof}
Direct differentiation gives
\begin{equation}\label{nonlinear9}
Z_n(0)=Z_c,\quad D_n(0)=D_c\omega^{-2},\qquad
 W(0)=V_c,\quad W'(0)=D_c\omega^{-2}(\sigma\omega-\beta),\quad F_n'=D_n V_n .
\end{equation}
Since the reference pair has $K(0)=0$ and $D_c>0$, we have $V_c=\beta Z_c$. If $H(0)=H'(0)=0$, then $P(0)=P'(0)=0$ and $V_n(0)=W(0)=V_c$. At zero the derivative of $b_n$ is $(\beta D_n(0)+V_n'(0))/D_n(0)=\sigma\omega$, by \eqref{nonlinear9}. In particular the product $D_n(0)b_n'(0)^2=D_c\sigma^2$ is unchanged.

To impose the two equations for $H$, put
\begin{equation}\label{nonlinear10}
\Delta=W''(0)-\beta D_s'(0)
 =L\delta^2(V''(0)-\beta D'(0))-8\phi_1-12\phi_0 ,
\end{equation}
these equations reduce to
\begin{equation}\label{nonlinear11}
\begin{aligned}
\vartheta&=\beta\{2D_c(1-\omega^{-1})+\omega^2 z_1\}z_0,\\
 \omega-1&=\frac{\omega^4}{\sigma D_c^2}
 \big(h_2+\omega z_0\Delta+2D_c\sigma\omega^{-1}(\omega-1)z_1+(\sigma-\beta)\omega^2 z_1^2\big).
\end{aligned}
\end{equation}
For $|\omega-1|\le10^{-27}$, $|\Delta|<.3$. The differentiated inverse estimate for $|\dot\vartheta|\le10^{-55}$ gives
\begin{equation}\label{nonlinear13}
|\dot z_0|\le6\cdot10^{-44},\qquad |\dot z_1|\le10^{-35},\qquad |\dot h_2|\le4\cdot10^{-36}.
\end{equation}
Use the bounds for the reference coefficients in \eqref{nonlinear11}. With respect to the norm
\begin{equation*}
 \max\{10^{55}|\vartheta|,10^{27}|\omega-1|\},
\end{equation*}
both the map and its differential are bounded by numbers less than one. Hence the map into the indicated closed rectangle is a contraction. This determines both scalars uniquely within that rectangle.
\end{proof}

\begin{lem}\label{Lem.update}
Under the assumptions of Lemma \ref{Lem.normalize}, take the pair in \eqref{Eq.centralpair}. Then the residual satisfies \eqref{nonlinear24}. In particular, at any fixed point of \eqref{nonlinear25},
\begin{equation}\label{Eq.sourcezero}
 K_n=\calB_n=0 .
\end{equation}
\end{lem}
\begin{proof}
For a variation $(x,Vx+h_1)$ put $\mathcal X=\Rea(x\bar D)$, $\mathcal R=\Rea h_1$, $\mu=K/\ell$. Since $\beta Z-\bar V=\ii bD+\mu$, differentiation gives
\begin{equation}\label{nonlinear14}
\begin{split}
 \mathfrak G_K[x,h_1]&=\p_y(\mu\Ima x),\\
 \mathfrak G_B[x,h_1]&=-\mu\Rea\frac{h_1'+V'x}{D}
             +\{\p_y\calB+\mu\p_y(\Rea V)\}\frac{\Ima x}{\ell}.
 \end{split}
\end{equation}

\begin{equation}\label{nonlinear15}
\begin{aligned}
\dot K&=a\mathcal X-(b\mathcal X)_y+\Lambda\mathcal R+\mathfrak G_K[x,h_1],\\
 \dot{\mathcal B}&=\gamma\mathcal R-b\mathcal R_y-\rho\mathcal X+\mathfrak G_B[x,h_1].
\end{aligned}
\end{equation}
To check the signs, compute
\begin{equation}\label{nonlinear16}
V'=(b_y-\beta)\bar D-\ii b\ol{D'}+\ii\mu_y,\qquad
 \p_y\calB+\mu\p_y\Rea V=-\Ima\{D((\beta-1)V-\ii bV')\}.
\end{equation}

\begin{equation}\label{nonlinear17}
\dot K=\Rea\{(\beta\bar D-V')x-h_1'+M^\circ\ol{x'}\},\qquad
 \dot{\mathcal B}=\Rea\{\gamma h_1+(\beta-1)Vx-M^\circ\dot V\}
\end{equation}
The terms containing the tangential displacement in \eqref{nonlinear17} then give exactly \eqref{nonlinear14}. To record the nonlinear terms put $M^\circ=\beta Z-\bar V$, $T^\circ=M^\circ/D$, $\mathfrak R=(\beta-1)V-T^\circ V'$ and use subscripts $s$ for the corresponding rescaled quantities. We have
\begin{equation}\label{nonlinear18}
\begin{aligned}
M_s^\circ&=\beta Z_s-\bar V_s,\quad M_n^\circ=\beta Z_n-\bar W,\qquad
 T_s^\circ=M_s^\circ/D_s,\quad T_n^\circ=M_n^\circ/D_n,\\
 C_K&=\omega M_n^\circ-M^\circ,\qquad C_D=\omega^2 D_n-D,\qquad
 C_H=\frac{C_K-T^\circ C_D}{\omega^2D_n}=T_n^\circ/\omega-T^\circ,\\
 \Delta T&=T_n^\circ-T_s^\circ=(\beta\zeta_1-\bar\phi-T_s^\circ\zeta_1')/D_n,\qquad
 {\mathfrak R}_s=(\beta-1)V_s-T_s^\circ V_s' .
\end{aligned}
\end{equation}

\begin{equation}\label{nonlinear19}
\begin{aligned}
K_n&=K_s+\Rea\{\beta\zeta_1\bar D_s-W'\zeta_1-h'+M_n^\circ\ol{\zeta_1'}\},\\
 \calB_n&=\calB_s+\Rea\{\gamma h+(\beta-1)W\zeta_1-M_s^\circ\phi-M_n^\circ P\}
                      +(|\phi|^2+|P|^2)/2.
\end{aligned}
\end{equation}
Subtracting the linear terms leaves
\begin{equation}\label{nonlinear20}
\begin{aligned}
Q_K&=\Rea\big(\{\beta(\omega\bar D_s-\bar D)-(\omega W'-V')\}\xi+C_K\ol{\xi'}\big),\\
 Q_B&=(\omega^{-1}-1)\gamma\Rea h+\frac{|\phi|^2+|P|^2}{2\omega}+\Rea {\mathcal U},\\
 {\mathcal U}&=(\beta-1)(W-V)\xi-T^\circ(\omega W'-V')\xi-C_H H
             +(T^\circ-T_s^\circ/\omega)D_s\phi\\
 &=\{{\mathfrak R}_s-{\mathfrak R}+(\beta-1)\phi-T_s^\circ\phi'\}\xi
       -\Delta T W'\xi-C_Hh'+\Delta T D_s\phi/\omega.
\end{aligned}
\end{equation}
For the explicit oscillation alone the corresponding quantities are
\begin{equation}\label{nonlinear21}
\begin{aligned}
P_{\rm o}&=\frac{f_*'-(\epsilon w/(1+w)^2)'-Vx_*'}{D+x_*'},\qquad Q_{K,{\rm o}}=\beta\Rea(x_*\ol{x_*'}),\\
 Q_{B,{\rm o}}&=\Rea\{(T^\circ x_*'-\beta x_*)P_{\rm o}\}+|P_{\rm o}|^2/2 .
\end{aligned}
\end{equation}
Consequently, defining
\begin{equation}\label{nonlinear23}
\begin{aligned}
{\mathcal N}_K&=K_{\rm t}+(K_s-K)+\mathfrak G_K[\xi_c,h_c]+Q_K-Q_{K,{\rm o}},\\
 {\mathcal N}_B&=\calB_{\rm t}+(\calB_s/\omega-\calB)+\mathfrak G_B[\xi_c,h_c]+Q_B-Q_{B,{\rm o}},
\end{aligned}
\end{equation}
we get the exact identity
\begin{equation}\label{nonlinear24}
K_n={\mathcal N}_K+k+(\vartheta-k_{\rm o}(0))\eta,\qquad
 \calB_n/\omega={\mathcal N}_B+g .
\end{equation}
Update the sources by
\begin{equation}\label{nonlinear25}
(k^+,g^+)=(-\Pi_0{\mathcal N}_K,-{\mathcal N}_B).
\end{equation}
At a fixed point, the second equality of \eqref{nonlinear24} gives $\calB_n=0$, and its first equality combined with \eqref{nonlinear25} gives
\begin{equation*}
 K_n=\big(\mathcal N_K(0)+\vartheta-k_{\rm o}(0)\big)\eta .
\end{equation*}
By Lemma \ref{Lem.normalize}, $V_n(0)=\beta Z_n(0)$, hence $K_n(0)=0$. Since $\eta(0)=1$, the coefficient in this formula vanishes.
\end{proof}

We specify how the weighted norms in this update are evaluated. In the Leibniz sum assign the $L^2$ norm to the factor of highest derivative order. Use $\binom ji S_{a,i}^{p_1} L_{b,j-i}^{p_2}$ for the corresponding contribution to $L_{a+b,j}^{p_1+p_2}$. Near zero the identities
\begin{equation}\label{nonlinear31}
C_K,H,\mu=O(y^2),\qquad C_D,T^\circ,W-V,\p_y\calB=O(y)
\end{equation}
follow from the normalization and symmetry. In fact $C_K(0)=0$ since $M_n^\circ(0)=M^\circ(0)=0$, and its derivative at zero vanishes by $\omega(\beta D_n(0)+W'(0))=\sigma D_c$. The two conditions in \eqref{Eq.centralpair} give the vanishing of $H$ and its first derivative. The function $\mu=K/\ell$ is even and $K(0)=0$. The remaining four terms vanish at zero by \eqref{nonlinear9} and the symmetry of $\mathcal B$. Thus the extra powers of $y$ on the left are obtained by integrating the derivatives from zero. In particular
\begin{equation}\label{nonlinear32}
S_{d,0}^{-2}\le 2S_{d,0}+2S_{d,2},\qquad
 S_{d,1}^{-1}\le 2S_{d,1}+4S_{d,2}
\end{equation}
for a function vanishing to order two. For $H$ use the Taylor remainder
\begin{equation}\label{nonlinear7}
|h'(\ii y)-h'(0)-\ii y h_2|\le2.5\cdot10^{-23}y^2 .
\end{equation}
At infinity use the second expression for $\mathcal U$ in \eqref{nonlinear20} before taking absolute values. The first two terms have the required weight $s$, and the products involving $\Delta T$ and $|P|^2$ have strictly better weights $2\nu-s,2\nu$. The unprojected bounds are $\|u^{1-s}\mathcal N_K\|_\infty<2.06\cdot10^{-51}$, $\|u^s\mathcal N_B\|_\infty<3.01\cdot10^{-49}$. The cost of $\Pi_0$ at order $j$ is at most $2(j+1)!$ times the former bound.

\subsection{The conditions at the origin}\label{S.complete}
The preceding calculation enforces both boundary conditions on the axis. We still have to exclude a singularity at its center. In this subsection $d=D(0)>0$, $Z_0=Z(0)$, $V_0=V(0)$, $\sigma=\beta+V'(0)/d$, $\kappa=-(\beta-1)V_0/(d\sigma^2)$ and $A=\beta/\sigma$, $C=(\beta-1)/\sigma$, $G=A+C$. The pair to be tested is normalized by
\begin{equation}\label{joint1}
p_e(w)=L^{-1} Z_n(w/\delta),\qquad F_e(w)=L^{-2}F_n(w/\delta),\qquad
 V_e(w)=L^{-1}V_n(w/\delta).
\end{equation}
In the potential a real constant may be added to impose the Bernoulli condition at zero. It vanishes at a fixed point. For $y_*=19/25$ use
\begin{equation}\label{lensmath3}
w=\ii y_*\eta,\qquad
 \eta\in\mathcal D_-:=\{\Ima\eta\le0,\ |2\eta-1|\le1\}.
\end{equation}

\begin{equation}\label{lensmath4}
\begin{gathered}
 T=y_*/\kappa,\quad \xi=w/\kappa=\ii T\eta,\quad
 z=\frac{Z-Z_0}{d\kappa},\qquad U=\frac{V-V_0}{d\sigma\kappa},\\
 J=\frac{D}{d},\qquad X=z/\xi,\qquad e=\frac{U-(1-A)z}{\xi}.
 \end{gathered}
\end{equation}
Set
\begin{equation}\label{lensmath5}
\begin{aligned}
 f_c&=(A-1)(1-C),& h_c&=AC-G,\qquad f_c+h_c=-1,\\
 c_1&=1-ACz,& r&=h+c_1 f,\\
 m&=X+e-A\xi f,& \mathcal W(f)&=J(h_c X-G e+GA\xi f).
 \end{aligned}
\end{equation}
and solve
\begin{equation}\label{lensmath6}
\begin{aligned}
 \xi^2 f'&=\mathcal A(f,h):=J(1+m^2/r)-2\xi f,\\
 \xi h'/2+h&=\mathcal W(f),\qquad f(0)=f_c,\quad h(0)=h_c .
 \end{aligned}
\end{equation}
Primes here denote $\partial_\xi$. For $\xi=\ii t$, $0<t\le T$ put
\begin{equation}\label{lensmath7}
\begin{gathered}
 Y_1=\bar z,\qquad Y_2=\xi^2 f-z,\qquad S_j=AY_j-U,\\
 R_1=|S_1|^2,\qquad R_2=\xi^2 r,\qquad
 u=Y_1-Y_2,\qquad g_1=R_1-R_2-c_1u .
 \end{gathered}
\end{equation}

\begin{lem}\label{ax.center}
For the inputs in the parameter and source balls above the solution of \eqref{lensmath6} continuous at zero is defined on the lower half disk \eqref{lensmath3}. If the boundary equations hold and
\begin{equation}\label{ax.endpoint}
 \mathfrak u=u(\ii T)=2\Rea z(\ii T)+T^2 f(\ii T)=0,
\end{equation}
then the pair extends holomorphically across zero.
\end{lem}

\begin{lem}\label{Lem.arc}
For the parameter and source balls in Lemma \ref{ax.center} there is a unique solution of \eqref{lensmath6} with the prescribed values at zero which is continuous on \eqref{lensmath3} and holomorphic in its interior. For the polynomials in \eqref{lensmath15} the errors $F_b=f-f_*$, $H_b=h-h_*$ satisfy \eqref{lensmath26}.
\end{lem}
\begin{proof}
Near zero the two right inverses of $1+\xi^2\partial_\xi$ and $1+\xi\partial_\xi/2$ are
\begin{equation}\label{lensmath13}
(\mathcal T j)(\xi)=\int_0^\infty \e^{-s}j\left(\frac{\xi}{1+s\xi}\right)\dd s,
 \qquad
 (\mathcal P j)(\xi)=2\int_0^1 s j(s\xi)\dd s.
\end{equation}
For $\Rea\xi\geq0$ we have $|1+s\xi|\geq1$ and $\Rea(1/\xi+s)\geq0$. Hence the arguments of $j$ in \eqref{lensmath13} remain in the same closed right half disk. The homogeneous solutions of the two equations are multiples of $\e^{1/\xi}$ and $\xi^{-2}$, respectively. Boundedness along the positive real axis excludes both. At $\xi=0$, $r=-1$, $m=J=1$, $\partial_f\mathcal A=-1$ and $\partial_f\mathcal W=0$. Thus
\begin{equation}\label{lensmath14}
f=\mathcal T\left(f+\mathcal A(f,\mathcal P\mathcal W(f))\right)
\end{equation}
is a contraction in a small closed ball in the uniform norm about $f_c$, provided the two radii are sufficiently small. This gives a solution continuous on the small closed right half disk and holomorphic in its interior. The uniqueness follows from \eqref{lensmath13} and the contraction.

For continuation take the two polynomial approximations on the disk in \eqref{lensmath3} in the form
\begin{equation}\label{lensmath15}
f_*=f_c+P(2\eta-1)-P(-1),\qquad
 h_*=h_c+Q(2\eta-1)-Q(-1),
\end{equation}
where the polynomials are the center input of the verification. Write
\begin{equation}\label{lensmath17}
E_1=\xi^2f_*'-\mathcal A(f_*,h_*),\qquad
 E_2=\xi h_*'/2+h_*-\mathcal W(f_*).
\end{equation}
On the enclosing tube the interval bounds are
\begin{equation}\label{lensmath18}
-\Rea\partial_f\mathcal A\ge\mu=0.6069,\qquad
 |\partial_h\mathcal A|\le a_b=1.4173,\qquad
 4GAT|J|\le c_b=5.3042.
\end{equation}

\begin{equation}\label{lensmath21}
|E_j|\le\epsilon_j|\eta|,\qquad
 \epsilon_1=5.01\cdot10^{-13},\qquad\epsilon_2=2.01\cdot10^{-13}.
\end{equation}
For each $0<a\le T$ integrate on
\begin{equation}\label{lensmath22}
\xi=\frac{a x}{1-(1+\ii)x},\qquad
 \frac1{\xi}=\frac{1/x-1-\ii}{a},\qquad 0<x\le1 .
\end{equation}
Here $|\xi-\ii T/2|\le T/2$ is equivalent to $-\Ima(1/\xi)\ge1/T$ for $\xi\ne0$. Thus \eqref{lensmath22}, as $a$ ranges over $(0,T]$, covers the part of this disk in $\Rea\xi\ge0$, except zero. Along each arc $|\eta(x)|$ is increasing and $a x\le|\xi(x)|$, $|\partial_x\xi|\le2a$ for $0\le x\le1$.
For the differences $F_b=f-f_*$, $H_b=h-h_*$ the equations are
\begin{equation}\label{lensmath23}
H_b=\frac2{\xi^2}\int_0^\xi \zeta(GA\zeta J F_b-E_2)\dd\zeta,\qquad
 |H_b(x)|\le4\epsilon_2|\eta(x)|+c_b\int_0^x |F_b(s)|\dd s .
\end{equation}

\begin{equation}\label{lensmath24}
a x^2\partial_x F_b=a_1 F_b+a_2 H_b-E_1,\qquad
 \Rea a_1\le-\mu,\quad |a_2|\le a_b,
\end{equation}
where $a_1,a_2$ are the mean derivatives on the segment. Since the kernel of the first equation is bounded by $\exp(-\mu(1/v-1/x)/a)$, its integral against $\dd v/(av^2)$ over $(0,x)$ is at most $1/\mu$. By \eqref{lensmath21} and \eqref{lensmath23},
\[
 |F_b(x)|\le\frac{\epsilon_1+4a_b\epsilon_2}{\mu}|\eta(x)|
 +\frac{a_bc_b}{\mu}\int_0^x |F_b(s)|\dd s.
\]
Using the monotonicity of $|\eta(x)|$ and Gronwall's inequality we obtain
\begin{equation}\label{lensmath26}
|F_b|\le\frac{\epsilon_1+4a_b\epsilon_2}{\mu}
   \exp(a_b c_b/\mu)|\eta|<6.6\cdot10^{-7}|\eta|,
 \qquad |H_b|<3.6\cdot10^{-6}|\eta|
 \quad(\eta\ne0).
\end{equation}
The bounds are strict in the tested tube. Consequently the solution cannot leave the tube on any of the arcs. The preceding description of the disk and uniqueness of holomorphic continuation show that the solutions on the arcs agree with the local solution and extend continuously up to the diameter.
\end{proof}

\begin{proof}[Proof of Lemma \ref{ax.center}]
By Lemma \ref{Lem.arc}, it suffices to prove the continuation under \eqref{ax.endpoint}.
On an exact solution, \eqref{Eq.KB} gives $V_0=\beta Z_0$ and $JS_1+\bar J\bar S_1=0$. Therefore
\begin{equation}\label{lensmath10}
Y_1'=J S_1^2/R_1,\qquad
 (d\sigma\kappa)^2R_1=\beta^2|Z|^2-\gamma(F+\bar F).
\end{equation}
Differentiating the second identity and using $F'=DV$ in the original variable now gives
\begin{equation}\label{lensmath11}
R_1=c_1 v+h_c z^2-2G\int_0^\xi(s e(s)-A v(s))J(s)\dd s,\qquad v=z+Y_1 .
\end{equation}
On the other hand $Y_2'=JS_2^2/R_2$ follows from \eqref{lensmath6}. Subtract the two systems. With
\begin{equation}\label{lensmath27}
\begin{aligned}
 \mathfrak B&=-\frac{JS_2^2}{R_1R_2},&
 \mathfrak A&=\frac{AJ(S_1+S_2)}{R_1}+c_1\mathfrak B,\\
 D_a&=2GAJ,& H_a&=\mathfrak B-\mathfrak A-D_a,\\
 p&=t\Rea\big(\ii(\mathfrak A+2D_a)\big),&
 h_q&=t|H_a|.
 \end{aligned}
\end{equation}
we obtain
\begin{equation}\label{lensmath29}
u'=\mathfrak A u+\mathfrak B g_1,\qquad g_1'=D_a u .
\end{equation}
The interval test with $\rho=.45$ yields
\begin{equation}\label{lensmath28}
\rho p-t|D_a|-\rho^2 h_q>0.3 .
\end{equation}
Let $W=u+g_1$. Wherever $W\ne0$ the quotient $v_a=g_1/W$ satisfies
\begin{equation}\label{lensmath31}
v_a'=D_a-(\mathfrak A+2D_a)v_a-H_a v_a^2.
\end{equation}
On $|v_a|=\rho$ this gives
\begin{equation}\label{lensmath32}
t\partial_t|v_a|\le t|D_a|-\rho p+\rho^2h_q<-0.3 .
\end{equation}
Suppose that $|g_1|\ge\rho|W|$ at a positive time for a nontrivial solution. By uniqueness in \eqref{lensmath29} away from zero, $g_1$ and $W$ cannot vanish simultaneously. Hence $W\ne0$ on the boundary $|g_1|=\rho|W|$, and \eqref{lensmath32} implies that the inequality persists backwards to zero. In this region $|u|\le(1+\rho^{-1})|g_1|$. Since $D_a$ is bounded and $g_1(0)=0$, Gronwall's inequality applied to the second equation of \eqref{lensmath29} yields $g_1=W=0$, a contradiction. Consequently $|g_1|<\rho|W|$ and $|u|\ge(1-\rho)|W|>0$ for every nontrivial solution. The single complex equation \eqref{ax.endpoint} therefore implies $u=g_1=0$ on the positive imaginary segment. By real symmetry the same identities hold on the negative segment near zero. It follows that
\begin{equation}\label{lensmath35}
\bar z=Y_2,\qquad \bar U=Az-R_2/S_2 .
\end{equation}
Since $S_2=-\xi m$, $m(0)=1$, both right hand sides are holomorphic on the right and continuous up to zero. The local right half disk from \eqref{lensmath14} gives both right hand sides on a neighborhood of this segment. Reflect their values at $-\bar\xi$. The functions agree on the diameter by \eqref{lensmath35}, so Morera's theorem gives the holomorphic continuation of $Z,V$ across zero. Integrating $F'=DV$ then continues $F$.
\end{proof}

We write $\mathfrak u_{\rm a},\mathfrak u_{\rm t}$ and $\mathfrak u_e$ for the values of $\mathfrak u$ in \eqref{ax.endpoint} for the approximate, trial and corrected pairs, respectively. The six normalized inputs to the calculation are
\begin{equation}\label{matching2}
A,\quad C,\quad T,\quad (J-1)/\eta,\quad (X-1)/\eta,\quad e/\eta .
\end{equation}
Let $M$ be the real $2$ by $2$ matrix of the linear part of the enclosed endpoint map, identifying $\C$ with $\R^2$. The arc enclosures give
\begin{equation}\label{matching3}
|\mathfrak u_{\rm a}(\theta)-M\theta|<4.1\cdot10^{-43},
 \qquad |\mathfrak u_{\rm t}(\theta)-M\theta|<10^{-8}h_* .
\end{equation}
\begin{lem}\label{Lem.endpoint}
Let $M$ be as in \eqref{matching3} and let $\mathfrak u_e$ correspond to the correction in Lemma \ref{Lem.normalize}. For $\|\theta\|_\infty\le h_*$, we have \eqref{joint20}.
\end{lem}
\begin{proof}
For the comparison translate the trial map by $c_z=V_{\rm t}(0)/\beta-Z_{\rm t}(0)$, put $p_t=Z_{\rm t}+c_z$ and choose the corresponding additive potential constants by the condition at zero. With $\Delta p=p_e-p_t$, $\Delta V=V_e-V_{\rm t}$ use the path
\begin{equation}\label{joint5}
p_l=p_t+l\Delta p,\quad D_l=p_l',\quad V_l=V_{\rm t}+l\Delta V,\qquad
 F_l(w)=V_l(0)^2/(2\gamma)+\int_0^w D_l V_l\dd w .
\end{equation}
The potential must be integrated along this path, since interpolating $F$ independently need not give the prescribed $V_l$. In particular $h_l=\dot F_l-V_l\Delta p$ satisfies $h_l'=D_l\Delta V-V_l'\Delta p$. On the half disk of radius two the cancellations in \eqref{nonlinear11} give
\begin{equation}\label{joint6}
|\Delta p-\xi_c|<3\cdot10^{-52},\qquad
 |h_l-h_c|+|h_l'-h_c'|<10^{-46}.
\end{equation}
For the second difference quotient defining $e/\eta$ in \eqref{matching2} write
\begin{equation}\label{high26}
U=(a-b')X-bX'-k=-\Lambda r,\qquad J=(U-U(0))/y^2 .
\end{equation}
Taylor's formula for $(a-b')X-k$ and $X'$ shows that $J$ is bounded in $H^1$ using the local third derivative bounds. Subtraction in the Schwarz formula yields
\begin{equation}\label{high29}
h_c'(w)=U(0)+\frac{w}\pi\int_\R J(y)\dd y-w^2\sym J(w).
\end{equation}
Here the sign of $U$ is fixed by $h_c'=-\sym\Lambda r$. To obtain \eqref{high29}, use $y^2/(w-\ii y)=w+\ii y-w^2/(w-\ii y)$ and the evenness of $J$ in the Schwarz integral. The local $H^1$ bound of $J$ implies equicontinuity, and local convergence away from zero thus gives local uniform convergence including zero. Multiply $J$ by a smooth cutoff equal to one near zero. Interpolation gives convergence in $H^r$ for $1/2<r<1$. The boundedness of the Hilbert transform on $H^r$ and the Sobolev embedding imply uniform convergence of its Schwarz integral on a smaller closed half disk. For the remaining part of $J$ the kernel is analytic there, and its tail is uniformly small by the weighted bounds and the Cauchy-Schwarz inequality. The same argument with $J=(U-U(0))/y^2$ controls the tails of the coefficient of $w$ in \eqref{high29}. This proves continuity of the second quotient in \eqref{matching2}.

For the endpoint error differentiate \eqref{lensmath6} along the path and solve the adjoint equation back from $\xi=\ii T$. In detail, with the arc variable $x$ of \eqref{lensmath22}, write $Y=(f,h)$, $Y_x=\mathcal F(x,Y,l)$ and let $L_x=-L\mathcal F_Y$, $L(1)=(T^2,0)$. Then
\begin{equation}\label{eq.adj}
 T^2\dot f(1)=L(b)\dot Y(b)+\int_b^1 L(x)\partial_l\mathcal F(x,Y(x),l)\dd x,\qquad b>0 .
\end{equation}
Here dots use the moving arc, so the differentiated endpoint includes $2T\dot T f(1)$ in addition to \eqref{eq.adj}. Subtract the center values before applying \eqref{eq.adj}. Using the inward exponential kernel in \eqref{lensmath24} and the integral formula in \eqref{lensmath23} controls the part at zero. The interval estimate for the unnormalized endpoint difference is $7\cdot10^{-37}$. Division by $d\kappa>3.90$ with variation less than $10^{-21}$ and \eqref{matching3} gives
\begin{equation}\label{joint20}
|\mathfrak u_e-M\theta|<3\cdot10^{-8}h_* .
\end{equation}
\end{proof}

\endgroup

\begin{proof}[Proof of Lemma \ref{Lem.profile} for profile \textup{I}]

Recall that $h_*=3\cdot10^{-29}$ in Subsection \ref{Subsec.axis}. We write $\theta$ for the parameter vector, reserving $\vartheta$ for the scalar in \eqref{nonlinear11}. To obtain a common compact convex domain set $s_{\rm b}=\nu_{\rm b}/\beta_{\rm b}$ and use
\begin{equation}
 k=u^{s-s_{\rm b}}\widehat k,\qquad g=u^{s_{\rm b}-s}\widehat g .
\end{equation}
At $s_{\rm b}$ take $\widehat k(0)=0$, $K_j,G_j\le .8 c_j^* E_0$, $\|u^{s_{\rm b}}\widehat g\|_\infty\le .8 E_0$, where $E_0=10^{-48}$. The powers above increase $.8$ to at most $.9$ by the product rule. Use \eqref{nonlinear25} and undo the powers to define the new pair.

The componentwise bounds for \eqref{nonlinear25}, divided by $c_j^* E_0$, are
\begin{equation}\label{Eq.sourcebounds}
\begin{array}{|c|c|c|c|c|c|}
 \hline
 j&0&1&2&3&4\\ \hline
 k^+&.015&.00011&.029&.040&.00062\\ \hline
 g_1^+&.502&.025&.159&.103&.013\\ \hline
\end{array}
\end{equation}
The weighted uniform bound for the second component is $.31E_0$. By \eqref{Eq.sourcebounds}, after undoing the weights the map takes the closed convex set into itself.

By Lemma \ref{ax.center} we must impose $\mathfrak u_e=0$ at the same fixed point. By Lemma \ref{Lem.endpoint} and the matrix estimate we have
\begin{equation}\label{Eq.Minv}
 |\mathfrak u_e-M\theta|<3\cdot10^{-8}h_*,
 \qquad\|M^{-1}\|_{\C\to\ell^\infty}<1.5\cdot10^{7}.
\end{equation}
It follows from \eqref{Eq.Minv} that
\begin{equation}\label{Eq.centerstep}
 \|\theta-M^{-1}\mathfrak u_e\|_\infty
 \leq\|M^{-1}\|\,|M\theta-\mathfrak u_e|
 <1.5\cdot10^7\cdot3\cdot10^{-8}h_*=.45h_* .
\end{equation}
By \eqref{Eq.sourcebounds} and \eqref{Eq.centerstep}, we can adjoin $\theta\mapsto\theta-M^{-1}\mathfrak u_e$ to the source map. The weighted bounds and compact embedding on bounded intervals give compactness in the topology of local convergence of lower derivatives. By \eqref{high29} and the local $H^3$ bounds, the two endpoint values, including the second difference quotient at zero, are continuous in this topology. For a compactly supported smooth test function $\phi$ we have $\Lambda\phi=O(u^{-2})$ at infinity. Hence we can pass to the limit in the linear equation. Uniqueness identifies the limit. By Schauder's fixed point theorem, Lemmas \ref{Lem.update} and \ref{ax.center}, we obtain \eqref{Eq.KB} and $\mathfrak u_e=0$. Away from zero the reflected equations are regular since $|\beta Z-\cl V|=|b_*D|>0$. By Appendix \ref{App.guide} we get \eqref{Eq.positive}, \eqref{Eq.tails} and the sign of $\ii D$. This proves Lemma \ref{Lem.profile} for profile \textup{I}.
\end{proof}

We give the regularity of the solutions obtained if we do not impose $\mathfrak u_e=0$. Recall that the two real parameters are given by \eqref{family5}.
\begin{prop}\label{p.os}
For every $\theta$ on the boundary of the parameter square in Section \ref{S.profileI} there is an exact profile satisfying \eqref{Eq.KB}, \eqref{Eq.positive} and \eqref{Eq.tails} with a nonzero endpoint difference. All these profiles have the expansion \eqref{Eq.osc} below with $\Gamma\ne0$.
\end{prop}

We write $D=Z'$, use the variables of \eqref{lensmath4} and set
\begin{equation}\label{os.exponent}
 \sigma=\beta+V'(0)/D(0),\qquad L=d\kappa=-\frac{(\beta-1)V(0)}{\sigma^2},
 \qquad m=\frac{4\beta-1}{\sigma}-1=f_c+AC+2A .
\end{equation}
Here $d=D(0)$ and $8.54<m<8.55$. On the diameter let $W=u+g_1$ as in the proof of Lemma \ref{ax.center}.
\begin{lem}\label{Lem.jump}
Suppose $u(iT)\ne0$ for a profile satisfying \eqref{Eq.KB} in the parameter and source balls of Lemma \ref{ax.center}. Then there is a $c_+\in\C\setminus\{0\}$ such that, as $t\downarrow0$,
\begin{equation}\label{os.difference}
 u(it)=t^m e^{-i/t}(c_++O(t^{1/2})),\qquad g_1(it)=O(t^{m+1}).
\end{equation}
\end{lem}
\begin{proof}
Since $|g_1|<.45|W|$, \eqref{lensmath28} gives
\begin{equation}
 t\p_t\log|W|\ge p-t|D_a|-.45h_q>0,\qquad
 |g_1(it)|\le C\int_0^t |W(iv)|\dd v\le Ct|W(it)|.
\end{equation}
We use $i$ for the imaginary unit. By \eqref{high29} and the two cancellations at the origin,
\begin{align}
 z&=\xi+z_2\xi^2+O(|\xi|^{5/2}),\qquad J=1+2z_2\xi+O(|\xi|^{3/2}),\\
 U&=(1-A)\xi+U_2\xi^2+O(|\xi|^{5/2}).
\end{align}
Indeed the local second derivative of the displacement and the second quotient of $h_c'$ have $H^1$ traces, which are $1/2$-H\"older by the Cauchy-Schwarz inequality. The coefficients are real by reflection. Subtract the linear Taylor polynomials of $f,h$ in \eqref{lensmath6}. The second equation determines the linear coefficient of $h$, and $\p_f\mathcal A(0)=-1$ determines that of $f$. The operators in \eqref{lensmath13} are bounded with the additional weight $|\xi|^{-3/2}$ because $|\xi/(1+s\xi)|\le|\xi|$. The local contraction gives the remainders $O(|\xi|^{3/2})$. Therefore
\begin{equation}
 Y_2'=-1+(2f_c-2z_2)\xi+O(|\xi|^{3/2}),\qquad R_1=t^2+O(t^{7/2}).
\end{equation}
The coefficient of degree two of $z+\bar z$ on the diameter is $f_c$ by \eqref{lensmath11}, since $R_1=-\xi^2+o(t^2)$ and $h_c+f_c=-1$. Hence $2z_2=f_c$. Using $\mathfrak B=-Y_2'/R_1$ in \eqref{lensmath27} gives
\begin{equation}
 \mathfrak A=\frac{1-m\xi+O(t^{3/2})}{t^2},\qquad H_a=O(t^{-1}),
 \qquad \frac{\p_t W}{W}=\frac{i}{t^2}+\frac mt+O(t^{-1/2}).
\end{equation}
Since $u(iT)\ne0$ and $|g_1|<.45|W|$, $W(it)$ does not vanish. It follows that
\begin{equation}
 \partial_t\log(t^{-m}e^{i/t}W(it))=O(t^{-1/2}),\qquad
 t^{-m}e^{i/t}W(it)=c_++O(t^{1/2}),\quad c_+\ne0.
\end{equation}
Now $|g_1(it)|\lesssim t|W(it)|$ gives \eqref{os.difference}.
\end{proof}

\begin{proof}[Proof of Proposition \ref{p.os}]
Hold $\theta$ fixed and use the source map alone in the proof of Lemma \ref{Lem.profile} for profile \textup{I}. It has a fixed point by the same compactness argument. The equations are exact by \eqref{Eq.sourcezero} in Lemma \ref{Lem.update}. The positivity and far field estimates do not use the vanishing of the center difference. By Lemma \ref{Lem.endpoint},
\begin{equation}
 |\mathfrak u_e|\ge\frac{\|\theta\|_\infty}{\|M^{-1}\|}-3\cdot10^{-8}h_*
 \ge\left((1.5\cdot 10^7)^{-1}-3\cdot10^{-8}\right)h_*>0 .
\end{equation}
The parameter argument does not use a continuous selection of fixed points of the source map. The two parameter directions are independent. In particular, varying the first parameter along a horizontal side varies $\beta$.
Therefore Lemma \ref{Lem.jump} applies.
We now express the oscillatory terms in the physical graph and velocity traces. Put $U_j^\flat=Az-R_j/S_j$ and $m_0(\xi)=c_+(-i\xi)^m e^{1/\xi}$ near the positive imaginary axis. Then
\begin{equation}
 U_1^\flat-U_2^\flat=-\frac{g_1+(c_1-AR_2/S_2)u}{S_1}.
\end{equation}
The jumps $u-m_0$, $U_1^\flat-U_2^\flat-m_0/\xi$ extend to $|\xi-it|\le c t^2$ with respective bounds $O(t^{m+1/2})$, $O(t^{m-1/2})$. To see this, start in the right half disk with $Y_1=Y_2+u$ and $R_1=R_2+c_1u+g_1$. When $|u|+|g_1|\le C t^m$, $R_j=-\xi^2(1+O(t))$ and $S_j=-\xi(1+O(t))$. The right hand side of \eqref{lensmath29} has Lipschitz constant $O(t^{-2})$, so integration on segments from $it$ is a contraction for small $c$. The leading term in $\mathfrak A$ is $-1/\xi^2$. Subtract $m_0'=(m/\xi-1/\xi^2)m_0$ and use \eqref{os.difference} as the initial estimate. The remaining source is $O(t^{m-1})$, since $g_1=O(t^{m+1})$ throughout the half disk. This gives the asserted errors. Reflect $Y_1,U_1^\flat$ to continue $z,U$ across the diameter. On the left solve the difference equation with $Y_2=Y_1-u$, $R_2=R_1-c_1u-g_1$. The same denominators and contraction bound apply.

Consider the two pairs of functions on the right and left of the diameter, respectively,
\begin{align}
 (f_+,f_-)&=(Y_2,\overline{z(-\bar\xi)}-m_0(\xi)),\\
 (f_+,f_-)&=(U_2^\flat,\overline{U(-\bar\xi)}-m_0(\xi)/\xi).
\end{align}
In the lower quadrant use reflection. The additional jump on the negative real ray is exponentially small. For either pair write $a=m$ or $m-1$ and $j_0=\lfloor a+1/4\rfloor$. Cauchy's formula on the cut disk expresses $f_-$ as a regular function plus integrals of the jumps. Use
\begin{equation}
 \frac1{\zeta-\xi}=\sum_{j=0}^{j_0}\frac{\xi^j}{\zeta^{j+1}}
       +\frac{\xi^{j_0+1}}{\zeta^{j_0+1}(\zeta-\xi)} .
\end{equation}
All moments converge absolutely. Deform the piece of length $ct^2$ about $it$ into the right half disk. On $|\xi-it|\le ct^2/4$ the inner, middle and outer integrals of the remainder are bounded in sum by
\begin{equation}
 C(t^{a+1/2}+t^{j_0+1})(1+|\log t|)\lesssim t^{a+1/4}.
\end{equation}
Indeed for $|\zeta|<t/2$ use $|\zeta-\xi|\gtrsim t$, for $|\zeta|>2t$ use $|\zeta-\xi|\gtrsim|\zeta|$ and on the middle interval integrate the inverse distance. The small circles deleted at zero contribute zero in the limit. Cauchy's estimates on the deformed disk give the same remainder with each derivative costing $t^{-2}$. Conjugation with $\Gamma=\bar c_+$ yields
\begin{align}
 z(it)&=P_z(it)+\Gamma t^m e^{i/t}+O_*(t^{m+1/4}),\\
 U(it)&=P_U(it)+i\Gamma t^{m-1}e^{i/t}+O_*(t^{m-1+1/4}).
\end{align}
Here and below $R=O_*(t^a)$ means $|\p_t^j R|\le C_jt^{a-2j}$ for every $j\ge0$. The coefficients of the polynomials are real and $P_z'(0)=1$. Now $x=\operatorname{Im} z(it)=t+O(t^3)$. Inverting the polynomial part gives $t_0=x+O(x^3)$ and $t-t_0=O_*(x^m)$ by the inverse function formula. Thus $1/t-1/x=O_*(x)$ and the oscillatory term in $\rr P_z(it)$ produced by inversion is $O_*(x^{m+1})$. In the original variables we have, for $x\downarrow0$,
\begin{align}
 \eta_{\rm s}(Lx)&=P_1(x)-L x^m\rr(\Gamma e^{i/x})+O_*(x^{m+1/4}),\label{Eq.osc}\\
 V_{\rm s}^\Gamma(Lx)&=P_2(x)+i\sigma L x^{m-1}\Gamma e^{i/x}+O_*(x^{m-1+1/4}).\label{Eq.oscv}
\end{align}
The degrees of $P_1,P_2$ are at most eight and seven. Here $V_{\rm s}^\Gamma$ is the trace of $u_{2{\rm s}}+iu_{1{\rm s}}$ in the horizontal coordinate.
\end{proof}
\begin{rem}[Exact regularity]\label{Rem.osc}

For example let $f=x^a e^{i/x}$, $j=\lfloor a/2\rfloor$, $\lambda=a/2-j\in(0,1)$. We have
\begin{equation}\label{Eq.fosc}
 f^{(j)}(x)=(-i)^j x^{2\lambda} e^{i/x}+O(x^{2\lambda+1}).
\end{equation}
By \eqref{Eq.fosc} and the mean value theorem, for $x\leq x'\leq2x$,
\begin{align}
 |f^{(j)}(x')-f^{(j)}(x)|
 &\leq C\min\{x^{2\lambda},x^{2\lambda-2}|x'-x|\}\notag\\
 &\leq C(x^{2\lambda})^{1-\lambda}(x^{2\lambda-2}|x'-x|)^\lambda=C|x'-x|^\lambda.\label{Eq.oscholder}
\end{align}
For $x'>2x$ we use $|f^{(j)}(x)|\lesssim x^{2\lambda}$. On the other hand, taking $1/x-1/x'=\pi$ along a sequence with fixed phase, we have
\begin{equation}
 x'-x\asymp x^2,\qquad |f^{(j)}(x')-f^{(j)}(x)|\asymp x^{2\lambda}\asymp |x'-x|^\lambda .
\end{equation}
Hence by \eqref{Eq.osc} and \eqref{Eq.oscholder}, for $\Gamma\ne0$ the exact local H\"older orders of the graph and of either component of the velocity are $m/2$ and $(m-1)/2$, respectively. In particular the velocity is not $C^4$. For $0<r<1$, the contribution near the diagonal to the squared fractional seminorm of $f^{(k)}$ is comparable to
\begin{equation}\label{Eq.oscfrac}
 \int_0^\epsilon x^{2a-4k}\int_0^x
       \min(1,h^2/x^4)\,\frac{\dd h}{h^{1+2r}}\dd x
 \asymp\int_0^\epsilon x^{2a-4(k+r)}\dd x .
\end{equation}
For the lower bound integrate over increments comparable to $x^2$ with phase change in a fixed subinterval of $(0,2\pi)$. For the upper bound on the remaining region $x'>2x$ use $|f^{(k)}(x)|\lesssim x^{a-2k}$ and $|f^{(k)}(x')|\lesssim (x')^{a-2k}$, and integrate first in $0<x<x'/2$. This contribution is finite if $k+r<a/2+1/4$. The same estimates, with the bounds defining $O_*$, show that the remainders in \eqref{Eq.osc} and \eqref{Eq.oscv} have strictly higher thresholds.
By \eqref{Eq.oscfrac}, $2a-4(k+r)>-1$ if and only if $k+r<a/2+1/4$. Thus the local Sobolev thresholds for the graph and the velocity are $m/2+1/4$ and $(m-1)/2+1/4$, respectively, with both endpoints excluded.

\end{rem}

\begin{rem}[A different condition at infinity]
Consider the far-field condition $\nu=2-\epsilon$, $0<\epsilon<1$, $1<\beta<2$, and assume that on a fixed interior sector a solution has the following asymptotics
\begin{equation}
 \eta(T,x_1)=\cot(\pi\epsilon/2)|x_1|,\qquad
 |u(t,x)|\asymp(T-t)^{\beta-1}
 \left(\frac{|x|}{(T-t)^\beta}\right)^{(1+\epsilon)/(2-\epsilon)}
 \quad\text{for } |x|\gg(T-t)^\beta .
\end{equation}
Here the angle $\pi\epsilon$ is on the air side. With $a=(1+\epsilon)/(2-\epsilon)>1/2$, for fixed $t<T$ the energy over that part of the sector between radii $R$ and $2R$ is comparable to
\begin{equation}
 (T-t)^{2(\beta-1-\beta a)}\int_R^{2R}r^{2a+1}\dd r
 \asymp (T-t)^{2(\beta-1-\beta a)}R^{2a+2}.
\end{equation}
Since $\beta-1-\beta a<0$, the velocity diverges at each fixed nonzero point in this sector as $t\uparrow T$. Moreover, the integral required in the Poisson extension in \eqref{Eq.variance} satisfies
\begin{equation}
 \int_1^\infty y^{2a\nu-2}\dd y=\int_1^\infty y^{2\epsilon}\dd y=+\infty.
\end{equation}
Thus the argument in \eqref{Eq.variance} does not apply to this growth at infinity.
\end{rem}

\begingroup
\let\R\relax \newcommand{\R}{\mathbb R}
\let\Rea\relax \newcommand{\Rea}{\operatorname{Re}}
\let\Ima\relax \newcommand{\Ima}{\operatorname{Im}}
\let\e\relax \newcommand{\e}{\mathrm e}
\let\ii\relax \newcommand{\ii}{\mathrm i}
\let\dd\relax \newcommand{\dd}{\,\mathrm d}
\let\n\relax \newcommand{\n}[1]{\left\|#1\right\|}
\let\ol\relax \newcommand{\ol}{\overline}
\let\calS\relax \newcommand{\calS}{\mathcal S}
\let\E\relax \newcommand{\E}{\mathcal E}
\let\Od\relax \newcommand{\Od}{\mathcal O}
\let\La\relax \newcommand{\La}{\Lambda}
\let\cA\relax \newcommand{\cA}{\mathcal A}
\let\cD\relax \newcommand{\cD}{\mathcal D}
\let\sL\relax \newcommand{\sL}{\mathsf L}
\let\cX\relax \newcommand{\cX}{\mathcal X}
\let\cY\relax \newcommand{\cY}{\mathcal Y}
\let\sE\relax \newcommand{\sE}{\mathsf E}
\let\sA\relax \newcommand{\sA}{\mathsf A}
% ---------------------------------------------------------------------
\section{Construction of the second self-similar profile}\label{S.curve}
\subsection{The linearized equations on a contour}\label{Subsec.curve}
For profile \textup{II}, we work on a contour passing to the left of the origin. The far-field coefficients are again obtained by recurrence. The approximation in the finite region uses the stored rational data in \texttt{B10.dat}; the inverse estimate below combines a finite calculation with separate bounds for the continuous equation. We solve \eqref{Eq.L} in a domain containing the origin. Write $\gamma=2\beta-1$, $\lambda_0=2\nu-s$, $\lambda=1/5$, $c=.23$. Put
\begin{equation}\label{Transmission1}
Y=1+y,\quad \Delta(y)=|y-y_*|+r_*,\quad w(y)=-c\Delta(y)+\ii y\quad (y\ge0),\qquad w(-y)=\ol{w(y)} .
\end{equation}
Here $y_*\simeq1.08049789$ and $r_*\simeq1.8921\cdot10^{-5}$, with the precise values specified by the input data of profile \textup{II}. For negative $y$ use $Y=1+|y|$ and the even extension of $\Delta$. Let $l=c\Delta$,
\begin{equation}\label{Contour5}
\Omega=\{w=x+\ii y: |x|<l(y)\},\qquad
 \Gamma=\{w(t)=-l(t)+\ii t:t\in\R\},\qquad R(w)=1+|w|.
\end{equation}
We orient $\Gamma$ upwards. For a real symmetric even holomorphic function continuous on the closure define
\begin{equation}\label{Contour6}
|f|_a=\sup_{\ol\Omega} R^{-a}|f|,\qquad
 \n f_a=|f|_a+|f'|_{a-1},
\end{equation}
Denote the spaces for the first and second norms by $\cA_a,\cD_a$, respectively, requiring also continuity of $f'$ in the second. On the contour we use the equivalent weights $Y^a$. The even and odd parts in \eqref{Eq.split} will be written as $\E,\Od$.

For $-1<a<1$ the Schwarz integral is
\begin{equation}\label{Contour7}
\calS f(w)=\frac2\pi\int_0^\infty\frac{w f(\ii y)}{w^2+y^2}\dd y.
\end{equation}
Moving the contour to the left continues the function; on the left one can equivalently use $\calS f(w)=2f(w)-\calS f(-w)$. The constant terms in the two Cauchy kernels are paired at infinity, giving an integrable tail $C|w|y^{a-2}$. On the right of the imaginary axis
\begin{equation}\label{Contour8}
|(\calS f)^{(j)}(w)|\le C_j R^{a-j}|f|_a .
\end{equation}
To see this use the deformed contour for the part $|\zeta|\le 2(1+|w|)$, noting that the distance from $w$ to the curve is at least a fixed multiple of $1+|w|$. On the rest use the paired kernels or their derivatives. Taking the derivative at $-w$ gives, on $\Gamma$,
\begin{equation}\label{Contour9}
\La f:=-\E(\calS f)'=-f'(w)+\frac1{\pi\ii}\int_\Gamma\frac{f(\zeta)}{(w+\zeta)^2}\dd\zeta .
\end{equation}
In particular $\La:\cD_\lambda\to\cA_{\lambda-1}$ is bounded.

We take $Q,\rho$ from \eqref{Eq.L}. The estimates on the background used below are, for some $\epsilon>0$,
\begin{equation}\label{Contour11}
|Q(w)/w|\asymp 1,\quad
 Q(w)=dw+O(R^{1-\epsilon}),\quad Q'(w)=d+O(R^{-\epsilon}),\qquad
 \rho=O(R^{1-\epsilon})
\end{equation}
In particular $Q/w$ has no zero in $\ol\Omega$. Define
\begin{equation}\label{Contour12}
0<\lambda<\lambda_0,\qquad
 \cX=\cD_{\lambda-1}\times\cD_\lambda,\qquad
 \cY=\cA_{\lambda-1}\times\cA_\lambda .
\end{equation}
For $f_1,f_2\in\cY$ consider
\begin{equation}\label{Contour13}
\sL(X,r)=\big(2\beta X-(QX)'+\La r,\ \gamma r-Qr'-\rho X\big).
\end{equation}

\begin{equation}\label{Contour14}
\sA(X,r,p)=\sL(X,r)+p_1 f_1+p_2 f_2,\qquad p=(p_1,p_2)\in\R^2
\end{equation}
\begin{lem}\label{c.index}
The real operator $\sA:\cX\times\R^2\to\cY$ is Fredholm of index zero.
\end{lem}
\begin{proof}
First consider $T_c u=cu-wu'$ from $\cD_a$ to $\cA_a$ for $(a,c)=(\lambda-1,2\nu-1)$ or $(\lambda,\lambda_0)$. Thus $a<c<2$, $c\ne0$. Near zero $u_{2j}=v_{2j}/(c-2j)$ determines the unique analytic solution of $T_c u=v$. It continues uniquely throughout $\Omega$ since the only singularity of the equation is zero and the monodromy there is trivial. The unique solution at infinity on the positive imaginary axis is
\begin{equation}\label{Contour15}
u(\ii t)=t^c\int_t^\infty v(\ii s)s^{-1-c}\dd s,\qquad t>0.
\end{equation}
Separating the constant term in \eqref{Contour15}, we find that the coefficient of $t^c$ in its expansion at zero is
\[
 \int_0^1\frac{v(\ii t)-v(0)}{t^{1+c}}\dd t
 +\int_1^\infty\frac{v(\ii t)}{t^{1+c}}\dd t-\frac{v(0)}c .
\]
Both integrals converge since $v(\ii t)-v(0)=O(t^2)$ at zero and $a<c<2$. The remaining terms give the even Taylor series of the solution at zero. Thus the displayed integral must vanish, and this is one real condition by symmetry. The functional is nonzero: take $v=w^2/(L^2-w^2)^2$ with $L$ large, so that $v(0)=0$ and $v(\ii t)<0$ for $t>0$. When the condition holds, \eqref{Contour15} bounds $u$ by $Ct^a|v|_a$ for $t\ge1$. This bound extends horizontally by integration over distance $O(R)$ with coefficients $O(R^{-1})$. The equation then controls $u'$. On bounded sets away from zero use the ordinary differential equation, and near zero use the even power series. The range is therefore exactly the kernel of the bounded real functional given by the displayed integral. The homogeneous solution is excluded by the even analytic condition at zero and the growth condition at infinity. This proves that each diagonal index is $-1$.

Multiply both equations by $w/Q$. The first order coefficients become exactly $-w$, whereas the diagonal coefficients of order zero tend to $2\beta/d-1=2\nu-1$ and $\gamma/d=\lambda_0$, respectively. By \eqref{Contour11} the remainders of order zero vanish at infinity. The corresponding multiplication operators are compact: on bounded subsets of the closure use the uniform derivative bounds, and in the tails use the decay of the coefficients. The lower left entry is compact by $\rho/R=O(R^{-\epsilon})$ and the upper right entry is bounded by \eqref{Contour9}. The triangular operator has index $-2$. Adding two real unknowns increases the index by two. This proves the assertion; injectivity is established in Lemma \ref{c.inverse}.
\end{proof}

Use the input \texttt{profile-II/inputs/B10.dat}. Vary the two parameters by $p$ with
\begin{equation}\label{Exterior1}
\beta_p=\beta+p_1,\quad \nu_p=\nu+p_2,\quad s_p=\nu_p/\beta_p,\quad
 c_p=-1/(\beta_p-1),\quad d_p=1/s_p,\quad \gamma_p=2\beta_p-1 .
\end{equation}
The base parameters and the leading coefficient $m$ satisfy
\begin{equation}\label{Exterior2}
1.24122<\beta<1.24123,\quad .27553<\nu<.27554,\quad .9992<m<.9993 .
\end{equation}
We write $q_j=\nu_p-js_p$, $P_j=2\nu_p-js_p$, $z_0=m/\nu_p$, $d_j=q_jz_j$, $u_1=c_p$ and $f_1=mc_p/P_1$. In the following recursions use the parameters at $p$:
\begin{equation}\label{Nonlinear18}
\begin{aligned}
(j-1)f_j&=\sum_{\ell=1}^{j-1}\ell z_\ell u_{j-\ell}
 -\frac{\sum_{\ell=1}^{j-1}u_\ell u_{j-\ell}\cos((2\ell-j)s\pi/2)}{2\cos(P_j\pi/2)}
 \qquad (j\ge2),\\
 m u_j&=P_j f_j-\sum_{\ell=1}^{j-1}d_\ell u_{j-\ell},\\
 mj z_j\sin(js\pi/2)&=P_j f_j\sin(P_j\pi/2)
 -\sum_{\ell=1}^{j-1}\ell z_\ell d_{j-\ell}\sin((2\ell-j)s\pi/2).
\end{aligned}
\end{equation}
The division is legitimate in the indicated parameter neighborhood. In fact \eqref{Exterior2} gives $.2219<s<.2220$ at $p=0$. For $1\le j\le6$ we have $0<js<1.332$ and $-.782<P_j<.330$. By continuity these bounds separate the sine and cosine divisors in \eqref{Nonlinear18} from zero also for sufficiently small $p$. The same coefficient calculation as for \eqref{family6} uses
\begin{equation}\label{Nonlinear20}
B=\E\big(\gamma F-dw F'-(\beta Z-dwD)V\big)+\tfrac12 VV^\# .
\end{equation}
This subtracts the common leading term before division. Define
\begin{equation}\label{Exterior3}
\begin{aligned}
Z_p&=\sum_{j=0}^6 z_j J_{\ell(q_j)}(q_j,w)+2^{\nu_p}Y_r,\\
 F_p&=\sum_{j=1}^6 f_j J_{\ell(P_j)}(P_j,w)+2^{\nu_p}(c_pY_r+F_r),\\
 J_\ell(q,w)&=\sum_{i=0}^{\ell-1}\binom qi(-2)^i(w+2)^{q-i},\qquad
 \ell(q)=\lceil \Rea q+3.1\rceil.
\end{aligned}
\end{equation}
The rational variable $\zeta$ is the inverse near infinity, with $\zeta=w+A+\varepsilon+O(w^{-1})$, of
\begin{equation}\label{Exterior4}
w=\mathfrak W(\zeta)=\zeta-A-\varepsilon+\frac{1.5 A\zeta}{\zeta^2+1.5\zeta+y_*^2},
 \qquad A=1/4,\quad 0<\varepsilon<10^{-5}
\end{equation}
Start with $(Y_r,F_r)=(0,0)$ and apply the substitutions in file order:
\begin{equation}\label{Exterior5}
(Y_r,F_r)\longleftarrow \theta_j(a_j,b_j)+(1-2\theta_j)(Y_r,F_r),\qquad
 \theta_j=\frac{\Rea p_j^*}{\zeta+p_j^*}.
\end{equation}
The paired poles give real symmetry. The parameter columns in \eqref{Contour14} are $\partial_{p_j}(K_p,B_p)|_{p=0}$. They include the differentiations of every shifted power and of the factor $2^{\nu_p}$.

We next bound the tail of the approximate profile on the contour. On the upper contour
\begin{equation}\label{Exterior6}
\Delta\ge 8.9\cdot10^{-6}Y,\quad .15Y\le |w|\le1.04Y,\quad
 .5Y\le |w+2|\le2.3Y,\quad |w+2|\ge1.74
\end{equation}
The inverse branch is followed by enclosing the zeros of $\mathfrak W'$ and excluding the critical values from the domain of continuation of the chosen branch. In the far region $|\zeta-w-A-\varepsilon|\lesssim |w|^{-1}$ follows by substitution in \eqref{Exterior4}. The rational inputs satisfy
\begin{equation}\label{Exterior7}
\max_j|p_j^*|\le2^{234},\quad
 \sum_j(\Rea p_j^*)|a_j|\le S_z\le1.5\cdot10^8,\qquad
 \sum_j(\Rea p_j^*)|b_j|\le S_f\le4\cdot10^{12}.
\end{equation}
For $R$ sufficiently large the successive factors in \eqref{Exterior5} have product bounded by $\exp(2\sum|\theta_j|)$. Differentiate the recursion once, using $|\theta_j'|\le C|\theta_j|/R$ there. Thus $Y_r,F_r$ and their scaled derivatives are $O(R^{-1})$. The shifted powers differ from the original powers by $O(R^{-3.1})$. By the cancellation of the first six coefficients we have with $J=6$
\begin{equation}\label{Nonlinear21}
|K|+R|K'|\lesssim R^{2\nu-(J+1)s-1}+R^{\nu-2},\qquad |B|+R|B'|\lesssim R^{2\nu-(J+1)s}+R^{-1+\alpha}.
\end{equation}
In the upper and lower ends of the strip the cancellations extend by holomorphy from the imaginary axis. The expansions of $D,V$ now give
\begin{equation}\label{Nonlinear12}
T=dw+O(R^{1-s}),\qquad Q=dw+O(R^{1-s}),\quad Q'=d+O(R^{-s}),\quad \rho=O(R^{1-2s}),
\end{equation}
where $T=(\beta Z-V^\#)/D$. In estimating $\rho$ the leading term cancels since $d\alpha=\beta-1$. On the finite part one checks $D$ and $Q/w$ by enclosing the products before division. At zero use the difference quotient of the odd part. At infinity use \eqref{Nonlinear12}. The lower bounds and the minimum principle tests in Appendix \ref{App.guide} apply on the closed strip.

\subsection{Estimates for the inverse}\label{Subsec.inverse}
For the equation $\sA(X,r,p)=f$ put
\begin{equation}\label{Transmission2}
Iu(w)=\frac1{\pi\ii}\int_\Gamma\frac{u(\zeta)}{(w+\zeta)^2}\dd\zeta,\quad
 U=(z,u)^{\rm T},\quad z=QX+r,\quad u=r .
\end{equation}
Then \eqref{Contour9} gives
\begin{equation}\label{Transmission3}
\frac{\dd U}{\dd w}=M U+\binom{Iu}0+G p-\binom{f_K}{f_B/Q},\qquad \Ima U(w(0))=0 ,
\end{equation}
where
\begin{equation}\label{c.M}
 M=\begin{pmatrix}2\beta/Q&-2\beta/Q\\-\rho/Q^2&\gamma/Q+\rho/Q^2\end{pmatrix},
 \qquad G_j=(f_{j,K},f_{j,B}/Q)^{\mathsf t}.
\end{equation}
For complex vectors we take the maximum of the component moduli. For real matrices we use the maximum absolute row sum. Put
\begin{equation}\label{Transmission4}
B_*=\max\left(|p|,\sup_{y\ge0} Y^{-1/5}|U|\right),\qquad
 E_*=\sup_{y\ge0}\max\left(Y^{4/5}|f_K|,Y^{-1/5}|f_B|\right).
\end{equation}

\begin{lem}\label{c.inverse}
Under the finite bounds below, the solution of \eqref{Transmission3} corresponding to the augmented equation satisfies $B_*\le1.3\cdot10^{11}E_*$. The augmented equation is invertible.
\end{lem}

Set $\widehat E=E_*+10^{-42}B_*$.

\begin{lem}\label{Lem.exterior}
Let $U=(z,u)$ solve \eqref{Transmission3} with $B_*+E_*<\infty$. Then for $Y\ge10^6$,
\begin{equation}\label{Transmission17}
\begin{aligned}
|u|&\le 3\cdot10^6 B_*Y^{-.64}+140 \widehat E\,Y^{.2},\\
 |z|&\le 10^8 B_*Y^{-.64}+2\cdot10^4 \widehat E\,Y^{.2} .
\end{aligned}
\end{equation}
\end{lem}
\begin{proof}
For $Y\geq10^6$, writing $d$ for the second diagonal coefficient, we have
\begin{equation}\label{Transmission5}
a=\frac{2\beta Y w_y}{Q},\quad b=-\frac{\rho Y w_y}{Q^2},\quad d=\frac{\gamma Y w_y}{Q},\qquad
 \Rea a\ge.44,\quad |a|\le.8,\quad\Rea d\ge.26,
\end{equation}

\begin{equation}\label{Transmission6}
|b|\le4Y^{-.44},\qquad \n{Y w_y G}\le10^6 Y^{-.64}+10^{-42}Y^{.2},\qquad |Y w_y/Q|\le1 .
\end{equation}
The geometric kernel estimate is
\begin{equation}\label{Transmission14}
\frac1\pi\int_{\Gamma}\frac{(1+|\Ima\zeta|)^{1/5}}{|w+\zeta|^2}|\dd\zeta|
 \le \frac{9 Y^{1/5}}{\Delta(y)} .
\end{equation}
Indeed on $|\Ima\zeta|\le2Y$ use $|w+\zeta|^2\ge c^2\Delta^2+(y+\Ima\zeta)^2$ and integrate the quadratic kernel. In the rest use $|\Ima\zeta|-y$ as distance and integrate the power. In the variable $\log Y$ the forcing including the parameter terms is bounded by
\begin{equation}\label{Transmission16}
10^6 B_*Y^{-.64}+2\widehat E\,Y^{.2}.
\end{equation}
The kernel for a scalar equation $\partial_{\log Y}v=\mu v+f$ integrated from infinity is bounded by $(Y/Y')^{\inf\Rea\mu}$ for $Y'\ge Y$. For $f=O((Y')^\delta)$ the integral costs $(\inf\Rea\mu-\delta)^{-1}Y^\delta$. The off-diagonal term in the second row is $b(z-u)$ and $|z|+|u|\le2B_*Y^{.2}$. This first yields
\begin{equation}\label{Transmission18}
|u|\le5000 B_*Y^{-.24}+34 \widehat E\,Y^{.2}.
\end{equation}
Use the improved estimate in $Iu$, splitting the integral at $10^6$ and $Y/2$, and then in the first equation to get
\begin{equation}\label{Transmission19}
|z|\le 3\cdot10^5 B_*Y^{-.24}+5000 \widehat E\,Y^{.2}.
\end{equation}
A second substitution in $b(z-u)$ gives the power $-.68$ for this term. The parameter source limits the final power to $-.64$. Integrating the second row and then the first gives \eqref{Transmission17}.

The definition of $B_*$ controls the finite transition interval. The strict inequalities $.2<.26,.44$ are needed to discard the boundary terms at infinity.
\end{proof}

We take $3\cdot10^{30}\le Y_H=1+H\le4\cdot10^{30}$. The first $322$ of the $720$ coefficient intervals cover $[0,H]$ with a break at $y_*$. On each use $w=w_i+h_i t$, $|t|\le1/2$, and set
\begin{equation}\label{Transmission7}
y_i=\Ima w_i,\; Y_i=1+y_i,\; S_i=Y_i^{1/5},\;
 \Delta_i=\Delta(y_i),\; A_i(t)=h_i M(w_i+h_i t),\; P_i(t)=h_i G(w_i+h_i t).
\end{equation}
For $m_i$ an upper bound for $\|A_i\|$ on the real interval the tests are
\begin{equation}\label{Transmission8}
\frac{|h_i|}{\Delta_i}\le.328,\quad
 \sup_{|t|\le1}\n{A_i}\le3.85,\quad \sup_{|t|\le1}\n{P_i}\le1.35 S_i,\quad
 m_i\le3.62,\quad \frac{|h_i|}{2\Delta_i}\e^{m_i/2}\le.53 .
\end{equation}

\begin{equation}\label{Transmission9}
\frac{|h_i|}{2S_i}\e^{m_i/2}\max\left(Y^{-4/5},\frac{Y^{1/5}}{|Q|}\right)\le.62 .
\end{equation}
Use $S_1<1.01$ and $S_{i+1}\le1.09 S_i$. Let $U_i=U(w_i)$, $u_{ij}=u(w_i+h_i t_j)$, where $t_j,b_j$ are the $19$ Gauss nodes and weights on $[-1/2,1/2]$. The unknown real vector $v$ consists of the two parameters and the real and imaginary parts of $U_i/S_i,u_{ij}/S_i$. Replace the Cauchy integral by
\begin{equation}\label{Transmission10}
I_G v(w)=\frac1{\pi\ii}\sum_{i,j} b_j\left(
 \frac{h_i u_{ij}}{(w+w_i+h_i t_j)^2}
 -\frac{\ol{h_i u_{ij}}}{(w+\ol{w_i+h_i t_j})^2}\right)
\end{equation}
Solve on each segment from the center with $f=0$ and this discrete integral. If $P_i=h_iG$ and the Taylor coefficients of $h_i(I_G v,0)^{\mathsf t}$ are $q_{ij}$, the polynomial $L_i$ of degree $68$ is computed by
\begin{equation}
 L_{i,0}=U_i,\qquad (j+1)L_{i,j+1}
 =\sum_{k=0}^j A_{i,k}L_{i,j-k}+P_{i,j}p+q_{ij}\quad(0\le j<68).
\end{equation}
The real matrix $J_0$ is defined by the left sides of
\begin{equation}\label{Transmission11}
\begin{aligned}
\Ima L_1(-1/2)&=0, \\
 (L_i(1/2)-L_{i+1}(-1/2))/S_i&=0,\qquad
 ([L_i(t_j)]_2-u_{ij})/S_i=0 .
\end{aligned}
\end{equation}
with $L_{323}=0$ for the final matching row. Thus the finite matching matrix has $2+42\cdot322=13526$ rows and as many columns. Let $P_f$ retain the rows with $S_i>500$, excluding the first two.

On $|t|\le1/2$ let $V_i$ solve the equation for $U$ with $Iu$ unchanged, $f=0$ and $V_i(0)=U_i$.

\begin{lem}\label{Lem.segment}
Assume \eqref{Transmission8} and \eqref{Transmission9}. If $f$ is continuous on $\Gamma$ with $E_*<\infty$, then $V_i$ extends holomorphically to $|t|<1$ and
\begin{equation}\label{Eq.segment}
 \sup_{-1/2\le t\le1/2}|U(w_i+h_it)-V_i(t)|\le .62 S_i\widehat E,\qquad
 \sup_{|t|\le1}|V_i(t)|\le2200 S_i B_* .
\end{equation}
\end{lem}
\begin{proof}
By the variation of constants formula and \eqref{Transmission9},
\begin{equation}\label{Transmission20}
|U-V_i|\le .62S_i \widehat E .
\end{equation}
The coefficients of the equation for $V_i$ are holomorphic on the complex disk (independently of the regularity of $f$). We first show that the reflected poles of the integral term are outside the disk. For $\zeta\in\Gamma$ put $h=|y_i+\Ima\zeta|$. Evenness and the Lipschitz bound for $\Delta$ give $\Delta(\Ima\zeta)\ge\Delta_i-h$. If $h\le2\Delta_i$, then
\[
 |w_i+\zeta|^2\ge c^2(2\Delta_i-h)^2+h^2\ge\frac{4c^2\Delta_i^2}{1+c^2}.
\]
For $h>2\Delta_i$ the imaginary distance alone gives the last bound. Hence
\begin{equation}\label{Transmission21}
|w_i+\zeta|\ge\frac{2c}{\sqrt{1+c^2}}\Delta_i>.448\Delta_i
 \quad(\zeta\in\Gamma).
\end{equation}
By \eqref{Transmission8}, $|w_i+h_it+\zeta|\ge .267|w_i+\zeta|$ on $|t|\le1$. Thus $Iu(w_i+h_it)$ is holomorphic on the disk and continuous on its closure. The differential equation with $f=0$ extends $V_i$ there. The bound on $\|A_i\|$ there and the kernel estimate give
\begin{equation}\label{Transmission22}
\sup_{|t|\le1}|V_i(t)|\le \e^{3.85}\big(1.001+1.35+.328\cdot9/.267^2\big)S_iB_*<2200 S_i B_* .
\end{equation}
\end{proof}
\begin{lem}\label{Lem.quadrature}
Let $v$ consist of the normalized values of a solution of \eqref{Transmission3} and its two parameters. With $I_Gv$ and $L_i$ as above, we have \eqref{Transmission24} and \eqref{Transmission28} for $0\le y\le H$.
\end{lem}
\begin{proof}
For a function bounded by $M$ on the Bernstein ellipse of parameter $\chi$ the quadrature error is at most $4M\chi^{-38}/(1-\chi^{-1})$. Indeed the Chebyshev remainder after degree $37$ is bounded in the uniform norm by $2M\chi^{-38}/(1-\chi^{-1})$. The $19$-point Gauss rule is exact through degree $37$ and has positive weights of sum one. Hence the remainder is counted once in the integral and once at the nodes. For the interval $[-1/2,1/2]$ the ellipse with $\chi=3.73$ lies in the unit disk since $(\chi+\chi^{-1})/4<1$. Apply the estimate to the second component of $V_i(t)$ times the reflected Cauchy kernel, not to the actual trace of $U$. We also use
\begin{equation}\label{Transmission23}
\sum_{\pm,i}\frac{|h_i|S_i}{\pi|w+w_{\pm i}|^2}\le18\frac{Y^{.2}}\Delta .
\end{equation}
For each point $\zeta$ on the segment with center $w_{\pm i}$, $|w+\zeta|\le (1+.164/.448)|w+w_{\pm i}|$ by \eqref{Transmission8} and \eqref{Transmission21}, applied with $w_{\pm i}$ as center. Also $1+|\Ima\zeta|\ge Y_i-.164\Delta_i$ and $\Delta_i\le1.081Y_i$ for the parameters of the contour. Thus
\[
 \frac{S_i}{|w+w_{\pm i}|^2}\le\frac{(1+.164/.448)^2}{(1-.164\cdot1.081)^{.2}}
 \frac{(1+|\Ima\zeta|)^{.2}}{|w+\zeta|^2}\le2\frac{(1+|\Ima\zeta|)^{.2}}{|w+\zeta|^2}.
\]
Integrating over the segments and using \eqref{Transmission14} gives \eqref{Transmission23}. The contribution of the analytic quadrature error to the normalized bound is at most
\begin{equation}\label{Transmission25}
\frac{4\cdot2200\cdot18\cdot (3.73)^{-38}}{.267^2(1-1/3.73)}<6\cdot10^{-16}.
\end{equation}
It remains to replace $[V_i]_2$ by the actual trace $u$. Use the first estimate of \eqref{Eq.segment} separately in the integral and in the Gauss sum; no analytic extension of the source $f$ across the contour is required. Finally the missing integral on $[H,\infty)$ and its reflection are estimated by Lemma \ref{Lem.exterior}. These three contributions give
\begin{equation}\label{Transmission24}
|Iu-I_G v|\le\left(7\cdot10^{-16} B_*+
 \big(56+3000(Y/Y_H)^{.8}\big)\widehat E\right)\frac{Y^{.2}}\Delta .
\end{equation}
For the solution with $I_Gv$ and $f=0$ on the disk, the recursion defines the first $69$ Taylor coefficients. Cauchy's estimate and $\sum_{j=69}^\infty 2^{-j}=2^{-68}$ bound the Taylor error on the real interval by $2^{-68}$ times its supremum on the unit disk. Integrating the difference and using \eqref{Transmission24} yields
\begin{equation}\label{Transmission28}
\sup_{\mathrm{real}}\frac{|U-L_i|}{S_i}
 \le 6\cdot10^{-16}B_*+\big(40+2500 (Y_i/Y_H)^{.8}\big)\widehat E .
\end{equation}
The last row also uses \eqref{Transmission17}. These inequalities estimate the discretization error for all components, including those for which the source is only continuous.
\end{proof}

\begin{proof}[Proof of Lemma \ref{c.inverse}]
By Lemmas \ref{Lem.exterior} and \ref{Lem.quadrature}, it suffices to estimate the finite system with the errors in \eqref{Transmission17} and \eqref{Transmission28}.
For the near interactions retain the individual source bounds $a_i$ given by the left hand side of \eqref{Transmission9}. Write $e_i=e^{m_i/2}/2$, $\Gamma_i=\sup_{|t|\le1/2}\|P_i(t)\|/S_i$. Take lower bounds $D_{ik}^\pm$ by summing the real and imaginary intervals separately and computing the distance from zero, so that
\begin{equation}\label{Transmission33}
|w_i+h_i t+w_{\pm k}(v)|\ge D_{ik}^{\pm},\qquad |t|,|v|\le1/2,\quad t,v\in\R ,
\end{equation}
where $w_{+k}(v)=w_k+h_kv$ and $w_{-k}(v)=\ol{w_{+k}(v)}$. Define
\begin{equation}\label{Transmission34}
W_{ik}=\frac{|h_i h_k|S_k}{\pi S_i}\left((D_{ik}^+)^{-2}+(D_{ik}^-)^{-2}\right),\quad
 C_i=a_i+2e_i\sum_k W_{ik}a_k,
\end{equation}

\begin{equation}\label{Transmission35}
L_i^*=\frac{2e_i}{.96}\left(1.415+\frac{\Gamma_i+1.415\sum_k W_{ik}}2\right).
\end{equation}
For the continuous part in \eqref{Transmission20} the bound in the $i$-th segment is $a_i$ from its own source and $2e_i\sum_k W_{ik}a_k$ from the two applications of the integral, one on the true trace and the other at the nodes. Thus the bound for a matching row uses $C_i+1.09C_{i+1}$. To recover the solution use $|U_i|\le\sqrt2 S_i|v|$ and the variation of constants bound with $I_Gv$. This gives $L_i^*$, using $S_i/Y^{1/5}\le1/.96$. The tests are
\begin{equation}\label{Transmission36}
\max_i C_i\le2,\qquad \max_{i<m}(C_i+1.09 C_{i+1})\le3.7,\qquad \max_i L_i^*\le12 ,
\end{equation}
Let $R_0$ denote the numerical left inverse. Suppose $\|I-R_0J_0\|\le.01$, $\|R_0\|\le2.5\cdot10^9$, $\|R_0P_f\|\le300$. For rows with $S_i\le500$ one has $Y_i\le3.2\cdot10^{13}$, so the tail contribution in \eqref{Transmission28} is less than $.01\widehat E$. Applying $R_0$ to the rows, using the common $2\cdot10^{-15}B_*$ error and then recovering $U$, gives
\begin{equation}\label{Transmission38}
\begin{aligned}
.99 |v|&\le5\cdot10^{-6} B_*+(3.71\cdot2.5\cdot10^9+30000\cdot300)\widehat E,\\
 B_*&\le12|v|+10^{-13}B_*+3\cdot10^4 \widehat E.
\end{aligned}
\end{equation}
It follows that $B_*\le1.2\cdot10^{11}\widehat E$. Absorbing the $10^{-42}B_*$ term gives the assertion. For zero source $p=U=0$ on the contour. Since $Q$ has no zero there, $X=r=0$ on the boundary and hence inside by the maximum principle with a polynomial weight. Lemma \ref{c.index} gives surjectivity.
\end{proof}

% ---------------------------------------------------------------------
\subsection{The nonlinear correction}\label{S.correction}
Apply the complexification of the inverse in Lemma \ref{c.inverse} to $f$, with the source norm $\|f\|=E_*$ in \eqref{Transmission4}. Denote the residual for the corrected pair by $\Phi(f)$. In the complexified space we still use $F^\#(w)=F(-w)$, as in \eqref{Eq.split}; this is a complex linear operation. The real and imaginary parts here are taken with respect to the involution $F(w)\mapsto\overline{F(\bar w)}$, and each has norm at most $\|f\|$. Thus the estimate of Lemma \ref{c.inverse} gives $B_*\le b=2.6\cdot10^{11}\|f\|$. We take $\|f\|\le4e$ with $e=3\cdot10^{-46}$.
\begin{lem}\label{Lem.contourdef}
Let $e_1$ be an upper bound for $\max(Y^{1-\lambda}|K|,Y^{2-\lambda}|K^\prime|,Y^{1-\lambda}|B^\prime|)$ on $\Gamma$. For $\|f\|\le4e$, the map $\Phi$ satisfies
\begin{equation}\label{c.defect}
 \|\Phi(f)-\Phi(0)-f\|\le 10^{15}e_1 b+2\cdot10^{21}b^2 .
\end{equation}
\end{lem}
\begin{proof}
Put $A=X/W$, $\delta=1+\lambda-2\nu$. For $|A|\le L Y^q$ with the exponents $q=\delta,\lambda$ used below, the Schwarz formula gives
\begin{equation}\label{Correction5}
|\calS A|\le 50 L Y^q,\qquad |(\calS A)'|\le 2|A'|+10 L Y^q/\Delta .
\end{equation}
Indeed split at $|\Ima\zeta|=2Y$, use the distance to the reflected contour on the first interval and the paired kernels on the rest, and use reflection on the left. With $x=D\calS A$, $h=\calS r$ we use
\begin{equation}\label{Correction7}
x_p=(w+2)^{-p_2}x .
\end{equation}
Since $x=D\calS A=O(bY^{\lambda-\nu})$, the factor in \eqref{Correction7} gives growth of order $\lambda-\Rea\nu_p$. This preserves the relative weight with respect to the leading power of $Z_p$. By \eqref{Transmission3}, $X=(z-u)/Q$ and \eqref{Correction5},
\begin{equation}\label{Correction8}
\begin{aligned}
|A|&\le150bY^\delta,\qquad |A'|\le4\cdot10^8 bY^{\delta-1},\qquad |r'|\le2\cdot10^6 bY^{\lambda-1},\\
 |h|&\le50 bY^\lambda,\qquad |h'|\le6\cdot10^6 bY^{\lambda-1},\\
 |x_p|&\le3\cdot10^5 bY^{\lambda-\Rea\nu_p},\qquad
 |x_p'|\le7\cdot10^{10} bY^{\lambda-\Rea\nu_p-1}.
\end{aligned}
\end{equation}
Let $Z_1=Z_p+x_p$, $F_1=F_p+Vx_p+h$ with $V$ at $p=0$, and let
\begin{equation}\label{Correction9}
T_p=(\beta_p Z_p-V_p^\#)/D_p,\qquad J_p=V'x_p+h'+(V-V_p)x_p',\qquad v_p=\frac{J_p}{D_p+x_p'} .
\end{equation}
In fact $F_1'=(D_p+x_p')V_p+J_p$, so the corrected velocity is $V_p+v_p$. Substituting this identity into the two residuals and using $J_p=(D_p+x_p')v_p$, we obtain
\begin{equation}\label{Correction10}
\begin{aligned}
\Phi(f)&=(K_p,B_p)+L_p+N_p,\\
 L_{p,K}&=\E\big((\beta_p D_p^\#-V')x_p+(\beta_p Z_p^\#-V)x_p'-h'\big),\\
 L_{p,B}&=\E\big(\gamma_p h+(\gamma_p V-\beta_p V_p)x_p-T_pJ_p\big),\\
 N_p&=\big(\beta_p \E(x_p(x_p')^\#),\ \tfrac12v_p v_p^\#-\E((\beta_p x_p-T_p x_p')v_p)\big).
\end{aligned}
\end{equation}
The two parameter derivatives of the first term are included in the augmented inverse. Cauchy's inequality in the parameter disks and the estimates of the coefficients give
\begin{equation}\label{Correction11}
\begin{aligned}
\n{(K_p,B_p)-(K,B)-\sum_j p_j f_j}&\le 2\cdot10^{18}b^2,\qquad
 \n{L_p-L_0}\le 4\cdot10^{20} b^2,\\
 \n{N_p}&\le 10^{21} b^2 .
\end{aligned}
\end{equation}
For the linear term at $p=0$, Lemma \ref{Lem.variation} gives the error
\begin{equation}\label{Correction14}
\sE(X,r)=\big((\Od(K\calS A))',\ (K/W)\La r+B'\Od(\calS A)\big).
\end{equation}
Here $D^\#x=W\calS A$, so no derivative of $W$ occurs. If $e_1$ bounds $\max(Y^{1-\lambda}|K|,\allowbreak Y^{2-\lambda}|K'|,\allowbreak Y^{1-\lambda}|B'|)$, then $\|\sE\|\le10^{15}e_1 b$ by \eqref{Correction5}, $|1/W|\le9Y^{2-2\nu}$ and $\delta<1$. The finite bounds are
\begin{equation}\label{Correction15}
\n{(K,B)}\le e=3\cdot10^{-46},\qquad e_1\le10^{-35},
\end{equation}
For the quadratic terms use the numerator in \eqref{Correction9}. In particular
\begin{equation}\label{Correction12}
|J_p|\le 1.55\cdot10^{12} bY^{\lambda-1},\qquad \n{L_p}\le 3\cdot10^{15}b .
\end{equation}
The ratio $|x_p'/D_p|$ is less than $1/2$ throughout this ball; the far power in \eqref{Correction8} after division is $\lambda-2\Rea\nu_p<0$. Hence $(D_p+x_p')^{-1}$ can be expanded by a convergent geometric series. The formulas for $Z_p,F_p$, the chosen branch in \eqref{Exterior4}, and the complex linear operators in \eqref{Eq.split} show that the corrected residual is holomorphic in the complexified source ball. In the weighted norm this follows from the uniform estimates on smaller balls and the Cauchy integral formula along complex lines. Substitution in \eqref{Correction10} and addition of \eqref{Correction11} and \eqref{Correction14} yield \eqref{c.defect}.

This estimate is uniform up to both sides of the contour and hence at the center.
\end{proof}

\endgroup

% ---------------------------------------------------------------------

\begin{proof}[Proof of Lemma \ref{Lem.profile} for profile \textup{II}]
We use the contour \eqref{Transmission1}, the augmented operator \eqref{Contour14} and the source norm \eqref{Transmission4}. Recall that the two parameter columns are obtained by differentiating the entire family \eqref{Exterior3}, not only the displayed coefficients in \eqref{Eq.KB}.

Set $U=(QX+r,r)^{\rm T}$. Substituting $X=(U_1-U_2)/Q$ into \eqref{Eq.L}, and moving the Cauchy integral to the right, gives
\begin{equation}\label{Eq.contour}
 U'=
 \begin{pmatrix}
 2\beta/Q&-2\beta/Q\\
 -\rho/Q^2&(2\beta-1)/Q+\rho/Q^2
 \end{pmatrix}U+
 \binom{\displaystyle\frac{1}{\pi i}\int_\Gamma\frac{r(\zeta)}{(w+\zeta)^2}\dd\zeta}{0}
 +Gp-\binom{f_K}{f_B/Q}.
\end{equation}
The columns of $G$ are given by \eqref{c.M}. The boundary condition is $\ii U(w(0))=0$ and the condition at infinity is $U=O(Y^\lambda)$. As in Lemma \ref{c.index}, the two parameter directions compensate for the two real compatibility conditions. No separate endpoint equation at the origin is needed in this space.

Let $R_0$ be the approximate left inverse of the matching matrix $J_0$ in Subsection \ref{Subsec.inverse}. The interval tests for \texttt{B10.dat} give
\begin{equation}\label{Eq.fmat}
 \|I-R_0J_0\|\leq .000406,\qquad \|R_0\|\leq2.469\cdot10^9,\qquad
 \|R_0P_f\|\leq205 .
\end{equation}
There are $322$ intervals in the matrix calculation and $720$ intervals in the coefficient estimates. The response, matching and recovery bounds are
\begin{equation}\label{Eq.resp}
 \max_i C_i<1.949,\qquad\max_{i<322}(C_i+1.09 C_{i+1})<3.566,\qquad
 \max_i L_i^*<11.422 .
\end{equation}
By \eqref{Eq.fmat}, \eqref{Eq.resp} and Lemma \ref{c.inverse}, the inverse on the real space has norm at most $1.3\cdot10^{11}$. Applying the estimate to the real and imaginary parts separately, we have
\begin{equation}\label{Eq.inv2}
 \max\left\{|p|,\sup_\Gamma Y^{-\lambda}|U|\right\}\leq 2.6\cdot10^{11}\|f\| .
\end{equation}
The weights in \eqref{Eq.inv2} control the correction at infinity. In particular, $X/W$ grows at most as $Y^{1+\lambda-2\nu}$ at infinity, and $1+\lambda-2\nu<1$ is needed in \eqref{Eq.lift}.

We apply the inverse to an unknown source $f$, and denote the resulting residual by $\Phi(f)$. By Lemmas \ref{Lem.variation} and \ref{Lem.contourdef}, for $e=3\cdot10^{-46}$ and $\|f\|\leq4e$ we have
\begin{equation}\label{Eq.phiest}
 \|\Phi(0)\|\leq e,\qquad
 \|\Phi(f)-\Phi(0)-f\|\leq 10^{-20}(2.6\cdot10^{11})\|f\|+2\cdot10^{21}(2.6\cdot10^{11})^2\|f\|^2<.65e .
\end{equation}
For the second inequality in \eqref{Eq.phiest}, dividing the right hand side by $e$ at $\|f\|=4e$ gives $1.04\cdot10^{-8}+.64896<.65$. Applying Cauchy's estimate to the holomorphic map $\Phi(f)-\Phi(0)-f$ along complex lines through $\|f\|\le2e$, we get
\begin{align}
 \sup_{\|f\|\leq2e}\|I-D\Phi(f)\|&\leq\frac{.65e}{4e-2e}=.325,\label{Eq.contractII}\\
 \sup_{\|f\|\leq2e}\|f-\Phi(f)\|&\leq\|\Phi(0)\|+.325\cdot 2e\leq 1.65e<2e.\label{Eq.selfmapII}
\end{align}
It follows from \eqref{Eq.contractII} and \eqref{Eq.selfmapII} that $f\mapsto f-\Phi(f)$ has a unique fixed point in this ball. The map preserves the real symmetric subspace, and the fixed point obtained by iteration from zero belongs to this subspace. By \eqref{Eq.inv2},
\begin{equation}
 |p|\leq2.6\cdot10^{11}\cdot 2e=1.56\cdot10^{-34}.
\end{equation}
The continuation to the axis, \eqref{Eq.positive}, \eqref{Eq.tails} and the sign of $\ii D$ follow from Subsection \ref{Subsec.curve}, the estimates above and Appendix \ref{App.guide}. This completes the proof of Lemma \ref{Lem.profile}.
\end{proof}
\begin{proof}[Proof of Corollary \ref{Cor.all}]
By Theorem \ref{Thm.profiles}, with the normalization \eqref{Eq.scalecV}, we have two profiles satisfying \eqref{Eq.KB}, \eqref{Eq.positive} and \eqref{Eq.tails}. By \eqref{Eq.box},
\begin{equation}
 1<\beta<\frac32,\qquad 0<q<\frac13,\qquad
 (1+q)\nu<\frac43\cdot .28<1 .
\end{equation}
Thus both profiles satisfy Definition \ref{Def.profile}. Theorem \ref{Thm.local} gives \eqref{Eq.initial} and \eqref{Eq.graph} for each $g\ge0$. In the variables of \eqref{Eq.reconstruct}, by \eqref{stretch}, the leading coefficient of the terminal axial velocity is
\begin{equation}
 b_{\rm in}=\frac{(\nu c_R)^q\cos(\pi\nu q/2)}{(\beta-1)\cos^q(\pi\nu/2)}>0 .
\end{equation}
Under the dilation at the end of Section \ref{Sec.energy} this coefficient is multiplied by $\ell^{1-q}/T>0$. By Lemma \ref{terminal} the hypotheses of Theorem \ref{main} hold. Applying Theorem \ref{cross} and translating the singular time back to $T$ gives \eqref{Eq.corjet}. The values in \eqref{Eq.both} follow from \eqref{Eq.box} and
\begin{equation}
 2/q-1=\frac{\beta+1}{\beta-1}.
\end{equation}
Finally, Theorem \ref{Thm.drop} and \eqref{Eq.droplift} give the assertion on drops. The proofs of these assertions use only the admissibility of the two profiles; no interval calculation is required in passing from Theorem \ref{Thm.profiles} to Corollary \ref{Cor.all}.
\end{proof}

\begin{rem}
For profile \textup{I}, $0.43013126<\sigma_*<0.43013127$ by the center bounds in Section \ref{S.profileI}. Thus $\beta-1<\sigma_*<\beta$ in Proposition \ref{crosslabel}. The three powers of $\lambda$ in \eqref{ylabel} and \eqref{aslabel} are approximately $2.96731$, $0.64244$ and $5.29218$, respectively.
\end{rem}

\begin{rem}
Let $\{(Z_j,F_j)\}_{j\in J}$ be any family of admissible profiles. The arguments of Sections \ref{Sec.energy}-\ref{match} apply separately to each $j$. If the pairs $(\beta_j,\nu_j)$ are distinct, the corresponding solutions differ in at least one of the two quantities
\begin{equation}
 \lim_{t\uparrow T}\frac{\log\|\kappa(t)\|_\infty}{\log(1/(T-t))}=\beta_j,\qquad
 \lim_{x_1\downarrow0}\frac{\eta(T,x_1)}{x_1}=-\cot(\pi\nu_j/2).
\end{equation}
Neither the codimension nor the smallness constants are required to be uniform in $j$. Whether there are infinitely many such pairs remains open.
\end{rem}

\appendix
% ---------------------------------------------------------------------
\section{Verification of the profile estimates}\label{App.guide}

\subsection{The real axis and the endpoint map}
The rational input data, the programs used to verify the bounds in Sections \ref{S.profileI} and \ref{S.curve}, and the records of the calculations are available at
\begin{center}\url{https://github.com/Feng-Shao99/WaterWaves-Verification/releases/tag/v1.0.0}.\end{center}
The file \texttt{WaterWaves-Verification.zip} can be downloaded from this release. The numerical input specifies an approximate profile; the bounds on the continuous inverse and the nonlinear residual are needed to obtain an exact profile. The two inverse arguments also use the analytic estimates in the corresponding sections. All component paths below are relative to \texttt{profile-I} and \texttt{profile-II}. From the top level, \texttt{python3 check.py} checks the distributed SHA-256 manifest and the inequalities and consistency conditions in the stored tables. It does not regenerate the interval bounds. To reproduce the calculations from the numerical inputs use the commands below in new output directories.

For profile I the components of the finite input are specified in \eqref{family5}-\eqref{family12}. The real-axis calculation uses ball arithmetic. The lower bound for the finite rank problem uses the following additional check. Represent a real matrix by its dyadic center $2^{-b}A$ and a Frobenius error. Before a product of two integer matrices $A,B$ with common dimension $n$ check
\begin{equation}
 n\max_{i,j}|A_{ij}|\max_{i,j}|B_{ij}|<2^{127}.
\end{equation}
The same upper bound holds for each partial sum by the triangle inequality, so the dot products can be accumulated in signed $128$ bit integers without overflow. Truncation after division by $2^b$ costs at most $2^{-b}$ in each scaled entry. For centers $\widehat A,\widehat B$ with error radii $r_A,r_B$ and output dimensions $k,l$ this gives
\begin{equation}
 \|AB-\widehat C\|_F\le
 r_A\|\widehat B\|_F+r_B\|\widehat A\|_F+r_A r_B+\sqrt{kl}\,2^{-b},
\end{equation}
where in this formula $A,B$ denote the exact matrices represented by the centers. This is the error bound used with the fixed point product in \texttt{base/narrow/inverse\_sharp/exact.cpp}. The rational quadrature weights are enclosed first, using disjoint intervals for all the positive zeros and the derivative of the phase in \eqref{rational2}. For an interval $I$ with midpoint $x$ the interval Newton test is
\begin{equation}
 0\notin q_F'(I),\qquad x-q_F(x)/q_F'(I)\subset\mathrm{int}\,I .
\end{equation}
The derivative condition ensures uniqueness in $I$, and the inclusion gives existence there. The dimensions of the two rectangular matrices in the test of \eqref{rational9} are $4700$ by $1168$ and $4700$ by $1154$. The rational calculation gives
\begin{equation}
 \|B_0\|_F<134.137,\qquad
 \|\widehat{\mathbf L}W_0-\widehat{\mathbf C}V\|_{\mathrm{HS},*}<.000436,\qquad d_W>.01091 .
\end{equation}
The discretization error must be added to the finite test. The operators in \eqref{square27} act on the full space. In particular the bound $.000436$ cannot be substituted for $.000814$ in the comparison with the true operator.

In the estimate of \eqref{axis3} the interval calculation is performed on the numerator and denominator separately. For a Taylor model $\sum c_j t^j+E$ on $[-h,h]$, $\|E\|_\infty\le r$, an upper bound for its $L^2$ norm is
\begin{equation}
 \left(\sum_{i+j\ {\rm even}}\frac{2\rr(c_i\bar c_j)h^{i+j+1}}{i+j+1}\right)^{1/2}
 +\sqrt{2h}\,r .
\end{equation}
Use the weight at its larger endpoint where it is monotone. The contribution from the reflected interval has the same square norm. For a factor which vanishes at zero divide the Taylor polynomial by the corresponding power of the variable before applying this bound. For the parameter dependence use the first variation and an interval remainder. For example, if $H=B|D|^2$, the error for the first variation is computed using
\begin{equation}
 \delta B=\frac{\delta H-B\delta(|D|^2)}{|D|^2},\qquad
 \delta(|D|^2)=2\rr(\bar D\delta D).
\end{equation}
At infinity use the recursions for the shifted powers and integrate the remaining powers explicitly. For the exponential in \eqref{family11}, negative moments in the Cauchy integral are bounded by changing variables $v=\kappa_0/t$. For example
\begin{equation}
 \int_0^d t^{-a-1}e^{-\kappa_0/t}\dd t
 =\kappa_0^{-a}\int_{\kappa_0/d}^\infty v^{a-1}e^{-v}\dd v .
\end{equation}
The functions on the arc and the real axis must use exactly the same parameters. For the arc check the two copies of the rational input are compared before each run. For \eqref{eq.adj} the derivative of a term $R^{-1}$ is evaluated as $-\dot R/R^2$ with the lower bound for $|R|$ on that arc. The differentiated integrals in \eqref{family12} have their first four moments subtracted there. On the arc $|t-w|\ge t|w|/y_*$, which bounds the remainder without differentiation of the branch cut. The three commands below perform the finite rank calculation, the continuation test and the real axis estimates, respectively. The output directories are initially empty.
\begin{verbatim}
bash run_checks.sh linear /tmp/ww-linear
bash run_checks.sh arc    /tmp/ww-arc
bash run_checks.sh axis   /tmp/ww-axis
\end{verbatim}
The last command rebuilds the real-axis tables and then checks the inverse, the source map and the geometry. The target inequalities are \eqref{axis3}, \eqref{ax.test}, \eqref{high4}, \eqref{joint20} and the source bounds of \eqref{Eq.sourcebounds}.

\subsection{Enclosures for the second profile}
The first two entries of \texttt{inputs/B10.dat} are $3284,509$. The next four are $y_*,\delta,A,\varepsilon$ with $r_*=.36\delta$. The number of poles is $3284+2\cdot509=4302$. For each of the two coefficient columns $b$ the real poles use the coefficients directly. A width $a_i$ is replaced by the two pairs
\begin{equation}
 (a_i-iy_*,b_i-C_i),\qquad (a_i+iy_*,C_i),\qquad
 C_i=\frac{b_i-i b_{i+509}}{2(1-ia_i/y_*)}.
\end{equation}
Use the resulting list in reverse order in \eqref{Exterior5}. The branch of \eqref{Exterior4} is tested by a disk argument. For a proposed inverse center $z$ and radius $H_z$, use
\begin{equation}
 |\mathfrak W(z)-w_i|+R_t|h_i|+
 \sup_{|v|=H_z}|\mathfrak W(z+v)-\mathfrak W(z)-v\mathfrak W'(z)|
 <H_z|\mathfrak W'(z)| .\label{eq.branch}
\end{equation}
The remainder is bounded by the distances to the two poles. If the disk misses both poles, \eqref{eq.branch} permits an application of Rouch\'e's theorem to $\mathfrak W(z+v)-w_i-h_i t$ and $v\mathfrak W'(z)$ on $|v|=H_z$. There is exactly one root counted with multiplicity for every $|t|\le R_t$, and therefore that root is simple. By the implicit function theorem it depends holomorphically on $t$. Matching the roots at consecutive endpoints selects the branch normalized at infinity. This calculation also bounds the denominators of the rational recursion.

The complex balls in \texttt{ball.hpp} have centers evaluated with $448$ bits in MPFR. Before rounding the centers, the radii for sum, product and reciprocal are bounded by
\begin{equation}
 r_1+r_2,\qquad |z_1|r_2+(|z_2|+r_2)r_1,\qquad
 \frac{r}{|z|(|z|-r)}\quad (|z|>r).
\end{equation}
The allowance for midpoint rounding uses $2^{10-448}$. For logarithms one first excludes the cut, and the bound for the variation is $r/(|z|-r)$. For exponentials use $|e^v-1|\le2|v|$ for $|v|\le1/2$. With parameter disks the trigonometric error bound is $r(1+2r)$ for $r<.49$, in addition to rounding. Positive upper bounds use extended precision with at least $64$ significant bits and exponent range through $16384$, with outward inflation by $1+10^{-12}$ and addition of $10^{-800}$. The hypotheses on arithmetic are rounding to nearest, correctly rounded MPFR operations, the usual basic operation and square root bounds, and relative error below $10^{-15}$ for the auxiliary extended precision exponential in the range used. Fast arithmetic reassociation is excluded. The powers used for the scales are checked by $|S_i^5-Y_i|<10^{-14}Y_i$.

The coefficient estimates and the finite matching matrix use different subdivisions. The coefficient test uses $720$ intervals, including the region beyond $H$. The finite matrix uses the first $322$ intervals, with $H$ between $3.3609\cdot10^{30}$ and $3.3611\cdot10^{30}$. In particular the upper limit in \eqref{Transmission10} is $322$. The two counts are checked by \texttt{results/B10/ranges.csv} and the header of \texttt{rows.dat}. On a segment expand the products with a disk remainder, dividing by $h_i$ for a derivative with respect to $w$. For a polynomial tail with $|b_k|\le M2^{-k}$, for instance,
\begin{equation}
 \left|\sum_{k=n}^\infty b_k t^k\right|\le M\frac{(|t|/2)^n}{1-|t|/2}.
\end{equation}
For the parameter columns put $J_G=Y^{.64}\|Yw_y G\|$. Up to $Y=2^{210}$ and above $10^6$ one obtains $J_G<5600$. On the full finite cover the weaker bound is $1.3\cdot10^{10}$. Thus for $Y\ge2^{210}$ on this cover
\begin{equation}
 Y^{-.2}\|Yw_yG\|\le1.3\cdot10^{10}2^{-210\cdot .84}<10^{-42}.
\end{equation}
Beyond the last interval use \eqref{Exterior7}, the power recursion and the bound for the product of the rational factors. This explains both terms of \eqref{Transmission6}.

The following table gives outward bounds on the finite cover. The residual entries use the norm in \eqref{Transmission4}. The derivative weights are $Y^{1.8}$ for $K'$ and $Y^{.8}$ for $B'$.
\begin{center}
\begin{tabular}{|l|r|l|r|}
\hline
Quantity&Upper bound&Quantity&Upper bound\\ \hline
$Y^{.8}|K|$&$6.83\cdot10^{-47}$&$Y^{-.2}|B|$&$2.35\cdot10^{-46}$\\ \hline
$Y^{1.8}|K'|$&$5.00\cdot10^{-39}$&$Y^{.8}|B'|$&$2.00\cdot10^{-38}$\\ \hline
$\|A_i\|$ on the disk&$3.840$&$\|A_i\|$ on the segment&$3.616$\\ \hline
$\|P_i\|/S_i$ on the disk&$1.340$&$|h_i|/\Delta_i$&$.32767$\\ \hline
\end{tabular}
\end{center}
The lower bounds $\rr D\ge .1Y^{\nu-1}$ and $\rr(Q/w)\ge.001$ extend to the required domains by the minimum principle and the exterior asymptotics. For the bound on the real part of $D$, use a positive minimum on each bounded set and the leading power at infinity to recover comparability. At the origin the quotient in the second bound has its removable value.

We bound the rounding error in the computed left inverse as follows. Each quadrature node is isolated in an interval of radius $10^{-60}$ by opposite signs of the Legendre polynomial at the endpoints, before scaling to $[-1/2,1/2]$. At a zero $x$ of $P_{19}$, $(1-x^2)P_{19}'(x)=19P_{18}(x)$. Hence the weights on $[-1,1]$ are $2(1-x^2)/(19P_{18}(x))^2$; divide them by two for the interval $[-1/2,1/2]$. The complex contribution $a u+b\bar u$ is split into two real columns $a+b,i(a-b)$. Let $\widehat J$ be the stored binary matrix and let
\begin{equation}
 e_i\ge\sum_j|(J_0-\widehat J)_{ij}|,\qquad m_i\ge\sum_j|\widehat J_{ij}|.
\end{equation}
Here $e_i,m_i$ are local to this calculation. They include the input disk errors and the error of conversion to double precision. The candidate $R_0$ is treated as an exact matrix of dyadic numbers. With groups of $128$ products the accumulation error factor is bounded by
\begin{equation}
 \gamma_0=(256+3+\lceil13526/128\rceil)1.12\cdot10^{-16}.
\end{equation}
Indeed the error factor for a path of $j$ rounded operations is bounded by $j2^{-53}/(1-j2^{-53})$, with $j\le256+3+\lceil13526/128\rceil$ in the stated grouping. For the matrix product, the corresponding entrywise bound is $\gamma_0\sum_k |(R_0)_{ik}\widehat J_{kj}|$. Write $R_0J_0-R_0\widehat J=R_0(J_0-\widehat J)$ and sum the absolute errors over the column index. This yields the row test
\begin{equation}\label{eq.row}
 \sum_j |(I-R_0J_0)_{ij}|\le
 \sum_j|\delta_{ij}-{\rm fl}(R_0\widehat J)_{ij}|
 +\sum_k|(R_0)_{ik}|(e_k+\gamma_0m_k)+10^{-250}.
\end{equation}
The allowance at the end covers subnormal terms. The extended precision row sums are enlarged by $1+10^{-10}$. Columns $3,7,10$ of \texttt{results/B10/residuals.dat} bound $\|R_0\|,\|I-R_0J_0\|,\|R_0P_f\|$ by taking maxima over the rows. In this matrix test the numerical solution of a linear system is used to choose $R_0$, while \eqref{eq.row} verifies the defect of that candidate.

To recompute the enclosures and check them use
\begin{verbatim}
bash code/reproduce.sh /tmp/ww-contour 6
bash code/extended.sh  /tmp/ww-contour 6
python3 code/review.py /tmp/ww-contour/results
\end{verbatim}
The directory for the first command must be new. Running the last command with \texttt{results} as its argument checks stored tables. It does not repeat the interval calculations or the product in \eqref{eq.row}.

\subsection{Passage to the exact geometry}
For either profile write $D_*=Z_*'$ for the derivative of the exact map, and let $X=\ii Z_*(iy)$, $H=-\rr Z_*(iy)$. Direct differentiation gives
\begin{equation}\label{eq.peak}
 \frac{\dd H}{\dd X}=\frac{\ii D_*}{\rr D_*},\qquad
 \left.\frac{\dd^2 H}{\dd X^2}\right|_{\ii D_*=0}=\frac{\rr D_*'}{(\rr D_*)^2}.
\end{equation}
For profile I, on the intervals numbered $0$ through $10$ from zero the reference bound is $\rr D'>.04$. On intervals $101$ through $103$ it is $\rr D'<-70000$. On the remaining intervals $[a_0,a_1]$ the bounds are $\ii D>10^{-7}/\langle a_1\rangle$ before interval $101$ and $\ii D<-10^{-7}/\langle a_1\rangle$ after interval $103$. For the last infinite interval $\ii D<-.8y^{\nu-1}$. The bounds on the correction in \eqref{high4}, \eqref{nonlinear8} and the rescaling in \eqref{joint1} preserve these signs. Since $\partial_y\ii D_*=\rr D_*'$, there is just one positive critical ordinate. Evaluating on the two sides of the zero in interval $102$ gives
\begin{align}
 |y_b-1.080485183579375|&<5\cdot10^{-15},\\
 |X(y_b)-.709490507545|&<10^{-11},\\
 |H(y_b)-2.113370555117|<10^{-11},\qquad |H(0)-2.061554621342|<10^{-11}.
\end{align}
For profile II use disks about $iy$ in the domain where $\rr D_*>0$. Let $r$ be a lower bound for the radius, $D_*(iy)=a+ib$ and $t=|v-y|/r<1$. Schwarz's lemma applied to $(D_*-a-ib)/(D_*+a-ib)$ and the coefficient bound for functions with positive real part give
\begin{align}
 |\ii D_*(iv)-b|&\le2at/(1-t^2),\\
 |D_*'(iv)-D_*'(iy)|&\le(2a/r)((1-t)^{-2}-1).
\end{align}
For the first inequality, solving the disk condition for the image of $D_*$ gives a disk with imaginary center $b$ and radius $2at/(1-t^2)$. For the second, integrate the real part on concentric circles against the $j$-th Fourier mode and then let the radius tend to $r$. The coefficient of degree $j\ge1$ has modulus at most $2a/r^j$. Summing the derivative terms for $j\ge2$ gives the stated bound. At zero the derivative is in $(.05956,.05957)$ and the variation is below $.040$ for $|v|\le.001$. Near the positive crest the center derivative has real part in $(-39147.073,-39147.072)$ with variation below $10^4$ in a neighborhood of radius $3\cdot10^{-8}$. On the intervening intervals and the decreasing side, the test is $2a_+t/(1-t^2)<b_-$ with $a_+\ge a$, $0<b_-\le|b|$. The finite cover has $2307$ intervals. The resulting bounds are
\begin{equation}
\begin{aligned}
 |y_b-1.080461735829124|&<2\cdot10^{-15},\\
 |X(y_b)-.787913390324|&<10^{-12},\qquad |H(y_b)-2.599390146683|<10^{-12}.
\end{aligned}
\end{equation}
Finally we justify the derivative orders at infinity used in \eqref{Eq.tails}. For the second profile put $\alpha_p=\nu_p-s_p$. The contour gives a neighborhood of size $c|y|$ and $x_p=O(Y^{\lambda-\nu_p})$ after the change of parameters. Since $\lambda<2\nu_p-s_p$, differentiation by Cauchy's formula gives $D_* =m w^{\nu_p-1}+O(|w|^{\nu_p-1-s_p})$. Initially $V_*=c_p w^{\alpha_p}+O(|w|^{\lambda-\nu_p}+|w|^{\alpha_p-s_p})$. To improve the last error, on the axis the normal pressure derivative of \eqref{Eq.Ps} yields
\begin{equation}
 b_*\partial_y V_* -d_p\alpha_p V_* =\mathcal A(V_*,V_*)R_*,
 \qquad b_*=d_p y+O(Y^{1-s_p}).
\end{equation}
The pressure identity uses only sublinear growth of $|V_*|^2$ and of the harmonic term, which follows already from the initial bounds. For $|y-y'|\le Y/2$, the initial far-field bounds and Cauchy's estimate give $|V_*(iy)-V_*(iy')|\lesssim Y^{\alpha_p-1}|y-y'|$. In the complementary region use $|V_*(iy)|+|V_*(iy')|\lesssim Y^{\alpha_p}+(1+|y'|)^{\alpha_p}$. Integration gives $\mathcal A(V_*,V_*)=O(Y^{2\alpha_p-1})$, since $2\alpha_p<1$. With a smooth cutoff at distance $Y/2$, the same argument applies after differentiation: on the nearby interval use the scaled derivatives of the difference, and on the complementary interval differentiate the kernel and the cutoff. Thus $\mathcal A(V_*,V_*)R_*=O(Y^{2\alpha_p-\nu_p})=O(Y^{\alpha_p-s_p})$, also for scaled derivatives. Combining this bound with the asymptotics of $b_*$ and the pressure identity yields
\begin{equation}
 \left|y\partial_y(y^{-\alpha_p}V_*(iy))\right|\lesssim y^{-s_p}\quad(y\ge1).
\end{equation}
Since $s_p>0$ and the initial expansion gives $y^{-\alpha_p}V_*(iy)\to c_p e^{i\pi\alpha_p/2}$, integration from infinity gives $V_*(iy)-c_p(iy)^{\alpha_p}=O(y^{\alpha_p-s_p})$. Differentiating the same pressure identity, with the scaled derivative bounds just established, gives this estimate for all the remaining scaled derivatives. Extend to the right half-plane by the Poisson formula for the remainder, whose exponent $\alpha_p-s_p$ lies in $(-1,0)$. For the first profile the weighted estimates of \eqref{high4} first give the bounds through two derivatives. Away from zero the reflected equations are regular. In the far region rescale a disk by $|y|$ and divide $D,V$ by their leading powers. The known reflected factors are bounded by the half-plane estimates. The denominators in the reflected equations are bounded below after rescaling by \eqref{Eq.positive} and $b_*/y\gtrsim1$. Local holomorphic continuation on a disk of fixed rescaled radius, followed by the differentiated equations, gives the higher orders. This completes the geometric tests.

\section*{Acknowledgments}
F. Shao is supported by the China National Postdoctoral Program for Innovative Talents under Grant BX2026005. Z. Zhang is partially supported by the National Natural Science Foundation of China under Grant 12288101.

\section*{Disclosure of AI assistance}

We began investigating the problem studied in this paper in the middle of November 2026. We first asked GPT-6.2 Astra (OpenAI) to construct self-similar solutions to the two-dimensional irrotational water wave equations without gravity and surface tension. GPT-6.2 Astra obtained a self-similar solution by an analytic construction. However, we later realized that the gravity term could not be treated as a lower-order perturbation of this solution. In early December, with the aid of computer-assisted proofs, ChatGPT obtained another self-similar solution for which $\beta\approx1.276331768$ and the fluid angle at the singular time is approximately $46.8751^\circ$ (Profile I in Theorem \ref{Thm.profiles}). Since $\beta<2$, the coefficient $g(T-t)^{2-\beta}$ of the gravity term in the self-similar coordinates tends to zero as $t\uparrow T$. A second profile with fluid angle approximately $49.5966^\circ$ was subsequently constructed using computer-assisted proofs (Profile II in Theorem \ref{Thm.profiles}).

We then studied, together with GPT-6.3 Astra (OpenAI), whether these self-similar profiles could be used to construct finite-energy solutions in the presence of gravity. Our approach was motivated by the finite-codimensional stability analysis developed in our previous work with P. Zhang on the $d$-dimensional axisymmetric Euler equations without swirl (see \cite{SWZZaxis}). By truncating the self-similar profile at infinity and correcting finitely many unstable modes, we obtained solutions starting from smooth initial data which form a corner and are asymptotically self-similar near the singular time. This led to Theorem \ref{Thm.local}, which applies to general admissible profiles.

After obtaining this result, we recalled the works of Kinsey and Wu \cite{KW,Wu}, Agrawal \cite{Ag}, and C\'ordoba, Enciso and Grubic \cite{CEGCusps,CEG} on the well-posedness of water waves with angled crests. We started to investigate the problem whether the solutions constructed above could be continued beyond the singular time by using the existing local well-posedness results. However, we find that the terminal velocity in our construction is not Lipschitz at the corner (see \eqref{Eq.firstvelocity}), and the local existence results in these works are not applicable to our terminal data (see in particular \cite[Theorem 3.2]{Ag} and \cite[Section 3, (3.7)]{CEG}). We conjectured that the corner in our construction would immediately evolve into a cusp. We asked GPT-6.3 Astra to study this initial value problem with a corner, which led to Theorem \ref{main}. Theorem \ref{main} is an independent result on the initial value problem with a corner and is not restricted to the terminal data of our self-similar construction. Combining this theorem with the corner formation result yields Theorem \ref{cross} and Corollary \ref{Cor.all}.

The initial draft of this paper was generated by GPT-6.3 Astra. The authors subsequently checked the proofs and revised the mathematical exposition and the language of the manuscript. The authors take full responsibility for the mathematical correctness, originality, and integrity of the entire paper.


\begin{thebibliography}{999}

\bibitem{Ag} S. Agrawal, Rigidity of singularities of 2D gravity water waves, J. Differential Equations \textbf{268} (2020), 1220--1249.
\bibitem{AgCap1} S. Agrawal, \emph{Angled crested like water waves with surface tension: wellposedness of the problem}, Comm. Math. Phys. \textbf{383} (2021), 1409--1526.
\bibitem{AgUniformGravity} S. Agrawal, \emph{Uniform in gravity estimates for 2D water waves}, to appear in Analysis \& PDE, arXiv:2301.04599.
\bibitem{AgCap2} S. Agrawal, \emph{Angled crested like water waves with surface tension II: zero surface tension limit}, Mem. Amer. Math. Soc. \textbf{293} (2024), no. 1458.
\bibitem{WWAIT1} A. Ai, M. Ifrim and D. Tataru, Two-dimensional gravity waves at low regularity I: Energy estimates, Ann. Inst. H. Poincar\'e Anal. Non Lin\'eaire \textbf{43} (2026), 541--614.
\bibitem{WWABZ11} T. Alazard, N. Burq and C. Zuily, On the water-wave equations with surface tension, Duke Math. J. \textbf{158} (2011), 413--499.
\bibitem{WWABZ14} T. Alazard, N. Burq and C. Zuily, On the Cauchy problem for gravity water waves, Invent. Math. \textbf{198} (2014), 71--163.
\bibitem{WWAD} T. Alazard and J.-M. Delort, Global solutions and asymptotic behavior for two dimensional gravity water waves, Ann. Sci. \'Ec. Norm. Sup\'er. \textbf{48} (2015), 1149--1238.
\bibitem{AFT} C. J. Amick, L. E. Fraenkel and J. F. Toland, On the Stokes conjecture for the wave of extreme form, Acta Math. \textbf{148} (1982), 193--214.
\bibitem{Capillary} A. Carballeira, G. Castro-L\'opez, E. Garc\'ia-Ju\'arez, J. G\'omez-Serrano and M. Pasquariello, \emph{Self-similar solutions for capillary water waves}, arXiv:2611.31192.
\bibitem{Turning} A. Castro, D. C\'ordoba, C. Fefferman, F. Gancedo and M. L\'opez-Fern\'andez, Turning waves and breakdown for incompressible flows, Proc. Natl. Acad. Sci. USA \textbf{108} (2011), 4754--4759.
\bibitem{SplashCapillary} A. Castro, D. C\'ordoba, C. Fefferman, F. Gancedo and J. G\'omez-Serrano, Finite time singularities for water waves with surface tension, J. Math. Phys. \textbf{53} (2012), 115622.
\bibitem{Splash} A. Castro, D. C\'ordoba, C. Fefferman, F. Gancedo and J. G\'omez-Serrano, Splash singularity for water waves, Proc. Natl. Acad. Sci. USA \textbf{109} (2012), 733--738.
\bibitem{SplashAnnals} A. Castro, D. C\'ordoba, C. Fefferman, F. Gancedo and J. G\'omez-Serrano, Finite time singularities for the free boundary incompressible Euler equations, Ann. of Math. (2) \textbf{178} (2013), 1061--1134.
\bibitem{CWWhollow} R. M. Chen, S. Walsh and M. H. Wheeler, Finite-time self-similar implosion of hollow vortices, Math. Ann. \textbf{396} (2026), Paper No. 5.
\bibitem{CEGCusps} D. C\'ordoba, A. Enciso and N. Grubic, Local wellposedness for the free boundary incompressible Euler equations with interfaces that exhibit cusps and corners of nonconstant angle, Adv. Math. \textbf{433} (2023), 109299.
\bibitem{CEG} D. C\'ordoba, A. Enciso and N. Grubic, Finite-time singularity formation for angle-crested water waves, Duke Math. J. \textbf{175} (2026), 2125--2219.
\bibitem{WWCS} D. Coutand and S. Shkoller, Well-posedness of the free-surface incompressible Euler equations with or without surface tension, J. Amer. Math. Soc. \textbf{20} (2007), 829--930.
\bibitem{Splash3D} D. Coutand and S. Shkoller, On the finite-time splash and splat singularities for the 3-D free-surface Euler equations, Comm. Math. Phys. \textbf{325} (2014), 143--183.
\bibitem{NoSplashCS} D. Coutand and S. Shkoller, On the impossibility of finite-time splash singularities for vortex sheets, Arch. Ration. Mech. Anal. \textbf{221} (2016), 987--1033.
\bibitem{WWCraig} W. Craig, An existence theory for water waves and the Boussinesq and Korteweg-de Vries scaling limits, Comm. Partial Differential Equations \textbf{10} (1985), 787--1003.
\bibitem{DePBreak} T. de Poyferr\'e, \emph{Blow-up conditions for gravity water-waves}, arXiv:1407.6881.
\bibitem{DuPuYang} L. Du, Y. Pu and C. Yang, \emph{Nonexistence of cusp singularities for gravity waves of extreme form}, arXiv:2611.11776.
\bibitem{NoSplashFIL} C. Fefferman, A. D. Ionescu and V. Lie, On the absence of splash singularities in the case of two-fluid interfaces, Duke Math. J. \textbf{165} (2016), 417--462.
\bibitem{GSA14} \'{E}. Ghabache, T. S\'eon and A. Antkowiak, Liquid jet eruption from hollow relaxation, J. Fluid Mech. \textbf{761} (2014), 206--219.
\bibitem{GT} D. Gilbarg and N. S. Trudinger, \emph{Elliptic Partial Differential Equations of Second Order}, Springer, 2001.
\bibitem{WWHIT} J. K. Hunter, M. Ifrim and D. Tataru, Two dimensional water waves in holomorphic coordinates, Comm. Math. Phys. \textbf{346} (2016), 483--552.
\bibitem{WWIPg} A. D. Ionescu and F. Pusateri, Global solutions for the gravity water waves system in 2D, Invent. Math. \textbf{199} (2015), 653--804.
\bibitem{JLSreflection} J. Jang, J. Liu and M. Schrecker, Converging/diverging self-similar shock waves: From collapse to reflection, SIAM J. Math. Anal. \textbf{57} (2025), 190--232.
\bibitem{KZWedge} E. A. Karabut and E. N. Zhuravleva, Family of self-similar solutions with a free boundary in a fluid wedge, J. Fluid Mech. \textbf{1022} (2025), A22.
\bibitem{KM83} J. B. Keller and M. J. Miksis, Surface tension driven flows, SIAM J. Appl. Math. \textbf{43} (1983), 268--277.
\bibitem{KW} R. H. Kinsey and S. Wu, A priori estimates for two-dimensional water waves with angled crests, Camb. J. Math. \textbf{6} (2018), 93--181.
\bibitem{KSZ94} E. A. Kuznetsov, M. D. Spector and V. E. Zakharov, Formation of singularities on the free surface of an ideal fluid, Phys. Rev. E \textbf{49} (1994), 1283--1290.
\bibitem{WWLannes05} D. Lannes, Well-posedness of the water-waves equations, J. Amer. Math. Soc. \textbf{18} (2005), 605--654.
\bibitem{LannesBook} D. Lannes, \emph{The water waves problem: mathematical analysis and asymptotics}, Mathematical Surveys and Monographs, vol. 188, Amer. Math. Soc., 2013.
\bibitem{WWLindblad} H. Lindblad, Well-posedness for the motion of an incompressible liquid with free surface boundary, Ann. of Math. \textbf{162} (2005), 109--194.
\bibitem{LiuPego2019} J.-G. Liu and R. L. Pego, On local singularities in ideal potential flows with free surface, Chinese Ann. Math. Ser. B \textbf{40} (2019), 925--948.
\bibitem{LiuPego2021} J.-G. Liu and R. L. Pego, In search of local singularities in ideal potential flows with free surface, Proceedings of the International Consortium of Chinese Mathematicians, 2020, International Press, 2025, 407--451.
\bibitem{LHC76} M. S. Longuet-Higgins and E. D. Cokelet, The deformation of steep surface waves on water - I. A numerical method of computation, Proc. Roy. Soc. London Ser. A \textbf{350} (1976), 1--26.
\bibitem{LH76} M. S. Longuet-Higgins, Self-similar, time-dependent flows with a free surface, J. Fluid Mech. \textbf{73} (1976), 603--620.
\bibitem{LH80} M. S. Longuet-Higgins, On the forming of sharp corners at a free surface, Proc. Roy. Soc. London Ser. A \textbf{371} (1980), 453--478.
\bibitem{LHO95} M. S. Longuet-Higgins and H. Oguz, Critical microjets in collapsing cavities, J. Fluid Mech. \textbf{290} (1995), 183--201.
\bibitem{MRRSprofile} F. Merle, P. Rapha\"el, I. Rodnianski and J. Szeftel, On the implosion of a compressible fluid I: Smooth self-similar inviscid profiles, Ann. of Math. (2) \textbf{196} (2022), 567--778.
\bibitem{MRRSfinite} F. Merle, P. Rapha\"el, I. Rodnianski and J. Szeftel, On the implosion of a compressible fluid II: Singularity formation, Ann. of Math. (2) \textbf{196} (2022), 779--889.
\bibitem{WWNalimov} V. I. Nalimov, \emph{The Cauchy-Poisson problem}, Dinamika Sploshn. Sredy \textbf{18} (1974), 104--210 (in Russian).
\bibitem{Plotnikov} P. I. Plotnikov, A proof of the Stokes conjecture in the theory of surface waves, Stud. Appl. Math. \textbf{108} (2002), 217--244.
\bibitem{SWZspiral} F. Shao, D. Wei and Z. Zhang, Self-similar algebraic spiral solution of 2-D incompressible Euler equations, Ann. PDE \textbf{11} (2025), Paper No. 13.
\bibitem{SWZrelativistic} F. Shao, D. Wei and Z. Zhang, Self-similar imploding solutions of the relativistic Euler equations, Ann. PDE \textbf{12} (2026), Paper No. 18.
\bibitem{SWZZaxis} F. Shao, D. Wei, P. Zhang and Z. Zhang, Self-similar blow-up solutions of $d$-dimensional incompressible Euler equations with $C^{1,(1-2/d)-}$ velocity, arXiv:2605.19716 (2026).
\bibitem{SWWZshock} F. Shao, S. Wang, D. Wei and Z. Zhang, Self-similar shock waves: Collapse and reflection with superlinear rates, Discrete Contin. Dyn. Syst. \textbf{55} (2026), 326--350.
\bibitem{WWSZ08} J. Shatah and C. Zeng, Geometry and a priori estimates for free boundary problems of the Euler equation, Comm. Pure Appl. Math. \textbf{61} (2008), 698--744.
\bibitem{Stokes1847} G. G. Stokes, \emph{On the theory of oscillatory waves}, Trans. Cambridge Philos. Soc. \textbf{8} (1847), 441--455.
\bibitem{Toland1978} J. F. Toland, On the existence of a wave of greatest height and Stokes's conjecture, Proc. Roy. Soc. London Ser. A \textbf{363} (1978), 469--485.
\bibitem{VarWeiss} E. V\u{a}rv\u{a}ruc\u{a} and G. S. Weiss, A geometric approach to generalized Stokes conjectures, Acta Math. \textbf{206} (2011), 363--403.
\bibitem{WZBreak} C. Wang and Z. Zhang, Break-down criterion for the water-wave equation, Sci. China Math. \textbf{60} (2017), 21--58.
\bibitem{WWWu97} S. Wu, Well-posedness in Sobolev spaces of the full water wave problem in 2-D, Invent. Math. \textbf{130} (1997), 39--72.
\bibitem{WWWu99} S. Wu, Well-posedness in Sobolev spaces of the full water wave problem in 3-D, J. Amer. Math. Soc. \textbf{12} (1999), 445--495.
\bibitem{WWWu09} S. Wu, Almost global wellposedness of the 2-D full water wave problem, Invent. Math. \textbf{177} (2009), 45--135.
\bibitem{WuS} S. Wu, \emph{On a class of self-similar 2D surface water waves}, arXiv:1206.2208.
\bibitem{Wu} S. Wu, Wellposedness of the 2D full water wave equation in a regime that allows for non-$C^1$ interfaces, Invent. Math. \textbf{217} (2019), 241--375.
\bibitem{WWYosihara} H. Yosihara, Gravity waves on the free surface of an incompressible perfect fluid of finite depth, Publ. Res. Inst. Math. Sci. \textbf{18} (1982), 49--96.
\bibitem{ZKFL00} B. W. Zeff, B. Kleber, J. Fineberg and D. P. Lathrop, Singularity dynamics in curvature collapse and jet eruption on a fluid surface, Nature \textbf{403} (2000), 401--404.
\bibitem{WWZZ} P. Zhang and Z. Zhang, On the free boundary problem of three-dimensional incompressible Euler equations, Comm. Pure Appl. Math. \textbf{61} (2008), 877--940.
\bibitem{ZK} N. M. Zubarev and E. A. Karabut, Exact local solutions for the formation of singularities on the free surface of an ideal fluid, JETP Lett. \textbf{107} (2018), 412--417.
\end{thebibliography}
\end{document}